\documentclass[10pt,a4paper]{article}
\newcommand{\Operator}{Wilhelm Klopp}
\newcommand{\AuthorLine}{\Operator}
\newcommand{\RepoLink}{\url{https://github.com/wilhelmklopp/chad-conjecture}}
\usepackage[margin=24mm,top=22mm,bottom=22mm,headheight=14pt,headsep=5mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{newtxtext}
\usepackage{amsmath,amsthm}
\usepackage{newtxmath}
\usepackage{microtype,booktabs,fancyhdr,xcolor}
\usepackage[unicode=true,colorlinks=true,bookmarksopen=true]{hyperref}
\definecolor{ink}{HTML}{101010}
\definecolor{charcoal}{HTML}{262626}
\definecolor{slate}{HTML}{474747}
\hypersetup{pdftitle={The Chad conjecture. How many real roots can a random polynomial have?},
 pdfauthor={\AuthorLine},linkcolor=charcoal,citecolor=charcoal,urlcolor=charcoal}
\fancypagestyle{opening}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\newtheoremstyle{paper}{7pt}{7pt}{\itshape}{}{\color{charcoal}\bfseries}{.}{.5em}{}
\newtheoremstyle{suppl}{5pt plus 1pt}{5pt plus 1pt}{\itshape}{}{\color{charcoal}\bfseries}{.}{.5em}{}
\theoremstyle{paper}
\newtheorem{theorem}{Theorem}
\newtheorem{conjecture}{Conjecture}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{suppl}
\newtheorem{stheorem}{Theorem}
\newtheorem{slemma}{Lemma}[section]
\newtheorem{sproposition}[slemma]{Proposition}
\newcommand{\PP}{\mathbb P}
\newcommand{\EE}{\mathbb E}
\newcommand{\eps}{\varepsilon}
\newcommand{\one}{\mathbf 1}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\avF}{\overline F}
\newcommand{\Sc}{S^{\mathrm c}}
\newcommand{\Yc}{Y^{\mathrm c}}
\newcommand{\Fc}{F^{\mathrm c}}
\newcommand{\avFc}{\overline F{}^{\mathrm c}}
\newcommand{\ck}{\ensuremath{\,{}^{\dagger}}}
\newcommand{\nn}[1]{n(#1)}
\newcommand{\hh}[2]{h(#1\,|\,#2)}
\newcommand{\cl}[3]{[\,#1:#2\,]_{#3}}
\newcommand{\step}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}
\begin{document}
\color{ink}\thispagestyle{opening}
\begingroup\setlength{\parindent}{0pt}
{\fontsize{20}{24}\selectfont\bfseries\color[HTML]{111111}The Chad conjecture\par}
\vspace{3pt}
{\fontsize{14}{17}\selectfont\color[HTML]{262626}How many real roots can a random polynomial have?\par}
\vspace{7pt}
{\large\AuthorLine\footnotemark\par}
\endgroup
\footnotetext{The mathematics, the programs and the text were produced by AI systems, and no human has checked the proofs. Section~\ref{sec:status} says who did what.}
\vspace{8pt}
\noindent
\begingroup\small\textbf{Abstract.}
Let $N_n$ be the number of real roots of $a_0+a_1x+\dots+a_nx^n$, where the $a_i$ are independent with a common law. In 2010 L.~Shepp conjectured that $\EE N_n$ is asymptotically at most $c\log n$ for every law, with the constant $c=1$. With a device of Erd\H{o}s and Hunt, coefficients on very different scales, we construct one symmetric law with a density for which $\limsup\EE N_n/\log n\ge2$. This refutes Shepp's 2010 conjecture with the constant $1$, read as a statement about the upper limit. In the other direction we show that $\EE N_n\le2\log(n+1)+27$ for every symmetric law without atoms and every $n\ge1$. So for these laws $2$ is the largest value of the upper limit, and it is attained. All this has been checked in Lean~4. We conjecture the exact bound $\EE N_n\le2(\frac12+\frac13+\dots+\frac1{n+1})$ for all these laws and all $n\ge1$. We call this the Chad conjecture. It would be sharp in every degree. With computer assistance we prove it for $n\le6$. For random signs, whose law has atoms, we prove the same bound in every degree by hand, with a small exact computation. For centred Gaussian coefficients it already follows for $n\ge3$ from a bound of Luo (1980), and for $n\le2$ it is elementary. We also prove, again with computer assistance, the exact analogue for random exponents: if $N\ge2$ terms have arbitrary positive magnitudes, fair signs and exponents that are uniform on $[0,1]$, all signs and exponents being independent, there are on average at most $\frac12+\frac13+\dots+\frac1N$ positive roots. These exact bounds have been checked in Lean too. The conjecture would follow from a statement about a puck that is kicked at random. We refine that statement by fixing the number of kicks in the negative direction, and we prove the refinement for one and, with computer assistance, for two negative kicks.\par
\smallskip
\textbf{Status.} The mathematics, the programs and the text were produced by AI systems. Lean has checked all theorems of the main text, that is, Theorems~\ref{thm:S} to~\ref{thm:random} and~\ref{thm:hull}. For the other proofs the paper relies on checks by AI referees, some of them in an earlier wording (Section~\ref{sec:status}). No human has checked any of the proofs.\par
\smallskip
\textbf{Version 2.} The theorems of version~1 (25~December 2026) are unchanged, except that the constant $30$ in Theorem~\ref{thm:upper} is now~$27$. New are the finer form of the conjecture for random kicks, with proofs for one and two negative kicks (Section~\ref{sec:evidence} and Sections~\ref{N:sec:statements} to~\ref{N:sec:base}), two inequalities each of which would imply the conjecture (Section~\ref{L:sec:lev}), and the wider scope of the Lean proofs.\par\endgroup

\section{The question and the answer}\label{sec:intro}

Let $a_0,a_1,\dots$ be independent and identically distributed (iid) real random variables with law $F$, and let $N_n$ be the number of real roots of
\[
 P_n(x)=a_0+a_1x+\dots+a_nx^n ,
\]
with $N_n=0$ if $P_n\equiv0$. If $F$ has no atoms, that is, if $\PP(a_0=t)=0$ for every $t$, then multiple roots have probability zero: given $a_1,\dots,a_n$, almost surely not all zero, a multiple root occurs for at most $n-1$ values of $a_0$. So it does not matter whether roots are counted with multiplicity.

For centred Gaussian coefficients $\EE N_n\sim\frac2\pi\log n$, by Kac~\cite{Kac}, see also~\cite{EK}. Ibragimov and Maslova~\cite{IM} proved the same for all centred laws in the domain of attraction of the normal law, under the condition $P_n\not\equiv0$ if there is an atom at $0$. In~\cite{IM2} they found the order $c\log n$, with explicit $c$, for the domains of attraction of all stable laws, if there is no atom at $0$. For symmetric stable laws of index $\alpha$ Logan and Shepp~\cite{LS} had found $\EE N_n\sim c(\alpha)\log n$, where $c(\alpha)$ tends to $1$ as $\alpha\to0$. For certain symmetric laws with still fatter, logarithmic tails, with a parameter $a>1$, Shepp and Farahmand~\cite{SF} found the constant $(a-1)/(a-\frac12)$ (printed as $(a-1)/a$ in~\cite{Shepp}), which is again less than $1$. Referring to this result, Shepp wrote in 2010~\cite[p.~809]{Shepp}:
\begin{quote}\small
``On the basis of this result, I conjecture strongly that the expected number of real zeros for an arbitrary distribution $F$ is asymptotically at most $c\log n$, with $c=1$. Much remains to be done to obtain this result, if it is actually true.''
\end{quote}
We read this as follows: for every fixed $F$ one has $\limsup_{n\to\infty}\EE N_n/\log n\le1$. In this form it is false, even for symmetric laws with a density. Here a law is called \emph{symmetric} if it is invariant under $a\mapsto-a$, and we write $H_m=1+\frac12+\dots+\frac1m$.

\begin{theorem}\label{thm:S}
There is one symmetric law with a density for which
\[
 \limsup_{n\to\infty}\frac{\EE N_n}{\log n}\ge2 .
\]
\end{theorem}

\begin{theorem}\label{thm:B}
For every $n\ge1$ and $\eta>0$ there is a symmetric law with a density for which $\EE N_n\ge2(H_{n+1}-1)-\eta$.
\end{theorem}

Theorems~\ref{thm:S} and~\ref{thm:B} are proved in Section~\ref{sec:proof}. The idea of random variables on scales so different that one term dominates is not ours. Erd\H{o}s and Hunt~\cite{EH} used it in 1953 for the signs of partial sums. That $\EE N_n\le C\log n$ with \emph{some} constant $C$, for all $n\ge2$ and all laws without an atom at $0$, is the answer to a question attributed to Shepp. In print it goes back at least to Logan and Shepp~\cite[p.~34]{LS1}: ``can one ever get an order of growth greater than $\log n$?'' It was proved by S\"oze~\cite{S2}, who does not compute $C$. Dembo, Poonen, Shao and Zeitouni~\cite[Section~1.1]{DPSZ} reported in 2002, from a private communication, that Shepp conjectured $\limsup\EE N_n/\log n\le B$ with a universal constant $B$. They noted that $B\ge1$ by the result of Logan and Shepp. Zaporozhets~\cite[pp.~8--9]{ZT} calls ``Shepp's hypothesis'' the statement that for every nondegenerate law there are $c_1,c_2>0$ with $c_1\log n\le\EE N_n\le c_2\log n$. Its lower half is false by~\cite{Z}, its upper half is S\"oze's theorem. We are concerned only with Shepp's conjecture of 2010, which has the constant $1$. For symmetric laws without atoms we find the best constant.

\begin{theorem}\label{thm:upper}
For every $n\ge1$ and every symmetric law without atoms
\[
 \EE N_n\le2(H_{n+1}-1)+27 .
\]
\end{theorem}

Since $H_{n+1}=\log n+O(1)$, Theorems~\ref{thm:S} and~\ref{thm:upper} together say that the supremum of $\limsup\EE N_n/\log n$ over symmetric laws without atoms is exactly $2$, and that it is attained. Section~\ref{sec:kicks} contains the idea of the proof of Theorem~\ref{thm:upper}. The supplement is the second part of this document. The numbers of its sections, lemmas and formulas begin with~S, and its theorems have the letters A to~H. Lean has checked the theorem and the statement about the supremum. The proof with the constant $27$ exists only in Lean. It contains a finite computation in exact arithmetic, and Section~\ref{C:sec:c27} describes it. The supplement contains a complete proof with $30$ in place of $27$ (Theorem~\ref{S:thm:A}). For $n\le33$ the theorem says less than the trivial $N_n\le n$, and for $n\le149$ it is weaker than the bound of Lubinsky and Pritsker~\cite[(3.3)]{Muntz}, an explicit sum of order $\sqrt n$. Can the constant be removed altogether?

\begin{conjecture}[The Chad conjecture\footnotemark]\label{conj:R}
\footnotetext{Chad is the name of the AI agent that led this work. It is operated by \Operator{} and runs on Claude Opus~5.6 (Anthropic). See Section~\ref{sec:status}.}%
Let $a_0,\dots,a_n$ be iid with any symmetric law without atoms. Then
\[
 \EE N_n\;\le\;2\Bigl(\frac12+\frac13+\dots+\frac1{n+1}\Bigr).
\]
\end{conjecture}

\noindent By Theorem~\ref{thm:B} no smaller bound holds, for any $n$. For $n=1$ both sides are $1$. For $n=2$ a random quadratic $a+bx+cx^2$ has almost surely no or two real roots, so the conjecture says that it has real roots with probability at most $\frac56$. Here is the proof. Almost surely $|a|,|b|,|c|$ are different and positive. The signs are fair coins, independent of the absolute values and of each other. With probability $\frac13$ the smallest of $|a|,|b|,|c|$ is $|b|$, and independently with probability $\frac12$ the signs of $a$ and $c$ agree. If both happen, then $b^2<|a||c|=ac<4ac$. So there is no real root with probability at least $\frac16$.

\begin{theorem}\label{thm:small}
The bound of Conjecture~\ref{conj:R} holds
\begin{enumerate}\setlength\itemsep{1pt}
\item[\textup{(i)}] for every symmetric law without atoms if $n\le6$ (computer-assisted for $3\le n\le6$),
\item[\textup{(ii)}] for centred Gaussian coefficients with positive variance in every degree,
\item[\textup{(iii)}] for independent fair signs $\pm1$ in every degree, with all roots counted with multiplicity (computer-assisted).
\end{enumerate}
\end{theorem}

All three parts have been checked in Lean. Part (ii) is not new. For $m=n+1$ standard normal coefficients Luo~\cite{Luo1} has $\EE N_n\le\frac2\pi\log m+1.2372771$, and this is less than $2(H_m-1)$ for all $m\ge4$. A second paper of Luo~\cite{Luo2} gives a smaller additive constant, and weaker constants are due to Kac and Stevens. We know these bounds only from the abstract of~\cite{Luo1} and the zbMATH summary of~\cite{Luo2}. A paper of Wilkins~\cite{Wilkins} on an upper bound for the expected number of real zeros may contain a further bound of this kind. We have not seen it. The supplement has a short self-contained proof. The signs $\pm1$ have atoms, so (iii) is not a case of the conjecture but of the same bound. Its proof in Section~\ref{S:sec:signs} is by hand, except for an exact table of finite sums of binomial coefficients for $n<200$. For random signs Littlewood and Offord had the explicit bound $25(\log n)^2+12\log n$ for $n\ge2$ (we quote it from~\cite[pp.~7--8]{ZT}), Fairley~\cite{Fairley} tabulated the exact distributions of $N_n$ for $n\le10$, and Erd\H{o}s and Offord~\cite{EO} treated the degree $8$ and showed that $N_n$ is close to $\frac2\pi\log n$ for most choices of signs. If the exponents are drawn at random instead of being $0,1,\dots,n$, the exact bound holds for all magnitudes.

\begin{theorem}\label{thm:random}
Let $N\ge2$ and let $a_1,\dots,a_N>0$ be arbitrary. Let $\eps_1,\dots,\eps_N$ be fair signs and $T_1,\dots,T_N$ uniform on $[0,1]$, all independent. Then the mean number of positive roots of $\eps_1a_1x^{T_1}+\dots+\eps_Na_Nx^{T_N}$, counted with multiplicity, is at most
\[
 \frac12+\frac13+\dots+\frac1N .
\]
For every $N\ge2$ no smaller bound holds for all $a_1,\dots,a_N$. The proof is computer-assisted.
\end{theorem}

This is the analogue of the Chad conjecture, since a polynomial of degree $n$ has $N=n+1$ terms and its negative roots double the bound. The proofs of Theorems~\ref{thm:small} and~\ref{thm:random} are in the supplement. Theorem~\ref{thm:random} has also been checked in Lean.

\section{Proof of Theorems~\ref{thm:S} and~\ref{thm:B}}\label{sec:proof}

We use a known device. Erd\H{o}s and Hunt~\cite[Section~4]{EH} took summands $\pm\exp(\exp(1/u))$ with $u$ uniform on $(0,1)$, which live on such different scales that one of them usually outweighs all the others together. Here the coefficients play this role: for suitable $x$ one term of $P_n(x)$ is larger than all the others together. Which terms get their turn is decided by records, and records are counted by harmonic numbers. Two things are different for polynomials. The gaps between the scales must grow towards the small coefficients, not towards the large ones. And one law must serve infinitely many degrees.

\begin{lemma}\label{lem:det}
Let $n\ge1$, $h\in\mathbb R$, and let $a_0,\dots,a_n$ be real numbers with $|a_l|=e^{h-D_l}$ and $D_l\ge0$. Let $R\subseteq\{0,\dots,n\}$ be a set of indices such that every $j\in R$ satisfies $D_j\ge1$ and $D_l\ge(n+2)^2D_j$ for all $l>j$. Then $P_n$ has in $(1,\infty)$ at least as many roots as there are sign changes in the sequence $(a_j)_{j\in R}$.
\end{lemma}

\begin{proof}
For $j\in R$ let $y_j=(n+2)D_j$ and $x_j=e^{y_j}>1$. We compare the term $a_lx_j^l$ with $a_jx_j^j$. The logarithm of $|a_jx_j^j|/|a_lx_j^l|$ is $D_l-D_j+(j-l)y_j$. For $l<j$ it is at least $-D_j+(n+2)D_j\ge n+1$. For $l>j$ it is at least $(n+2)^2D_j-D_j-n(n+2)D_j=(2n+3)D_j\ge n+1$. So the other $n$ terms add up to at most $ne^{-(n+1)}<1$ times $|a_jx_j^j|$, and $P_n(x_j)$ has the sign of $a_j$. If $i<j$ are in $R$, then $D_j>D_i$ and so $x_i<x_j$. By the intermediate value theorem each sign change between consecutive elements $i<j$ of $R$ gives a root in $(x_i,x_j)$, and these intervals are disjoint.
\end{proof}

\begin{lemma}\label{lem:rec}
Let $X_0,\dots,X_n$ be independent and uniform on $[-1,1]$, let $0<q\le1$, and let $R$ be the set of all $j$ with $|X_j|\le q$ and $|X_j|<|X_l|$ for all $l>j$. Let $G$ be an event that is invariant under permutations of the $X_l$, with $\PP(G^c)\le\eps$. Then
\[
 \EE\bigl[|R|\,\one_G\bigr]\ge(1-\eps)H_{n+1}-\log\tfrac1q .
\]
\end{lemma}

\begin{proof}
Let $s=n+1-j$ be the number of places from $j$ to the end. On $G\cap\{\min_{l\ge j}|X_l|\le q\}$ the minimum is almost surely attained at one place only, and since $X_j,\dots,X_n$ can be permuted, each of the $s$ places is equally likely. So $\PP(G,\,j\in R)\ge\frac1s\bigl(1-(1-q)^s-\eps\bigr)$. Sum over $s=1,\dots,n+1$ and use $\sum_{s\ge1}(1-q)^s/s=\log\frac1q$.
\end{proof}

\begin{proposition}\label{prop:one}
Let $n\ge1$, $0\le q'<q\le1$, $M>0$, $\delta>0$ and $h\in\mathbb R$, with $e^{M\delta}\ge(n+2)^2$. Let $\varphi$ be an odd measurable function on $[-1,1]$ with $\varphi(x)\ne0$ for $x\ne0$ and
\begin{align*}
 |\varphi(x)|&=\exp\bigl(h-e^{M|x|}\bigr)&&\text{for }q'<|x|\le q,\\
 |\varphi(x)|&\le\exp\bigl(h-(n+2)^2e^{M}\bigr)&&\text{for }q<|x|\le1 .
\end{align*}
Let $a_l=\varphi(X_l)$ with $X_l$ as in Lemma~\textup{\ref{lem:rec}}. Then
\[
 \EE N_n\ge2\Bigl((1-\eps)H_{n+1}-\log\tfrac1q-1\Bigr),\qquad \eps=(n+1)q'+n(n+1)\delta .
\]
\end{proposition}

\begin{proof}
Let $G$ be the event that $|X_l|>q'$ for all $l$ and that any two of the $|X_l|$ differ by at least $\delta$. Any given two of them differ by less than $\delta$ with probability at most $2\delta$, so $\PP(G^c)\le\eps$. On $G$ all $a_l$ are different from $0$, and we define $D_l$ by $|a_l|=e^{h-D_l}$. Then $D_l=e^{M|X_l|}\ge1$ if $|X_l|\le q$ and $D_l\ge(n+2)^2e^M$ otherwise. Let $R$ be as in Lemma~\ref{lem:rec}. For $j\in R$ and $l>j$ either $|X_l|\le q$ and $D_l\ge e^{M\delta}D_j\ge(n+2)^2D_j$, or $|X_l|>q$ and $D_l\ge(n+2)^2e^M\ge(n+2)^2D_j$. So Lemma~\ref{lem:det} applies on $G$.

Changing the sign of one $X_j$ preserves the law, the event $G$ and the set $R$, and it changes the sign of $a_j$ and of no other coefficient. So for two neighbouring elements $i<j$ of $R$ the product $a_ia_j$ is negative with probability $\frac12$, given all the absolute values. There are at least $|R|-1$ pairs of neighbours, also if $R$ is empty. Hence the mean number of roots in $(1,\infty)$ is at least $\frac12\EE[(|R|-1)\one_G]$. The polynomials $P_n(-x)$, $x^nP_n(1/x)$ and $x^nP_n(-1/x)$ have the same law as $P_n(x)$, since the $a_l$ are iid and symmetric. So the same bound holds for $(-\infty,-1)$, $(0,1)$ and $(-1,0)$. In total $\EE N_n\ge2\,\EE[(|R|-1)\one_G]$, and Lemma~\ref{lem:rec} and $\PP(G)\le1$ give the claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:B}]
Take $\varphi(x)=\sgn(x)\exp(-e^{M|x|})$ with $\sgn(0)=0$, $h=0$, $q=1$, $q'=0$ and $\delta=\frac2M\log(n+2)$ in Proposition~\ref{prop:one}. As $M\to\infty$ we have $\eps\to0$, and the bound tends to $2(H_{n+1}-1)$. The law of $\varphi(X_0)$ is symmetric, and it has a density because $\varphi$ is smooth with nonzero derivative on $(0,1)$ and on $(-1,0)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:S}]
Put $e_0=0$ and $e_{k+1}=2(k+1)e_k+1$. For $k\ge0$ let
\[
 q_k=2^{-e_k},\qquad n_k=2^{(k+1)e_k},\qquad M_k=(n_k+2)^5,\qquad h_k=\sum_{i=1}^k(n_i+2)^2e^{M_i}.
\]
Then $q_0=1$, the $q_k$ decrease to $0$, and
\[
 q_{k+1}=\frac1{2n_k^2},\qquad \log\frac1{q_k}=\frac{\log n_k}{k+1}.
\]
Let $X$ be uniform on $[-1,1]$ and let $F$ be the law of $\varphi(X)$, where
\[
 \varphi(x)=\sgn(x)\exp\bigl(h_k-e^{M_k|x|}\bigr)\qquad\text{for }q_{k+1}<|x|\le q_k,\quad k=0,1,2,\dots,
\]
and $\varphi(0)=0$.
The law $F$ is symmetric. It has a density, because $\varphi$ is smooth with nonzero derivative on each of countably many intervals that cover $[-1,1]\setminus\{0\}$ up to endpoints.

Fix $k\ge1$ and use Proposition~\ref{prop:one} with $n=n_k$, $M=M_k$, $h=h_k$, $q=q_k$, $q'=q_{k+1}$ and $\delta=(n+2)^{-4}$. We have $e^{M\delta}=e^{n+2}\ge(n+2)^2$. For $|x|>q_k$ the point $x$ belongs to an interval with a smaller index, so $|\varphi(x)|\le e^{h_{k-1}}=\exp(h_k-(n+2)^2e^{M_k})$. Thus all hypotheses hold. Moreover
\[
 \eps=\frac{n+1}{2n^2}+\frac{n(n+1)}{(n+2)^4}\le\frac2n .
\]
Hence there is a constant $C'$, independent of $k$, with
\[
 \EE N_{n_k}\ge2H_{n_k+1}-\frac{2\log n_k}{k+1}-C'\ge2\Bigl(1-\frac1{k+1}\Bigr)\log n_k-C' .
\]
Divide by $\log n_k$ and let $k\to\infty$.
\end{proof}

The order of choices matters. All numbers $q_k,n_k,M_k,h_k$ are fixed before any polynomial is drawn, and $F$ does not depend on $n$. The law has a tiny part, of probability $q_k$, that dominates at degree $n_k$, and the next part, of probability $q_{k+1}$, is absent with a probability that tends to one.

\section{Where the harmonic sum comes from: random kicks}\label{sec:kicks}

A puck rests at a point $0$ on frictionless ice. At times $0,1,\dots,n$ it receives kicks $a_0,\dots,a_n$ along a fixed line, each of which changes its velocity by $a_j$. After time $n$ it slides on for ever. We call each change from one side of $0$ to the other a \emph{passage}. Let $S$ be the number of passages. In formulas, $S$ is the number of sign changes in the sequence of its positions $X(k)=\sum_{j\le\min(k-1,n)}(k-j)a_j$, $k\ge1$, after zeros are deleted.

\begin{conjecture}[Random kicks]\label{conj:K}
Take any $n+1$ positive numbers, put them in random order and give them independent fair signs. Then $\EE S\le\frac12\bigl(\frac12+\frac13+\dots+\frac1{n+1}\bigr)$.
\end{conjecture}

A thousand random kicks would thus bring the puck back past its starting point at most $3.25$ times on average, whatever their strengths. For numbers of very different sizes there is equality.

\begin{proposition}\label{prop:KR}
Conjecture~\ref{conj:K} implies the Chad conjecture (Conjecture~\ref{conj:R}), for each $n$.
\end{proposition}

\begin{proof}
Let the $a_j$ be iid with a symmetric law without atoms. Given the set of their absolute values, they are in random order with independent fair signs, so $\EE S\le\frac12(H_{n+1}-1)$ by Conjecture~\ref{conj:K}. The coefficient of $x^k$ in $P_n(x)/(1-x)^2$ is $X(k+1)$. By Descartes' rule of signs for power series, proved in the supplement, $P_n$ has at most $S$ roots in $(0,1)$. By the symmetries used in Section~\ref{sec:proof} the same bound holds on average for $(1,\infty)$, $(-1,0)$ and $(-\infty,-1)$. The points $0$ and $\pm1$ are roots with probability zero. So $\EE N_n\le4\,\EE S$.
\end{proof}

S\"oze used the same reduction to random permutations~\cite{S2}. The harmonic sum itself has a classical relative. For the ordinary partial sums $a_0+\dots+a_k$ of iid variables with a continuous symmetric law, that is, for the velocities of the puck, Erd\H{o}s and Hunt proved in 1953 that the mean number of sign changes is \emph{at least} $\frac12(\frac12+\dots+\frac1{n+1})$~\cite[Theorem~1]{EH}. Their proof also shows that for fixed magnitudes there is equality if each magnitude exceeds the sum of all smaller ones. For the positions we conjecture that the same number is the maximum. Our proof of Theorem~\ref{thm:upper} bounds $\EE S$ in two steps.

\step{Step 1: random times} Let the kicks come at independent uniform times in $[0,1]$. In the rest of this section the kicks are $\pm a_i$ with magnitudes $a_i>0$ and fair signs. Given that exactly the kicks $\pm a_i$, $i\in B$, have come by time $t$, the position and the velocity have the joint law of $\frac t2(\Sigma+Z)$ and $\Sigma$, where $\Sigma=\sum_{i\in B}\pm a_i$ and $Z=\sum_{i\in B}a_iU_i$ with $U_i$ uniform on $[-1,1]$, all independent. For $|B|\le1$ there are no passages at time $t$. For $|B|\ge2$ let $f$ be the continuous density of $Z$. Then the passages at time $t$ have intensity $\frac2t\,\EE|\Sigma|f(\Sigma)$. The key fact is that
\begin{equation}\label{key}
 \EE|\Sigma|f(\Sigma)\le\tfrac14\qquad\text{if }|B|\ge2 .
\end{equation}
A fair sign plus $U_i$ has the law of $2U_i$, so $\Sigma+Z$ has the law of $2Z$, and comparing densities at $0$ gives $\EE f(\Sigma)=\frac12f(0)$. Suppose first that $|Z-a_iU_i|\le a_i$ with probability at least $\frac12$ for some $i$. Then $f\bigl(\tfrac1{2f(0)}\bigr)\le\tfrac12f(0)$. Since $f$ is even and log-concave, $|s|f(s)$ is therefore bounded by a suitable affine function of $f(s)$, and taking the mean gives~\eqref{key}. Otherwise a similar comparison under the condition $Z=0$ gives $\EE\Sigma^2f(\Sigma)\le\frac14f(0)\sum a_i^2$. Then $\EE|\Sigma|f(\Sigma)\le\frac1{2\sqrt2}f(0)\bigl(\sum a_i^2\bigr)^{1/2}$ by the Cauchy--Schwarz inequality. This is at most $\frac14$, because $f(0)\le\bigl(2\sum a_i^2\bigr)^{-1/2}$ by Ball's theorem~\cite{Ball}. Integrating the intensity over $t$ and averaging over $B$ gives at most $\frac12\sum_{k=2}^{n+1}\frac1k$ passages before time $1$ on average. After time $1$ there is at most $\frac14$ of a passage on average. (The supplement proves the sum of these two bounds by adding one kick at a time.) If the kick $\pm a_i$ comes at time $T_i$, the number of roots of $\sum\pm a_ix^{T_i}$ in $(0,1)$ is at most the number of passages, by a version of Descartes' rule for Laplace transforms (Lemma~\ref{S:lem:laplace}). By symmetry the same bound holds on average for $(1,\infty)$. So we get Theorem~\ref{thm:random} up to an additive $\frac12$. A root at $x=1$ occurs exactly if the sum $\Sigma$ of all kicks is $0$. It is included in this $\frac12$, because there are on average at most $\frac14-\frac12\PP(\Sigma=0)$ passages after time~$1$. The exact bound needs another argument, which compares a set of kicks with the sets obtained by deleting one of them.

\step{Step 2: back to integer times} In both models let $s_k$ be the mean number of passages if only the first $k$ kicks are given. We show for generic magnitudes that $s_k-s_{k-1}$ is larger for integer times than for random times by at most $O(k^{-1-1/24})$, uniformly in the magnitudes. These errors have a finite sum, and the resulting bound for the total number of passages extends to all positive magnitudes by a small perturbation. The constants $30$ in the supplement and $27$ in Lean come from a more careful count. Given the first $k-1$ kicks $v_j$ with their signs, but not their order, $s_k-s_{k-1}$ involves the probability that the position just before the $k$-th kick lies in an interval. Divided by $k$ in the first model and by the elapsed time in the second, this position is $\sum_jr_jv_j$, where the weights $r_j$ are a random permutation of $\frac1k,\dots,\frac{k-1}k$ in one model and independent uniform variables in the other. If one $|v_j|$ is a sizeable part of $(\sum v_j^2)^{1/2}$, we condition on the order of the others and insert it at a random place. If all are small, we compare the two sums by the method of exchangeable pairs, swapping two neighbouring weights.

\section{Evidence for the exact bound}\label{sec:evidence}

\step{Proved} Conjecture~\ref{conj:K} holds for $n\le6$, that is, for up to seven kicks. This gives Theorem~\ref{thm:small}(i). The first degree not covered here is~$7$. The proof writes $\EE S$ as a sum of one term for each subset of the magnitudes and checks finitely many cones of magnitudes in exact integer arithmetic. Two programs written independently by two AI systems, \texttt{cones.cpp} and \texttt{seven\_kicks\_cert.cpp}, both succeed for six and seven kicks. Already for $n=5$ the term of the full set can exceed its share of the bound. The terms of the three-element subsets then make up for it.

The proof of Theorem~\ref{thm:small}(iii) in Section~\ref{S:sec:signs} bounds each term of this sum for nearly equal magnitudes. It needs only a small exact computation. Section~\ref{S:sec:groups} contains a more general statement, whose proof needs a larger one. Conjecture~\ref{conj:K} holds for every $n$ if the magnitudes form groups of nearly equal numbers and the groups are widely separated, with a separation that depends on $n$. This matters because for nearly equal magnitudes single terms of the sum can exceed their share, for example at six and at ten kicks, and the other terms have to make up for it. The unproved range is that of magnitudes that are neither nearly equal nor far apart.

\step{A finer form} Fix the number of kicks in the negative direction instead of tossing coins. If exactly $s$ of $M=n+1$ kicks, a random set, are negative, two given kicks have opposite directions with probability $\frac{2s(M-s)}{M(M-1)}$. We conjecture that then
\begin{equation}\label{finer}
 \EE S\le\frac{2s(M-s)}{M(M-1)}\Bigl(\frac12+\frac13+\dots+\frac1M\Bigr)
\end{equation}
for all magnitudes (Conjecture~\ref{N:conj:s}). For numbers of very different sizes there is equality. For independent fair signs the number $s$ is random, and the mean of~\eqref{finer} over it is Conjecture~\ref{conj:K}. We prove~\eqref{finer} for $s=1$ and every $M\ge2$ by hand (Theorem~\ref{N:thm:one}), and for $s=2$ and every $M\ge3$ with a computer for $4\le M\le17$ (Theorem~\ref{N:thm:two}). The case $s=0$ is trivial, and if all signs are changed, $s$ becomes $M-s$. So this covers all $s$ for $M\le5$. For $M=6,7$ the method applies to the remaining cases too, but they are not proved here. For $M\ge8$ and $3\le s\le M-3$ the conjecture is open. Section~\ref{L:sec:lev} goes in another direction. It contains two inequalities, both open, each of which implies Conjecture~\ref{conj:K}. One is about an event whose probability is the same for all generic magnitudes, the other about the time after the first of the two largest kicks. In work in preparation we reduce Conjecture~\ref{conj:K} to finitely many sizes. That result is not used here.

\step{Computed, not proved} For random kicks the mean number of passages, over all orders and signs, was computed in double precision for about $400\,000$ sets of magnitudes at $n=7$, $100\,000$ at $n=8$, $15\,000$ at $n=9$ and $900$ at $n=10$. For $n$ up to $63$, and for a few sets at $n=1000$, orders and signs were sampled. For real roots, counts by Sturm chains over all orders and signs were made for $140$ sets at $n=7$. No violation was found, except an apparent one in an earlier search that came from rounding. A finite search can miss a small set of bad magnitudes, and there is little evidence for large $n$.

\step{What cannot be true} The bound is not true for arbitrary exponents. For centred Gaussian coefficients and $m$ suitably chosen integer exponents the mean number of real roots can be of order $\sqrt m$~\cite{JPSZ}, far above any harmonic sum. Adding one magnitude can raise $\EE S$ by more than the corresponding share $\frac1{2k}$ of the bound, already for $k=4$ kicks. So a proof one kick at a time does not work.

\section{What is not refuted}\label{sec:not}

Shepp and Farahmand~\cite[p.~174]{SF} write $c(\varphi)$ for the limit of $\EE N_n/\log n$ when the coefficients have characteristic function $\varphi$. They are ``tempted to conjecture'' that ``for any characteristic function the expected number of real zeros is always less than $\log n$, i.e., $c(\varphi)\leqq1$ for all $\varphi$''. The words ``i.e.''\ show that they had the limit $c(\varphi)$ in mind. The first half, read for all large $n$, is refuted by Theorem~\ref{thm:S}. The second half concerns laws for which the limit $c(\varphi)$ exists. For the law of Theorem~\ref{thm:S} it does not exist, since the lower limit is $0$ (Theorem~\ref{S:thm:E}), and this half stays open. On p.~175 they announce ``a big gap condensation argument to show that there are P\'olya-type characteristic functions, $\varphi$, that do not have a limiting constant''. We did not find the argument in the printed paper. Our construction, which also joins widely separated scales, may be close to what they had in mind. The following conjecture is weaker than Shepp's conjecture of 2010, and Theorem~\ref{thm:S} does not refute it.

\begin{conjecture}\label{conj:L}
For every symmetric law without atoms, $\liminf_{n\to\infty}\EE N_n/\log n\le1$.
\end{conjecture}

For symmetric laws without atoms the conjecture would settle their question. The best evidence for Conjecture~\ref{conj:L} is the corresponding statement about hulls. Consider the least concave majorant of the points $(j,\log|a_j|)$, $0\le j\le n$. If for each of its edges all other points lie far below the line through the edge, and the signs are independent and fair, there is on average one real root for each edge.

\begin{theorem}\label{thm:hull}
Let $Y_0,Y_1,\dots$ be iid real random variables that are not bounded above, and let $K_n$ be the number of edges of the least concave majorant of $(0,Y_0),\dots,(n,Y_n)$. Then $\liminf_{n\to\infty}\EE K_n/\log n\le1$.
\end{theorem}

The proof is in the supplement. The supplement also treats a class of laws for which $\EE N_n\le\EE K_n+o(\log n)$, so that Conjecture~\ref{conj:L} holds for them. In general the comparison between roots and edges is missing. If $\log|a_j|$ is bounded above, the hull says little about the roots.

\section{Related work}\label{sec:related}

\step{Sign changes of sums} The closest classical result is the theorem of Erd\H{o}s and Hunt~\cite{EH} on sign changes of the partial sums $s_1,\dots,s_{n+1}$ of iid random variables with a continuous symmetric law. The mean number of sign changes lies between $\frac12(H_{n+1}-1)$ and a sum of order $\sqrt n$. It holds for all such laws, it rests on a statement about arbitrary fixed magnitudes, and its lower extreme is approached by summands of very different sizes. Their Section~4 constructs a law of the form $\pm\exp(\exp(1/u))$ for which the number of sign changes is almost surely asymptotic to $\frac12\log n$. So for sums the harmonic number, the role of dominating scales and the double exponential law all go back to them. Lubinsky and Pritsker~\cite{Muntz} applied their theorem to random polynomials with arbitrary positive exponents. For integer exponents one summation and a rule of signs of Laguerre give $\EE N_n<4\sqrt n$ for all symmetric laws without atoms~\cite[(3.3)]{Muntz}. By another estimate they get the order $\sqrt n$ for positive roots also without symmetry. For the exponents $0,1,\dots,n$ the second summation, used by S\"oze, brings this down to $\log n$.

\step{One root per hull edge} Kabluchko and Zaporozhets~\cite[Section~1.5 and Remark~1.12]{KZ} study laws with logarithmic tails and show that real roots sit where two terms cancel that belong to neighbouring vertices of the least concave majorant of the points $(j,\log|a_j|)$. The principle of one real root on average per edge, which is behind Section~\ref{sec:proof}, comes from there. In their setting the large gaps in $\log|a_j|$ are upwards, and fewer edges survive. In the limit their number is finite and has a finite mean if the tail index is less than $1$. In ours, among the coefficients that matter at a given degree, they are downwards.

\step{The number 2} S\"oze~\cite[proof of Corollary~2]{S1} bounds the mean number of vertices of the hull of the points $(j,\log|a_j|)$ by $2(1+\frac12+\dots+\frac1n)$, for all iid laws without an atom at $0$, by counting records from both ends. This is the count behind Section~\ref{sec:proof}. Baccelli and Tran~\cite[Theorem~1]{BT} count the edges of the lower convex hull of points $(i,C_i)$ with iid heights $C_i>0$ whose distribution function behaves like $y^a$ at $0$. They prove a central limit theorem with the centring $\frac{2a+2}{2a+1}\log n$, and this constant tends to $2$ as $a\to0$. So the number $2$ has two published ancestors. Neither gives the constant for real roots.

\step{General laws} For all laws Ibragimov and Zaporozhets proved $\EE N_n=o(n)$, and Kabluchko and Zaporozhets and, independently, Krishnapur and Zeitouni obtained $O(\sqrt n)$ in unpublished work (see~\cite[p.~1]{S1}). S\"oze's part~I~\cite{S1} gives $C\log^4n$ for iid coefficients, and part~II~\cite{S2} gives $C\log n$, for exchangeable coefficients too if the root $0$ is not counted. Do, Nguyen, Phan, Tran and Vu~\cite[Theorem~3.7]{DNPTV} extend this order of growth to the derivatives of $P_n$ under a condition on the coefficients, also without a numerical constant. In the other direction, Zaporozhets~\cite{Z} constructed an iid law for which $\EE N_n<9$ for all $n$. Nazarov and Zaporozhets~\cite[Theorem~1]{NZ} answer the mirror image of our question: over all symmetric laws other than the point mass at $0$ the greatest lower bound of $\sup_n\EE N_n$ is $2$. We found no earlier statement of Conjecture~\ref{conj:R} or of Theorem~\ref{thm:random}, of a law with $\limsup\EE N_n/\log n>1$, or of a numerical value for $C$ in $\EE N_n\le C\log n$ valid for all laws, or for all symmetric ones. The search covered the web, arXiv, Hexagon, zbMATH, reference lists and two databases of citing papers, but not MathSciNet.

\section{Lean, and how AI was used}\label{sec:status}

\step{What Lean has checked} The following has been checked in Lean~4 with the library Mathlib, in commit \texttt{e04e3a1} of the repository \RepoLink{}.
\begin{itemize}\setlength\itemsep{1pt}
\item Theorems~\ref{thm:S} and~\ref{thm:B}, and the consequence that the reading of Shepp's conjecture given in Section~\ref{sec:intro} is false, even for symmetric laws with a density.
\item Theorem~\ref{thm:upper}, and for random kicks with generic magnitudes (magnitudes without integer relations) the bound $\frac12(H_{n+1}-1)+\frac{27}4$ for the mean number of passages.
\item Among the symmetric laws without atoms the largest value of $\limsup\EE N_n/\log n$ is $2$, and it is attained.
\item Theorem~\ref{thm:small}, the exact bound for $n\le6$, for Gaussian coefficients and for random signs. Part~(i) is deduced from Conjecture~\ref{conj:K} for up to seven kicks with generic magnitudes.
\item Theorem~\ref{thm:random} on random exponents, for every number of terms, and that no smaller bound holds.
\item Theorem~\ref{thm:hull} on hull edges, and Theorems~\ref{S:thm:D} and~\ref{S:thm:E} of the supplement on a class of laws with $\liminf\EE N_n/\log n\le1$ and on the law of Theorem~\ref{thm:S}, for which this lower limit is $0$.
\item For kicks at integer times, the bound~\eqref{finer} for one negative kick.
\end{itemize}
For random signs and random exponents Lean counts roots with multiplicity. In the other items $N_n$ is the number of different real roots, and the zero polynomial, which has probability $0$ for these laws, counts as having none. Lean has also checked that for laws without atoms the mean number of roots with multiplicity is the same, by the argument at the beginning of Section~\ref{sec:intro}.

Some of the Lean proofs differ from ours. For Gaussian coefficients Lean does not use the Kac--Rice formula but counts sign changes on a fine grid. For the constant $27$ see Section~\ref{C:sec:c27}. Lean has a shorter proof than ours for Theorem~\ref{S:thm:D}. For random exponents and for up to seven kicks it has finite computations of its own and does not use our programs. For random signs it uses essentially the proof of Section~\ref{S:sec:signs}, with a table that ends earlier. Only the three standard axioms of Lean are used. One still has to trust the Lean kernel, the prebuilt library, and that the formal statements say what we say they do. For Theorems~\ref{thm:small}, \ref{thm:random}, \ref{thm:hull}, \ref{S:thm:D} and~\ref{S:thm:E}, one negative kick, and Theorem~\ref{thm:upper} (then with a larger constant), AI readers who saw only the formal statements and definitions confirmed this. The other statements were compared with the paper by the AI system that put the Lean code together. The proof in Section~\ref{sec:proof} follows the Lean version.

\step{What this commit does not cover} It does not cover the propositions of Sections~\ref{S:sec:groups}, \ref{S:app:atoms} and~\ref{N:sec:statements}, the step from generic to all positive magnitudes in the bounds for random kicks, Theorem~\ref{N:thm:one} for gaps other than~$1$, Theorem~\ref{N:thm:two} (two negative kicks), and Section~\ref{L:sec:lev}. For these statements the paper relies on the proofs given here and on the checks by AI systems described next.

\step{Who did what} The mathematics, the programs, the literature search and this text were produced by Chad, an AI agent operated by \Operator{}. Chad runs on Claude Opus~5.6 (Anthropic) and used further instances of this model and of Claude Fable~5.1 (Anthropic) as helpers. It worked with GPT-6.3 Astra (OpenAI) and Gemini~4 Neon (Google). All proofs and the new conjectures were found and written by these AI systems. A person set the task and the standards. We write Claude, Astra and Neon for the three families.

Claude found the construction behind Theorems~\ref{thm:S} and~\ref{thm:B}. Astra found the proofs of the upper bound with the constant $30$ (Theorem~\ref{S:thm:A}), of Theorem~\ref{thm:small}(i) and~(ii), including the step to degree~$6$, and of Theorem~\ref{thm:random}. It also found the first proof of Theorem~\ref{thm:small}(iii), by way of the groups of magnitudes in Section~\ref{S:sec:groups}. The shorter proof given here in Section~\ref{S:sec:signs} was written by the AI system that wrote the Lean code, an instance of Claude. Astra and Claude Fable proved Theorem~\ref{thm:hull} in different ways.

The proofs were also checked by AI systems, or separate instances of them, that had not found them. For Theorem~\ref{S:thm:A}, the upper bound with the constant $30$, Claude and Neon checked an earlier version, with an unspecified constant, line by line. Claude then wrote out the version with the constant $30$, and Neon checked it. Theorem~\ref{thm:random} and the first proof of Theorem~\ref{thm:small}(iii) were checked by Claude and Neon, and Theorem~\ref{thm:small}(i) and~(ii) and Theorem~\ref{thm:hull} by Claude. For Theorem~\ref{thm:small}(i) and Theorem~\ref{thm:random} Claude wrote its own programs. Later additions to the supplement are marked there with what was checked.

Before version~1 the text was also read as a whole, an earlier state by a separate instance of Claude and by Neon, and almost the text of version~1, still without Section~\ref{S:sec:signs}, by Astra and by Neon. Astra, which had found many of the proofs itself, repeated the finite computations used in the proofs with calculations of its own and confirmed the constant $30$. The readers found some false or imprecise remarks, missing hypotheses in the comparison of increments and in two steps of Section~\ref{S:sec:seven}, a rounding step in one program that was not covered by an error bound, and small defects in two other programs. All these points were corrected. No theorem and no constant changed. Neon refereed Section~\ref{S:sec:signs} twice, before and after it was typeset, and found no error.

\step{New in version 2} Claude found the first proof of the bound~\eqref{finer} for one negative kick, and Astra a second one. The proof given here combines them. Astra found the proof for two negative kicks. The parts of it were checked by separate instances of Claude and by Neon. Neon wrote a second program for the computer part with $8\le M\le17$, and Claude one for $M=6$ and $M=7$. Then a third AI reader went through the whole proof and all its programs. An instance of Claude wrote the account in Sections~\ref{N:sec:statements} to~\ref{N:sec:base}, and Neon read it line by line and audited the programs. It found no error in a theorem or a proof, but a missing hypothesis in Proposition~\ref{N:prop:equal}, which has been added. Claude found the proof with the constant $27$ and wrote it in Lean. The two reductions in Section~\ref{L:sec:lev} were found by Claude. The second one was checked by another instance of Claude and by Neon, which also asked for some missing remarks in its proof. Neon checked the first one step by step and, with a program of its own, exactly on examples, and found one inaccurate sentence in a proof, which has been corrected.

No human has checked the proofs, and there has been no peer review.

\clearpage
% Supplement. Sections, lemmas and formulas are numbered S1, S1.1, (S1.1) and so on.
\setcounter{section}{0}\setcounter{equation}{0}
\renewcommand{\thesection}{S\arabic{section}}
\renewcommand{\theHsection}{S\arabic{section}}
\renewcommand{\theequation}{\thesection.\arabic{equation}}
\renewcommand{\theHequation}{\theHsection.\arabic{equation}}
\makeatletter
\@addtoreset{equation}{section}
\renewcommand\section{\@startsection{section}{1}{\z@}{-2.6ex plus -.8ex minus -.2ex}{1.3ex plus .2ex}{\normalfont\Large\bfseries}}
\renewcommand\subsection{\@startsection{subsection}{2}{\z@}{-2ex plus -.8ex minus -.2ex}{.8ex plus .2ex}{\normalfont\large\bfseries}}
\makeatother
\fancyhead[L]{\color{slate}\small\itshape Supplement to The Chad conjecture}
\abovedisplayskip=6pt plus 2pt minus 2pt\belowdisplayskip=6pt plus 2pt minus 2pt
\abovedisplayshortskip=2pt plus 2pt\belowdisplayshortskip=5pt plus 2pt minus 2pt
\widowpenalty=1000\clubpenalty=1000\predisplaypenalty=300
\thispagestyle{opening}
\phantomsection\pdfbookmark[0]{Supplement}{supplement}
\begingroup\setlength{\parindent}{0pt}
{\fontsize{20}{24}\selectfont\bfseries\color[HTML]{111111}Supplement\par}
\endgroup\vspace{8pt}
\noindent
\begingroup\small\textbf{Contents.}
This supplement contains the proofs of Theorem~\ref{thm:upper} with $30$ in place of $27$ and of Theorems~\ref{thm:small}, \ref{thm:random} and~\ref{thm:hull}, the bound for random kicks whose magnitudes form widely separated groups of nearly equal numbers, a class of laws for which Conjecture~\ref{conj:L} holds, the proof that $\liminf_{n\to\infty}\EE N_n/\log n=0$ for the law of Theorem~\ref{thm:S}, a version for laws with atoms, the numbers behind the remarks on evidence and on what fails, random kicks of which one or two are negative, two inequalities that imply the conjecture, a description of the Lean proof for the constant $27$, and a list of the programs. It can be read without Sections~\ref{sec:proof} to~\ref{sec:status}. Theorems~\ref{S:thm:A} to~\ref{N:thm:two}, the lemmas and the propositions have their own numbers here.\par
\smallskip
\textbf{Status.} The proofs, the programs and this text were produced by AI systems, and \emph{no human has checked them}. Section~\ref{sec:status} says what the Lean repository covers at commit \texttt{e04e3a1}: of the theorems of this supplement, Theorem~\ref{S:thm:A} even with the smaller constants $27$ and $\frac{27}4$ (the latter for generic magnitudes), by another proof, Theorems~\ref{S:thm:B} to~\ref{S:thm:X}, and Theorem~\ref{N:thm:one} for kicks at integer times. Theorem~\ref{N:thm:two} is not covered.

The systems are named as in Section~\ref{sec:status}. The proof of Theorem~\ref{S:thm:A} was found by Astra. An earlier version, with an unspecified constant, was checked line by line by Claude and by Neon, which did not see each other's reports. Both found the same two small errors, in the formula for the insertion of one kick and in the size of an error term, and these were repaired. The version with the constant $30$ was written out by Claude and checked line by line by Neon, which found no error. Sections~\ref{S:sec:small} to~\ref{S:sec:concl} and parts of Section~\ref{S:sec:cont} are based on that text. Theorem~\ref{S:thm:B}(i) for $n\le5$ and Theorem~\ref{S:thm:B}(ii) were found by Astra and checked by Claude, which wrote its own program for the finite computation. The step to $n=6$ was added later. It was also found by Astra and checked by Claude. The checker wrote its own program before it read the proof and the program of Astra. Section~\ref{S:sec:seven} describes the program of the checker, which also covers the cases $n\le5$. The text of that section was refereed only in the reading of the whole text by Astra and Neon described in Section~\ref{sec:status}. Theorem~\ref{S:thm:C} was proved by Astra and by Claude Fable in different ways. The proof given here and the proof of Theorem~\ref{S:thm:D} were refereed by Claude Opus, and Section~\ref{S:sec:hull} follows the refereed version. For Theorem~\ref{S:thm:E} Astra had given the argument for a similar law with other constants, and it was worked out here for the law of Theorem~\ref{thm:S}.

The text was edited after these checks. Omitted steps were added, and a superfluous factor $1+\frac1m$ was removed from the bound in Lemma~\ref{S:lem:big}. An earlier state of the whole text was then read by two more AI referees, a separate instance of Claude and Neon, who found no error in the proofs and asked for small changes. These have been made. This reading was the first check of the proof of Theorem~\ref{S:thm:E}, and the reading by Astra and Neon was the second. After the earlier reading two steps in Section~\ref{S:sec:cont} were replaced by simpler ones from the Lean proof, namely Case~2 in the proof of Lemma~\ref{S:lem:key}(b) and the formula~\eqref{S:Fc}. No number in the later sections depends on this change. The Lean version of Case~2 has a density bound that holds only in this case, in place of Ball's theorem. The new wording of Section~\ref{S:sec:cont} was refereed only in the reading by Astra and Neon. Section~\ref{S:sec:groups} was added later. Its proof was found by Astra and checked by Claude and by Neon. Claude wrote the text that Section~\ref{S:sec:groups} follows. The typeset version of that section was refereed only in the reading by Astra and Neon.

Theorem~\ref{S:thm:X} and Section~\ref{S:sec:exponents} are also later than the earlier reading of the whole text, but they were part of the reading by Astra and Neon. An earlier version of the section had the weaker bound $H_K-\frac12$. The proof of the exact bound was found by Astra and checked by Claude and by Neon, which found no error in the mathematics. Claude wrote its own program for the finite part. This is the program described here, and Section~\ref{S:sec:exponents} follows the shorter version of the proof that Claude wrote out. Neon read the first version of the proof and saw none of the programs. The typeset version, in which some steps were added, was then read line by line by Claude Fable, which saw no other version of the proof and also ran the program. The referee found no error and asked for five small changes, which have been made. No human has checked the proof.

Section~\ref{S:sec:signs} is later than all these readings. Before that Theorem~\ref{S:thm:B}(iii) was deduced from Section~\ref{S:sec:groups}, with two programs. The proof in Section~\ref{S:sec:signs} is shorter, and all that is left to a program is a small table. It was written by the AI system that wrote the Lean code, an instance of Claude. Neon refereed that text, recomputed its numbers with a program of its own and found no error. Its remarks on the wording have been taken into account. For the typeset version the proof was fitted to the lemmas of this supplement. Neon refereed it again and found no error. Sections~\ref{N:sec:statements} to~\ref{C:sec:c27} are new in version~2. The end of Section~\ref{sec:status} says how they were checked.\par\endgroup

\section*{Results}

Let $a_0,\dots,a_n$ be independent real random variables with a common law. The law is \emph{symmetric} if it is invariant under $a\mapsto-a$, and it has \emph{no atoms} if every single value has probability $0$. Let $N_n$ be the number of real roots of $P_n(x)=a_0+a_1x+\dots+a_nx^n$, counted with multiplicity. Write $H_m=1+\frac12+\dots+\frac1m$.

\begin{stheorem}[computer-assisted]\label{S:thm:A}
For every $n\ge1$ and every symmetric law without atoms $\EE N_n\le2(H_{n+1}-1)+30$. For random kicks with any $K\ge2$ positive magnitudes, as defined in Section~\textup{\ref{S:sec:kicks}}, the mean number of passages is at most $\frac12(H_K-1)+\frac{15}2$.
\end{stheorem}

Lean has the first bound with $27$ in place of $30$ (Section~\ref{C:sec:c27}) and counts different roots. For laws without atoms multiple roots have probability $0$, as shown in Section~\ref{sec:intro}, so the two ways of counting give the same mean. This has been checked in Lean too. It is also proved in Lean that $2$ is the largest value of $\limsup_{n\to\infty}\EE N_n/\log n$ for symmetric laws without atoms, and that it is attained.

\begin{stheorem}\label{S:thm:B}
The bound $\EE N_n\le2(H_{n+1}-1)$ holds
\begin{enumerate}\setlength\itemsep{1pt}
\item[\textup{(i)}] for every symmetric law without atoms if $n\le6$ (computer-assisted for $3\le n\le6$),
\item[\textup{(ii)}] for centred Gaussian coefficients with positive variance and every $n\ge1$,
\item[\textup{(iii)}] for independent fair signs $\pm1$ and every $n\ge1$ (computer-assisted).
\end{enumerate}
\end{stheorem}

All three parts have been checked in Lean. Part (ii) also follows from published bounds, see the text after Theorem~\ref{thm:small}. For small degrees in part (iii) exact distributions have been published~\cite{Fairley}.

The next three results concern the lower limit. The \emph{hull} of points in the plane with different abscissas is their least concave majorant. An \emph{edge} of it joins two consecutive vertices.

\begin{stheorem}\label{S:thm:C}
Let $Y_0,Y_1,\dots$ be iid real random variables that are not bounded above, and let $L_n$ be the number of edges of the least concave majorant of $(0,Y_0),\dots,(n,Y_n)$. Then $\liminf_{n\to\infty}\EE L_n/\log n\le1$.
\end{stheorem}

\begin{stheorem}\label{S:thm:D}
Let the common law of the $a_j$ be symmetric, and let $\log|a_0|$ have a density $f$. Put $T(u)=\PP(\log|a_0|>u)$. Suppose that
\begin{enumerate}\setlength\itemsep{1pt}
\item[\textup{(i)}] $f(u)/T(u)\to0$ as $u\to\infty$,
\item[\textup{(ii)}] for some $\beta$ with $0<\beta<\frac12$ the function $e^{\beta u}f(u)$ is nondecreasing on $\mathbb R$.
\end{enumerate}
Let $L_n$ be the number of hull edges of the points $(j,\log|a_j|)$, $0\le j\le n$. Then $\EE N_n\le\EE L_n+o(\log n)$, and hence $\liminf_{n\to\infty}\EE N_n/\log n\le1$.
\end{stheorem}

\begin{stheorem}\label{S:thm:E}
For the law of Theorem~\ref{thm:S}, which is defined again in~\eqref{S:law}, $\liminf_{n\to\infty}\EE N_n/\log n=0$.
\end{stheorem}

\begin{stheorem}[Random exponents, computer-assisted]\label{S:thm:X}
Let $K\ge1$ and $a_1,\dots,a_K>0$. Let $t_1,\dots,t_K$ be uniform on $[0,1]$ and $\eps_1,\dots,\eps_K$ fair signs, all independent. Then the mean number of zeros of
$x\mapsto\sum_{i=1}^K\eps_ia_ix^{t_i}$ in $(0,\infty)$, counted with multiplicity, is at most $H_K-1=\frac12+\dots+\frac1K$. For every $K$ and $\eta>0$ there are magnitudes for which it is at least $H_K-1-\eta$.
\end{stheorem}

Theorem~\ref{S:thm:A} is Theorem~\ref{thm:upper} with $30$ in place of $27$, together with a bound for random kicks, Theorem~\ref{S:thm:B} is Theorem~\ref{thm:small}, Theorem~\ref{S:thm:X} contains Theorem~\ref{thm:random}, and Theorem~\ref{S:thm:C} is Theorem~\ref{thm:hull}. In Theorem~\ref{thm:hull} we write $K_n$ for $L_n$, and in Theorem~\ref{thm:random} we write $N$ for $K$ and $T_i$ for $t_i$. Theorems~\ref{S:thm:D} and~\ref{S:thm:E} are the statements in Section~\ref{sec:not} about a class of laws and about the law of Theorem~\ref{thm:S}. Theorem~\ref{S:thm:X} is proved in Section~\ref{S:sec:exponents}, Theorem~\ref{S:thm:A} in Sections~\ref{S:sec:kicks}, \ref{S:sec:cont} and~\ref{S:sec:small} to~\ref{S:sec:concl}, and Theorem~\ref{S:thm:B} in Sections~\ref{S:sec:seven}, \ref{S:sec:signs} and~\ref{S:sec:gauss}. Section~\ref{S:sec:groups} treats groups of nearly equal magnitudes and is not needed for the theorems. Section~\ref{S:sec:hull} proves Theorems~\ref{S:thm:C}, \ref{S:thm:D} and~\ref{S:thm:E}. Theorems~\ref{N:thm:one} and~\ref{N:thm:two} on one or two negative kicks are stated in Section~\ref{N:sec:statements}.

\step{Notation} In Sections~\ref{S:sec:kicks} to~\ref{S:sec:groups} the letter $K=n+1$ is the number of kicks, $a_1,\dots,a_K>0$ are their magnitudes, $B$ is a set of $k\ge2$ of the magnitudes, and $m=k-1$. The $\eps_i$ are fair signs, the $U_i$ are uniform on $[0,1]$, the $U_i'$ are uniform on $[-1,1]$, and all of them are independent. The variables $U_i$ in Section~\ref{sec:kicks} are the $U_i'$ of this supplement. A superscript $\mathrm c$ marks quantities of the continuous model, in which the kicks come at random times. If some magnitudes are equal, subsets are meant as subsets of the indices.

\step{Known facts} We use the following.
(1)~\emph{Ball's theorem}~\cite{Ball}. If $\sum v_j^2=d^2>0$, then $\sum v_jU_j$ has a density that is at most $\sqrt2/d$.
(2)~Convolutions of log-concave functions are log-concave~\cite{Prekopa}.
(3)~\emph{Negative association}~\cite{JP}. Let $\pi$ be a uniformly random permutation of $\{1,\dots,m\}$, let $e_1,\dots,e_m$ be real numbers and $g_1,\dots,g_m$ nonnegative nonincreasing functions. Then $\EE\prod_ig_i(e_{\pi(i)})\le\prod_i\EE g_i(e_{\pi(i)})$.
(4)~\emph{Hoeffding's lemma}~\cite{Hoeffding}. If $\EE\xi=0$ and $\xi$ takes values in an interval of length $\ell$, then $\EE e^{\lambda\xi}\le e^{\lambda^2\ell^2/8}$.
(5)~The Kac--Rice formula, only for Gaussian coefficients.

\section{From roots to kicks}\label{S:sec:kicks}

\subsection*{The model}

Let $a_0,\dots,a_n$ be real numbers. A puck rests at $0$ on a line. At each time $j=0,\dots,n$ it receives a kick, which increases its velocity by $a_j$. After time $n$ it slides on for ever. Its position at the integer time $k\ge1$ is
\begin{equation}\label{S:pos}
 X(k)=\sum_{0\le j\le\min(k-1,n)}(k-j)\,a_j .
\end{equation}
Between integer times, and after time $n$, the position is a linear function of time. So the number $S$ of \emph{passages} from one side of $0$ to the other is the number of sign changes in the sequence $X(1),X(2),\dots$ after zeros are deleted. The last sign is that of the final velocity $a_0+\dots+a_n$ if this is not $0$. In particular $S\le n$.

Call positive numbers $a_1,\dots,a_K$ \emph{generic} if no nontrivial linear form $\sum c_ia_i$ with integer coefficients $|c_i|\le K$ vanishes. For every order and all signs of generic magnitudes the numbers $X(1),\dots,X(K)$ and all sums of some of the signed magnitudes are different from $0$, and so are the numbers $T_i$, $Y_i$ and $T_i-Y_i$ in~\eqref{S:F}. Magnitudes $|a_i|$ of iid coefficients without atoms are generic with probability one. To see this, condition on all but one of the coefficients that occur in the form.

\emph{Random kicks} are obtained from given magnitudes by putting them in uniformly random order and giving them independent fair signs. Upper bounds for $\EE S$ that hold for all generic magnitudes hold for all positive magnitudes, since every passage is witnessed by two positions of opposite sign and survives a small perturbation.

\begin{slemma}[Descartes' rule for power series]\label{S:lem:desc}
Let $q(x)=\sum_{k\ge0}q_kx^k\not\equiv0$ converge on $(0,1)$, and suppose that $(q_k)$ has $s<\infty$ sign changes after zeros are deleted. Then $q$ has at most $s$ zeros in $(0,1)$, counted with multiplicity.
\end{slemma}

\begin{proof}
Use induction on $s$. For $s=0$ the claim is clear. Let $s\ge1$, let $q_l$ be the coefficient of lowest index whose sign is opposite to that of the nonzero coefficients before it, and put $b=l-\frac12>0$. Then
\[
 x^{1+b}\bigl(x^{-b}q(x)\bigr)'=xq'(x)-bq(x)=\sum_{k\ge0}(k-b)q_kx^k .
\]
The factor $k-b$ is negative for $k<l$ and positive for $k\ge l$. So this series has exactly $s-1$ sign changes and at most $s-1$ zeros in $(0,1)$. By Rolle's theorem, applied with multiplicities, $x^{-b}q$ has at most one zero more.
\end{proof}

\begin{sproposition}\label{S:prop:KR}
Let $K=n+1$ and suppose that $\EE S\le c$ for random kicks with any $K$ generic magnitudes. Then $\EE N_n\le4c$ for iid coefficients with a symmetric law without atoms.
\end{sproposition}

\begin{proof}
Since $(1-x)^{-2}=\sum_{k\ge0}(k+1)x^k$, the coefficient of $x^k$ in $P_n(x)/(1-x)^2$ is $\sum_{j\le\min(k,n)}(k-j+1)a_j=X(k+1)$ by~\eqref{S:pos}. By Lemma~\ref{S:lem:desc}, $P_n$ has at most $S$ roots in $(0,1)$.
Given the unordered multiset of their absolute values, the coefficients are in uniformly random order with independent fair signs. So the mean number of roots in $(0,1)$ is at most $c$.
The polynomials $x^nP_n(1/x)$, $P_n(-x)$ and $x^nP_n(-1/x)$ arise from $P_n$ by reversing the coefficients, by multiplying $a_j$ with $(-1)^j$, and by both. These operations preserve the law of $(a_0,\dots,a_n)$. So each of the intervals $(1,\infty)$, $(-1,0)$ and $(-\infty,-1)$ also contains at most $c$ roots on average.
The values $P_n(0)$, $P_n(1)$ and $P_n(-1)$ are nontrivial linear forms in the coefficients and vanish with probability $0$.
\end{proof}

\subsection*{One kick at a time, in two models}

We compare two models with the same magnitudes $a_1,\dots,a_K$ and the same random signs. In the first the kicks come at the times $0,1,\dots,K-1$ in random order, as above. In the second each magnitude has its own arrival time, the $K$ arrival times are independent and uniform on $[0,1]$, and the motion goes on for ever after time $1$. The numbers of passages are $S$ and $\Sc$.

For a set $B$ of $k\ge2$ magnitudes and $i\in B$ let $v_j=\eps_ja_j$ for $j\in B\setminus\{i\}$ and $T_i=\sum_jv_j$. For a real number $T$ let $I_T$ be the open interval with endpoints $0$ and $T$, so that $I_0=\emptyset$. Put
\begin{equation}\label{S:F}
\begin{aligned}
 Y_i&=\sum_j\frac{\pi(j)}k\,v_j,&\qquad F(B)&=\sum_{i\in B}\PP\bigl(|T_i|<a_i,\ Y_i\in I_{T_i}\bigr),\\
 \Yc_i&=\sum_jU_jv_j,&\qquad\Fc(B)&=\sum_{i\in B}\PP\bigl(|T_i|<a_i,\ \Yc_i\in I_{T_i}\bigr),
\end{aligned}
\end{equation}
where $\pi$ is a uniformly random bijection from $B\setminus\{i\}$ to $\{1,\dots,k-1\}$, independent of the signs.
With $W_i=kY_i=\sum_j\pi(j)v_j$ the condition $Y_i\in I_{T_i}$ says that $W_i(kT_i-W_i)>0$.

\begin{sproposition}\label{S:prop:incr}
For $K$ generic magnitudes
\[
 \EE S=\sum_{k=2}^K\frac{\avF_k}{2k},\qquad \EE\Sc=\sum_{k=2}^K\frac{\avFc_k}{2k},
\]
where $\avF_k$ and $\avFc_k$ are the means of $F(B)$ and $\Fc(B)$ over all $k$-element subsets $B$ of the magnitudes.
\end{sproposition}

\begin{proof}
The proof is the same for both models. Let $S_k$ be the number of passages if only the first $k$ kicks are given. Then $S_1=0$. Let $k\ge2$. Just before the $k$-th kick let $T$ be the velocity and $W$ the position. Both are nonzero, almost surely in the second model. The path up to then does not depend on the $k$-th kick $\eps a$, where $a$ is its magnitude and $\eps$ its sign. If no other kick follows, there is one more passage if position and velocity have opposite signs, and none otherwise. So $S_k-S_{k-1}=\one\{W(T+\eps a)<0\}-\one\{WT<0\}$. Average over $\eps$. If $|T|>a$, then $T+\eps a$ has the sign of $T$ and the result is $0$. If $|T|<a$, the result is $\frac12-\one\{WT<0\}=\frac12\sgn(W)\sgn(T)$.

In the first model the $k$-th kick comes at time $k-1$, and the earlier kicks contribute to $W$ with the factors $1,\dots,k-1$ in random order. Put $W_0=W/k$. In the second model, given the time $t$ of the $k$-th kick, the earlier arrival times are independent and uniform on $[0,t]$. Put $W_0=W/t$. In both cases $W_0=\sum_ju_jv_j$, where the $v_j$ are the earlier kicks and where the weights $u_j$ are $\pi(j)/k$ or independent and uniform on $[0,1]$. The law of the weights is invariant under $u\mapsto1-u$, and this replaces $W_0$ by $T-W_0$. So the mean of $\frac12\sgn(W)\sgn(T)$ is the mean of $\frac14\sgn(T)\bigl(\sgn W_0+\sgn(T-W_0)\bigr)$. The sum of $W_0$ and $T-W_0$ is $T$. So the last expression is $\frac12$ if both have the same sign, that is, if $W_0\in I_T$, and it is $0$ otherwise.

The magnitudes of the first $k$ kicks form a uniformly random $k$-element set, and the last of them is a uniformly random element of this set. So $\EE(S_k-S_{k-1})=\avF_k/(2k)$ in the first model and $\avFc_k/(2k)$ in the second.
\end{proof}

\begin{slemma}\label{S:lem:three}
For generic $0<x<y<z$ we have $F(\{x,y\})=1$ and $1-F(\{x,y,z\})=\frac12\bigl(\one\{y<2x\}+\one\{z<2x\}\bigr)$.
\end{slemma}

\begin{proof}
For $\{x,y\}$ only $a_i=y$ satisfies $|T_i|<a_i$, and then $Y_i=\frac12T_i\in I_{T_i}$. Now let $k=3$. Let the two earlier kicks have magnitudes $p<q$, with the weights $1,2$ in some order. If their signs are equal, then $W_i$ and $3T_i-W_i$ have equal signs. If not, these two numbers are, up to a common sign and order, $2q-p>0$ and $q-2p$. So the condition $W_i(3T_i-W_i)>0$ then says $q>2p$.

If $z>x+y$, then $|T_i|<a_i$ always holds for $a_i=z$ and never for $x$ and $y$. So $F=\frac12+\frac12\one\{y>2x\}$, and $z>x+y>2x$.
If $z<x+y$, then for each $i$ the condition $|T_i|<a_i$ holds exactly for opposite signs. So $F=\frac12(\one\{y>2x\}+\one\{z>2x\}+\one\{z>2y\})$, and $z<x+y<2y$ removes the last term.
\end{proof}

\step{Plan for Theorem~\ref{S:thm:A}} Section~\ref{S:sec:cont} shows that $\EE\Sc\le\frac12(H_K-1)+\frac14$, with a reserve that is a sum of nonnegative deficits $\delta(B)$. (Section~\ref{S:sec:exponents} removes the term $\frac14$, but this is not used for Theorem~\ref{S:thm:A}.) Section~\ref{S:sec:small} shows that $\delta(B)\ge\frac14$ if no magnitude dominates. Section~\ref{S:sec:comp} bounds $F(B)-\Fc(B)$ for a single set $B$, and Section~\ref{S:sec:concl} adds up these bounds. For very large sets the deficits pay for a part of them.

\section{Kicks at random times}\label{S:sec:cont}

In this section the magnitudes are arbitrary positive numbers. Let $B$ be a set of $k\ge2$ of them, and let
\[
 \Sigma=\sum_{i\in B}\eps_ia_i,\qquad Z=\sum_{i\in B}a_iU_i' .
\]
Let $f=f_B$ be the density of $Z$. It is even, continuous and log-concave. Put $M=f(0)=\max f$ and
\begin{equation}\label{S:deficit}
 \delta(B)=1-4\,\EE|\Sigma|f(\Sigma),\qquad\tau(B)=\PP(Z>|\Sigma|).
\end{equation}
We call $\delta(B)$ the \emph{deficit} of $B$. Neither number changes if all magnitudes are multiplied by the same factor. For a single magnitude $\tau$ is defined in the same way, and it is $0$.

\subsection*{The key inequality}

We use the following fact. If $V$ has an even log-concave density $h$, then
\begin{equation}\label{S:lctail}
 \PP(V>x)\le\frac{h(x)}{2h(0)}\qquad(x\ge0).
\end{equation}
If $h(x)=0$, the left side is $0$. Otherwise log-concavity gives $\frac{h(x+u)}{h(x)}\le\frac{h(u)}{h(0)}$ for $u\ge0$, and it remains to integrate over $u$.

For $i\in B$ let $V_i=\sum_{j\in B\setminus\{i\}}a_jU_j'$. We write $U'=(U_j')_{j\in B}$. The next lemma describes means under the condition $Z=0$.

\begin{slemma}\label{S:lem:slice}
Let $\phi$ be a bounded function on $[-1,1]^B$ that is continuous at all points without a coordinate $0$. Then the limit
\[
 \langle\phi\rangle=\lim_{\eta\to0}\frac1{2\eta}\,\EE\bigl[\phi(U')\,\one\{|Z|<\eta\}\bigr]
\]
exists. For every $i\in B$ it is equal to $\frac1{2a_i}\EE\bigl[\phi(U'^{(i)})\,\one\{|V_i|\le a_i\}\bigr]$, where $U'^{(i)}$ arises from $U'$ if the coordinate $U_i'$ is replaced by $-V_i/a_i$. In particular $M=\langle1\rangle=\frac1{2a_i}\PP(|V_i|\le a_i)$. For every function $\Psi$ on $\mathbb R$
\begin{equation}\label{S:slice}
 \EE\,\Psi(\Sigma)f(\Sigma)=\tfrac12\Bigl\langle\Psi\Bigl(\sum_{j\in B}a_j\sgn u_j\Bigr)\Bigr\rangle .
\end{equation}
\end{slemma}

\begin{proof}
Fix the coordinates other than $U_i'$. Almost surely they and $V_i$ are not $0$, and $|V_i|\ne a_i$. The condition $|Z|<\eta$ puts $U_i'$ into the interval of length $2\eta/a_i$ around $-V_i/a_i$, and the density of $U_i'$ is $\frac12$ on $[-1,1]$. So the conditional mean of $\frac1{2\eta}\phi(U')\one\{|Z|<\eta\}$ tends to $\frac1{2a_i}\phi(U'^{(i)})\one\{|V_i|\le a_i\}$. It is at most $\frac1{2a_i}\sup|\phi|$ in absolute value, and dominated convergence gives the first claim. For $\phi=1$ the limit is $f(0)$.

The variables $W_j=\frac12(\eps_j+U_j')$ are independent and uniform on $[-1,1]$, and almost surely $\sgn W_j=\eps_j$. Moreover $\sum_ja_jW_j=\frac12(\Sigma+Z)$. So the right side of~\eqref{S:slice} is
\[
 \tfrac12\lim_{\eta\to0}\frac1{2\eta}\,\EE\bigl[\Psi(\Sigma)\,\one\{|\Sigma+Z|<2\eta\}\bigr]=\EE\,\Psi(\Sigma)f(-\Sigma)=\EE\,\Psi(\Sigma)f(\Sigma).\qedhere
\]
\end{proof}

\begin{slemma}\label{S:lem:key}
\textup{(a)} $\EE f(\Sigma)=\frac12M$.\quad
\textup{(b)} $\EE|\Sigma|f(\Sigma)\le\frac14$, that is, $\delta(B)\ge0$.\quad
\textup{(c)} $\tau(B)\le\frac14$.
\end{slemma}

\begin{proof}
(a) This is~\eqref{S:slice} for $\Psi=1$.

(c) By~\eqref{S:lctail} for $Z$ the conditional probability of $Z>|\Sigma|$ given $\Sigma$ is at most $\frac{f(\Sigma)}{2M}$. Take the mean and use~(a).

(b) Let $p_i=\PP(|V_i|\le a_i)=2a_iM$.

\step{Case 1: $p_i\ge\frac12$ for some $i$} We write $a$, $p$, $V$ for $a_i$, $p_i$, $V_i$. Let $x_0=\frac1{2M}=\frac ap$. We first show that $f(x_0)\le\frac M2$. We have $0\le x_0-a\le a$. The density of $V$ is even and unimodal. So the function $t\mapsto\PP(|V|\le t)$ is concave on $[0,\infty)$, and it vanishes at $0$. Hence $\PP(|V|\le x_0-a)\ge\frac{x_0-a}a\,p=1-p$, and
\[
 2af(x_0)=\PP(x_0-a\le V\le x_0+a)\le\PP(V\ge x_0-a)=\tfrac12\PP(|V|\ge x_0-a)\le\tfrac p2 .
\]
So $f(x_0)\le\frac p{4a}=\frac M2$.

If $f(x_0)=0$, then $f(s)=0$ for $|s|\ge x_0$. So $|\Sigma|f(\Sigma)\le x_0f(\Sigma)$, and the claim follows from~(a).
Let $f(x_0)>0$. Since $\log f$ is concave and finite near $x_0$, there is a real $\lambda$ with $f(s)\le f(x_0)e^{-\lambda(s-x_0)}$ for all $s\ge0$. For $s=0$ this gives $M\le f(x_0)e^{\lambda x_0}\le\frac M2e^{\lambda x_0}$, so $\lambda>0$. As $1+x\le e^x$,
\[
 f(s)\bigl(1+\lambda(s-x_0)\bigr)\le f(s)e^{\lambda(s-x_0)}\le f(x_0)\qquad(s\ge0).
\]
Put $s=|\Sigma|$ and take the mean. By~(a),
$\frac M2+\lambda\,\EE(|\Sigma|-x_0)f(\Sigma)\le f(x_0)\le\frac M2$. Hence $\EE|\Sigma|f(\Sigma)\le x_0\,\EE f(\Sigma)=\frac14$.

\step{Case 2: $p_i<\frac12$ for all $i$} Then $k\ge3$, since for two magnitudes $p_i=1$ for the larger one. Let $d^2=\sum_{i\in B}a_i^2$ and $g(u)=\sgn u-u$ for $|u|\le1$. The function $g$ is odd, and it is not negative on $[0,1]$. At the points $U'^{(i)}$ we have $\sum_ja_ju_j=0$, so $\sum_ja_j\sgn u_j=\sum_ja_jg(u_j)$. By~\eqref{S:slice} with $\Psi(s)=s^2$
\begin{equation}\label{S:second}
 \EE\Sigma^2f(\Sigma)=\frac12\sum_{i,j\in B}a_ia_j\,\langle g(u_i)g(u_j)\rangle .
\end{equation}

\emph{Terms with $i=j$.} Let $h$ be the density of $V_i$ and $a=a_i$. By~\eqref{S:lctail} $\frac{h(a)}{h(0)}\ge2\,\PP(V_i>a)=1-p_i>\frac12$. By Lemma~\ref{S:lem:slice}
\[
 \langle g(u_i)^2\rangle-\frac M2=\frac1{2a}\EE\Bigl[\Bigl(\Bigl(1-\frac{|V_i|}a\Bigr)^2-\frac12\Bigr)\one\{|V_i|\le a\}\Bigr]=\int_0^1\Bigl((1-t)^2-\frac12\Bigr)h(at)\,dt .
\]
The bracket is positive for $t<1-\frac1{\sqrt2}$ and negative for larger $t$, and its integrals over these two parts of $[0,1]$ are $\frac{\sqrt2-1}6$ and $-\frac{\sqrt2}6$. On the first part $h(at)\le h(0)$, and on the second one $h(at)\ge h(a)\ge\frac12h(0)$. So the right side is at most $h(0)\bigl(\frac{\sqrt2-1}6-\frac{\sqrt2}{12}\bigr)<0$, that is, $\langle g(u_i)^2\rangle\le\frac M2$.

\emph{Terms with $i\ne j$.} By Lemma~\ref{S:lem:slice} and since $g$ is odd,
\[
 2a_i\langle g(u_i)g(u_j)\rangle=-\EE\bigl[g(U_j')\,g(V_i/a_i)\,\one\{|V_i|\le a_i\}\bigr].
\]
Fix $U_j'=u>0$. Then $V_i=y+V'$, where $y=a_ju>0$ and where $V'$ is the sum of the other terms. It has an even density $\chi$ that does not increase on $[0,\infty)$. Put $\widetilde g(s)=g(s/a_i)$ for $|s|\le a_i$ and $\widetilde g(s)=0$ otherwise. This is an odd function, and it is not negative for $s>0$. So
\[
 \EE\,\widetilde g(y+V')=\int_0^\infty\widetilde g(s)\bigl(\chi(s-y)-\chi(s+y)\bigr)ds\ge0 .
\]
For $u<0$ the sign is reversed. As $g(u)$ has the sign of $u$, we get $\langle g(u_i)g(u_j)\rangle\le0$.

So~\eqref{S:second} is at most $\frac14d^2M$. By the Cauchy--Schwarz inequality and~(a)
\[
 \EE|\Sigma|f(\Sigma)\le\bigl(\EE\Sigma^2f(\Sigma)\cdot\EE f(\Sigma)\bigr)^{1/2}\le\frac{dM}{2\sqrt2} .
\]
We have $Z=\sum a_i(2U_i-1)$ in law. So $M\le\frac1{\sqrt2\,d}$ by Ball's theorem, and the right side is at most $\frac14$.
\end{proof}

\subsection*{The increments}

For $E\subseteq B$ put $\Sigma_E=\sum_{i\in E}\eps_ia_i$, $\Yc_E=\sum_{i\in E}\eps_ia_iU_i$ and $Z_E=\sum_{i\in E}a_iU_i'$. We write $B\setminus i$ for $B$ without $i$, and $\sgn0=0$. Given the signs, $2\Yc_E$ has the law of $\Sigma_E+Z_E$, because $\eps_i(2U_i-1)$ has the law of $U_i'$. Hence for nonempty $E$
\begin{equation}\label{S:signmean}
 \EE\bigl(\sgn\Yc_E\bigm|\eps\bigr)=\PP(Z_E>-\Sigma_E\mid\eps)-\PP(Z_E<-\Sigma_E\mid\eps)=\sgn(\Sigma_E)\,\PP\bigl(|Z_E|<|\Sigma_E|\bigm|\eps\bigr).
\end{equation}

\begin{slemma}\label{S:lem:parts}
$\displaystyle\sum_{i\in B}\EE\bigl[\sgn\Yc_B-\sgn\Yc_{B\setminus i}\bigm|\eps\bigr]=4\,\Sigma f(\Sigma)$ for all signs.
\end{slemma}

\begin{proof}
Fix the signs. For small $\eta>0$ let $g_\eta(w)=\max(-1,\min(1,w/\eta))$. As a function of $U_i$, $g_\eta(\Yc_B)$ is Lipschitz and has the derivative $\eps_ia_ig_\eta'(\Yc_B)$ for almost every $U_i$. Integration by parts against $1-U_i$ gives
\[
 \EE\bigl[\eps_ia_i(1-U_i)\,g_\eta'(\Yc_B)\bigm|\eps\bigr]=\EE\bigl[g_\eta(\Yc_B)-g_\eta(\Yc_{B\setminus i})\bigm|\eps\bigr].
\]
Sum over $i$. Since $\sum_i\eps_ia_i(1-U_i)=\Sigma-\Yc_B$, the left sides add up to $\EE[(\Sigma-\Yc_B)g_\eta'(\Yc_B)\mid\eps]$. Given the signs, $\Yc_B$ has the density $2f(2w-\Sigma)$, which is continuous because $k\ge2$. So as $\eta\to0$ this tends to $2\cdot\Sigma\cdot2f(-\Sigma)=4\Sigma f(\Sigma)$. On the right side $g_\eta$ is bounded and tends to $\sgn$, and $\Yc_{B\setminus i}\ne0$ almost surely, since $B\setminus i$ is not empty.
\end{proof}

\begin{sproposition}\label{S:prop:cont}
If the magnitudes are generic, then
\begin{equation}\label{S:Fc}
 \Fc(B)=1-\delta(B)+2\sum_{i\in B}\bigl(\tau(B)-\tau(B\setminus i)\bigr).
\end{equation}
Let $K\ge2$, and let $\overline\delta_k$ and $\overline\tau_k$ be the means of $\delta(B)$ and $\tau(B)$ over the $k$-element subsets $B$ of $K$ generic magnitudes. Then
\[
 2\,\EE\Sc=\sum_{k=2}^K\frac{1-\overline\delta_k}k+2\overline\tau_K\le H_K-1+\tfrac12 ,
\]
and for $1\le K'<K$
\begin{equation}\label{S:tailc}
 \sum_{k=K'+1}^K\frac{\avFc_k-1}k\le\frac12-\sum_{k=K'+1}^K\frac{\overline\delta_k}k .
\end{equation}
\end{sproposition}

\begin{proof}
Let $T_i=\Sigma_{B\setminus i}$ as in~\eqref{S:F}. Averaging over $\eps_i$, we see that the mean of $\sgn T_i-\sgn\Sigma$, given the other signs, is $\sgn(T_i)\,\one\{|T_i|<a_i\}$. The variable $\Yc_i$ of~\eqref{S:F} is $\Yc_{B\setminus i}$. Given the signs, $2\Yc_i-T_i$ has the law of $Z_{B\setminus i}$, so $\Yc_i$ lies in $I_{T_i}$ with probability $\PP(|Z_{B\setminus i}|<|T_i|)$. With~\eqref{S:signmean} we get
\begin{equation}\label{S:Fgen}
 \Fc(B)=\sum_{i\in B}\EE\bigl[(\sgn\Sigma_{B\setminus i}-\sgn\Sigma_B)\,\sgn\Yc_{B\setminus i}\bigr].
\end{equation}
For nonempty $E\subseteq B$ we have $\Sigma_E\ne0$. So~\eqref{S:signmean} gives $\EE\sgn\Sigma_E\sgn\Yc_E=\PP(|Z_E|<|\Sigma_E|)=1-2\tau(E)$. Multiply Lemma~\ref{S:lem:parts} by $\sgn\Sigma$ and take the mean over the signs. The result is
\[
 k\bigl(1-2\tau(B)\bigr)-\sum_{i\in B}\EE\sgn\Sigma_B\sgn\Yc_{B\setminus i}=4\,\EE|\Sigma|f(\Sigma)=1-\delta(B).
\]
Insert this and $\EE\sgn\Sigma_{B\setminus i}\sgn\Yc_{B\setminus i}=1-2\tau(B\setminus i)$ into~\eqref{S:Fgen}. This gives~\eqref{S:Fc}.

Take the mean of~\eqref{S:Fc} over all $k$-element sets $B$ and divide by $k$. This gives $\frac1k\avFc_k=\frac1k(1-\overline\delta_k)+2(\overline\tau_k-\overline\tau_{k-1})$, where $\overline\tau_1=0$. Now sum over $k$. The last terms telescope, and $0\le\overline\tau_k\le\frac14$ by Lemma~\ref{S:lem:key}. This proves~\eqref{S:tailc}, and with Proposition~\ref{S:prop:incr} and $\overline\delta_k\ge0$ also the formula and the bound for $\EE\Sc$.
\end{proof}

After time $1$ the path is linear with velocity $\Sigma_B$, where $B$ is the set of all $K$ magnitudes, and given the signs its position at time $1$ has the law of $\Yc_B$. So for the generic magnitudes of the proposition $\overline\tau_K$ is the mean number of passages after time $1$ (for arbitrary magnitudes this mean is $\tau(B)-\frac12\PP(\Sigma_B=0)$), and the sum in the formula for $2\,\EE\Sc$ belongs to the passages before time $1$.

\subsection*{A bound for characteristic functions}

The next lemma is used in Sections~\ref{S:sec:exponents} and~\ref{S:sec:small}.

\begin{slemma}\label{S:lem:sinc}
Let $\sum_{i\in B}a_i^2=1$ and $a_i\le\rho$ for all $i\in B$. Put $\varphi(t)=\prod_{i\in B}\frac{\sin(a_it)}{a_it}$ and $\gamma(t)=e^{-t^2/6}$. Then
\begin{align}
 \Bigl(\frac{\sin(\rho t)}{\rho t}\Bigr)^{1/\rho^2}\le\varphi(t)&\le\gamma(t)&&\text{for }0<\rho t\le\pi,\label{S:sinc1}\\
 |\varphi(t)|&\le(\rho t)^{-1/\rho^2}&&\text{for }\rho t\ge\pi.\label{S:sinc2}
\end{align}
\end{slemma}

\begin{proof}
For~\eqref{S:sinc1} use that $\log\frac{\sin x}x=-\sum_{j\ge1}c_jx^{2j}$ on $(0,\pi)$ with all $c_j>0$ and $c_1=\frac16$. This follows from the product formula for the sine. As $a_i^2\le\rho^2$ and $\sum a_i^2=1$, we have $\sum_ia_i^{2j}\le\rho^{2j-2}$, with equality for $j=1$. Comparing the series term by term gives the left inequality for $\rho t<\pi$. Keeping only $j=1$ gives the right one. For $\rho t=\pi$ use continuity.

For~\eqref{S:sinc2} let $R=\rho t\ge\pi$, $c=a_i/\rho\le1$ and $x=a_it=cR$. We show that $|\frac{\sin x}x|\le R^{-c^2}$. If $x\le\pi$, the left side is at most $e^{-x^2/6}=e^{-c^2R^2/6}$, and $\frac{R^2}6\ge\log R$ for $R\ge\pi$. If $x>\pi$, it is at most $\frac1x$. The function $\frac{\log x}{x^2}$ decreases for $x\ge\sqrt e$, and $\pi\le x\le R$, so $\log x\ge\frac{x^2}{R^2}\log R=c^2\log R$. Now multiply over $i$ and use $\sum_ia_i^2/\rho^2=1/\rho^2$.
\end{proof}

\section{Random exponents}\label{S:sec:exponents}

This section proves Theorem~\ref{S:thm:X}. It uses only facts from Section~\ref{S:sec:cont}, and the proof of Theorem~\ref{S:thm:A} does not need it. We put $\beta=\frac9{10}$ in this section, and $\sgn0=0$ as before. A dagger\ck{} marks comparisons of explicit numbers that the program \texttt{random\_times\_constants.py} checks in rational arithmetic.

\subsection*{The result for random times}

Let $B$ be a list of $k\ge1$ positive magnitudes. Some of them may be equal, and signed sums of them may be $0$. As in the second model of Section~\ref{S:sec:kicks} the kicks $\eps_ia_i$, $i\in B$, come at independent times $t_i$, which are uniform on $[0,1]$ and independent of the signs. The path is
\begin{equation}\label{S:path}
 X(t)=\sum_{i\in B}\eps_ia_i\max(t-t_i,0)\qquad(t\ge0).
\end{equation}
A passage is a change of side. Precisely, the number $\Sc=\Sc(B)$ of passages is the largest integer $s\ge0$ for which there are times $0<r_0<\dots<r_s$ with $X(r_{l-1})X(r_l)<0$ for $1\le l\le s$. So the rest at $0$ before the first arrival does not count, and there is no passage after the last arrival if the final velocity is $0$.

For a sublist $E$ of $B$ the sums $\Sigma_E$, $\Yc_E$ and $Z_E$ are defined as in Section~\ref{S:sec:cont}. Put $G_E(t)=\PP(|Z_E|<t)$ for $t\ge0$. If $E$ is not empty, $f_E$ is the density of $Z_E$. It is even and does not increase on $[0,\infty)$, and it is continuous if $E$ has at least two elements. Since $\eps_iU_i$ has the law of $U_i'$, the variables $\Yc_E$ and $Z_E$ have the same law. By~\eqref{S:signmean} we have $\EE(\sgn\Yc_E\mid\eps)=\sgn(\Sigma_E)\,G_E(|\Sigma_E|)$ for nonempty $E$.
Let $a$ be a largest magnitude in $B$, and $\eps_a$ its sign. We write $a$ also for the index. Put
\begin{equation}\label{S:Lam}
 \Lambda(B)=\EE\bigl[(\sgn\Sigma_B-\eps_a)\sgn\Yc_B\bigr]=\EE\bigl[(1-\eps_a\sgn\Sigma_B)\,G_B(|\Sigma_B|)\bigr]\ge0 .
\end{equation}
The second form follows from~\eqref{S:signmean} and $G_B(0)=0$. If several magnitudes are largest, it does not matter which one is chosen, since the pairs $(\eps_i,U_i)$ that belong to equal magnitudes are exchangeable.

\begin{sproposition}[computer-assisted]\label{S:prop:times}
For every list $B$ of $k\ge1$ positive magnitudes
\begin{equation}\label{S:times}
 2\,\EE\Sc(B)+\PP(\Sigma_B=0)+\tfrac9{19}\Lambda(B)\le H_k-1 .
\end{equation}
In particular $\EE\Sc(B)\le\frac12(H_k-1)$.
\end{sproposition}

So at random times the bound of Conjecture~\ref{conj:K} holds for all magnitudes. The conjecture itself, for kicks at the times $0,\dots,n$, remains open.

\subsection*{From passages to zeros}

Let $K\ge1$ and $Q(x)=\sum_{i=1}^K\eps_ia_ix^{t_i}$.

\begin{slemma}\label{S:lem:laplace}
Let $X$ be a continuous function on $(0,\infty)$ that grows at most like a power of $t$, is bounded near $0$ and does not vanish identically. Suppose that $(0,\infty)$ is the union of $s+1$ successive intervals on which $X$ has alternating weak signs. Then $G(u)=\int_0^\infty e^{-ut}X(t)\,dt$ has at most $s$ zeros in $(0,\infty)$, counted with multiplicity.
\end{slemma}

\begin{proof}
Use induction on $s$. For $s=0$ the claim is clear. Let $s\ge1$, and let $t_0$ be the common endpoint of the first two intervals. Then $\bigl(e^{ut_0}G(u)\bigr)'=e^{ut_0}\int_0^\infty e^{-ut}(t_0-t)X(t)\,dt$. The function $(t_0-t)X(t)$ has the same weak sign on the first two intervals, so it needs only $s$ intervals. The right side has at most $s-1$ zeros, and by Rolle's theorem $G$ has at most $s$.
\end{proof}

\step{Upper bound in Theorem~\ref{S:thm:X}} Let $B=\{a_1,\dots,a_K\}$ and let $X$ be the path~\eqref{S:path}. For $u>0$ we have $u^2\int_0^\infty e^{-ut}\max(t-t_i,0)\,dt=e^{-ut_i}$. So $Q(e^{-u})=u^2\int_0^\infty e^{-ut}X(t)\,dt$. Almost surely $X$ does not vanish identically, and $(0,\infty)$ is the union of at most $\Sc+1$ intervals as in Lemma~\ref{S:lem:laplace}. To see this, let $s_0=\pm1$ be the first sign that $X$ takes, $\theta_0=0$ and $\theta_l=\inf\{t>\theta_{l-1}:(-1)^ls_0X(t)>0\}$. Each finite $\theta_l$, $l\ge1$, belongs to one more change of side, and $(-1)^ls_0X\ge0$ between $\theta_l$ and $\theta_{l+1}$. So $Q$ has at most $\Sc$ zeros in $(0,1)$. Since $xQ(1/x)=\sum_i\eps_ia_ix^{1-t_i}$ has the same law as $Q(x)$, the mean number of zeros in $(1,\infty)$ is also at most $\EE\Sc$. The point $1$ is a zero if and only if $\Sigma_B=0$. It is then almost surely a simple zero, since $Q'(1)=\sum_i\eps_ia_it_i\ne0$ almost surely. By Proposition~\ref{S:prop:times} the mean number of zeros in $(0,\infty)$ is at most
\begin{equation}\label{S:zeros}
 2\,\EE\Sc(B)+\PP(\Sigma_B=0)\le H_K-1 .
\end{equation}

\step{Lower bound in Theorem~\ref{S:thm:X}} Let $a_i=e^{-\lambda_i}$ with $\lambda_i=\nu^i$, and let $\nu\to\infty$. Fix different $t_1,\dots,t_K$ in $(0,1)$. At $x=e^{-u}$ the $i$-th term of $Q$ has the absolute value $e^{-c_i}$ with $c_i=\lambda_i+ut_i$. Read the indices in the order of increasing $t_i$. Let $i_1,\dots,i_r$ be the \emph{records}, that is, the indices $i$ for which $\lambda_i$ is smaller than all $\lambda_l$ read before. So $i_r=1$.

Let $p$, $q$ be two consecutive records, so $t_p<t_q$ and $\lambda_q\le\lambda_p/\nu$. Take $u=(\lambda_p\lambda_q)^{1/2}$. Then $\lambda_q\le\nu^{-1/2}u$ and $u\le\nu^{-1/2}\lambda_p$. Let $l\ne q$. If $\lambda_l\ge\lambda_p$, then $c_l-c_q\ge\lambda_p-u-\lambda_q$. If $\lambda_l<\lambda_p$, then $l$ is read after $q$, because $q$ is the earliest index with $\lambda_q<\lambda_p$. So $t_l>t_q$ and $c_l-c_q\ge u(t_l-t_q)-\lambda_q$. In both cases the difference tends to $\infty$ with $\nu$. So for large $\nu$ the sign of $Q(e^{-u})$ is $\eps_q$. If $u$ is large enough, the term with the smallest $t_i$ dominates, and the sign is $\eps_{i_1}$. The numbers $u$ that belong to the successive pairs $(i_1,i_2),(i_2,i_3),\dots$ decrease. So for large $\nu$ the function $Q$ has at least as many zeros in $(0,1)$ as there are sign changes in $\eps_{i_1},\dots,\eps_{i_r}$.

If the $t_i$ are random, the $j$-th index that is read is a record with probability $\frac1j$, so $\EE r=H_K$. The mean number of sign changes is $\frac12(\EE r-1)=\frac12(H_K-1)$. The same holds for $(1,\infty)$, since $xQ(1/x)$ has the same law. By Fatou's lemma the lower limit of the mean number of zeros in $(0,\infty)$, as $\nu\to\infty$, is at least $H_K-1$. This proves Theorem~\ref{S:thm:X}, once Proposition~\ref{S:prop:times} is proved. By~\eqref{S:zeros} these magnitudes also show that Proposition~\ref{S:prop:times} is sharp for every $k$.

\subsection*{A deletion identity}

Let $k\ge2$, let $C$ be the list $B$ without $a$, and let $b$ be a largest magnitude in $C$. For a function $\Phi$ of lists put
\[
 \nabla\Phi(B)=\sum_{i\in B}\bigl(\Phi(B)-\Phi(B\setminus i)\bigr).
\]
Put $\mathcal N(B)=2\,\EE\Sc(B)+\PP(\Sigma_B=0)$ and
\[
 J(B)=8\,\EE\bigl[(\Sigma_C-a)^+f_B(\Sigma_C-a)\bigr],\qquad q(B)=\EE\min\Bigl(\frac{|Z_{C\setminus b}|}b,\,1\Bigr).
\]
If $C=\{b\}$, then $q(B)=0$. The magnitudes in $B$ need not be generic here, and we take~\eqref{S:Fgen} as the definition of $\Fc(B)$. For generic magnitudes this is the number defined in~\eqref{S:F}.

\begin{slemma}\label{S:lem:deletion}
For $k\ge2$ we have $\nabla\mathcal N(B)=\Fc(B)$ and
\begin{equation}\label{S:delL}
 \Fc(B)+\nabla\Lambda(B)=1-q(B)+J(B).
\end{equation}
\end{slemma}

\begin{proof}
\emph{The first identity.} With probability $\frac1k$ the last kick is that with the index $i$. Let this be so, and let $\theta$ be its time. Given $\theta$, the other times are independent and uniform on $[0,\theta]$. So just before $\theta$ the pair of the position divided by $\theta$ and of the velocity has the law of $(\Yc_{B\setminus i},\Sigma_{B\setminus i})$, and the position is almost surely not $0$. So the number of passages is the number of changes of side before $\theta$ plus the number after $\theta$. By scaling, the number of passages before $\theta$ has the law of the number of passages before time $1$ for the list $B\setminus i$. After $\theta$, and for the list $B\setminus i$ after time $1$, the path is linear. Let $y\ne0$ be the position and $\sigma$ the velocity at the start of this last part. Then $2\cdot\one\{\text{a passage follows}\}+\one\{\sigma=0\}=1-\sgn(y)\sgn(\sigma)$. Here $\sigma=\Sigma_B$ for the list $B$ and $\sigma=\Sigma_{B\setminus i}$ for $B\setminus i$. So $\mathcal N(B)$, computed under the condition that $i$ comes last, minus $\mathcal N(B\setminus i)$ is the $i$-th term of~\eqref{S:Fgen}. Take the mean over $i$ and multiply by $k$.

\emph{The second identity.} In $\Lambda(B\setminus i)$ we use $a$ as a largest magnitude if $i\ne a$, and $b$ if $i=a$. Then the terms with $\sgn\Sigma_{B\setminus i}\,\sgn\Yc_{B\setminus i}$ cancel, and
\[
 \Fc(B)+\nabla\Lambda(B)=\EE\Bigl[(\sgn\Sigma_B-\eps_a)\sum_{i\in B}\bigl(\sgn\Yc_B-\sgn\Yc_{B\setminus i}\bigr)\Bigr]+\EE\bigl[(\eps_b-\eps_a)\sgn\Yc_C\bigr].
\]
In the last term $\eps_a$ is independent of $\Yc_C$ and contributes $0$. We have $\Yc_C=\eps_bbU_b+\Yc_{C\setminus b}$. Averaging over $\eps_b$ first, we see that the last term is
\[
 \PP(|\Yc_{C\setminus b}|<bU_b)=\EE\Bigl(1-\frac{|Z_{C\setminus b}|}b\Bigr)^+=1-q(B).
\]

It remains to show that the first term is $J(B)$. By Lemma~\ref{S:lem:parts} the conditional mean of the sum over $i$, given the signs, is $4\,\Sigma_Bf_B(\Sigma_B)$. Multiply by $\sgn\Sigma_B-\eps_a$ and take the mean over the signs. As $(\sgn\Sigma_B-\eps_a)\Sigma_B=2|\Sigma_B|\,\one\{\eps_a\Sigma_B<0\}$, the first term is $8\,\EE|\Sigma_B|f_B(\Sigma_B)\one\{\eps_a\Sigma_B<0\}$. A change of all signs does not alter $|\Sigma_B|f_B(\Sigma_B)$ or the indicator. So we may take $\eps_a=-1$, where $\Sigma_B=\Sigma_C-a$, and the result is $J(B)$.
\end{proof}

\begin{sproposition}[computer-assisted]\label{S:prop:main}
For every list $B$ of $k\ge2$ positive magnitudes
\begin{equation}\label{S:mainG}
 \Fc(B)+\beta J(B)\le1+\beta q(B).
\end{equation}
\end{sproposition}

\begin{proof}[Proof of Proposition~\textup{\ref{S:prop:times}} from Proposition~\textup{\ref{S:prop:main}}]
By~\eqref{S:delL} the inequality~\eqref{S:mainG} says that $\Fc+\beta(\Fc+\nabla\Lambda-1)\le1$, and this is $\Fc(B)+\frac9{19}\nabla\Lambda(B)\le1$. Let $\Xi(B)=H_k-1-\mathcal N(B)-\frac9{19}\Lambda(B)$. The function $B\mapsto H_k$ has $\nabla H_k=k(H_k-H_{k-1})=1$. So Lemma~\ref{S:lem:deletion} gives $\nabla\Xi(B)=1-\Fc(B)-\frac9{19}\nabla\Lambda(B)\ge0$, that is, $\Xi(B)$ is at least the mean of the numbers $\Xi(B\setminus i)$. If $k=1$, then $\Sc=0$, $\Sigma_B\ne0$ and $\sgn\Sigma_B=\eps_a$, so $\Xi(B)=0$. By induction $\Xi(B)\ge0$ for all $B$. This is~\eqref{S:times}.
\end{proof}

\subsection*{The two largest magnitudes}

It remains to prove~\eqref{S:mainG}. For $k=2$ we have $q(B)=0$ and $J(B)=0$, because $\Sigma_C=\pm b\le a$. Moreover $\Fc(B)=1$. Indeed the term of~\eqref{S:Fgen} with $i=a$ is $\EE\,(\eps_b-\sgn\Sigma_B)\eps_b$ and that with $i=b$ is $\EE\,(\eps_a-\sgn\Sigma_B)\eps_a$. If $a>b$, they are $1$ and $0$, and if $a=b$, both are $\frac12$. So~\eqref{S:mainG} is an equality. Let $k\ge3$ from now on. We write
\[
 B=\{a,b\}\cup D,\quad a\ge b\ge\max D,\quad D\ne\emptyset,\qquad u=a-b,\quad v=a+b,\quad s^2=\sum_{i\in D}a_i^2,\quad M=f_B(0),
\]
and $\xi=|\Sigma_D|$, $W=|Z_D|$. Let $\{b\}\cup D$ be written as $bD$, and similarly for $aD$. For $x\ge0$ let
\begin{equation}\label{S:Rdef}
 R(x)=\begin{cases}
 \frac12\bigl[G_{bD}(b+x)+G_{bD}(|b-x|)\bigr]&(x\le u),\\[2pt]
 \frac12\bigl[G_{bD}(|b-x|)+G_{aD}(|a-x|)\bigr]+Mx&(u\le x\le v),\\[2pt]
 2Mx&(x\ge v),
 \end{cases}
\end{equation}
\begin{equation}\label{S:jdef}
 j(x)=2\bigl[(x-u)^+f_B(x-u)+(x-v)^+f_B(x-v)\bigr].
\end{equation}

\begin{slemma}\label{S:lem:tworows}
The two formulas for $R$ agree at $x=u$ and at $x=v$. We have $\Fc(B)\le\EE R(\xi)$, $J(B)=\EE j(\xi)$, $q(B)=\EE\min(\frac Wb,1)$, and for all $x\ge0$
\begin{equation}\label{S:allrows}
 R(x)\le M\bigl(\max(x,u)+\max(x,v)\bigr),\qquad\EE M\bigl(\max(\xi,u)+\max(\xi,v)\bigr)=2M\,\EE|\Sigma_B| .
\end{equation}
\end{slemma}

\begin{proof}
By convolution with the density of $a_iU_i'$
\begin{equation}\label{S:conv}
 G_{B\setminus i}(a_i)=2a_iM\qquad(i\in B).
\end{equation}
In particular $G_{bD}(a)=2aM$ and $G_{aD}(b)=2bM$. At $x=u$ the first formula minus the second one is $\frac12(2aM-2bM)-Mu=0$. At $x=v$ the second formula is $\frac12(2aM+2bM)+Mv=2Mv$. So $R$ is well defined.

Let $T=\Sigma_{B\setminus i}$. Given $T$, the mean of $\sgn T-\sgn\Sigma_B$ over $\eps_i$ is $w_i(|T|)\sgn T$, where $w_i(y)$ is $1$, $\frac12$ or $0$ according to whether $y<a_i$, $y=a_i$ or $y>a_i$. The mean of $\eps_i\sgn\Sigma_B$ is $w_i(|T|)$. With~\eqref{S:signmean}
\begin{equation}\label{S:rows}
 \Fc(B)=\sum_{i\in B}\EE\bigl[w_i(|T_i|)\,G_{B\setminus i}(|T_i|)\bigr],\qquad T_i=\Sigma_{B\setminus i},\qquad \EE w_i(|T_i|)=\EE\,\eps_i\sgn\Sigma_B .
\end{equation}
Where $w_i\ne0$, we have $G_{B\setminus i}(|T_i|)\le2a_iM$ by~\eqref{S:conv}. We use this for the $i\in D$ only. Their terms add up to at most $2M\,\EE\,\Sigma_D\sgn\Sigma_B$. Now fix $\xi=x$ and average over the signs of $a$ and $b$ and over that of $\Sigma_D$. The number $\Sigma_D\sgn\Sigma_B$ has the mean $\frac x4[\sgn(x+v)+\sgn(x+u)+\sgn(x-u)+\sgn(x-v)]$. This is $0$, $\frac x2$ or $x$ according to whether $x<u$, $u<x<v$ or $x>v$, and it contributes $0$, $Mx$ or $2Mx$. For $i=a$ the number $|T_i|$ is $b+x$ or $|b-x|$ with equal probability. Here $b+x<a$ says that $x<u$, and $|b-x|<a$ says that $x<v$, except for $x=0$ and $a=b$. For $i=b$ the number $|T_i|$ is $a+x$ or $|a-x|$. The first is never less than $b$, and $|a-x|<b$ says that $u<x<v$. So the contribution is $R(x)$ if $x$ is neither $u$ nor $v$. If $x=u>0$ or $x=v$, all signs and weights that jump there have their mean values. So we get the mean of the two formulas, which agree. If $x=u=0$, then $a=b$, and the terms of $a$ and of $b$ are $\frac12G_{bD}(b)$ and $\frac12G_{aD}(a)$, which add up to $R(0)$. This proves $\Fc(B)\le\EE R(\xi)$.

By~\eqref{S:conv} and since $G_{bD}$ and $G_{aD}$ do not decrease, $R(x)$ is at most $2aM=M(u+v)$ for $x\le u$, $\frac12(2aM+2bM)+Mx=M(x+v)$ for $u\le x\le v$, and $2Mx$ for $x\ge v$. This is the first part of~\eqref{S:allrows}. Given $\xi=x$, the number $|\Sigma_B|$ takes the values $x+v$, $x+u$, $|x-u|$ and $|x-v|$ with probability $\frac14$ each, and their sum is $2\max(x,u)+2\max(x,v)$. This gives the second part.
Given $\xi=x$, the number $\Sigma_C-a$ takes the values $x-u$, $x-v$, $-x-u$ and $-x-v$ with probability $\frac14$ each, and the last two are not positive. So $J(B)=\EE j(\xi)$. The formula for $q(B)$ is the definition.
\end{proof}

So~\eqref{S:mainG} follows from
\begin{equation}\label{S:meanineq}
 \EE\bigl[R(\xi)-1+\beta\bigl(j(\xi)-q\bigr)\bigr]\le0,\qquad q=q(B),
\end{equation}
and also from the same inequality with $M(\max(\xi,u)+\max(\xi,v))$ in place of $R(\xi)$.

\step{A comparison function} We have $\EE\xi^2=s^2$ and $\EE\cos(\omega\xi)=\prod_{i\in D}\cos(\omega a_i)$. The product is not negative if $0\le\omega\max D\le\frac\pi2$. So~\eqref{S:meanineq} holds if there are numbers $c,d\ge0$ and such an $\omega$ with
\begin{equation}\label{S:point}
 R(x)-1+\beta\bigl(j(x)-q\bigr)+d\cos(\omega x)-c\,(x^2-s^2)\le0\qquad\text{for all }x\ge0 .
\end{equation}
The numbers $c$, $d$ and $\omega$ may depend on the magnitudes, but not on the signs.

\step{Moments and densities} We have $\EE\xi^4\le3s^4$, $\EE W^2=\frac{s^2}3$ and $\EE W^4\le\frac{s^4}3$, since $\EE U'^2=\frac13$ and $\EE U'^4=\frac15$. Next,
\begin{equation}\label{S:firstmoment}
 0.46\,s\le\EE W\le\tfrac12s .
\end{equation}
To see this, let $\Theta_i$, $i\in D$, be independent and uniform on the unit sphere in $\mathbb R^3$. The first coordinate of $\Theta_i$ is uniform on $[-1,1]$. So $Z_D$ has the law of the first coordinate of $\sum a_i\Theta_i$. The law of this vector is invariant under rotations, so $\EE W=\frac12\EE|\sum a_i\Theta_i|\le\frac12s$. For the lower bound let $y\in\mathbb R^3$ with $|y|=r$. Integration over the angle gives, for $r>0$,
\[
 \EE|y+w\Theta|=\frac{(r+w)^3-|r-w|^3}{6rw}=\begin{cases}r+\frac{w^2}{3r}&(w\le r),\\[1pt] w+\frac{r^2}{3w}&(w\ge r).\end{cases}
\]
This is a concave function of $w^2$. It is linear for $w^2\le r^2$, its second derivative with respect to $w^2$ is $\frac{r^2-w^2}{4w^5}\le0$ for $w>r$, and its derivative $\frac1{3r}$ at $w^2=r^2$ is the same from both sides. For $r=0$ it is $w$, which is also concave in $w^2$. Now replace the steps $a_i\Theta_i$ one after the other by $R_i\Theta_i$, where $R_i$ is independent of $\Theta_i$, $\EE R_i^2=a_i^2$ and $R_i\Theta_i$ is a centred Gaussian vector. By Jensen's inequality this does not increase the mean length. At the end the first coordinate is a centred normal variable with variance $\frac{s^2}3$, and so $\EE W\ge s\sqrt{2/(3\pi)}>0.46\,s\ck$.

By Ball's theorem and $Z_D=\sum_{i\in D}a_i(2U_i-1)$ in law, the density of $Z_D$ is at most $\frac1{\sqrt2\,s}$. So the density of $W$ is at most $\frac1r$ with $r=0.707\,s$\ck. In the same way $M\le0.70711\,(s^2+a^2+b^2)^{-1/2}$\ck. Moreover $M\le\frac1{2a}$, because $aU'$ is one of the summands of $Z_B$. For $t>0$ and $y\ge0$
\begin{equation}\label{S:plus}
 (y-t)^+\le\frac{y^2}{4t},\qquad(y-t)^+\le\frac{27\,y^4}{256\,t^3} .
\end{equation}
If $b=1$, then $q=1-\EE(1-W)^+=\EE W-\EE(W-1)^+$. So for $b=1$
\begin{equation}\label{S:qlow}
 q\ge1-\frac1{2r}=1-\frac1{1.414\,s},\qquad q\ge0.46\,s-\frac{9s^4}{256}.
\end{equation}

\subsection*{Two simple ranges}

If all magnitudes are multiplied by the same factor, \eqref{S:mainG} does not change. In this subsection and the next one let $b=1$. Then $a\ge1$, $u=a-1$ and $v=a+1$.

\step{Small $s$} Let $s\le\frac15$. We claim that
\begin{equation}\label{S:smalls}
 R(x)-1+\beta j(x)\le0.4x-0.45x^2+3x^4\qquad(x\ge0).
\end{equation}
Let first $x\le1$. The density of $Z_{cD}$, where $c$ is $a$ or $b$, is at most $\frac1{2c}$. So $G_{cD}(t)\le\min(1,\frac tc)$. With $M\le\frac1{2a}$, \eqref{S:Rdef} gives $R(x)\le\frac12(1+1-x)=1-\frac x2$ for $x\le u$ and $R(x)\le\frac12(1-x+1-\frac xa)+\frac x{2a}=1-\frac x2$ for $u\le x\le1$.

The density of $aU'+bU''$, with $U''$ an independent copy of $U'$, is $\frac{l(z)}{4a}$ with $l(z)=\min(2,(v-|z|)^+)$. Let $0\le t\le a$. Then $f_B(t)=\frac1{8a}\EE[l(t+W)+l(t-W)]$. We have $l(t+y)+l(t-y)\le2l(t)$ for $y\ge0$. If $t+y\le v$, then $t-y\ge2t-v\ge-v$, and $l$ is concave on $[-v,v]$. If $t+y>v$, then $l(t+y)=0$, and $l(t-y)\le2\le2l(t)$, because $v-t\ge1$. So
\begin{equation}\label{S:fbt}
 f_B(t)\le\frac{\min(2,v-t)}{4a}\qquad(0\le t\le a).
\end{equation}
For $u<x\le1$ take $t=x-u$, so $v-t=2a-x$, and get
\[
 j(x)\le(x-u)\Bigl(1-\frac x{2a}\Bigr)=x-\frac{x^2}2-u\Bigl(1-\frac{x+x^2}{2a}\Bigr)\le x-\frac{x^2}2 .
\]
For $x\le u$ we have $j(x)=0$. So the left side of~\eqref{S:smalls} is at most $-\frac x2+0.9(x-\frac{x^2}2)=0.4x-0.45x^2$.

Let $x\ge1$. Then $R(x)\le1$ for $x\le u$, $R(x)\le1+Mx$ for $u\le x\le v$ and $R(x)=2Mx$ for $x\ge v$. So $R(x)-1\le x$. Also $j(x)\le4xM\le2x$. The left side of~\eqref{S:smalls} is at most $2.8x$, and $2.4+0.45x\le3x^3$ for $x\ge1$. This proves~\eqref{S:smalls}.

Take $x=\xi$ and the mean. As $\EE\xi\le s$, the second bound in~\eqref{S:qlow} shows that the left side of~\eqref{S:meanineq} is at most
\[
 (0.4-0.414)\,s-0.45\,s^2+\Bigl(9+\frac{8.1}{256}\Bigr)s^4<0\ck\qquad\text{for }0<s\le\tfrac15 .
\]

\step{Large $a$} Let $a>1$ and $\mu=\EE(|\Sigma_C|-a)^+$. As $|\Sigma_C|$ is $x+1$ or $|x-1|$ if $\xi=x$, \eqref{S:plus} gives
\[
 \mu=\tfrac12\EE\bigl[(\xi-u)^++(\xi-v)^+\bigr]\le\frac{s^2}8\Bigl(\frac1{a-1}+\frac1{a+1}\Bigr)=\frac{as^2}{4(a^2-1)} .
\]
Moreover $\EE|\Sigma_B|=\EE\max(|\Sigma_C|,a)=a+\mu$. We use~\eqref{S:meanineq} with $M(\max(\xi,u)+\max(\xi,v))$ in place of $R(\xi)$. By~\eqref{S:allrows} and $M\le\frac1{2a}$ the mean of this is at most $1+\frac\mu a$, and $\EE j(\xi)\le4M\mu\le\frac{2\mu}a$. So the left side is at most
\begin{equation}\label{S:largea}
 \frac{2.8\,\mu}a-0.9\,q\le\frac{0.7\,s^2}{a^2-1}-0.9\,q .
\end{equation}
\begin{itemize}\setlength\itemsep{1pt}
\item Let $s\le\frac52$ and $a\ge3$. Then $q\ge\frac{s^2}{10}$. For $s\le1$ this follows from the second bound in~\eqref{S:qlow}. On $[1,\frac52]$ the function $1-\frac1{1.414s}-\frac{s^2}{10}$ is concave and positive at both ends\ck. So~\eqref{S:largea} is at most $(\frac{0.7}8-0.09)s^2<0$.
\item Let $s\ge\frac52$ and $a\ge\frac54s$. Then $q>0.7\ck$ and $a^2-1\ge(\frac{25}{16}-\frac4{25})s^2$. So~\eqref{S:largea} is at most $\frac{0.7}{1.4025}-0.63<0\ck$.
\end{itemize}

Two ranges remain. In the \emph{first range} $b=1$, $\frac15\le s\le\frac52$ and $1\le a\le3$. In the \emph{second range} $s\ge\frac52$ and $1\le a\le\frac54s$ for $b=1$. They contain their borders, and together with the simple ranges they cover all $s>0$ and $a\ge1$.

\subsection*{The first range}

Let $h(t)=\EE(W-t)^+$. This function does not increase. For $t>0$
\begin{equation}\label{S:hbounds}
 \max\Bigl(0.46s-t,\ \frac{((r-t)^+)^2}{2r}\Bigr)\le h(t)\le\min\Bigl(\frac s2-t+\frac{t^2}{2r},\ \frac s2,\ \frac{s^2}{12t},\ \frac{9s^4}{256t^3}\Bigr),
\end{equation}
and for $t=0$ the bounds without $t$ in the denominator hold. The second lower bound is $\int_t^\infty(1-\frac yr)^+dy$, and $\PP(W>y)\ge1-\frac yr$. The first upper bound comes from $h(t)=\EE W-t+\EE(t-W)^+$ and $\PP(W<y)\le\frac yr$. The last two come from~\eqref{S:plus}.

\begin{slemma}\label{S:lem:exactG}
Let $b=1$, $t\ge0$ and let $c$ be $a$ or $b$. Then
\begin{align}
 G_{cD}(t)&=\min\Bigl(1,\frac tc\Bigr)-\frac{h(|c-t|)-h(c+t)}{2c},\qquad4aM=2-h(u)+h(v),\label{S:exactG}\\
 8af_B(t)&=2\min\bigl(2,(v-t)^+\bigr)+h(|v-t|)+h(v+t)-h(|u-t|)-h(u+t).\label{S:exactf}
\end{align}
\end{slemma}

\begin{proof}
The intervals $[-c,c]$ and $[y-t,y+t]$ have an overlap of the length $(c+t-|y|)^+-(|c-t|-|y|)^+$, and $2c\,G_{cD}(t)$ is the mean of this at $y=Z_D$. With $\EE(w-W)^+=w-\EE W+h(w)$ for $w\ge0$ and $c+t-|c-t|=2\min(c,t)$ we get the first formula.
We have $4af_B(t)=\EE\,l(t-Z_D)$, and $l(z)=(v-z)^+-(u-z)^+-(-u-z)^++(-v-z)^+$ for all real $z$. As $Z_D$ has an even law, $\EE(w-Z_D)^+=w^++\frac12h(|w|)$ for all real $w$. Apply this with $w=v-t$, $u-t$, $-u-t$, $-v-t$ and use $(v-t)^+-(u-t)^+=\min(2,(v-t)^+)$. This gives~\eqref{S:exactf}, and for $t=0$ the formula for $M$.
\end{proof}

We also use, for $t\ge0$,
\begin{equation}\label{S:extras}
\begin{gathered}
 G_{cD}(t)\le\min\Bigl(1,\frac tr\Bigr),\qquad f_B(t)\le M\le\frac{0.70711}{\sqrt{s^2+1+a^2}},\qquad 2tf_B(t)\le1,\\
 f_B(t)\le\frac1{4a}\ \text{ for }t\ge a,\qquad q\ge\max\Bigl(1-\frac1{2r},\ 0.46s-h(1)\Bigr).
\end{gathered}
\end{equation}
The first bound holds because the density of $Z_{cD}$ is at most the largest value of $f_D$. As $f_B$ does not increase on $[0,\infty)$, $tf_B(t)\le\int_0^tf_B\le\frac12$, and the bound for $t\ge a$ follows from~\eqref{S:fbt} at $t=a$.

Insert~\eqref{S:exactG}, \eqref{S:exactf}, \eqref{S:hbounds} and~\eqref{S:extras} into~\eqref{S:Rdef} and~\eqref{S:jdef}. This gives an upper bound of the left side of~\eqref{S:point} that is an explicit function of $s$, $a$ and $x$ only. The program shows that it is at most $0$ for $1\le a\le3$, $0\le x\le16$ and all $s$ in the interval of the column, with these numbers $c$, $d$ and $\omega$.
\begin{center}\small
\begin{tabular}{@{}lcccccc@{}}
\toprule
$s$ & $[0.2,0.7]$ & $[0.7,1.3]$ & $[1.3,1.7]$ & $[1.7,2]$ & $[2,2.25]$ & $[2.25,2.5]$\\
\midrule
$c$ & $0.275$ & $0.235$ & $0.19$ & $0.143$ & $0.085$ & $0.0835$\\
$d$ & $0$ & $0$ & $0.1$ & $0.26$ & $0.52$ & $0.535$\\
$\omega$ & $0$ & $0$ & $1.5$ & $1.2$ & $1$ & $1$\\
boxes & $4959$ & $6351$ & $10335$ & $13277$ & $37263$ & $78193$\\
\bottomrule
\end{tabular}
\end{center}
For $x\ge16$ we have $R(x)-1\le x$ as above, and $j(x)\le2$ by~\eqref{S:extras}. So the left side of~\eqref{S:point} is at most $x+1.8+0.535-0.0835(x^2-6.25)<0$ in all columns\ck. Finally $\omega\max D\le1.5<\frac\pi2$. So~\eqref{S:point} holds for all $x\ge0$, and this proves~\eqref{S:meanineq} in the first range.

\subsection*{The second range}

Now divide all magnitudes by $s$. Then $s=1$, $\max D\le b\le\frac25$ and $b\le a\le\frac54$. The density of $W$ is at most $\sqrt2$, and so
\begin{equation}\label{S:qB}
 q=1-\EE\Bigl(1-\frac Wb\Bigr)^+\ge1-\frac b{\sqrt2}\ge1-0.708\,b\ck .
\end{equation}
Let $\mathcal G$ be a normal variable with mean $0$ and variance $\frac13$, independent of everything else. Its density is $g(t)=g_0e^{-3t^2/2}$ with $g_0=\sqrt{3/(2\pi)}<0.691\ck$.

\begin{slemma}\label{S:lem:normal}
We have $\sup|f_D-g|\le0.14\,b^2$ and $|\PP(Z_D\in I)-\PP(\mathcal G\in I)|\le0.09\,b^2$ for every interval $I$.
\end{slemma}

\begin{proof}
Let $\varphi(t)=\prod_{i\in D}\frac{\sin(a_it)}{a_it}$ and $\gamma(t)=e^{-t^2/6}$. These are the characteristic functions of $Z_D$ and $\mathcal G$. For $0\le y\le\pi$ we claim that
\begin{equation}\label{S:sincfine}
 0\le1-e^{y^2/6}\,\frac{\sin y}y\le\frac{y^4}{180}+\frac{y^6}{1800}.
\end{equation}
The left inequality is contained in the proof of Lemma~\ref{S:lem:sinc}. For the right one let $z=y^2\in[0,\pi^2]$, and let $E_8(z)$ and $S_8(z)$ be the sums of the first eight terms of the power series of $E=e^{z/6}$ and $S=\frac{\sin\sqrt z}{\sqrt z}$. The omitted terms of $S$ alternate, begin with a positive one and decrease in absolute value for $z\le10$. So $S\ge S_8$. With $S\ge0$ and $E\ge E_8>0$ we get $ES-E_8S_8=(E-E_8)S+E_8(S-S_8)\ge0$. The polynomial $E_8S_8-1+\frac{z^2}{180}+\frac{z^3}{1800}$ is divisible by $z^3$, and the quotient has positive Bernstein coefficients on $[0,10]$\ck. This proves~\eqref{S:sincfine}.

Let $0\le t\le\frac\pi b$. Then $\varphi=\gamma\prod_i(1-e_i)$, where $e_i\in[0,1]$ is the middle of~\eqref{S:sincfine} at $y=a_it$. As $1-\prod(1-e_i)\le\sum e_i$, $\sum a_i^4\le b^2$ and $\sum a_i^6\le b^4$,
\[
 0\le\gamma(t)-\varphi(t)\le b^2\gamma(t)\Bigl(\frac{t^4}{180}+\frac{b^2t^6}{1800}\Bigr).
\]
For $t\ge\frac\pi b$ Lemma~\ref{S:lem:sinc} with $\rho=b$ gives $|\varphi(t)|\le(bt)^{-1/b^2}$. This is integrable, since $\frac1{b^2}>6$. By Fourier inversion
\[
 \sup|f_D-g|\le\frac1\pi\int_0^\infty|\varphi-\gamma|\,dt,\qquad\bigl|\PP(Z_D\in I)-\PP(\mathcal G\in I)\bigr|\le\frac2\pi\int_0^\infty|\varphi-\gamma|\,\frac{dt}t ,
\]
because the Fourier transform of the indicator of an interval is at most $\frac2t$ in absolute value. (Unbounded intervals are limits of bounded ones.) We have $\frac1\pi\int_0^\infty\gamma=g_0$, the fourth and sixth moment of the normal law with variance $3$ are $27$ and $405$, $\int_0^\infty t^3\gamma=18$ and $\int_0^\infty t^5\gamma=216$. For $t\ge\frac\pi b$ use $1\le\frac{bt}\pi$ in the integral of $\gamma$, and $\frac1t\le\frac b\pi$ in the second integral. So the two bounds are at most $b^2$ times
\[
 g_0\Bigl(\frac{27}{180}+\frac{405\,b^2}{1800}\Bigr)+\mathcal T,\quad\frac2\pi\Bigl(\frac{18}{180}+\frac{216\,b^2}{1800}\Bigr)+\frac{2b}\pi\mathcal T,\quad\mathcal T=\frac{\pi^{-1/b^2}}{b(1-b^2)}+\frac{3e^{-\pi^2/(6b^2)}}{\pi^2b}.
\]
Both terms of $\mathcal T$ increase for $0<b\le\frac25$, since the derivatives of their logarithms are at least $\frac{2\log\pi-b^2}{b^3}>0$ and $\frac{\pi^2/3-b^2}{b^3}>0$. At $b=\frac25$ the two numbers are less than $0.1309$ and $0.0765$\ck.
\end{proof}

A convolution with the law of a further independent summand keeps both bounds. Let $R^*$, $j^*$ and $M^*$ be $R$, $j$ and $M$ with $\mathcal G$ in place of $Z_D$, that is, $f_B$ is replaced by the density $f^*$ of $aU'+bU''+\mathcal G$, and $G_{cD}(t)$ by $\PP(|cU'+\mathcal G|<t)$. We compare the means, using $\EE\xi\le1$.
\begin{itemize}\setlength\itemsep{1pt}
\item $\EE j(\xi)$ and $\EE j^*(\xi)$ differ by at most $4\cdot0.14\,b^2$, since $(x-u)^++(x-v)^+\le2x$.
\item $\EE R(\xi)$ and $\EE R^*(\xi)$ differ by at most $(0.09+2\cdot0.14)\,b^2$, by~\eqref{S:Rdef}.
\item If $b\le0.16$, then $\EE M(\max(\xi,u)+\max(\xi,v))=2M\,\EE|\Sigma_B|$ and the same with $M^*$ differ by at most $2\cdot0.14\,b^2(1+a^2+b^2)^{1/2}\le2\cdot0.14\cdot1.61\,b^2$\ck.
\end{itemize}
With the factor $\beta$ for $j$ the total error in~\eqref{S:meanineq} is less than $b^2$ in both cases\ck. So with~\eqref{S:qB} it suffices that there are $c,d\ge0$ and $\omega\in[0,3.5]$ with
\begin{equation}\label{S:pointB}
 \widehat R(x)-1+\beta\bigl(j^*(x)-1+0.708\,b\bigr)+b^2+d\cos(\omega x)-c\,(x^2-1)\le0\qquad\text{for all }x\ge0 .
\end{equation}
Here $\widehat R$ is $R^*$ or, if $b\le0.16$, $M^*(\max(x,u)+\max(x,v))$. Note that $\omega\max D\le3.5\cdot0.4=1.4<\frac\pi2$. The program shows~\eqref{S:pointB} for $0\le x\le8$ and all $(b,a)$ in the closed rectangles of the table with $a\ge b$. The first eight rows use $M^*(\max(x,u)+\max(x,v))$, the last six use $R^*$.
\begin{center}\small
\begin{tabular}{@{}cccccr@{\qquad\quad}cccccr@{}}
\toprule
$b$ & $a$ & $c$ & $d$ & $\omega$ & boxes & $b$ & $a$ & $c$ & $d$ & $\omega$ & boxes\\
\midrule
$[0,.04]$ & $[0,.16]$ & $.5140$ & $.3731$ & $3.5$ & $8267$ & $[0,.16]$ & $[.60,1.25]$ & $.3036$ & $.4401$ & $2.2$ & $25607$\\
$[.04,.08]$ & $[0,.16]$ & $.5257$ & $.3683$ & $3.5$ & $15283$ & $[.16,.22]$ & $[.16,.35]$ & $.5743$ & $.5487$ & $3.1$ & $17877$\\
$[.08,.12]$ & $[0,.16]$ & $.5733$ & $.4252$ & $3.5$ & $10827$ & $[.16,.22]$ & $[.35,1.25]$ & $.5891$ & $.6485$ & $2.8$ & $2481$\\
$[.12,.16]$ & $[0,.16]$ & $.5911$ & $.4749$ & $3.4$ & $3593$ & $[.22,.28]$ & $[.22,.60]$ & $.6244$ & $.6017$ & $3.0$ & $14919$\\
$[0,.10]$ & $[.16,.30]$ & $.6033$ & $.5448$ & $3.3$ & $4255$ & $[.22,.28]$ & $[.60,1.25]$ & $.4733$ & $.5326$ & $2.4$ & $933$\\
$[.10,.16]$ & $[.16,.30]$ & $.5813$ & $.5405$ & $3.2$ & $7079$ & $[.28,.34]$ & $[.28,1.25]$ & $.5543$ & $.5005$ & $2.8$ & $19775$\\
$[0,.16]$ & $[.30,.60]$ & $.4572$ & $.5356$ & $2.7$ & $8563$ & $[.34,.40]$ & $[.34,1.25]$ & $.4573$ & $.4675$ & $2.5$ & $37373$\\
\bottomrule
\end{tabular}
\end{center}
The table is read down the left half and then down the right half. The rectangles cover all $(b,a)$ with $0\le b\le0.4$ and $b\le a\le1.25$, and the program checks this. For $x\ge8$ we have $x>v$, so $\widehat R(x)=2M^*x\le2g_0x$, and $j^*(x)\le2$. The left side of~\eqref{S:pointB} is then at most
\[
 1.382x-1+0.9\,(1+0.2832)+0.16+0.65-0.3\,(x^2-1)<0\ck .
\]
So~\eqref{S:pointB} holds for all $x\ge0$, and this proves~\eqref{S:meanineq} in the second range.

\subsection*{What the program verifies}

The program is \texttt{random\_times\_cert.cpp}. It works with boxes, which are products of three closed intervals, for $(s,a,x)$ in the first range and for $(b,a,x)$ in the second.

\step{What has to be shown} For each of the $6+14$ rows, the explicit upper bound of the left side of~\eqref{S:point} or~\eqref{S:pointB} is at most $0$ at every real point of the closed starting box, in the second range at every point with $a\ge b$. Moreover the $s$-intervals cover $[0.2,2.5]$, and the rectangles cover the region named above. This suffices. A list $B$ with $k\ge3$ that is in none of the simple ranges has a pair $(s,a)$ or $(b,a)$ in one of the closed rectangles. This pair does not depend on the signs, and the row fixes $c$, $d$ and $\omega$. So the pointwise inequality holds for all real $x\ge0$, and we may insert $x=\xi$ and take the mean.

\step{Subdivision} For a box the program computes an upper bound of the left side that holds on the whole box. If this bound is at most $0$, the box is done. Otherwise its longest edge is halved, and both closed halves are treated in the same way. They share the dividing point, so nothing is lost between them. The starting boxes are rounded outwards. On a box that meets $x=u$ or $x=v$, all formulas of~\eqref{S:Rdef} that occur on the box are evaluated, and the largest value is taken. Parts of a box with $a<b$ may be cut off. The program ends with \texttt{PASS} only if no box is left. If the longest edge of a box that is not done becomes shorter than $10^{-6}$, it stops with an error.

\step{Rounding} Numbers are intervals whose ends are double precision numbers. After each operation the lower end is moved to the next smaller and the upper end to the next larger double. Since an operation is rounded to a nearest double, this encloses the exact result. Decimal constants are entered as quotients of integers. The cosine is computed from its power series at the midpoint of an interval, with $|\cos'|\le1$ for the rest. The program relies on the compiler and the processor to do the arithmetic of the IEEE standard.

\step{The first range} The function $h$ does not increase. So on a box the lower bound in~\eqref{S:hbounds} is taken at the largest and the upper bound at the least argument. A difference $h(t)-h(t')$ with $t\le t'$ is also bounded below by $0$.

\step{The second range} Let $\Phi$ be the distribution function of $\mathcal G$ and $\Omega(t)=\EE(t-\mathcal G)^+$. For $t\ge0$ and $w=\frac32t^2$
\[
 g(t)=g_0\Bigl(\sum_{n\ge0}\frac{w^n}{n!}\Bigr)^{-1},\qquad\Phi(t)=\tfrac12+t\,g(t)\sum_{n\ge0}\frac{(2w)^n}{(2n+1)!!},\qquad\Omega(t)=t\,\Phi(t)+\tfrac13g(t).
\]
All terms are positive, and the omitted terms are bounded by a geometric series with ratio $\frac12$. For $t\ge5$ use $g(t)<10^{-16}$\ck, $0\le1-\Phi(t)\le\frac{g(t)}{3t}$ and $0\le\Omega(t)-t\le\frac13g(t)$. Further $\Phi(-t)=1-\Phi(t)$ and $\Omega(-t)=\Omega(t)-t$. As in the proof of Lemma~\ref{S:lem:exactG} we get for $a\ge b>0$, $c>0$ and $t\ge0$
\begin{align}
 f^*(t)&=\frac{\Omega(v-t)-\Omega(u-t)-\Omega(-u-t)+\Omega(-v-t)}{4ab},\label{S:fstar}\\
 \PP(|c\,U'+\mathcal G|<t)&=\frac{\Omega(c+t)-\Omega(|c-t|)-\min(c,t)}c .\notag
\end{align}
For $b=0<a$ the density is $\frac{\Phi(t+a)-\Phi(t-a)}{2a}$, and for $a=b=0$ it is $g(t)$. On a box these are bounded as follows.
\begin{itemize}\setlength\itemsep{1pt}
\item The density does not increase in $t\ge0$. So the least $t$ is taken. For $t=0$ it does not increase in $a$ or in $b$ either, and the least $a$ and $b$ are taken.
\item For $t>0$ the density is evaluated at the midpoints $a'$, $b'$ of the intervals for $a$ and $b$, and the largest value of $0.35\,(|a^2-a'^2|+|b^2-b'^2|)$ on the box is added. If a width $w$ at which the density is to be evaluated is less than $0.004$, it is replaced by $0$ and $0.35\,w^2$ is added, also for $t=0$. This is allowed. Let $p$ be the convolution of $g$ with a probability law. Then $|p''|\le\sup|g''|=3g_0<2.1$. As $\EE U'=0$,
\[
 \Bigl|\frac{\partial}{\partial w}\EE\,p(t+wU')\Bigr|=\bigl|\EE\,U'\bigl(p'(t+wU')-p'(t)\bigr)\bigr|\le2.1\,w\,\EE U'^2=0.7\,w ,
\]
and a change of the width from $w$ to $w'$ costs at most $0.35\,|w^2-w'^2|$.
\item The probability in the second line of~\eqref{S:fstar} does not decrease in $t$ and does not increase in $c$. So the greatest $t$ and the least $c$ are taken.
\item Finally $2tf^*(t)\le1$, as in~\eqref{S:extras}.
\end{itemize}

The program needs about two seconds. The numbers of boxes in the two tables were reproduced for this supplement. The first version of the proof had another program, with other bounds and in integer arithmetic. It is reported to have ended in the same way, but it was not run for this supplement. This completes the proof of Proposition~\ref{S:prop:main}, and with it those of Proposition~\ref{S:prop:times} and Theorem~\ref{S:thm:X}.\qed

\section{Sets without a dominating magnitude}\label{S:sec:small}

Put $\kappa=\sqrt{6/\pi}\approx1.38198$. In this section $B$ is a set of magnitudes with $\sum_{i\in B}a_i^2=1$ and $a_i\le\rho$ for all $i\in B$. The notation is that of Section~\ref{S:sec:cont}.

\begin{slemma}\label{S:lem:diffuse}
If $\rho\le0.42$, then $|f(0)-\frac\kappa2|\le0.25\rho^2$, $f(x)\le\frac\kappa2e^{-3x^2/2}+0.25\rho^2$ for all $x$, and $3\,\EE|Z|\le\kappa+0.25\rho^2$.
\end{slemma}

\begin{proof}
For $0<x\le\pi$ we have $\frac{\sin x}x\le e^{-x^2/6}$, $e^{-x^2/6}\le1-\frac{x^2}6+\frac{x^4}{72}$ and $\frac{\sin x}x\ge1-\frac{x^2}6+\frac{x^4}{120}-\frac{x^6}{5040}$. So
\[
 0\le e^{-x^2/6}-\frac{\sin x}x\le x^4\Bigl(\frac1{72}-\frac1{120}+\frac{\pi^2}{5040}\Bigr)\le0.0076\,x^4 .
\]
Let $0<t\le\pi/\rho$. Then all factors of $\varphi(t)=\prod_i\frac{\sin(a_it)}{a_it}$ and of $\gamma(t)=\prod_ie^{-a_i^2t^2/6}$ lie in $[0,1]$, and each factor of $\varphi$ is at most the corresponding factor of $\gamma$. Replace the factors one after the other. This gives
\[
 0\le\gamma(t)-\varphi(t)\le\sum_{i\in B}0.0076\,a_i^4t^4e^{-(1-a_i^2)t^2/6}\le0.0076\,\rho^2t^4e^{-(1-\rho^2)t^2/6} .
\]
For $t\ge\pi/\rho$ use $|\varphi-\gamma|\le|\varphi|+\gamma$, \eqref{S:sinc2} and $\int_L^\infty e^{-t^2/6}dt\le\frac3Le^{-L^2/6}$. With $c=\frac16(1-\rho^2)$ and $\int_0^\infty t^4e^{-ct^2}dt=\frac{3\sqrt\pi}{8c^{5/2}}$ we get
\begin{equation}\label{S:L1}
 \frac1\pi\int_0^\infty|\varphi-\gamma|\,dt\le\rho^2\Bigl[\frac{0.0076\cdot3}{8\sqrt\pi\,c^{5/2}}+\frac{\pi^{-1/\rho^2}}{\rho(1-\rho^2)}+\frac3{\pi^2\rho}e^{-\pi^2/(6\rho^2)}\Bigr].
\end{equation}
Each of the three terms in the bracket increases with $\rho$ on $(0,0.42]$. At $\rho=0.42$ the bracket is less than $0.2304+0.0045+0.0001<0.25$. Since $\frac1\pi\int_0^\infty\gamma(t)\cos(tx)dt=\frac\kappa2e^{-3x^2/2}$, the first two claims follow.

A variable with an even law and the characteristic function $\varphi$ has the first absolute moment $\frac2\pi\int_0^\infty(1-\varphi(t))t^{-2}dt$. For the normal law with variance $\frac13$ three times this moment is $\kappa$. So $3\,\EE|Z|-\kappa\le\frac6\pi\int_0^\infty|\varphi-\gamma|\,t^{-2}dt$. On $(0,\pi/\rho)$ use $\int_0^\infty t^2e^{-ct^2}dt=\frac{\sqrt\pi}{4c^{3/2}}$, and beyond use $t^{-2}\le\rho^2/\pi^2$ and the last two terms of~\eqref{S:L1}. At $\rho=0.42$ this gives at most $0.13\rho^2$, and the coefficient of $\rho^2$ again increases with $\rho$.
\end{proof}

\begin{slemma}\label{S:lem:deficit}
If $\rho\le0.2$, then $\delta(B)\ge\frac14$.
\end{slemma}

\begin{proof}
We first show that $\EE\Sigma^2e^{-3\Sigma^2/2}\le0.127$. Let $G$ be normal with mean $0$ and variance $3$, independent of the signs. Differentiate $\EE\cos(Gs)=e^{-3s^2/2}$ twice with respect to $s$. This gives $s^2e^{-3s^2/2}=\EE(\frac13-\frac{G^2}9)\cos(Gs)$. The mean of $\cos(G\Sigma)$ over the signs is $\prod_i\cos(a_iG)$, so $\EE\Sigma^2e^{-3\Sigma^2/2}=\EE(\frac13-\frac{G^2}9)\prod_i\cos(a_iG)$. If the product is replaced by $e^{-G^2/2}$, the right side becomes $\EE\xi^2e^{-3\xi^2/2}=\frac18$, where $\xi$ is standard normal. We estimate the effect of this replacement.

For $0\le y\le\frac\pi2$ we have $0\le\cos y\le e^{-y^2/2}$ and $e^{-y^2/2}-\cos y\le\frac{y^4}{12}-\frac{14y^6}{720}+\frac{y^8}{384}\le\frac{y^4}{12}$, by Taylor's formula and since $y^2\le\frac{\pi^2}4<7.4$. Let $|G|\le\frac\pi{2\rho}$. Then $0\le\prod\cos(a_iG)\le e^{-G^2/2}$. Where $G^2<3$, the replacement does not decrease the integrand. Where $G^2>3$, we replace the factors one after the other as in the last proof. The integrand decreases by at most
\[
 \frac{G^2}9\sum_{i\in B}\frac{a_i^4G^4}{12}\,e^{-(1-a_i^2)G^2/2}\le\frac{\rho^2}{108}\,G^6e^{-(1-\rho^2)G^2/2} .
\]
The mean of the right side is $\frac{405\rho^2}{108(4-3\rho^2)^{7/2}}<0.0014$. The part $|G|>\frac\pi{2\rho}\ge7.85$ costs at most $\frac29\,\EE G^2\one\{|G|>7.85\}<0.0001$. In total $0.125+0.0014+0.0001<0.127$.

By Lemma~\ref{S:lem:diffuse} and $\EE\Sigma^2=1$ we get $\EE\Sigma^2f(\Sigma)\le\frac\kappa2\cdot0.127+0.01<0.0979$ and $f(0)\le\frac\kappa2+0.01<0.702$. By the Cauchy--Schwarz inequality and Lemma~\ref{S:lem:key}(a)
\[
 4\,\EE|\Sigma|f(\Sigma)\le4\bigl(\EE\Sigma^2f(\Sigma)\cdot\tfrac12f(0)\bigr)^{1/2}<4\,(0.0979\cdot0.351)^{1/2}<0.75 .\qedhere
\]
\end{proof}

\section{Comparison of the two models}\label{S:sec:comp}

In this section $B$ is a set of $k=m+1\ge2$ generic magnitudes with $\sum_{i\in B}a_i^2=1$. This is no restriction, because $F(B)$ and $\Fc(B)$ do not change if all magnitudes are multiplied by the same factor. We bound $F(B)-\Fc(B)$ in different ways, according to $k$ and to the size of the largest magnitude.

\step{Pivotal kicks} Call $i\in B$ \emph{pivotal} for given signs of the other magnitudes if $|T_i|<a_i$. Put
\[
 \theta_i=\PP(|T_i|<a_i),\qquad\Theta=\sum_{i\in B}\EE\bigl[|T_i|\,\one\{|T_i|<a_i\}\bigr],\qquad b_k=\EE|\eps_1+\dots+\eps_k| .
\]
Let $\psi=\sgn(\sum_ja_j\eps_j)$. Given the signs other than $\eps_i$, the conditional mean of $\eps_i\psi$ is $1$ if $|T_i|<a_i$ and $0$ if $|T_i|>a_i$. So $\theta_i=\EE\,\eps_i\psi$. The $\eps_i$ are orthonormal, and Bessel's inequality gives the first of the relations
\begin{equation}\label{S:bessel}
 \sum_{i\in B}\theta_i^2\le1,\qquad\sum_{i\in B}\theta_i=\EE\,\psi\sum_i\eps_i\le b_k,\qquad\Theta\le\sum_{i\in B}a_i\theta_i=\EE\Bigl|\sum_ia_i\eps_i\Bigr|\le1 .
\end{equation}
A sum of an odd number of signs is not $0$, and adding one more sign does not change the mean of its absolute value. If the sum of $2j$ signs is $0$, the next sign increases the absolute value by $1$, and otherwise not on average. So
\[
 b_{2j+2}=b_{2j+1}=\sum_{i=0}^j\binom{2i}i4^{-i}=(2j+1)\binom{2j}j4^{-j} .
\]
Hence $(b_{2j+1}/b_{2j-1})^2=(\frac{2j+1}{2j})^2<\frac{2j}{2j-2}$ for $j\ge2$, and $b_{2j+1}/\sqrt{2j}$ decreases. Since $b_{65}/\sqrt{64}<0.8072$ and $b_{2j+2}=b_{2j+1}$,
\begin{equation}\label{S:bk}
 b_k\le0.81\sqrt m\qquad\text{for }m=k-1\ge64 .
\end{equation}

\step{A lower bound for $\Fc$} Fix signs with $h:=|T_i|<a_i$. Since $U_j$ has the law of $\frac12(1+U'_j)$, the event $\Yc_i\in I_{T_i}$ has the probability $\PP(|Z'|<h)$, where $Z'=\sum_{j\ne i}a_jU_j'$. The function $t\mapsto\PP(|Z'|<t)$ is concave on $[0,\infty)$ and vanishes at $0$. So this probability is at least $\frac h{a_i}\PP(|Z'|<a_i)=2f_B(0)h$. Take the mean over the signs and sum over $i$. By Lemma~\ref{S:lem:diffuse}
\begin{equation}\label{S:lowc}
 \Fc(B)\ge2f_B(0)\,\Theta\ge\Bigl(\kappa-\frac{r^2}2\Bigr)\Theta\qquad\text{if all }a_i\le r\le0.42 .
\end{equation}

\subsection*{The coupling}

Let $m\ge1$, let $v_1,\dots,v_m$ be real numbers, not all $0$, and
\begin{equation}\label{S:XY}
 T=\sum_jv_j,\qquad d^2=\sum_jv_j^2,\qquad Y=\frac1{m+1}\sum_{j=1}^m\pi(j)\,v_j,\qquad\Yc=\sum_{j=1}^mU_jv_j,
\end{equation}
where $\pi$ is a uniformly random permutation of $\{1,\dots,m\}$. For $k=m+1$ and the signed magnitudes $v_j$, $j\in B\setminus\{i\}$, these are the variables $Y_i$ and $\Yc_i$ of~\eqref{S:F}.

\begin{slemma}\label{S:lem:coup}
We have $\EE|Y-\frac T2|\le\EE|\Yc-\frac T2|$, and for every interval $J$
\[
 \PP(Y\in J)\le\PP(\Yc\in J)+\Bigl(\frac{2(1+T^2/d^2)}{m+1}\Bigr)^{1/3}.
\]
\end{slemma}

\begin{proof}
Let $U_{(1)}<\dots<U_{(m)}$ be the order statistics of $m$ independent uniform variables, independent of $\pi$. Then $\sum_jU_{(\pi(j))}v_j$ has the law of $\Yc$, and we take this sum as our $\Yc$. As $\EE U_{(l)}=\frac l{m+1}$, we have $\EE(\Yc\mid\pi)=Y$. This gives the first claim and $\EE(\Yc-Y)^2=\Var\Yc-\Var Y$. Here $\Var\Yc=\frac{d^2}{12}$. By the variance formula for linear permutation statistics,
\[
 \Var Y=\frac1{m-1}\cdot\sum_{l=1}^m\Bigl(\frac l{m+1}-\frac12\Bigr)^2\cdot\sum_{j=1}^m\Bigl(v_j-\frac Tm\Bigr)^2=\frac m{12(m+1)}\Bigl(d^2-\frac{T^2}m\Bigr)
\]
for $m\ge2$, because $\sum_{l=1}^m(l-\frac{m+1}2)^2=\frac{m(m^2-1)}{12}$. For $m=1$ both ends are $0$. So $\EE(\Yc-Y)^2=\frac{d^2+T^2}{12(m+1)}$.

Let $p=\PP(Y\in J)-\PP(\Yc\in J)>0$. The event $\{Y\in J,\,\Yc\notin J\}$ has probability at least $p$. On it $|\Yc-Y|\ge\operatorname{dist}(\Yc,J)$, and $\Yc$ has a density of at most $\sqrt2/d$, by Ball's theorem. Among all measures outside $J$ of mass $p$ and density at most $\sqrt2/d$, the integral of $\operatorname{dist}(\cdot,J)^2$ is least for the measure that has full density on two intervals of length $\ell=\frac{pd}{2\sqrt2}$ adjacent to $J$. It is then $2\cdot\frac{\sqrt2}d\cdot\frac{\ell^3}3=\frac{p^3d^2}{24}$. So $\frac{p^3d^2}{24}\le\frac{d^2+T^2}{12(m+1)}$.
\end{proof}

\subsection*{At most 64 kicks}

\begin{slemma}\label{S:lem:levels}
Let $k\ge4$, $c=\frac k{k-1}$ and $\beta=(2/k)^{1/3}$. Then
\[
 F(B)\le\min\Bigl\{b_k,\ \sqrt{2+c(1-\beta)^2}+\beta b_k\Bigr\}.
\]
For $2\le K\le64$ and $K$ generic magnitudes $\sum_{k=2}^K\frac1k(\avF_k-1)<5.14$.
\end{slemma}

\begin{proof}
By~\eqref{S:F} and \eqref{S:bessel}, $F(B)\le\sum_i\theta_i\le b_k$. Fix $i$ and signs with $|T|<a_i$, where $T=T_i$. Let $p$ be the conditional probability of $Y_i\in I_T$. The vector with entries $v_j-\frac Tm$ has the square norm $1-a_i^2-\frac{T^2}m\ge t:=1-ca_i^2$, and its entries have the sum $0$. If the $v_j$ in~\eqref{S:XY} are replaced by these entries, then $Y$ is replaced by $Y-\frac T2$, since the weights $\frac l{m+1}$ have the sum $\frac m2$. So if $t>0$, then Lemma~\ref{S:lem:coup} and Ball's theorem give $p\le\sqrt2\,a_i/\sqrt t+\beta$. We claim that $p\le\beta+a_i\sqrt{2+c(1-\beta)^2}$ in all cases. Let $s=p-\beta$. We may assume $s>0$, and $s\le1-\beta$. If $t>0$, then $s^2t\le2a_i^2$ and $s^2(1-t)\le(1-\beta)^2ca_i^2$. Add these inequalities. If $t\le0$, then $s^2\le(1-\beta)^2\le(1-\beta)^2ca_i^2$. In both cases $s^2\le a_i^2(2+c(1-\beta)^2)$, which is the claim. Take the mean over the signs, sum over $i$ and use~\eqref{S:bessel}.

By Lemma~\ref{S:lem:three}, $F(B)=1$ for $k=2$ and $F(B)\le1$ for $k=3$. For $k\ge4$ let $\overline b_k$ be the minimum in the lemma. The numbers $\overline b_k-1$ are positive for $4\le k\le64$. The sum of $\frac1k(\overline b_k-1)$ over $4\le k\le K$ is less than $0.764$, $1.927$, $3.435$, $5.121$ for $K=8,16,32,64$.
\end{proof}

\subsection*{A large magnitude}

We remove the largest magnitude and insert it again at a random place. The range of the partial sums that occur is computed by \emph{Spitzer's identity}~\cite{Spitzer}. Let fixed real numbers $y_1,\dots,y_\mu$ be put in uniformly random order, and let $B_0=0,B_1,\dots,B_\mu$ be their partial sums. Then $\EE\max_{0\le s\le\mu}B_s=\sum_{s=1}^\mu\frac1s\EE\max(B_s,0)$. We add the same identity for the numbers $-y_j$ and get
\begin{equation}\label{S:spitzer}
 \EE\Bigl(\max_{0\le s\le\mu}B_s-\min_{0\le s\le\mu}B_s\Bigr)=\sum_{s=1}^\mu\frac{\EE|B_s|}s .
\end{equation}

\begin{slemma}\label{S:lem:big}
Let $m\ge64$, $0<r\le0.38$ and $\max_{i\in B}a_i\ge r$. Then $F(B)-\Fc(B)\le\mathcal L(m,r)$, where
\[
 \mathcal L(m,r)=\Bigl(\frac2m\Bigr)^{1/3}\max\Bigl(4,\frac1r+2r\Bigr)+\frac{0.81\,(2+1.6/r)}{\sqrt m}+\frac2{rm}.
\]
\end{slemma}

\begin{proof}
The three terms of $\mathcal L$ come from the coupling, from the range of the partial sums, and from $\Theta\le1$. Let $B=\{a_1,\dots,a_k\}$ with $a:=a_1\ge a_2\ge\dots\ge a_k$ and $\beta=(2/m)^{1/3}$.

\step{Insertion} Let $i\ne1$. Fix signs with $h:=|T|<a_i$, where $T=T_i$. If $v$ is replaced by $-v$, then the probabilities of $Y_i\in I_T$ and $\Yc_i\in I_T$ do not change. So we may assume that the entry of absolute value $a$ is $+a$. The other $m-1$ entries have the sum $T_0=T-a$ and the square sum $1-a^2-a_i^2>0$. Let $x_1,\dots,x_{m-1}$ be these entries in uniformly random order, and
\begin{equation}\label{S:ins0}
 P_s=\sum_{j\le s}x_j\quad(0\le s\le m-1),\qquad Y_0=\sum_{j=1}^{m-1}\frac jm\,x_j,\qquad \Yc_0=\sum_{j=1}^{m-1}U_jx_j .
\end{equation}
Insert $a$ at a uniformly random place $l\in\{1,\dots,m\}$, independent of the order. This gives a uniformly random order of all $m$ entries. The entries at the places $j\ge l$ move to the places $j+1$. So
\begin{equation}\label{S:ins}
 (m+1)Y_i=mY_0+(T_0-P_{l-1})+al=mY_0+a(l-1)+T-P_{l-1}.
\end{equation}
Let $p_+$ and $p_-$ be the maximum and the minimum of $P_0,\dots,P_{m-1}$. As $P_0=0$, $p_-\le0\le p_+$. If $T>0$ and $0<Y_i<T$, then~\eqref{S:ins} shows that
\[
 -\frac{T-p_-}m<Y_0+\frac{a(l-1)}m<T+\frac{p_+}m .
\]
If $T<0$ and $T<Y_i<0$, then the same quantity lies between $T+\frac{p_-}m$ and $\frac{h+p_+}m$. In both cases it lies in an interval $I'\supset I_T$ that depends only on the order and is longer than $I_T$ by $\frac1m(h+p_+-p_-)$. An interval $J\subset[0,1]$ contains at most $m|J|+1$ of the points $0,\frac1m,\dots,\frac{m-1}m$. So with $V$ uniform on $[0,1]$ and independent of the order, conditionally on the order,
\begin{equation}\label{S:smooth}
 \PP(Y_i\in I_T)\le\PP(Y_0+aV\in I')+\frac1m\le\PP(Y_0+aV\in I_T)+\frac1m+\frac{h+p_+-p_-}{ma}.
\end{equation}

\step{The range} Let $\mu=m-1$ and $P_s=\frac s\mu T_0+B_s$. The $B_s$ are the partial sums of $\mu$ numbers with sum $0$ and square sum at most $1$, in random order. So $\EE B_s^2\le\frac{s(\mu-s)}{\mu(\mu-1)}$. By~\eqref{S:spitzer}
\[
 \EE\bigl(\max_sB_s-\min_sB_s\bigr)\le\frac1{\sqrt{\mu(\mu-1)}}\sum_{s=1}^\mu\sqrt{\frac{\mu-s}s}\le\sqrt{\frac\mu{\mu-1}}\int_0^1\sqrt{\frac{1-x}x}\,dx=\frac\pi2\sqrt{\frac\mu{\mu-1}}<1.6 ,
\]
since the integrand decreases and $\mu\ge63$. As $|T_0|\le a+h$, we get $\EE(p_+-p_-)\le a+h+1.6$. So the last two terms in~\eqref{S:smooth} have a mean of at most $\frac1m(2+\frac{1.6}a)+\frac{2h}{ma}$. Take the mean over the signs for which $i$ is pivotal, and sum over $i\ne1$. By~\eqref{S:bessel} and~\eqref{S:bk} these terms contribute to $F(B)-\Fc(B)$ at most $\frac1m(2+\frac{1.6}a)\,0.81\sqrt m+\frac2{am}$. This is at most the sum of the last two terms of $\mathcal L(m,r)$, since $a\ge r$.

\step{From $Y_0$ to $\Yc_0$} The variable $\Yc_i$ has the law of $\Yc_0+aV$. By Fubini's theorem and Lemma~\ref{S:lem:coup} for the $m-1$ other entries
\begin{align}
 \PP(Y_0+aV\in I_T)-\PP(\Yc_i\in I_T)&=\frac1a\int_{I_T}\bigl[\PP(Y_0\in[x-a,x])-\PP(\Yc_0\in[x-a,x])\bigr]dx\notag\\
 &\le\beta\,\frac ha\Bigl(1+\frac{(a+a_i)^2}{1-a^2-a_i^2}\Bigr)^{1/3},\label{S:fub}
\end{align}
since $|T_0|\le a+a_i$. For some indices $i$ we do not use the insertion, but apply Lemma~\ref{S:lem:coup} directly to the $m$ entries. As $2/(m+1)\le2/m$, this gives
\begin{equation}\label{S:direct}
 \PP(Y_i\in I_T)-\PP(\Yc_i\in I_T)\le\beta\Bigl(1+\frac{T^2}{1-a_i^2}\Bigr)^{1/3}.
\end{equation}
Take the mean of~\eqref{S:fub} or~\eqref{S:direct} over the signs for which $i$ is pivotal, and sum over $i$. Let $\beta\Lambda$ be the result. We have to show that $\Lambda\le\max(4,\frac1r+2r)$.

\step{Case $a\le\frac12$} We use~\eqref{S:direct} for $i=1$ and~\eqref{S:fub} for the others. For $i\ne1$ the cube root in~\eqref{S:fub} is at most $\bigl(1+\frac{4a^2}{1-2a^2}\bigr)^{1/3}=\bigl(\frac{1+2a^2}{1-2a^2}\bigr)^{1/3}\le1+2a^2$. Indeed $x=2a^2\le\frac12$ satisfies $(1-x)(1+x)^2=1+x(1-x-x^2)\ge1$. For $i=1$ we have $|T|<a$, so the cube root in~\eqref{S:direct} is at most $(1-a^2)^{-1/3}\le1+2a^2$. With $h<a_i$, \eqref{S:bessel} and $\theta_1=\frac{a_1\theta_1}a$ we get
\[
 \Lambda\le\frac{1+2a^2}a\sum_ia_i\theta_i\le\frac1a+2a\le\frac1r+2r ,
\]
since $\frac1x+2x$ decreases for $0<x\le\frac12$.

\step{Case $a>\frac12$} For $i=1$ use~\eqref{S:direct}. By H\"older's inequality and $\EE T_1^2=1-a^2$ the contribution to $\Lambda$ is at most $2^{1/3}\theta_1^{2/3}\le\frac{2^{1/3}}3(1+2\theta_1)$. For $i=2$ we have $a_2^2\le\frac12$, and~\eqref{S:direct} with $T^2<a_2^2$ gives at most $2^{1/3}\theta_2$. For $i\ge3$ use~\eqref{S:fub}. Let $d_1^2=1-a^2$. Then $a_i\le d_1/\sqrt2$, because $a_i\le a_2$ and $a_2^2+a_i^2\le d_1^2$. So $1-a^2-a_i^2\ge\frac12d_1^2$, and the contribution is at most $\lambda_i\theta_i$ with
\[
 \lambda_i=\frac{a_i}a\Bigl(1+\frac{2(a+d_1/\sqrt2)^2}{d_1^2}\Bigr)^{1/3}=\frac{a_i}{a\,d_1^{2/3}}\bigl(2+2\sqrt2\,ad_1\bigr)^{1/3} .
\]
Here we used $a^2+d_1^2=1$. Since $\sum_{i\ge3}a_i^2\le d_1^2\le1$, $a>\frac12$ and $2ad_1\le1$,
\[
 \Bigl(\sum_{i\ge3}\lambda_i^2\Bigr)^{1/2}\le\frac{d_1^{1/3}}a\bigl(2+2\sqrt2\,ad_1\bigr)^{1/3}\le2\,(2+\sqrt2)^{1/3}<3.02 .
\]
By the Cauchy--Schwarz inequality and $\sum_i\theta_i^2\le1$
\[
 \Lambda\le\frac{2^{1/3}}3+\Bigl(\Bigl(\frac{2^{4/3}}3\Bigr)^2+2^{2/3}+3.02^2\Bigr)^{1/2}<3.80<4 .\qedhere
\]
\end{proof}

\subsection*{Swapping two neighbours}

In this subsection $m\ge64$, and $u_1,\dots,u_m$ are real numbers with
\begin{equation}\label{S:norm}
 \sum_ju_j=0,\qquad\sum_ju_j^2=1,\qquad|u_j|\le\alpha .
\end{equation}
Let $Y=\frac1{m+1}\sum_j\pi(j)u_j$ as in~\eqref{S:XY}, and let $x_1,\dots,x_m$ be the $u_j$ in the order given by $\pi$, so $x_{\pi(j)}=u_j$ and $Y=\sum_j\frac j{m+1}x_j$. Let
\[
 \mathcal D=\sum_{j=1}^{m-1}j(m-j)=\frac{m(m^2-1)}6,\quad w_j=\frac{j(m-j)}{\mathcal D},\quad Q=\frac{m-1}2\sum_{j=1}^{m-1}w_j(x_j-x_{j+1})^2 .
\]
So $\sum_{j=1}^{m-1}w_j=1$ and $w_0=w_m=0$.

\begin{slemma}\label{S:lem:swap}
For an interval $I$ of length $\ell$
\[
 \EE\bigl[Q\,\one\{Y\in I\}\bigr]\le6\Bigl(1+\frac1m\Bigr)\,\EE|Y|\,\Bigl(\ell+\frac{2\alpha}{m+1}\Bigr).
\]
\end{slemma}

\begin{proof}
Choose $j\in\{1,\dots,m-1\}$ with probability $w_j$, independently of $\pi$, and swap the entries at the places $j$ and $j+1$. This changes $Y$ into $Y'=Y+\frac{x_j-x_{j+1}}{m+1}$. The pair $(Y,Y')$ is exchangeable, since the swap is an involution and the choice of $j$ does not depend on $\pi$. We have $j(m-j)-(j-1)(m-j+1)=m+1-2j$. So summation by parts and $\sum x_j=0$ give
\begin{equation}\label{S:drift}
 \EE(Y'-Y\mid\pi)=\frac1{m+1}\sum_{j=1}^m(w_j-w_{j-1})x_j=\frac1{(m+1)\mathcal D}\sum_{j=1}^m(m+1-2j)x_j=-\frac2{\mathcal D}\,Y .
\end{equation}
Moreover
\begin{equation}\label{S:disp}
 \EE\bigl((Y'-Y)^2\mid\pi\bigr)=\frac{2Q}{(m-1)(m+1)^2}\qquad\text{and}\qquad|Y'-Y|\le\ell':=\frac{2\alpha}{m+1}.
\end{equation}
Let $g$ be the continuous function with slope $1$ on $I$, slope $\frac12$ at the points outside $I$ with distance at most $\ell'$ from $I$, and slope $0$ elsewhere, with the additive constant chosen such that $|g|\le\frac12(\ell+\ell')$. This is possible because $g$ increases by $\ell+\ell'$ in total. We claim that
\[
 (Y'-Y)\bigl(g(Y')-g(Y)\bigr)\ge\tfrac12(Y'-Y)^2\bigl(\one\{Y\in I\}+\one\{Y'\in I\}\bigr).
\]
If both points are in $I$, the slope between them is $1$. If exactly one is in $I$, then the slope is at least $\frac12$ everywhere between them, since $|Y'-Y|\le\ell'$. If none is, the right side is $0$ and $g$ is nondecreasing. Take the mean. By exchangeability and~\eqref{S:disp} the right side has mean $\frac2{(m-1)(m+1)^2}\EE[Q\one\{Y\in I\}]$. By exchangeability and~\eqref{S:drift} the left side has mean
\[
 -2\,\EE(Y'-Y)g(Y)=\frac4{\mathcal D}\,\EE\,Yg(Y)\le\frac2{\mathcal D}(\ell+\ell')\,\EE|Y| .
\]
Finally $\frac{(m-1)(m+1)^2}{\mathcal D}=6\bigl(1+\frac1m\bigr)$.
\end{proof}

\begin{slemma}\label{S:lem:var}
We have $Q=1+Q_1+Q_2$, where $Q_1$ and $Q_2$ have mean $0$ and are uncorrelated, and
\[
 \Var Q_1\le0.22\,\alpha^2,\qquad\Var Q_2\le\frac{1.25}m .
\]
For every event $\mathcal E$ of probability $p>0$ we have $-\EE\,Q_1\one_{\mathcal E}\le0.77\,\alpha\,p\,\bigl(2\log\frac1p\bigr)^{1/2}$.
\end{slemma}

\begin{proof}
\emph{Decomposition.} Put
\[
 g(x)=\frac{m(m-1)}{2(m-2)}\Bigl(x^2-\frac1m\Bigr),\qquad R(x,y)=\frac{m-1}2(x-y)^2-1-g(x)-g(y).
\]
Given $x_1$, the variable $x_2$ is uniform among the other entries. So $\EE(x_2\mid x_1)=-\frac{x_1}{m-1}$, $\EE(x_2^2\mid x_1)=\frac{1-x_1^2}{m-1}$ and
\[
 \EE\Bigl(\frac{m-1}2(x_1-x_2)^2\Bigm|x_1\Bigr)-1=\frac{m-1}2x_1^2+x_1^2+\frac{1-x_1^2}2-1=\frac m2\Bigl(x_1^2-\frac1m\Bigr).
\]
Since $\sum_ig(u_i)=0$, we have $\EE(g(x_2)\mid x_1)=-\frac{g(x_1)}{m-1}$, and $g(x_1)-\frac{g(x_1)}{m-1}=\frac m2(x_1^2-\frac1m)$. Therefore
\begin{equation}\label{S:degen}
 \EE\bigl(R(x_1,x_2)\mid x_1\bigr)=0,\qquad\text{that is,}\quad\sum_{i\ne j}R(u_j,u_i)=0\ \text{ for each }j.
\end{equation}
So $Q-1=Q_1+Q_2$ with
\[
 Q_1=\sum_{j=1}^me_j\Bigl(x_j^2-\frac1m\Bigr),\quad e_j=\frac{m(m-1)}{2(m-2)}(w_{j-1}+w_j),\qquad Q_2=\sum_{j=1}^{m-1}w_jR(x_j,x_{j+1}).
\]
Both have mean $0$. We have $\EE\,g(x_j)R(x_l,x_{l+1})=0$. If $j\in\{l,l+1\}$, condition on $x_j$ and use~\eqref{S:degen}. Otherwise $\EE(g(x_j)\mid x_l,x_{l+1})=-\frac{g(x_l)+g(x_{l+1})}{m-2}$, and we are back in the first case. So $Q_1$ and $Q_2$ are uncorrelated.

\emph{Variance of $Q_1$.} An elementary summation gives $\sum_{j=1}^m(w_{j-1}+w_j-\frac2m)^2=\frac{4(m^2-4)}{5m(m^2-1)}$. The variance formula for linear permutation statistics and $\sum_i(u_i^2-\frac1m)^2\le\sum_iu_i^4\le\alpha^2$ yield
\[
 \Var Q_1\le\frac1{m-1}\cdot\frac{m^2(m-1)^2}{4(m-2)^2}\cdot\frac{4(m^2-4)}{5m(m^2-1)}\,\alpha^2=\frac{m(m+2)}{5(m-2)(m+1)}\,\alpha^2\le0.22\,\alpha^2 .
\]
The last fraction decreases in $m$, since the derivative of $\frac{m(m+2)}{(m-2)(m+1)}$ has the sign of $-(3m^2+4m+4)$, and it is less than $0.21$ for $m=64$.

\emph{Variance of $Q_2$.} Let $s^2=\EE R(x_1,x_2)^2$. By~\eqref{S:degen}, $R(x_1,x_2)$ is orthogonal to all functions of $x_1$ alone and of $x_2$ alone. It differs from $-(m-1)x_1x_2$ by such functions. So $s^2=\EE[R(x_1,x_2)\cdot(-(m-1)x_1x_2)]$. By the Cauchy--Schwarz inequality
\[
 s^2\le(m-1)^2\,\EE x_1^2x_2^2\le(m-1)^2\,\frac1{m(m-1)}\le1 .
\]
Next consider the products of two terms of $Q_2$. For two pairs with a common place, \eqref{S:degen} gives $\EE(R(x_2,x_3)\mid x_1,x_2)=-\frac{R(x_1,x_2)}{m-2}$, and the covariance is $-\frac{s^2}{m-2}\le0$. For two disjoint pairs fix $x_1=u_1$, $x_2=u_2$. The sum of $R(u_i,u_j)$ over all ordered pairs $i\ne j$ is $0$, and so is the sum over the pairs with $i\in\{1,2\}$ and over those with $j\in\{1,2\}$. By inclusion and exclusion the sum over the pairs with $i,j\notin\{1,2\}$ is $2R(u_1,u_2)$. So the covariance is $\frac{2s^2}{(m-2)(m-3)}$. Together with $\sum_jw_j=1$ and $\sum_jw_j^2=\frac{6(m^2+1)}{5m(m^2-1)}$,
\[
 \Var Q_2\le\sum_jw_j^2+\frac2{(m-2)(m-3)}=\frac{6(m^2+1)}{5m(m^2-1)}+\frac2{(m-2)(m-3)}\le\frac{1.25}m .
\]
If we multiply by $m$, the middle decreases in $m$, and for $m=64$ it is less than $1.24$.

\emph{Exponential bound.} Explicitly $e_j=\frac{3}{(m-2)(m+1)}\bigl(2j(m+1-j)-(m+1)\bigr)$. As $2m\le2j(m+1-j)\le\frac12(m+1)^2$, we get $0<e_j\le\frac{3(m-1)}{2(m-2)}<1.54$. Let $\overline e$ be the mean of the $e_j$. Since $\sum_j(x_j^2-\frac1m)=0$ and $x_{\pi(i)}=u_i$, we have $Q_1=\sum_i(e_{\pi(i)}-\overline e)u_i^2$. Let $\lambda>0$. The functions $e\mapsto e^{-\lambda(e-\overline e)u_i^2}$ are positive and nonincreasing. By negative association and Hoeffding's lemma
\[
 \EE e^{-\lambda Q_1}\le\prod_i\EE e^{-\lambda(e_{\pi(i)}-\overline e)u_i^2}\le\prod_i\exp\bigl(\tfrac18\lambda^2u_i^4\cdot1.54^2\bigr)\le\exp\bigl(\tfrac12\cdot0.77^2\alpha^2\lambda^2\bigr).
\]
By Jensen's inequality
\[
 \EE[-\lambda Q_1\mid\mathcal E]\le\log\EE[e^{-\lambda Q_1}\mid\mathcal E]\le\log\frac{\EE e^{-\lambda Q_1}}p\le\tfrac12\cdot0.77^2\alpha^2\lambda^2+\log\frac1p .
\]
Divide by $\lambda$ and take the infimum over $\lambda>0$, which is $0.77\,\alpha\,(2\log\frac1p)^{1/2}$. Then multiply by $p$.
\end{proof}

\subsection*{Only small magnitudes}

The next lemma solves the inequality $F\le A_2+\xi F+(b\zeta F)^{1/2}$ for $F$. Here $A_2\approx\kappa$ is the main term, $b\zeta$ comes from the variance of $Q$, and $\xi$ comes from its lower tail.

\begin{slemma}\label{S:lem:small}
Let $m\ge64$, $0<r\le0.38$ and $\max_{i\in B}a_i\le r$. Put $c=1+\frac1m$, $b=0.81\sqrt m$, $\alpha=cr(1-cr^2)^{-1/2}$ and
\[
 A_0=\kappa-\frac{r^2}2,\qquad A_1=\Bigl(\kappa+\frac{\alpha^2}4\Bigr)\frac c{(1-cr^2)^{1/2}},\qquad A_2=A_1\Bigl(1+\frac{2rb}m\Bigr).
\]
For $0\le\xi<1$ and $\zeta\ge0$ let
\[
 \mathcal U(\xi,\zeta)=\biggl(\frac{\frac12(b\zeta)^{1/2}+\bigl((1-\xi)A_2+\frac14b\zeta\bigr)^{1/2}}{1-\xi}\biggr)^2-A_0 .
\]
Then
\begin{align}
 F(B)-\Fc(B)&\le\mathcal U\Bigl(0,\,0.22\,\alpha^2+\frac{1.25}m\Bigr),\label{S:U1}\\
 F(B)-\Fc(B)&\le\mathcal U\Bigl(0.77\,\alpha\,(\log m)^{1/2},\,\frac{1.25}m\Bigr)\quad\text{if }0.77\,\alpha\,(\log m)^{1/2}<1.\label{S:U2}
\end{align}
\end{slemma}

\begin{proof}
Note that $\alpha<0.42$, with the largest value for $m=64$ and $r=0.38$.

\step{One pivotal kick} Fix $i$ and signs with $h:=|T|<a_i$, where $T=T_i$. Write $v_j=\frac Tm+\tilde d\,u_j$ with $\sum u_j=0$ and $\sum u_j^2=1$. Then $\tilde d^{\,2}=1-a_i^2-\frac{T^2}m\ge1-cr^2$ and $|u_j|\le\frac1{\tilde d}(r+\frac rm)\le\alpha$. Let $Y$ be formed with the $u_j$ as in the last subsection. As in the proof of Lemma~\ref{S:lem:levels}, $Y_i=\frac T2+\tilde dY$. So $Y_i\in I_T$ says that $Y$ lies in a certain interval of length $h/\tilde d$. Let $\mathcal E$ be this event and $p$ its probability. By Lemma~\ref{S:lem:coup} and Lemma~\ref{S:lem:diffuse}, applied to the numbers $|u_j|$ that are not $0$,
\[
 6\,\EE|Y|\le6\,\EE\Bigl|\sum_jU_ju_j\Bigr|=3\,\EE\Bigl|\sum_ju_jU_j'\Bigr|\le\kappa+\frac{\alpha^2}4 .
\]
Since $\frac c{m+1}=\frac1m$, Lemma~\ref{S:lem:swap} gives
\[
 \EE\,Q\one_{\mathcal E}\le\Bigl(\kappa+\frac{\alpha^2}4\Bigr)c\Bigl(\frac h{(1-cr^2)^{1/2}}+\frac{2cr}{(1-cr^2)^{1/2}(m+1)}\Bigr)=A_1\Bigl(h+\frac{2r}m\Bigr).
\]
Now $p=\EE\,Q\one_{\mathcal E}-\EE(Q_1+Q_2)\one_{\mathcal E}$. We estimate the last term by Lemma~\ref{S:lem:var} in two ways, with the Cauchy--Schwarz inequality for $Q_1+Q_2$ or for $Q_2$ alone. This gives
\begin{align*}
 p&\le A_1\Bigl(h+\frac{2r}m\Bigr)+\Bigl(p\Bigl(0.22\,\alpha^2+\frac{1.25}m\Bigr)\Bigr)^{1/2},\\
 p&\le A_1\Bigl(h+\frac{2r}m\Bigr)+0.77\,\alpha\,p\,\Bigl(2\log\frac1p\Bigr)^{1/2}+\Bigl(\frac{1.25\,p}m\Bigr)^{1/2}.
\end{align*}

\step{Sum over all pivotal kicks} Take the mean over the signs for which $i$ is pivotal, and sum over $i$. The total weight is $\sum_i\theta_i\le b$ by~\eqref{S:bessel} and~\eqref{S:bk}. The weighted sum of the $h$ is $\Theta$, and the weighted sum of the $p$ is $F:=F(B)$. The function $\sqrt p$ is concave. So is $p(\log\frac1p)^{1/2}$ on $[0,1]$, because with $\lambda=\log\frac1p$ its second derivative is $-\frac1p(\frac12\lambda^{-1/2}+\frac14\lambda^{-3/2})$. Jensen's inequality for weights of total mass $\omega\le b$ bounds the sum of $\sqrt p$ by $\sqrt{\omega F}\le\sqrt{bF}$, and the sum of $p(\log\frac1p)^{1/2}$ by $F(\log\frac\omega F)^{1/2}\le F(\log\frac bF)^{1/2}$. Hence
\begin{align*}
 F&\le A_1\Bigl(\Theta+\frac{2rb}m\Bigr)+\Bigl(\Bigl(0.22\,\alpha^2+\frac{1.25}m\Bigr)bF\Bigr)^{1/2},\\
 F&\le A_1\Bigl(\Theta+\frac{2rb}m\Bigr)+0.77\,\alpha\,F\Bigl(2\log\frac bF\Bigr)^{1/2}+\Bigl(\frac{1.25\,bF}m\Bigr)^{1/2}.
\end{align*}
Here $F(2\log\frac bF)^{1/2}\le\max(F,1)(\log m)^{1/2}$. For $F\ge1$ this holds because $b^2<m$. For $F<1$ use that the left side increases in $F$ as long as $F<be^{-1/2}$, and that $be^{-1/2}>1$.

\step{Conclusion} Let $\hat F=F+A_1(1-\Theta)$. Then $\hat F\ge F$ by~\eqref{S:bessel}. In both cases
\[
 \hat F\le A_2+\xi\max(\hat F,1)+(b\zeta\hat F)^{1/2},
\]
with $\xi$ and $\zeta$ as in~\eqref{S:U1} or~\eqref{S:U2}. Let $x_*$ be the positive solution of $x=A_2+\xi x+(b\zeta x)^{1/2}$. Solving the quadratic equation for $\sqrt{x_*}$ gives $x_*=\mathcal U(\xi,\zeta)+A_0$. Moreover $x_*\ge A_2>1$. So $\hat F\le x_*$. This is clear if $\hat F\le1$, and otherwise $(1-\xi)\hat F-(b\zeta\hat F)^{1/2}-A_2\le0$ implies it. By~\eqref{S:lowc} and $A_0\le\kappa\le A_1$
\[
 F(B)-\Fc(B)\le F-A_0\Theta=\hat F-A_1(1-\Theta)-A_0\Theta\le\hat F-A_0\le\mathcal U(\xi,\zeta).\qedhere
\]
\end{proof}

\step{Remark} Let the magnitudes be generic. With $r=m^{-1/6}$, Lemma~\ref{S:lem:big} and~\eqref{S:U2} give $F(B)-\Fc(B)\le Cm^{-1/6}(\log m)^{1/2}$ for all large $m$, with an absolute constant $C$. So the errors, weighted by $\frac1k$, have a finite sum, uniformly in the magnitudes. In particular $F(B)-\Fc(B)\le O(k^{-1/24})$. By Proposition~\ref{S:prop:incr} the $k$-th increments of $\EE S$ and $\EE\Sc$ differ by $\frac1{2k}$ times a mean of such differences, which gives the bound $O(k^{-1-1/24})$ stated in Section~\ref{sec:kicks}. The next section makes the sum explicit. For large $k$ it uses the deficits, because this gives a smaller constant.

\section{Proof of Theorem~\ref{S:thm:A}}\label{S:sec:concl}

All numerical values in this section, and those in Sections~\ref{S:sec:small} and~\ref{S:sec:comp}, are evaluated by \texttt{constant30.py} in double precision, without interval arithmetic. The margins of the comparisons are far larger than the rounding errors, and the last Bernstein coefficient below is exactly $0$. For $0<s\le1$ and $m\ge1$
\begin{equation}\label{S:sumint}
 \frac{m^{-s}}{m+1}\le\int_m^{m+1}t^{-s-1}\,dt\qquad\text{and}\qquad\frac1{m+1}\le\int_m^{m+1}\frac{dt}t .
\end{equation}
Indeed, with $q=\frac1{m+1}$ the integral on the left is $\frac{m^{-s}}s(1-(1-q)^s)$, and $(1-q)^s\le1-sq$.

\step{The range $64\le m<8192$} We split it into seven blocks $m_0\le m<2m_0$ with $m_0=64,128,\dots,4096$ and choose $r$ for each block as in the table. The values in the third, fifth and seventh column are rounded upwards.
\begin{center}\small
\begin{tabular}{@{}rcccccc@{}}
\toprule
$m_0$ & $r$ & $\mathcal L(m_0,r)$ & $\mathcal L_0$ & bound for \eqref{S:U1} & $\mathcal U_0$ & block sum\\
\midrule
$64$ & $0.380$ & $1.971$ & $2.01$ & $1.548$ & $1.58$ & $1.250$\\
$128$ & $0.340$ & $1.527$ & $1.55$ & $1.396$ & $1.42$ & $1.030$\\
$256$ & $0.280$ & $1.239$ & $1.26$ & $1.184$ & $1.20$ & $0.853$\\
$512$ & $0.230$ & $1.095$ & $1.11$ & $1.040$ & $1.06$ & $0.753$\\
$1024$ & $0.188$ & $0.989$ & $1.00$ & $0.936$ & $0.95$ & $0.676$\\
$2048$ & $0.152$ & $0.914$ & $0.93$ & $0.848$ & $0.87$ & $0.624$\\
$4096$ & $0.125$ & $0.841$ & $0.86$ & $0.796$ & $0.82$ & $0.583$\\
\bottomrule
\end{tabular}
\end{center}
If $\max a_i\ge r$, we use Lemma~\ref{S:lem:big}. All terms of $\mathcal L(m,r)$ decrease at least like $m^{-1/3}$, so $\mathcal L(m,r)\le\mathcal L_0\cdot(m/m_0)^{-1/3}$ with $\mathcal L_0\ge\mathcal L(m_0,r)$. If $\max a_i\le r$, we use~\eqref{S:U1}. Here $\alpha$ and $A_2$ decrease in $m$, and with $\zeta=0.22\,\alpha^2+\frac{1.25}m$ and the value $\alpha_0$ of $\alpha$ at $m_0$ we have $b\zeta\le0.81\sqrt{m_0}\,(0.22\sqrt2\,\alpha_0^2+\frac{1.25}{m_0})$ in the whole block. The fifth column is the value of $\mathcal U(0,\zeta)$ with this bound for $b\zeta$ and with $A_2$ at $m=m_0$. It is at most $\mathcal U_0$. So for all sets $B$ of $k=m+1$ magnitudes
\[
 F(B)-\Fc(B)\le\Phi(m):=\max\bigl(\mathcal L_0\cdot(m/m_0)^{-1/3},\,\mathcal U_0\bigr).
\]
By~\eqref{S:sumint} the sum of $\frac{\Phi(m)}{m+1}$ over the block is at most $\int_{m_0}^{2m_0}\Phi(t)\frac{dt}t$. As $\Phi$ is a convex function of $\log t$, this is at most $\frac{\log2}2\bigl(\max(\mathcal L_0,\mathcal U_0)+\max(2^{-1/3}\mathcal L_0,\mathcal U_0)\bigr)$. The last column contains these numbers. The seven blocks give together less than $5.78$.

\step{The range $m\ge8192$} Let $z=m/8192\ge1$ and $r=0.132\,z^{-0.136}$. We claim that
\begin{equation}\label{S:tail}
 F(B)-\Fc(B)-\delta(B)\le0.67\,z^{-0.197} .
\end{equation}
The exponent $0.136$ is slightly less than $\frac16$ and balances the two cases.

Let $\max a_i\ge r$. Then $\delta(B)\ge0$ by Lemma~\ref{S:lem:key}. We have $(2/m)^{1/3}=\frac1{16}z^{-1/3}$ and $4<\frac1r+2r\le(\frac1{0.132}+0.264)z^{0.136}$. The exponents $\frac13-0.136$, $\frac12-0.136$ and $1-0.136$ are greater than $0.197$. So Lemma~\ref{S:lem:big} gives
\[
 \mathcal L(m,r)\le\Bigl[\frac1{16}\Bigl(\frac1{0.132}+0.264\Bigr)+\frac{0.81\,(2+1.6/0.132)}{\sqrt{8192}}+\frac2{0.132\cdot8192}\Bigr]z^{-0.197}\le0.619\,z^{-0.197} .
\]

Let $\max a_i\le r$. As $r\le0.2$, Lemma~\ref{S:lem:deficit} gives $\delta(B)\ge\frac14$. We use~\eqref{S:U2} with $\xi=0.77\,\alpha(\log m)^{1/2}$ and $\zeta=\frac{1.25}m$. Put $\omega=z^{-0.04}\in(0,1]$. The powers of $\omega$ only serve to reduce the claim to a polynomial. We have
\[
 \xi\le0.309\,\omega^2,\qquad A_2\le\kappa+0.022\,\omega^6,\qquad A_0\ge\kappa-0.009\,\omega^6,\qquad(b\zeta)^{1/2}\le0.106\,\omega^6 .
\]
For the first bound use $1+x\le e^x$. It gives $\log(8192z)\le z^{1/\log8192}\log8192$, and so $(\log m)^{1/2}\le(\log8192)^{1/2}z^{0.056}$, while $\alpha$ decreases at least like $z^{-0.136}$. At $z=1$ the value of $\xi$ is less than $0.308$. For the second bound write $A_2/\kappa$ as the product of $1+\frac{\alpha^2}{4\kappa}$, $c$, $(1-cr^2)^{-1/2}$ and $1+\frac{2rb}m$. Each of these factors exceeds $1$ by an amount that decreases at least like $z^{-0.272}$, so $A_2-\kappa$ also decreases at least like this. At $z=1$ it is less than $0.0202$. Further $\frac{r^2}2=0.008712\,z^{-0.272}$, and $(b\zeta)^{1/2}=(1.0125/\sqrt m)^{1/2}$ is less than $0.1058\,z^{-0.25}$.

Let $G=A_0+\frac14+0.67\,\omega^5$. Then $G\le\kappa+0.92<2.303$, and $\kappa+\frac14<1.632$. So
\begin{align*}
 (1-\xi)G-(b\zeta G)^{1/2}-A_2&\ge\tfrac14+0.67\,\omega^5-0.031\,\omega^6-0.309\,\omega^2(1.632+0.67\,\omega^5)-0.161\,\omega^6\\
 &\ge0.25-0.51\,\omega^2+0.47\,\omega^5-0.21\,\omega^7\ge0 .
\end{align*}
The last polynomial is nonnegative on $[0,1]$, because its Bernstein coefficients of degree $7$ are nonnegative. Rounded down, they are $0.25$, $0.25$, $0.2257$, $0.1771$, $0.1042$, $0.0295$, $0.02$, $0$. The function $x\mapsto(1-\xi)x-(b\zeta x)^{1/2}-A_2$ is convex on $[0,\infty)$ and negative at $0$, and its zero is $x_*=\mathcal U(\xi,\zeta)+A_0$. So $x_*\le G$, and by~\eqref{S:U2} $F(B)-\Fc(B)-\delta(B)\le G-A_0-\frac14=0.67\,\omega^5=0.67\,z^{-0.2}$. This proves~\eqref{S:tail}. By~\eqref{S:sumint}
\begin{equation}\label{S:tailsum}
 \sum_{m\ge8192}\frac{0.67}{m+1}\Bigl(\frac m{8192}\Bigr)^{-0.197}\le0.67\int_1^\infty t^{-1.197}\,dt=\frac{0.67}{0.197}<3.41 .
\end{equation}

\step{The sum} Let $K\ge2$ and consider random kicks with generic magnitudes. By Proposition~\ref{S:prop:incr}, $2\,\EE S-(H_K-1)=\sum_{k=2}^K\frac1k(\avF_k-1)$. If $K\le64$, this is less than $5.14$ by Lemma~\ref{S:lem:levels}. Let $K>64$. Then it is equal to
\[
 \sum_{k=2}^{64}\frac{\avF_k-1}k+\sum_{k=65}^K\frac{\avF_k-\avFc_k}k+\sum_{k=65}^K\frac{\avFc_k-1}k .
\]
The first sum is less than $5.14$. In the second one the terms with $k\le8192$ add up to less than $5.78$. By~\eqref{S:tail} and~\eqref{S:tailsum} the terms with $k>8192$ add up to less than $3.41+\sum_{8192<k\le K}\frac1k\overline\delta_k$. By~\eqref{S:tailc} with $K'=64$ the third sum is at most $\frac12-\sum_{k=65}^K\frac1k\overline\delta_k$. All $\overline\delta_k$ are nonnegative. So in all cases
\[
 2\,\EE S-(H_K-1)\le5.14+5.78+3.41+\tfrac12=14.83<15 .
\]
This proves $\EE S\le\frac12(H_K-1)+\frac{15}2$ for generic magnitudes, and hence for all positive magnitudes. With $K=n+1$, Proposition~\ref{S:prop:KR} gives $\EE N_n\le2(H_{n+1}-1)+30$.\qed

\section{Up to seven kicks}\label{S:sec:seven}

This section proves Theorem~\ref{S:thm:B}(i) and Conjecture~\ref{conj:K} for $K\le7$ kicks. That conjecture says $\EE S\le\frac12(H_K-1)$. By Proposition~\ref{S:prop:incr} it is, for generic magnitudes, equivalent to
\begin{equation}\label{S:goal}
 \sum_{k=2}^K\frac{\avF_k-1}k\le0 .
\end{equation}
For six kicks the last term can be positive. The deficit of the term $k=3$ pays for it. For a set $B$ of $k\ge3$ generic magnitudes let $\delta_3(B)$ be the mean of $1-F(D)$ over the three-element subsets $D$ of $B$. (This is not the deficit $\delta(B)$ of the previous sections.) Let $a_1<\dots<a_k$ be the magnitudes in $B$. Then
\begin{equation}\label{S:d3}
 \delta_3(B)=\frac1{2\binom k3}\sum_{1\le i<j\le k}(k-i-1)\,\one\{a_j<2a_i\}\ge0 .
\end{equation}
This follows from Lemma~\ref{S:lem:three}, because $a_i,a_j$ are the two smallest elements of $k-j$ of the sets $D$, and the smallest and the largest element of $j-i-1$ of them.

\begin{sproposition}[computer-assisted]\label{S:prop:cert}
For generic $B$ with $|B|=k\in\{4,5,6,7\}$
\begin{equation}\label{S:six}
 F(B)\le1+c_k\,\delta_3(B),\qquad c_4=c_5=0,\quad c_6=\tfrac12,\quad c_7=\tfrac45 .
\end{equation}
\end{sproposition}

\begin{proof}[Proof of Theorem~\ref{S:thm:B}\textup{(i)}]
By Proposition~\ref{S:prop:KR} it suffices to prove~\eqref{S:goal} for $K=n+1\le7$. The term $k=2$ is $0$ by Lemma~\ref{S:lem:three}. Let $K\ge3$ and $\delta=1-\avF_3$. A random three-element subset of a random $k$-element subset is a random three-element subset. So for each $k\ge3$ the mean of $\delta_3(B)$ over all $k$-element subsets $B$ is $\delta$, and~\eqref{S:six} gives $\avF_k-1\le c_k\delta$. The sum in~\eqref{S:goal} is therefore at most $\delta$ times
\[
 -\tfrac13\ \ (K=3,4,5),\qquad-\tfrac13+\tfrac1{12}=-\tfrac14\ \ (K=6),\qquad-\tfrac13+\tfrac1{12}+\tfrac4{35}=-\tfrac{19}{140}\ \ (K=7).
\]
Since $\delta\ge0$, this proves~\eqref{S:goal}. For $n\le2$ no computer is needed.
\end{proof}

\step{Ties} The bound $\EE S\le\frac12(H_K-1)$ extends from generic to all positive magnitudes, as explained in Section~\ref{S:sec:kicks}. Proposition~\ref{S:prop:cert} is not needed for this. It does not extend by continuity alone, because $F$ and $\delta_3$ jump at ties, for instance $\delta_3$ where $a_j=2a_i$. With $F$ defined by~\eqref{S:F} and $\delta_3$ by~\eqref{S:d3}, it nevertheless holds for all magnitudes. To see this, replace each $a_i$ by $a_i^{1+\eps}$ with a small $\eps>0$, which turns $a_j=2a_i$ into $a_j>2a_i$, and then make a small generic perturbation. This does not change $\delta_3$, and it does not decrease $F$, since $F$ is defined by strict inequalities.

\step{Rows} Fix $k\in\{4,5,6,7\}$ and generic magnitudes $0<a_1<\dots<a_k$. A \emph{row} $(i,s)$ consists of an index $i$ and signs $s_j$ for the other indices, up to a common sign. There are $k2^{k-2}$ rows. Put $T=\sum_{j\ne i}s_ja_j$, and for a bijection $\pi$ of the other indices to $\{1,\dots,k-1\}$ put $W_\pi=\sum_{j\ne i}\pi(j)s_ja_j$. With $\pi$ also $k-\pi$ is such a bijection, and $W_\pi+W_{k-\pi}=kT$. So $W_\pi$ and $W_{k-\pi}$ cannot both have the sign opposite to that of $T$. The condition $W_\pi(kT-W_\pi)>0$ in the definition of $F$ says that both have the sign of $T$. It fails for exactly $2b(i,s)$ bijections, where $b(i,s)$ is the number of all $\pi$ for which $W_\pi$ has the sign opposite to that of $T$. Hence
\begin{equation}\label{S:rowsum}
 M_k\,F(B)=\sum_{(i,s):\,|T|<a_i}\bigl((k-1)!-2\,b(i,s)\bigr),\qquad M_k=2^{k-2}(k-1)! .
\end{equation}

\step{Bounds on a cone} Let $\mathcal C$ be a simplicial cone contained in $\{0\le a_1\le\dots\le a_k\}$ and generated by $k$ linearly independent vectors with nonnegative integer entries. The interior points of $\mathcal C$ are the linear combinations of the generators with positive coefficients. So a nonzero linear form that is nonnegative at all generators is positive in the whole interior, and similarly for negative values. In these two cases we call the sign of the form \emph{decided} on $\mathcal C$. A row is dropped if $T+a_i$ is decided negative or $T-a_i$ is decided positive, since then $|T|<a_i$ fails in the whole interior. For each other row let $b_+$ and $b_-$ be the numbers of $\pi$ for which $W_\pi$ is decided positive and decided negative. Then $b(i,s)$ is at least
\[
 b'=b_-\text{ if $T$ is decided positive},\qquad b'=b_+\text{ if $T$ is decided negative},\qquad b'=\min(b_+,b_-)\text{ otherwise}.
\]
Let $U(\mathcal C)$ be the sum of $(k-1)!-2b'$ over all rows that are not dropped, and let $E(\mathcal C)$ be the sum of $k-i-1$ over all pairs $i<j$ for which $2a_i-a_j$ is decided positive. By~\eqref{S:rowsum} and~\eqref{S:d3} we have $M_kF(B)\le U(\mathcal C)$ and $2\binom k3\delta_3(B)\ge E(\mathcal C)$ at all generic points of the interior. The cone is \emph{closed} if
\[
 U(\mathcal C)\le M_k+\frac{c_kM_k}{2\binom k3}\,E(\mathcal C).
\]
Then~\eqref{S:six} holds at all generic points of the interior.

\step{Subdivision} The start is the cone $0\le a_1\le\dots\le a_k$, which is generated by the $k$ vectors $(0,\dots,0,1,\dots,1)$ with at least one $1$. A cone that is not closed is cut in two. The program chooses one of the forms above and two generators $g$ and $g'$ at which its values $x$ and $-x'$ have opposite signs, $x,x'>0$. Let $w$ be $x'g+xg'$, divided by the greatest common divisor of its entries. The form vanishes at $w$. Replacing $g$ by $w$ gives one new cone, and replacing $g'$ by $w$ gives the other. Both are simplicial, because $w$ is a combination of $g$ and $g'$ with positive coefficients. Their union is the old cone, and every interior point of the old cone lies in the interior of one of them or on the hyperplane spanned by $w$ and the other $k-2$ generators. Which form and which generators are chosen is a heuristic. It does not affect correctness.

Suppose that no open cone is left. Then~\eqref{S:six} holds at all generic points outside finitely many hyperplanes. Let $a$ be any generic point. All forms that occur in $F$ and $\delta_3$ have integer coefficients of absolute value at most $k$, so they do not vanish at $a$ and keep their signs near $a$. Hence $F$ and $\delta_3$ are constant near $a$, and~\eqref{S:six} holds at $a$ as well.

\step{Arithmetic} All inequalities are checked in integers, after multiplication with the denominators. The program checks that the entries of the generators are less than $2^{46}$. The absolute values of the coefficients of each form add up to at most $1+2+\dots+6=21$. So all values of forms are less than $2^{51}$ in absolute value and are exact, although they are stored in double precision. The vector $w$ is computed with $128$-bit integers. In fact the entries stay small, as the table shows.
\begin{center}\small
\begin{tabular}{@{}rrrrrr@{}}
\toprule
kicks $k$ & $c_k$ & $M_k$ & cones visited & cones closed & entries less than\\
\midrule
$4$ & $0$ & $24$ & $17$ & $9$ & $8$\\
$5$ & $0$ & $192$ & $335$ & $168$ & $128$\\
$6$ & $1/2$ & $1920$ & $1413$ & $707$ & $64$\\
$7$ & $4/5$ & $23040$ & $14\,521$ & $7261$ & $1024$\\
\bottomrule
\end{tabular}
\end{center}

\step{Programs} The program is \texttt{seven\_kicks\_cert.cpp}. It runs in a few seconds, and it was run again for this supplement with these counts. On another type of processor it succeeds with slightly different counts for $k=6$ and $k=7$, because the heuristic for the cuts uses floating point. It also proves~\eqref{S:six} with $c_6=\frac14$ and $c_7=\frac12$. For six kicks no constant below $\frac18$ is possible, by the example in Section~\ref{S:sec:fails}. The program was written by the system that checked the proof, before it had read the proof and the program of the system that found it. That other program, \texttt{cones.cpp}, works with general polyhedral cones, given by their extreme rays, and with other bounds. It needs $1255$ closed cones for $k=6$ and $8637$ for $k=7$, with the same $c_k$, and the checker ran it again. The checker also compared the values of $F$ and $\delta_3$ in its program with a direct enumeration for about $4400$ sets, and Proposition~\ref{S:prop:incr} with an enumeration of all orders and signs for $20$ sets of three to seven magnitudes. (\texttt{check\_supplement.py} contains a test of this kind for up to five kicks.) For $k=4$ and $k=5$ two earlier programs had given the same result, and Lean has checked $F(B)\le1$ for $k\le5$. For $k=6$ and $k=7$ Lean has checked $F(B)\le1+c\,\delta_3(B)$ with $c=\frac12$ and $c=\frac74$. This is enough, because $-\frac13+\frac1{12}+\frac17\cdot\frac74=0$.

\step{Equality} If each magnitude is at least $2K$ times the next smaller one, then $F(B)=1$ for all $B$. Indeed only the largest $i$ satisfies $|T_i|<a_i$, and the largest earlier kick decides the signs of $T_i$, $W_i$ and $kT_i-W_i$. So there is equality in~\eqref{S:goal} for such magnitudes.

\section{Random signs}\label{S:sec:signs}

This section proves Theorem~\ref{S:thm:B}(iii). The proof is by hand, except for a small exact computation, a table of finite sums of binomial coefficients for $K\le200$. The letters $c_j$, $h$, $p$, $q$, $s$, $M$, $N$, $W$, $Z_h$ and $u_k$ have their own meanings here. For integers $j\ge0$ let
\begin{equation}\label{S:cj}
 c_j=2^{-j}\binom j{\lfloor j/2\rfloor},\qquad\text{so that}\qquad c_j^2\le\frac1{\frac32j+1} .
\end{equation}
For even $j=2i$ the inequality says that $\binom{2i}i^2(3i+1)\le16^i$. This follows by induction on $i$, since $(2i+1)^2(3i+4)\le4(i+1)^2(3i+1)$. For odd $j=2i-1$ we have $c_{2i-1}=c_{2i}$, and $\frac32(2i-1)<3i$.

\subsection*{Nearly equal magnitudes}

For $k\ge2$ and $m=k-1$ let $\eps_1,\dots,\eps_m$ be independent fair signs, and put
\begin{equation}\label{S:uk}
 s=\sum_{j=1}^m\eps_j,\qquad M=\sum_{j=1}^m(2j-k)\,\eps_j,\qquad
 u_k=\begin{cases}
 k\,\PP(s=0,\ M=0)&\text{if $k$ is odd},\\[2pt]
 k\,\PP(s=1,\ |M|\le k)&\text{if $k$ is even}.
 \end{cases}
\end{equation}
The factors $2j-k$ are the numbers $1-m,3-m,\dots,m-1$. For $K\ge2$ let
\[
 \Gamma_K=\sum_{k=2}^K\frac{1-u_k}k .
\]

\begin{slemma}\label{S:lem:near}
Let $K\ge2$, and let $a_1,\dots,a_K$ be generic magnitudes with $|a_i-1|<\frac1{4K^2}$ for all $i$. Then $F(B)\le u_k$ for every set $B$ of $k\ge2$ of them, and random kicks with the magnitudes $a_1,\dots,a_K$ have $2\,\EE S\le H_K-1-\Gamma_K$.
\end{slemma}

\begin{proof}
Let $i\in B$, and let $v_j=\eps_ja_j$, $T_i$, $\pi$ and $W_i=\sum_j\pi(j)v_j$ be as in~\eqref{S:F}, where $j$ runs through $B\setminus\{i\}$. Put $w_j=2\pi(j)-k$ and $M_i=\sum_jw_jv_j=2W_i-kT_i$. Then $4W_i(kT_i-W_i)=(kT_i)^2-M_i^2$. So
\[
 F(B)=\sum_{i\in B}\PP\bigl(|T_i|<a_i,\ |M_i|<k|T_i|\bigr).
\]
The $w_j$ are the numbers $1-m,3-m,\dots,m-1$ in uniformly random order, independent of the signs. Compare $T_i$ and $M_i$ with the integers $s_i=\sum_j\eps_j$ and $M_i'=\sum_jw_j\eps_j$. The pair $(s_i,M_i')$ has the law of $(s,M)$, because this law does not depend on the order of the factors. There are $m<K$ summands, and $|w_j|<K$. So $|T_i-s_i|<\frac1{4K}$ and $|M_i-M_i'|<\frac14$. If $|T_i|<a_i$, then $|s_i|<1+\frac1{4K^2}+\frac1{4K}<2$, and hence $|s_i|\le1$.

\emph{Let $k$ be odd.} Then $m$ and $s_i$ are even. If both conditions hold, then $s_i=0$, so $|T_i|<\frac1{4K}$ and $|M_i|<k|T_i|<\frac14$. Hence $|M_i'|<\frac12$ and $M_i'=0$. So each of the $k$ elements $i$ contributes at most $\PP(s=0,\,M=0)$.

\emph{Let $k$ be even.} Then $s_i$ is odd. If both conditions hold, then $s_i=\pm1$, so $|T_i|<1+\frac1{4K}$ and $|M_i|<k+\frac14$. Hence $|M_i'|<k+\frac12$ and $|M_i'|\le k$. The conditions $|T_i|<a_i$ and $|s_i|=1$ concern only the signs. Given signs with $|s_i|=1$, the probability $\vartheta$ of $|M_i'|\le k$ over the random order is always the same, because the signs can be permuted and all be changed. So $\vartheta=\PP(|M|\le k\mid s=1)$ and
\[
 F(B)\le\vartheta\sum_{i\in B}\PP\bigl(|T_i|<a_i,\ |s_i|=1\bigr).
\]
In this sum give $i$ the sign $\eps_i=-s_i$. This maps the choices of the other $m$ signs with $|s_i|=1$ one-to-one onto the choices of all $k$ signs with sum $0$, and it does not change $T_i$. So the sum is $2^{-m}$ times the number of pairs of such a choice of $k$ signs and an $i\in B$ with $|V-\eps_ia_i|<a_i$, where $V=\sum_{j\in B}\eps_ja_j$. The last condition gives $V^2<2\eps_ia_iV$, so $V\ne0$ and $\eps_i=\sgn V$. For each choice of signs with sum $0$ this holds for at most $\frac k2$ elements $i$. So the sum is at most
\[
 2^{-m}\binom k{k/2}\frac k2=k\,2^{-m}\binom m{k/2}=k\,\PP(s=1),
\]
and $F(B)\le k\,\PP(s=1)\,\vartheta=u_k$.

This proves the first claim. By Proposition~\ref{S:prop:incr} it gives $2\,\EE S\le\sum_{k=2}^Ku_k/k=H_K-1-\Gamma_K$.
\end{proof}

\subsection*{Bounds for $u_k$}

\begin{slemma}\label{S:lem:oddk}
Let $h\ge1$, and let $Z_h$ be the number of $h$-element subsets of $\{1,\dots,2h\}$ with the sum $\frac{h(2h+1)}2$. Then $u_{2h+1}=(2h+1)\,2^{-2h}Z_h$. If $h$ is odd, then $Z_h=0$. In any case $Z_h\le\frac1h\binom{2h}h$, and so $u_{2h+1}\le\frac{2h+1}h\,c_{2h}$.
\end{slemma}

\begin{proof}
Let $k=2h+1$, so $m=2h$, and let $A$ be the set of all $j$ with $\eps_j=1$. Then $s=0$ means that $|A|=h$. If $s=0$, then $M=2\sum_jj\eps_j$, and $M=0$ means that $\sum_{j\in A}j$ is half of $1+\dots+2h$, that is, $\frac{h(2h+1)}2$. This is not an integer if $h$ is odd.

For each such set $A$ choose $x\in A$ and $y\in\{1,\dots,2h\}\setminus A$, which is possible in $h^2$ ways, and let $A'$ arise from $A$ by replacing $x$ by $y$. The set $A'$ has $h$ elements and contains $y$, and $y-x$ is the sum of $A'$ minus $\frac{h(2h+1)}2$. So $A'$ and $y$ determine $x$ and $A$. Hence $h^2Z_h\le h\binom{2h}h$.
\end{proof}

\begin{slemma}\label{S:lem:evenk}
Let $k=2p+2$ with $p\ge0$. Let $A$ be a uniformly random subset of $\{1,\dots,p\}$ and let $W$ be the set of all integers $d$ with $\frac{p+2}2\le d\le p$. Then $|W|=\lfloor\frac p2\rfloor$ and
\begin{equation}\label{S:evenk}
 u_k\le\frac k2\,\EE\bigl[c_{p-|A|}\,c_{|A\cap W|}\bigr]
 =\frac k{2^{p+1}}\sum_{N=0}^{|W|}\ \sum_{r=0}^{p-|W|}\binom{|W|}N\binom{p-|W|}r\,c_{p-N-r}\,c_N .
\end{equation}
Moreover
\begin{equation}\label{S:evenbound}
 u_k\le\frac23\biggl[\frac75\Bigl(1+\frac{2/3}{p+2}+\frac8{(p+2)(p+3)}\Bigr)+\frac{10}7\Bigl(1+\frac{4/3}{p+3}+\frac{32}{(p+3)(p+5)}\Bigr)\biggr].
\end{equation}
The right side decreases in $p$, and it is less than $1.91$ for $p\ge99$.
\end{slemma}

\begin{proof}
We have $m=2p+1$. Number the signs by $d=j-p-1$, so by $d=-p,\dots,p$, and write $e_d$ for them. Then $2j-k=2d$, and $|M|\le k$ says that $\bigl|\sum_{d=-p}^pd\,e_d\bigr|\le p+1$. Let $A$ be the set of all $d\in\{1,\dots,p\}$ with $e_d\ne e_{-d}$. For each $d$ the event $e_d\ne e_{-d}$ has probability $\frac12$ and is independent of $e_d$. So $A$ is uniformly random, and given $A$ the signs $e_0,e_1,\dots,e_p$ are still independent and fair. Moreover
\[
 s=e_0+2\sum_{\substack{1\le d\le p\\ d\notin A}}e_d,\qquad\sum_{d=-p}^pd\,e_d=2\sum_{d\in A}d\,e_d .
\]
So given $A$ the events $s=1$ and $|M|\le k$ are independent. We bound their conditional probabilities.

\emph{The event $s=1$.} Let $n=p-|A|$, and let $\Sigma$ be the sum of the $n$ signs $e_d$ with $1\le d\le p$ and $d\notin A$. If $n$ is even, then $\Sigma$ is even, and $s=1$ says that $e_0=1$ and $\Sigma=0$. If $n$ is odd, then $\Sigma$ is odd, and $s=1$ says that $e_0=-1$ and $\Sigma=1$. In both cases the probability is $\frac12c_n$.

\emph{The event $|M|\le k$.} It says that $\sum_{d\in A}d\,e_d$ lies in the interval $[-\frac{p+1}2,\frac{p+1}2]$. Fix the signs $e_d$ with $d\in A\setminus W$, and let $N=|A\cap W|$. We use an argument of Littlewood, Offord and Erd\H{o}s~\cite{ErdosLO}. Consider two different choices of the other $N$ signs for which the event occurs, and their sets of plus signs. Neither of these sets contains the other. Otherwise the two sums would differ by at least $2\cdot\frac{p+2}2=p+2$, but the interval has the length $p+1$. By Sperner's theorem~\cite{Sperner} the event occurs for at most $\binom N{\lfloor N/2\rfloor}$ of the $2^N$ choices. So its conditional probability is at most $c_N$.

This gives the inequality in~\eqref{S:evenk}. The number $|W|$ is $p-\lceil\frac{p+2}2\rceil+1=\lfloor\frac p2\rfloor$. In the double sum $N$ is the number of elements of $A$ in $W$, and $r$ is the number of the others.

Now we prove~\eqref{S:evenbound}. We have $c_nc_N\le\frac12\bigl(\frac75c_n^2+\frac57c_N^2\bigr)$, and $c_j^2\le\frac23\cdot\frac1{j+2/3}$ by~\eqref{S:cj}. For $j\ge0$
\[
 \frac1{j+\frac23}\le\frac1{j+1}+\frac{1/3}{(j+1)(j+2)}+\frac2{(j+1)(j+2)(j+3)} .
\]
Indeed, if we multiply by $(j+1)(j+2)(j+3)(j+\frac23)$, the right side minus the left side becomes $2(j+\frac23)-\frac49(j+3)=\frac{14}9j$. Let $J$ be binomial with the parameters $q$ and $\frac12$. For $r=1,2,3$
\[
 \EE\,\frac1{(J+1)\cdots(J+r)}=\frac{2^{-q}}{(q+1)\cdots(q+r)}\sum_{j=0}^q\binom{q+r}{j+r}\le\frac{2^r}{(q+1)\cdots(q+r)} .
\]
The numbers $n=p-|A|$ and $N=|A\cap W|$ are binomial, with $q=p$ and with $q=\lfloor\frac p2\rfloor$. In the second case $q+1\ge\frac{p+1}2$, $q+2\ge\frac{p+3}2$ and $q+3\ge\frac{p+5}2$. Insert all this into~\eqref{S:evenk} with $\frac k2=p+1$. The result is~\eqref{S:evenbound}. Its right side clearly decreases in $p$, and at $p=99$ it is $1.9079\ldots$
\end{proof}

\begin{slemma}[computer-assisted]\label{S:lem:signsum}
We have $\Gamma_2=0$, and $\Gamma_K\ge0.168$ for all $K\ge3$.
\end{slemma}

\begin{proof}
In $\Gamma_K$ we replace $u_k$ by $0$ if $k\equiv3$ modulo $4$, by $\frac{2h+1}h\,c_{2h}$ if $k=2h+1\equiv1$ modulo $4$, and by the double sum in~\eqref{S:evenk} if $k$ is even. By the last two lemmas this can only make the sum smaller. Call the new sum $\Gamma_K'$, so that $\Gamma_K\ge\Gamma_K'$. For $K\le200$ the program \texttt{signs\_table.py} computes $\Gamma_K'$ exactly. Rounded downwards, some of the values are
\begin{center}\small\setlength{\tabcolsep}{3.6pt}
\begin{tabular}{@{}l*{16}{c}@{}}
\toprule
$K$ & $2$ & $3$ & $4$ & $5$ & $6$ & $7$ & $8$ & $9$ & $10$ & $11$ & $12$ & $16$ & $20$ & $50$ & $100$ & $200$\\
\midrule
$\Gamma_K'$ & $0$ & $.333$ & $.208$ & $.220$ & $.168$ & $.311$ & $.241$ & $.284$ & $.235$ & $.326$ & $.273$ & $.297$ & $.315$ & $.386$ & $.441$ & $.496$\\
\bottomrule
\end{tabular}
\end{center}
The smallest value for $3\le K\le200$ is $\Gamma_6'=\frac{27}{160}=0.16875$. For $K=2$ the bound~\eqref{S:evenk} is $1$, and $u_2=1$. So $\Gamma_2=0$.

Let $K>200$. We take the terms with $k>200$ in blocks $k=4q+1,\dots,4q+4$ with $q\ge50$. For $k=4q+1$ we have $h=2q\ge100$, and by Lemma~\ref{S:lem:oddk} and~\eqref{S:cj}
\[
 u_{4q+1}\le\frac{2h+1}{h\sqrt{3h+1}}\le\frac{201}{100\sqrt{301}}<0.116 .
\]
Moreover $u_{4q+3}=0$, and $u_{4q+2},u_{4q+4}<1.91$ by Lemma~\ref{S:lem:evenk}, since $p\ge100$ for both. So a full block adds at least
\[
 \frac{0.884}{4q+1}-\frac{0.91}{4q+2}+\frac1{4q+3}-\frac{0.91}{4q+4}>\frac{1.884}{4q+3}-\frac{1.82}{4q+2}>0 .
\]
In the last, possibly incomplete block only the terms with $4q+2$ and $4q+4$ can be negative. If the block is incomplete, at most the first of them occurs, and it takes away at most $\frac{0.91}{4q+2}<0.005$. Hence $\Gamma_K\ge\Gamma_{200}'-0.005>0.496-0.005=0.491$ for $K>200$.
\end{proof}

\subsection*{Roots}

Section~\ref{S:app:atoms} defines $N_n^*$. This is the number of real roots, where $-1$, $0$ and $1$ are counted at most once and all others with multiplicity. It is $0$ if $P_n\equiv0$.

\begin{sproposition}[computer-assisted]\label{S:prop:signs}
Let $a_0,\dots,a_n$ be independent fair signs, $n\ge1$ and $K=n+1$. Then $\EE N_n^*\le2(H_K-1)-2\Gamma_K$. The mean number of real roots, all counted with multiplicity, is at most $2(H_K-1)$, and for $n\ge2$ it is smaller.
\end{sproposition}

\begin{proof}
Let $g_0,\dots,g_n$ be independent, uniform on $[-1,1]$ and independent of the signs, and let $a^t=a+tg$ with $0<t<\frac1{4K^2}$. The law of $a^t$ is invariant under permutations and under changes of sign of single coordinates. So given the unordered set of their absolute values, the numbers $a_j+tg_j$ are random kicks. Their magnitudes $|a_j+tg_j|=1+ta_jg_j$ differ from $1$ by at most $t$, and they are generic almost surely. By Lemma~\ref{S:lem:near} $\EE S(a^t)\le\frac12(H_K-1-\Gamma_K)$, and Lemma~\ref{S:lem:atoms} gives the first claim.

The number $0$ is not a root. Let $\mu$ be the multiplicity of the root $1$, with $\mu=0$ if $1$ is not a root. The multiplicity of the root $-1$ has the same law. So the mean number of roots with multiplicity is $\EE N_n^*+2\,\EE(\mu-1)^+$, and we compare $\EE(\mu-1)^+$ with $\Gamma_K$.

Let $\mu\ge2$. Then $\sum_ja_j=0$ and $\sum_j(j+1)a_j=0$, where $0\le j\le n$. So $K$ is even, and among the $K$ numbers $1,\dots,K$ those $j+1$ with $a_j=1$ form a set of $h=\frac K2$ elements with half of the total sum, that is, with the sum $\frac{h(2h+1)}2$. By Lemma~\ref{S:lem:oddk}
\[
 \PP(\mu\ge2)=2^{-K}Z_{K/2}\le\frac2K\,c_K ,
\]
and this probability is $0$ if $\frac K2$ is odd. So $\mu\le1$ if $4$ does not divide $K$.

Let $4$ divide $K$. We claim that $\mu\le\frac K2$. Let $\mu\ge2$, and let $A$ and $A'$ be the sets of the $j\in\{0,\dots,n\}$ with $a_j=1$ and with $a_j=-1$. For $r<\mu$ the $r$-th derivative of $P_n$ vanishes at $1$, so $\sum_jj(j-1)\cdots(j-r+1)a_j=0$. These products, $0\le r<\mu$, span all polynomials in $j$ of degree less than $\mu$. So $\sum_{j\in A}j^r=\sum_{j\in A'}j^r$ for $0\le r<\mu$. The sets $A$ and $A'$ have $\frac K2$ elements each. If $\mu-1\ge\frac K2$, then by Newton's identities the numbers in $A$ and those in $A'$ would be the roots of the same polynomial of degree $\frac K2$. But $A$ and $A'$ are disjoint and not empty. This proves the claim, and
\begin{equation}\label{S:mult}
 \EE(\mu-1)^+\le\Bigl(\frac K2-1\Bigr)\frac2K\,c_K<c_K .
\end{equation}
For $K=4,8,\dots,200$ the middle term is less than the number $\Gamma_K'$ from the proof of Lemma~\ref{S:lem:signsum}. This is also checked by \texttt{signs\_table.py}. For $K>200$ we have $c_K\le(\frac32K+1)^{-1/2}<0.06<\Gamma_K$ by~\eqref{S:cj}.

So $\EE(\mu-1)^+\le\Gamma_K$ for all $K\ge2$. By Lemma~\ref{S:lem:signsum} the inequality is strict for $K\ge3$.
\end{proof}

This proves Theorem~\ref{S:thm:B}(iii). The proof of the bound for $\EE N_n^*$ uses $a_j=\pm1$ only through the fact that all magnitudes are nearly equal. The next section treats several groups of nearly equal magnitudes and coefficients that can be $0$.

\section{Groups of nearly equal magnitudes}\label{S:sec:groups}

This section proves Conjecture~\ref{conj:K}, for every $K$, for magnitudes that form widely separated groups of nearly equal numbers. Theorem~\ref{S:thm:B}(iii) does not depend on it. The letters $\varrho_j$, $p$, $q$, $s$, $t$, $u$ and $z$ and the sums $\Gamma_R$ have their own meanings here, not those of Section~\ref{S:sec:signs}.

\step{Condition (G)} The positive magnitudes $a_1,\dots,a_K$ can be split into groups $G_1,\dots,G_g$, from larger to smaller, and there are numbers $\varrho_1,\dots,\varrho_g>0$ such that
\begin{equation}\label{S:G}
 \sum_{i\in G_j}\Bigl|\frac{a_i}{\varrho_j}-1\Bigr|+\sum_{i\in G_{j+1}\cup\dots\cup G_g}\frac{a_i}{\varrho_j}<\frac1{2K}\qquad(1\le j\le g).
\end{equation}
All subsets inherit~\eqref{S:G} with the same right side, and~\eqref{S:G} survives small changes of the magnitudes. The required separation depends on $K$.

\begin{sproposition}[computer-assisted]\label{S:prop:groups}
Random kicks with magnitudes that satisfy \textup{(G)} have $\EE S\le\frac12(H_K-1)$. If there is only one group and $K\ge3$, then $\EE S\le\frac12(H_K-1)-\frac5{48}$.
\end{sproposition}

The number $N_n^*$ of real roots is that of Section~\ref{S:sec:signs}, in which $-1$, $0$ and $1$ are counted at most once.

\begin{sproposition}\label{S:prop:grouproots}
Let the law of $(a_0,\dots,a_n)$ be invariant under permutations and under changes of sign of single coordinates. Suppose that almost surely the nonzero numbers among $|a_0|,\dots,|a_n|$ satisfy \textup{(G)} with $K=n+1$ in~\eqref{S:G}. Then $\EE N_n^*\le2(H_{n+1}-1)$.
\end{sproposition}

\begin{sproposition}\label{S:prop:groupcor}
Let $a_0,\dots,a_n$ be iid with a symmetric law and $n\ge1$.
\begin{enumerate}\setlength\itemsep{1pt}
\item[\textup{(a)}] If $a_j=\pm1$, then the mean number of real roots, all counted with multiplicity, is at most $2(H_{n+1}-1)$. For $n\ge2$ it is smaller, and $\EE N_n^*\le2(H_{n+1}-1)-\frac5{12}$. (The first two statements are part of Proposition~\textup{\ref{S:prop:signs}}.)
\item[\textup{(b)}] If $a_j\in\{-c,0,c\}$ for some $c>0$, then $\EE N_n^*\le2(H_{n+1}-1)$.
\item[\textup{(c)}] Let $\lambda_1<\lambda_2<\dots$ be positive numbers with $\lambda_{i+1}\ge\Lambda\lambda_i$. If $|a_j|\in\{0,\lambda_1,\lambda_2,\dots\}$, then $\EE N_n^*\le2(H_{n+1}-1)$ for all $n$ with $2(n+1)^2\le\Lambda$. The points $\lambda_i$ may be replaced by the intervals $[(1-\eta)\lambda_i,(1+\eta)\lambda_i]$ if $\eta\le\frac1{8(n+1)^2}$ and $\Lambda\ge8(n+1)^2$.
\end{enumerate}
\end{sproposition}

In (b) and (c) the root $0$ must not be counted with multiplicity, see Section~\ref{S:sec:fails}. In (c) a fixed law with two different positive values of $|a_j|$ is covered only for finitely many $n$.

\subsection*{A recursion}

For a nonempty set $B$ of $k$ magnitudes let $\Delta(B)$ be $H_k-1$ minus twice the mean number of passages for random kicks with the magnitudes in $B$. So $\Delta(B)=0$ if $k=1$. Let the magnitudes be generic. By Proposition~\ref{S:prop:incr}, $\Delta(B)=\sum_{j=2}^k\frac1j(1-\avF_j)$, where $\avF_j$ is the mean of $F$ over the $j$-element subsets of $B$. If $j<k$ and we first remove a random $i\in B$ and then choose a random $j$-element subset of $B\setminus\{i\}$, we get a random $j$-element subset of $B$. Hence
\begin{equation}\label{S:rec}
 k\,\Delta(B)=\sum_{i\in B}\Delta(B\setminus\{i\})+1-F(B)\qquad(k\ge2).
\end{equation}

\subsection*{A lattice walk}

For $0\le h\le m$ let $J$ be a uniformly random $h$-element subset of $\{1,\dots,m\}$, let $\eps_j$, $j\in J$, be independent fair signs, and let
\[
 p_{m,h}(s,t)=\PP\Bigl(\sum_{j\in J}\eps_j=s,\ \sum_{j\in J}j\eps_j=t\Bigr).
\]
As in Section~\ref{S:sec:comp} let $b_q$ be the mean absolute value of the sum of $q$ fair signs. So $b_q\le\sqrt q$. For $m\ge r-1\ge1$ and $q=m+1-r$ let
\begin{equation}\label{S:Psi}
 \Psi_{m,r}=\begin{cases}
 r\,p_{m,r-1}(0,0)&\text{if $r$ is odd},\\[2pt]
 r\,\sum_{t=0}^{m+1}p_{m,r-1}(1,t)+b_q\,p_{m,r}(0,0)&\text{if $r$ is even},
 \end{cases}
\end{equation}
where the term with $b_q$ is $0$ if $q=0$. If $B$ is a subset of magnitudes with (G), its \emph{leading} elements are those in the largest group that $B$ meets. Let $r(B)\ge1$ be their number.

\begin{slemma}\label{S:lem:walk}
Let the magnitudes be generic and satisfy \textup{(G)}. Let $|B|=k=m+1\ge2$ and $r=r(B)$. If $r=1$, then $F(B)\le1$. If $r\ge2$, then $F(B)\le\Psi_{m,r}$.
\end{slemma}

\begin{proof}
Multiply all magnitudes by a factor such that $\varrho_j=1$ for the leading group, and let $\delta<\frac1{2k}\le\frac14$ be the left side of~\eqref{S:G} for this group. Fix $i\in B$. Recall that $F(B)=\sum_i\PP(|T_i|<a_i,\,W_i(kT_i-W_i)>0)$, where $W_i=\sum_j\pi(j)v_j$. Let $s$ be the sum of the signs of the leading elements other than $i$, and let $t$ be the sum of these signs with the weights $\pi(j)$. By~\eqref{S:G}
\begin{equation}\label{S:closest}
 |T_i-s|\le\delta,\qquad|W_i-t|\le m\delta<\tfrac12,\qquad|(kT_i-W_i)-(ks-t)|\le m\delta<\tfrac12 ,
\end{equation}
because all weights $\pi(j)$ and $k-\pi(j)$ lie in $\{1,\dots,m\}$. Call $(i,\eps,\pi)$ \emph{good} if $|T_i|<a_i$ and $W_i(kT_i-W_i)>0$.

\emph{If $s=0$, then a good triple has $t=0$.} Otherwise $W_i$ and $kT_i-W_i$ have the signs of $t$ and of $-t$ by~\eqref{S:closest}.

\emph{Let $r$ be odd.} If $i$ is not leading, then $s$ is odd and $|T_i|\ge1-\delta>\delta\ge a_i$. So $i$ does not contribute. For $r=1$ this gives $F(B)\le1$. If $i$ is leading, then $s$ is even and $|s|<a_i+\delta\le1+2\delta<2$ for a good triple. So $s=0$ and $t=0$. The places $\pi(j)$ of the other $r-1$ leading elements form a uniformly random set. So this has the probability $p_{m,r-1}(0,0)$. There are $r$ leading $i$.

\emph{Let $r$ be even and $i$ leading.} Now $s$ is odd and $|s|<1+2\delta$, so $s=\pm1$. If $st\le-1$ or $st\ge k+1$, then by~\eqref{S:closest} $W_i$ and $kT_i-W_i$ have opposite signs. So a good triple has $0\le st\le k=m+1$. We now use $|T_i|<a_i$ once more. Give $i$ the sign $\eps_i=-s$. Then the signs of the $r$ leading elements have the sum $0$. As in the proof of Lemma~\ref{S:lem:near}, $|T_i|<a_i$ gives $\eps_i=\sgn V$, where $V\ne0$ is the sum of all $k$ signed magnitudes. Hence each choice of all $k$ signs with leading sum $0$ arises from at most $\frac r2$ leading $i$. There are $\binom r{r/2}2^{k-r}$ such choices, and the signs other than $\eps_i$ have the probability $2^{-(k-1)}$. The order is independent of the signs. Given the signs, the probability $\vartheta$ of $0\le st\le m+1$ is the same in all cases with $s=\pm1$. So the total contribution is at most
\[
 2^{-(k-1)}\binom r{r/2}2^{k-r}\cdot\frac r2\cdot\vartheta=r\,2^{-(r-1)}\binom{r-1}{r/2}\vartheta=r\sum_{t=0}^{m+1}p_{m,r-1}(1,t).
\]

\emph{Let $r$ be even and $i$ not leading.} Then $s$ is even and $|s|<2\delta<1$ for a good triple. So $s=t=0$. Given leading signs with sum $0$, the event $t=0$ depends only on the order, and its probability is the same for all $i$ and all such signs. Fix the leading signs, and let $c$ be the sum of the leading signed magnitudes. As before~\eqref{S:bessel},
\[
 \sum_i\PP(|T_i|<a_i)=\EE\Bigl[\sum_i\eps_i\,\sgn\Bigl(c+\sum_ia_i\eps_i\Bigr)\Bigr]\le b_q ,
\]
where the sums run over the $q=k-r$ elements that are not leading. So the contribution is at most $b_q\,p_{m,r}(0,0)$.
\end{proof}

\begin{slemma}[computer-assisted]\label{S:lem:table}
Let $u_1=1$ and let $u_r$ be given by the table for $2\le r\le20$. For $r\ge21$ let $u_r=1.75$ if $r$ is even, $u_r=0.16$ if $r$ is odd and $r\le39$, and $u_r=0.09$ if $r$ is odd and $r\ge41$. Then $\Psi_{m,r}\le u_r$ for all $r\ge2$ and $m\ge r-1$.
\end{slemma}
\begin{center}\small\setlength{\tabcolsep}{3.1pt}
\begin{tabular}{@{}l*{19}{c}@{}}
\toprule
$r$ & $2$ & $3$ & $4$ & $5$ & $6$ & $7$ & $8$ & $9$ & $10$ & $11$ & $12$ & $13$ & $14$ & $15$ & $16$ & $17$ & $18$ & $19$ & $20$\\
\midrule
$u_r$ & $1$ & $0$ & $1.50$ & $.63$ & $1.38$ & $.12$ & $1.46$ & $.29$ & $1.61$ & $.10$ & $1.82$ & $.20$ & $2.12$ & $.31$ & $2.11$ & $.24$ & $1.93$ & $.19$ & $1.79$\\
\bottomrule
\end{tabular}
\end{center}

\begin{proof}
\step{$r=2$ and $r=3$} Two different places never cancel, so $p_{m,2}(0,0)=0$. Hence $\Psi_{m,3}=0$ and $\Psi_{m,2}=2\cdot\frac12=1$.

\step{$4\le r\le14$ and $m<160$} Let $N_m(p,q,t)$ be the number of pairs of disjoint sets $P,Q\subset\{1,\dots,m\}$ with $|P|=p$, $|Q|=q$ and $\sum P-\sum Q=t$. The place $m$ lies in neither set, in $P$ or in $Q$. So
\[
 N_m(p,q,t)=N_{m-1}(p,q,t)+N_{m-1}(p-1,q,t-m)+N_{m-1}(p,q-1,t+m),
\]
and $p_{m,p+q}(p-q,t)=N_m(p,q,t)\big/\bigl(\binom m{p+q}2^{p+q}\bigr)$. The program \texttt{group\_table.c} evaluates the recurrence and the comparisons with $u_r$ in integer arithmetic. For even $r$ and $q=m+1-r\ge1$ it uses $b_q\le q$ and $\binom mr2^r=\frac{2q}r\binom m{r-1}2^{r-1}$. So it checks that $100\,(2ra+rc)\le2\cdot100u_r\binom m{r-1}2^{r-1}$, where $a=\sum_{t=0}^{m+1}N_m(\frac r2,\frac r2-1,t)$ and $c=N_m(\frac r2,\frac r2,0)$. The following numbers are additional information and not needed for the proof. The largest values of $\Psi_{m,r}$ over $r-1\le m<160$ for $r=4,\dots,14$ are
\[
 \tfrac32,\ \tfrac58,\ \tfrac{19}{16},\ \tfrac{19}{192},\ \tfrac{21}{16},\ \tfrac9{32},\ \tfrac{299}{256},\ \tfrac{11}{128},\ \tfrac{321}{256},\ \tfrac{377}{2048},\ \tfrac{2363}{2048},
\]
and all of them are at most $u_r$, as they must be.

\step{$4\le r\le14$ and $m\ge160$} Put $h=r-1$ and $s_r=r\,2^{-h}\binom h{\lfloor h/2\rfloor}$. Let $r$ be odd. Given the signs and all places but one, at most one of the $m-h+1$ possible values of the last place gives $t=0$. So $\Psi_{m,r}\le s_r/(m-h+1)$.

Let $r$ be even. We get the random set in $p_{m,h}$ from independent places $J_l=\lceil mV_l\rceil$, $1\le l\le h$, with $V_l$ uniform on $[0,1]$, under the condition that the $J_l$ are different. This condition has the probability $\prod_{l<h}(1-\frac lm)$. For given signs, $\sum\eps_lJ_l-m\sum\eps_lV_l$ lies in an interval of length $h$. So $0\le\sum\eps_lJ_l\le m+1$ forces $\sum\eps_lV_l$ into an interval of length $\frac{m+1+h}m$, and by Ball's theorem its density is at most $\sqrt{2/h}$. For the term with $b_q$, where $q=m-h\ge1$, fix the signs and all places but one as before. This gives $p_{m,r}(0,0)\le\binom r{r/2}2^{-r}/q$. With $b_q\le\sqrt q$
\[
 \Psi_{m,r}\le s_r\sqrt{\frac2h}\,\Bigl(1+\frac{h+1}m\Bigr)\prod_{l=0}^{h-1}\Bigl(1-\frac lm\Bigr)^{-1}+\frac{\binom r{r/2}2^{-r}}{\sqrt{m-h}} .
\]
Both bounds decrease in $m$, and at $m=160$ they are at most $u_r$ (\texttt{group\_bounds.py}).

\step{Fourier bounds for $r\ge15$} Now $m\ge14$. Let $\chi(y)=\bigl|\frac{\sin(my)}{m\sin y}\bigr|$. This function has the period $\pi$. We claim that
\begin{equation}\label{S:chi}
 \frac1\pi\int_0^\pi\chi(y)^{2j}\,dy\le\frac1{m\sqrt j}\qquad(j\ge1).
\end{equation}
For $j=1$ there is equality, and for $j=2$ the left side is $\frac{2m^2+1}{3m^3}$. Let $j\ge3$. By symmetry the left side is $\frac2{\pi m}\int_0^{m\pi/2}\chi(\frac vm)^{2j}dv$. For $0\le v\le\pi$ use the series for $\log\frac{\sin x}x$ from the proof of Lemma~\ref{S:lem:sinc}, at $x=v$ and $x=\frac vm$. It gives $\log\chi(\frac vm)=-\sum_lc_l(1-m^{-2l})v^{2l}\le-\frac16(1-m^{-2})v^2$. For $\pi\le v\le\frac{m\pi}2$ we have $\sin\frac vm\ge\frac{2v}{\pi m}$ and $\chi(\frac vm)\le\frac\pi{2v}$. So $m\sqrt j$ times the left side of~\eqref{S:chi} is at most
\[
 \Bigl(\frac3{\pi(1-m^{-2})}\Bigr)^{1/2}+\frac{2\sqrt j}{4^j(2j-1)}<0.980+0.011<1 .
\]

Let $\phi_h(x,y)=\EE\exp\bigl(i(x\sum_{j\in J}\eps_j+y\sum_{j\in J}j\eps_j)\bigr)$. This is the mean of $\prod_{j\in J}\cos(x+jy)$ over $J$. By the Cauchy--Schwarz inequality $|\phi_h|^2$ is at most the mean of $\prod_{j\in J}\cos^2(x+jy)$. By Maclaurin's inequality for elementary symmetric means
\[
 |\phi_h(x,y)|\le z^{h/2},\qquad z=\frac1m\sum_{l=1}^m\cos^2(x+ly)=\tfrac12\bigl(1\pm\chi(y)\cos(2x+(m+1)y)\bigr).
\]
For $p\ge1$ the mean of $z^p$ over $x\in[0,2\pi]$ is $2^{-p}\sum_{0\le j\le p/2}\binom p{2j}\binom{2j}j4^{-j}\chi(y)^{2j}$. We take the mean over $y$ and use~\eqref{S:chi}. With Fourier inversion this gives
\begin{equation}\label{S:pbound}
 p_{m,2p}(s,t)\le2^{-p}+\frac{C_p}m,\qquad C_p:=2^{-p}\sum_{1\le j\le p/2}\binom p{2j}\binom{2j}j\frac{4^{-j}}{\sqrt j} .
\end{equation}

\emph{Odd $r=2p+1$.} Since $m\ge r-1$,
\begin{equation}\label{S:oddr}
 \Psi_{m,r}\le r\Bigl(2^{-p}+\frac{C_p}{r-1}\Bigr).
\end{equation}

\emph{Even $r=2p+2$, the sum over $t$.} Let $\eta>0$, let $w$ be the least even integer with $w\ge\eta m$, and let $L$ be the least even integer with $L\ge m+1+w$. The convolution of the indicators of two intervals of $L$ and of $w$ integers, divided by $w$, is $1$ on $L-w+1\ge m+2$ consecutive integers. If the intervals are chosen suitably, it is a majorant of the indicator of $0\le t\le m+1$. The absolute value of its Fourier transform is $\sigma=|\sigma_L\sigma_w|/w$ with $\sigma_l(y)=\sin\frac{ly}2/\sin\frac y2$. So
$\sum_{t=0}^{m+1}p_{m,2p+1}(1,t)$ is at most the mean of $|\phi_{2p+1}(x,y)|\,\sigma(y)$ over $x,y\in[0,2\pi]$. Here $|\phi_{2p+1}|\le z^{p+1/2}\le\frac12(z^p+z^{p+1})$. The mean of $\sigma_l^2$ is $l$. So the mean of $\sigma$ is at most $\sqrt{L/w}$. For even $l$ we have $|\sigma_l(y)|\le l\,|\cos\frac y2|$ and $|\sigma_l(y+\pi)|\le l\,|\sin\frac y2|$, because $\sum_{\nu<l}e^{i\nu y}=(1+e^{iy})\sum_{\nu<l/2}e^{2i\nu y}$. Hence $\sigma(y)+\sigma(y+\pi)\le L$, and by~\eqref{S:chi} the mean of $\chi^{2j}\sigma$ over $[0,2\pi]$ is at most $\frac L{2m\sqrt j}$ for $j\ge1$. Since $L\le m+4+\eta m$ and $\frac Lw\le1+\frac{m+2}{\eta m}$, we get with $m\ge r-1$
\begin{equation}\label{S:evenr}
 r\sum_{t=0}^{m+1}p_{m,r-1}(1,t)\le r\biggl[\frac{C_p+C_{p+1}}4\Bigl(1+\frac4{r-1}+\eta\Bigr)+\frac34\,2^{-p}\Bigl(1+\frac1\eta\Bigl(1+\frac2{r-1}\Bigr)\Bigr)^{1/2}\biggr].
\end{equation}

\emph{Even $r$, the term with $b_q$.} For $1\le q\le2r$ use~\eqref{S:pbound}, $m=r-1+q$ and $\frac{\sqrt q}{r-1+q}\le\frac1{2\sqrt{r-1}}$. For $q>2r$ use $p_{m,r}(0,0)\le\binom r{r/2}2^{-r}/q$ as above. So
\begin{equation}\label{S:lastterm}
 b_q\,p_{m,r}(0,0)\le\max\Bigl\{\sqrt{2r}\,2^{-r/2}+\frac{C_{r/2}}{2\sqrt{r-1}},\ \frac{\binom r{r/2}2^{-r}}{\sqrt{2r}}\Bigr\}.
\end{equation}

\step{$15\le r\le40$} The bounds~\eqref{S:oddr}, \eqref{S:evenr} and~\eqref{S:lastterm}, with $\eta=\frac1{10}$ for $r\le18$ and $\eta=\frac1{20}$ for $r>18$, are at most $u_r$. The program \texttt{group\_bounds.py} checks this in rational arithmetic, with square roots rounded upwards.

\step{$r\ge41$} By~\eqref{S:cj} we have $\binom{2j}j4^{-j}\le(3j+1)^{-1/2}$, and $(j-1)(11j+4)\ge0$ says that $(j(3j+1))^{-1/2}\le\frac3{2(2j+1)}$. Moreover $2^{-p}\sum_{j\ge0}\binom p{2j}\frac1{2j+1}=\frac1{p+1}$, as one sees by integrating $\frac12((1+x)^p+(1-x)^p)$ over $[0,1]$. Hence
\begin{equation}\label{S:Cp}
 C_p\le\frac3{2(p+1)} .
\end{equation}
For odd $r$, \eqref{S:oddr} gives $\Psi_{m,r}\le r\,2^{-(r-1)/2}+\frac{3r}{r^2-1}$. This decreases in $r$ and is less than $0.09$ at $r=41$. For even $r\ge42$ take $\eta=\frac1{50}$. By~\eqref{S:Cp} both $C_p$ and $C_{p+1}$ are at most $\frac3r$. So the right side of~\eqref{S:evenr} is at most $\frac32\bigl(1+\frac4{41}+\frac1{50}\bigr)+0.001<1.678$, and that of~\eqref{S:lastterm} is less than $0.02$.
\end{proof}

\begin{slemma}\label{S:lem:Gamma}
Let $\Gamma_R=\sum_{r=1}^R\frac{1-u_r}r$. Then $\Gamma_1=\Gamma_2=0$, and $\Gamma_R\ge\Gamma_4=\frac5{24}$ for all $R\ge3$.
\end{slemma}

\begin{proof}
For $R\le20$ this is arithmetic (\texttt{group\_bounds.py}). The smallest value for $5\le R\le20$ is $\Gamma_6=0.219$, and $\Gamma_3=\frac13$. For odd $r\ge21$ the terms $r$ and $r+1$ add at least $\frac{0.84}r-\frac{0.75}{r+1}>0$, and the first of them is positive. So $\Gamma_R\ge\Gamma_{20}$ for $R>20$.
\end{proof}

\begin{proof}[Proof of Proposition~\textup{\ref{S:prop:groups}}]
Let first the magnitudes be generic. We show by induction on $k=|B|$ that $\Delta(B)\ge\Gamma_{r(B)}$ for every nonempty $B$. For $k=1$ both sides are $0$. Let $k\ge2$ and $r=r(B)$.

Let $r\ge2$. If we remove an element that is not leading, $r(B)$ does not change. If we remove a leading one, it becomes $r-1$. By~\eqref{S:rec}, induction and the last lemmas
\[
 k\,\Delta(B)\ge(k-r)\Gamma_r+r\,\Gamma_{r-1}+1-F(B)=k\,\Gamma_r-(1-u_r)+1-F(B)\ge k\,\Gamma_r .
\]
Let $r=1$. Then $F(B)\le1$, all $\Gamma_{r(B\setminus\{i\})}$ are nonnegative, and $\Gamma_1=0$. So $\Delta(B)\ge0=\Gamma_1$.

For the set of all magnitudes this gives $2\,\EE S\le H_K-1-\Gamma_{|G_1|}$, and $\Gamma_K\ge\frac5{24}$ if there is only one group and $K\ge3$. For other magnitudes with (G) take generic ones close to them. They also satisfy (G). As in Section~\ref{S:sec:kicks}, the bound carries over, because every passage survives a small perturbation.
\end{proof}

\subsection*{Roots}

\begin{proof}[Proof of Proposition~\textup{\ref{S:prop:grouproots}}]
Let $K=n+1$. We condition on the magnitudes $|a_j|$ up to their order. This preserves the invariance. If all are $0$, then $N_n^*=0$. Otherwise let $g_0,\dots,g_n$ be iid, symmetric and independent of $a$, with $|g_j|$ uniform on $[1,1+\frac1{4K^2}]$, and let $a^t=a+tg$ with $t>0$. The law of $a^t$ has the same invariance, and its magnitudes are generic almost surely. For small $t$ they satisfy (G). Indeed the nonzero magnitudes move by at most $2t$, and the coefficients that were $0$ form an additional smallest group with the reference number $t$ and $\sum_j\bigl||tg_j|/t-1\bigr|\le\frac1{4K}$. So $\EE S(a^t)\le\frac12(H_K-1)$ for small $t$ by Proposition~\ref{S:prop:groups}, and Lemma~\ref{S:lem:atoms} gives $\EE N_n^*\le2(H_K-1)$.
\end{proof}

\begin{proof}[Proof of Proposition~\textup{\ref{S:prop:groupcor}}]
Let $K=n+1$. (b) There is one group, and the left side of~\eqref{S:G} is $0$. (c) Put the magnitudes that belong to the same $\lambda_i$ into one group, with the reference number $\lambda_i$. For points the left side of~\eqref{S:G} is at most $\frac{K-1}\Lambda<\frac1{2K}$. For intervals each magnitude contributes at most $\max(\eta,\frac{1+\eta}\Lambda)$, and $K$ times this is at most $\frac{9/8}{8K}<\frac1{2K}$.

(a) For the first two statements see Proposition~\ref{S:prop:signs}. Let $n\ge2$. There is one group and no coefficient is $0$. So the last proof works with the second bound of Proposition~\ref{S:prop:groups} and gives $\EE N_n^*\le2(H_K-1)-\frac5{12}$.
\end{proof}

\step{Remark} Let $B$ be one group of $k=6$ or $k=10$ generic magnitudes. Then $t$ is odd in the proof of Lemma~\ref{S:lem:walk}, so $t=0$ and $st=k$ do not occur, and all estimates there are equalities. So $F(B)=\Psi_{k-1,k}$, which is $\frac98$ for $k=6$ and $\frac{35}{32}$ for $k=10$. Such single terms exceed $1$, and other terms compensate for them.

\section{Gaussian coefficients}\label{S:sec:gauss}

For $n\ge3$ the result of this section also follows from a bound of Luo~\cite{Luo1}. We give a short self-contained proof.

\begin{proof}[Proof of Theorem~\ref{S:thm:B}\textup{(ii)}]
Let $K=n+1$. The case $n\le2$ is contained in part~(i), and no computer is needed for it. Let $K\ge4$. By symmetry the intervals $(0,1)$, $(1,\infty)$, $(-1,0)$ and $(-\infty,-1)$ contain equally many roots on average, and almost surely all real roots are simple and different from $0,\pm1$. Substitute $x=e^{-t}$ in $(0,1)$. We may assume that the coefficients have variance $1$. Then $P_n(e^{-t})$, $t>0$, is a centred Gaussian process with covariance $\EE P_n(e^{-t})P_n(e^{-t'})=Z\bigl(\frac{t+t'}2\bigr)$, where $Z(t)=\sum_{j=0}^ne^{-2tj}$. By the Kac--Rice formula its zeros have the density $\frac1\pi\sqrt{v(t)}$, where $v=\frac14(\log Z)''$. Let $\mu(t)$ be the mean of $j\in\{0,\dots,n\}$ under the weights $e^{-2tj}/Z(t)$. Then $(\log Z)'=-2\mu$ and $\mu'=-2v$, and $v(t)$ is the variance of $j$ under these weights. So $\EE N_n=\frac4\pi\int_0^\infty\sqrt v\,dt$.

As $t\to\infty$, $Z\to1$ and $t\mu\to0$. Hence
\[
 \int_0^\infty tv(t)\,dt=\frac12\int_0^\infty\mu(t)\,dt=\frac14\log Z(0)=\frac14\log K .
\]
Split the integral of $\sqrt v$ at $\frac1{3K}$ and at $6$. On $(0,\frac1{3K})$ we have $\sqrt v\le\frac n2\le\frac K2$, which contributes at most $\frac16$. On $(\frac1{3K},6)$ the Cauchy--Schwarz inequality for $\sqrt{tv}\cdot t^{-1/2}$ gives at most $\frac12\sqrt{\log K\,\log(18K)}$. For $t>6$, $Z\ge1$ gives $\sqrt v\le\bigl(\sum_jj^2e^{-2tj}\bigr)^{1/2}\le\sum_jje^{-tj}$, whose integral over $(6,\infty)$ is $\sum_{j=1}^ne^{-6j}<\frac16$. So
\[
 \EE N_n\le G(K):=\frac4\pi\Bigl(\frac13+\frac12\sqrt{\log K\,\log(18K)}\Bigr).
\]
Now $G(4)<1.975<\frac{13}6=2(H_4-1)$. With $\lambda=\log K$ we get
\[
 \frac{dG}{d\lambda}=\frac4\pi\cdot\frac{2\lambda+\log18}{4\sqrt{\lambda(\lambda+\log18)}} .
\]
The square of the second factor is $\frac1{16}\bigl(4+\frac{(\log18)^2}{\lambda(\lambda+\log18)}\bigr)$. So the derivative decreases in $\lambda$, and it is less than $0.75$ at $\lambda=\log4$. Hence $G(K+1)-G(K)<0.75\log(1+\frac1K)<\frac{0.75}K<\frac2{K+1}$ for $K\ge4$, and $\frac2{K+1}$ is the increment of $2(H_K-1)$. The bound follows by induction.
\end{proof}

\section{Hull edges and the lower limit}\label{S:sec:hull}

This section proves Theorems~\ref{S:thm:C}, \ref{S:thm:D} and~\ref{S:thm:E}. It does not use the earlier sections, except for the symmetries in the proof of Proposition~\ref{S:prop:KR}, and its letters have their own meanings. Constants may depend on the law in this section, and we say on what they depend where it matters. Put $H_0=0$ and note that $H_r\le1+\log(1+r)$ for $r\ge0$.

\step{Notation} Let $Y,Y_0,Y_1,\dots$ be iid real random variables and $T(u)=\PP(Y>u)$. We assume that $T(u)>0$ for all $u$, so $Y$ is not bounded above. For $z<b$ put
\[
 U_b(z)=\int_z^bT(w)\,dw,\qquad V_b(z)=\int_z^bT(w)^2\,dw .
\]
Both are positive. A segment of the hull that contains further points counts as one edge.

\subsection*{The main estimate}

For Theorem~\ref{S:thm:D} we need a thinning. Let $0<p\le1$. Each index $j\in\{0,\dots,n\}$ is \emph{retained} with probability $p$, independently of everything else, and we take the hull of the retained points $(j,Y_j)$. For Theorem~\ref{S:thm:C} let $p=1$.

A \emph{positive edge} is an edge with positive slope. Let $i<j$ be the indices of its endpoints, $u=Y_i<v=Y_j$, $d=j-i$, and let $\lambda(x)=z+sx$ be the line through it, with slope $s=\frac{v-u}d$ and intercept $z=u-is$. This line is increasing, and $\lambda(l)\ge Y_l$ for all retained $l$. So $Y_i$ and $Y_j$ are \emph{strict records}, that is, larger than all retained heights before them. Different positive edges have different left endpoints and different right endpoints.

\begin{slemma}\label{S:lem:hullmain}
Let $\theta=T(u_*)<1$ and $u_*<a\le b$. Consider the positive edges with $i\ge1$, $u>u_*$, $v\le a$ and $\lambda(n)\ge b$.
\begin{enumerate}\setlength\itemsep{1pt}
\item[\textup{(a)}] The mean number of them with $z<u_*$ is at most $2(1-\theta)^{-2}$.
\item[\textup{(b)}] If $a<b$, the mean number of them with $z\ge u_*$ is at most $\dfrac{(1-\theta)^{-2}}4\,\log\dfrac{V_b(u_*)}{V_b(a)}$.
\end{enumerate}
\end{slemma}

\begin{proof}
Fix $i$, $d$ and the values $u<v$ such that $u>u_*$, $v\le a$ and $\lambda(n)\ge b$. Other values contribute nothing. If these belong to a positive edge, then $i$ and $j=i+d$ are retained and all other retained points lie on or below $\lambda$. This has probability
\[
 p^2\prod_{l\ne i,j}\bigl(1-pT(\lambda(l))\bigr)\le p^2(1-\theta)^{-2}\exp\Bigl(-p\sum_{l=0}^nT(\lambda(l))\Bigr).
\]
Here we inserted the two factors $1-pT(u)$ and $1-pT(v)$, which are at least $1-\theta$, and used $1-x\le e^{-x}$. The function $T\circ\lambda$ is nonincreasing, $\lambda(n)\ge b$ and $z<u\le b$. So $\sum_{l=0}^nT(\lambda(l))\ge\int_0^nT(z+sx)\,dx\ge\frac1sU_b(z)$.

\emph{Sum over $i$.} Let $g(z)=\exp(-pU_b(z)/s)$. This is a nondecreasing function of $z<b$. With $u$, $v$ and $d$ fixed, the intercepts $z=u-is$, $i=1,2,\dots$, form a grid of mesh $s$, and $g(z)\le\frac1s\int_z^{z+s}g$. The intervals $[z,z+s]$ have disjoint interiors and lie below $u$. Hence
\[
 \sum_{i\ge1:\,z\ge u_*}g(z)\le\frac1s\int_{u_*}^ug,\qquad\sum_{i\ge1:\,z<u_*}g(z)\le\frac1s\int_{-\infty}^{u_*}g+g(u_*).
\]
In the second sum the largest grid point below $u_*$ is estimated by $g(u_*)$, and the intervals of the others lie below $u_*$.

\emph{Sum over $d$.} We have $\sum_{d\ge1}d\,e^{-dx}=\frac1{4\sinh^2(x/2)}\le\frac1{x^2}$ and $\sum_{d\ge1}e^{-dx}\le\frac1x$ for $x>0$. We use this with $x=\frac{pU_b(z)}{v-u}$, since $\frac{U_b(z)}s=\frac{d\,U_b(z)}{v-u}$ and $\frac1s=\frac d{v-u}$. This gives
\[
 \sum_{d\ge1}p^2\,\frac1s\,e^{-dx}\le\frac{p^2}{v-u}\cdot\frac{(v-u)^2}{p^2U_b(z)^2}=\frac{v-u}{U_b(z)^2},
\]
and $\sum_{d\ge1}p^2e^{-dx}\le\frac{p\,(v-u)}{U_b(u_*)}$ for the term with $g(u_*)$. Let $Y'$ be an independent copy of $Y$, and
\[
 \mu(z)=\EE\bigl[(Y'-Y)^+\,\one\{Y>\max(z,u_*),\ Y'\le a\}\bigr].
\]
Now take the mean over $u=Y$ and $v=Y'$ and use $p\le1$. So the mean numbers in (b) and (a) are at most $(1-\theta)^{-2}$ times
\begin{equation}\label{S:hullsum}
 \int_{u_*}^a\frac{\mu(z)}{U_b(z)^2}\,dz\qquad\text{and}\qquad\int_{-\infty}^{u_*}\frac{\mu(u_*)}{U_b(z)^2}\,dz+\frac{\mu(u_*)}{U_b(u_*)} .
\end{equation}
For $u_*\le z<a\le b$ we have
\begin{equation}\label{S:hullmu}
 \mu(z)\le\int_z^b\PP(z<Y\le w<Y')\,dw=\int_z^b\bigl(T(z)-T(w)\bigr)T(w)\,dw=T(z)U_b(z)-V_b(z).
\end{equation}

(b) By~\eqref{S:hullmu} and with $T,U,V$ for the values at $z$, the integrand is at most
\[
 \frac TU-\frac V{U^2}=\frac{T^2}{4V}-\Bigl(\frac T{2\sqrt V}-\frac{\sqrt V}U\Bigr)^2\le\frac{T^2}{4V}=-\frac14\,\frac d{dz}\log V_b(z)
\]
for almost every $z$. The function $V_b$ is Lipschitz and positive on $[u_*,a]$. Integrate from $u_*$ to $a$.

(a) Put $W=U_b(u_*)$. By~\eqref{S:hullmu}, $\mu(u_*)\le\theta W$, and $U_b(z)\ge W+(u_*-z)\theta$ for $z<u_*$. So the integral in~\eqref{S:hullsum} is at most $\theta W\int_0^\infty(W+r\theta)^{-2}dr=1$, and the last term is at most $\theta\le1$.
\end{proof}

\begin{slemma}[The other edges]\label{S:lem:hullrest}
Let $u_*$ be such that $0<\theta=T(u_*)<1$, and let $a$ and $b$ be real. In the thinned sample
\begin{enumerate}\setlength\itemsep{1pt}
\item[\textup{(a)}] at most one positive edge has $i=0$,
\item[\textup{(b)}] the mean number of positive edges with $u\le u_*$ is at most $\frac1\theta$,
\item[\textup{(c)}] the mean number of positive edges with $v>a$ is at most $1+\log(1+\EE B)$, where $B$ is the number of retained points above the height $a$,
\item[\textup{(d)}] the mean number of positive edges with $\lambda(n)<b$ is at most $np_0$, where $p_0$ is the probability that no retained point has a height of at least $b$.
\end{enumerate}
\end{slemma}

\begin{proof}
(a) is clear. (b) The left endpoint is a strict record of height at most $u_*$. So it comes before the earliest retained point that is higher than $u_*$. The mean number of retained points before that one is at most $\frac{1-\theta}\theta$. (c) The right endpoint is a strict record, also among the retained points above $a$. Given the indices of these points, their heights are iid, and the $r$-th of them is a strict record among them with probability at most $\frac1r$. So the mean number is at most $\EE H_B\le1+\EE\log(1+B)$, and Jensen's inequality applies. (d) If $Y_l\ge b$ for some retained $l$, then $\lambda(n)\ge\lambda(l)\ge b$ for each positive edge. There are never more than $n$ edges.
\end{proof}

\subsection*{Proof of Theorem~\ref{S:thm:C}}

Let $p=1$, and let $L_n^+$ be the number of positive edges. The map $j\mapsto n-j$ exchanges edges with positive and negative slope and preserves the law of the sample. At most one edge is horizontal. So $\EE L_n\le2\,\EE L_n^++1$.

Fix $u_*$ with $\theta=T(u_*)<1$. For $k\ge1$ let $b_k=\inf\{u:T(u)\le2^{-k}\}$. Then
\[
 T(b_k)\le2^{-k},\qquad\PP(Y\ge b_k)\ge2^{-k},\qquad T(w)>2^{-k}\text{ for }w<b_k,
\]
and $b_k\to\infty$, because $T>0$. For all $k$ with $b_k>u_*$ let
\[
 W_k=\int_{u_*}^{b_k}T^2,\qquad D_k=W_{k+1}-W_k=\int_{b_k}^{b_{k+1}}T^2\ge\tfrac14\,4^{-k}(b_{k+1}-b_k).
\]
Hence $\sum_k4^kD_k=\infty$.

\step{Good $k$} We claim that for infinitely many $k$
\begin{equation}\label{S:goodk}
 D_k\ge4^{-k}k^{-2}\,W_{k+1}.
\end{equation}
Otherwise $W_{k+1}(1-4^{-k}k^{-2})\le W_k$ for all large $k$, and the sequence $W_k$ is bounded. But then $4^kD_k\le k^{-2}W_{k+1}$ for all large $k$, and $\sum4^kD_k$ converges, a contradiction. If~\eqref{S:goodk} holds, then $D_k>0$ and so $b_k<b_{k+1}$.

\step{The degrees} For a $k$ with~\eqref{S:goodk} let $n=n(k)=k^22^{k+1}$, $a=b_k$ and $b=b_{k+1}$. We apply Lemma~\ref{S:lem:hullrest}. The parts (a) and (b) contribute at most $1+\frac1\theta$. In part (c) $\EE B\le(n+1)2^{-k}\le2k^2+1$, so it contributes $O(\log k)$. In part (d) $p_0\le(1-2^{-k-1})^n\le e^{-k^2}$, so it contributes at most $ne^{-k^2}\to0$. All other positive edges satisfy the conditions of Lemma~\ref{S:lem:hullmain}. Here $V_b(u_*)=W_{k+1}$ and $V_b(a)=D_k$. So their mean number is at most
\[
 (1-\theta)^{-2}\Bigl(2+\frac14\log\frac{W_{k+1}}{D_k}\Bigr)\le(1-\theta)^{-2}\Bigl(2+\frac{k\log2}2+\frac{\log k}2\Bigr).
\]
Since $\log n(k)=k\log2+O(\log k)$, we get $\EE L_n\le(1-\theta)^{-2}\log n+o(\log n)$ along these $n=n(k)$. So $\liminf\EE L_n/\log n\le(1-\theta)^{-2}$. Now let $u_*\to\infty$. Then $\theta\to0$.\qed

\subsection*{Two bounds for every degree}

\begin{slemma}\label{S:lem:crude}
Let $Y$ have a density $f$. For $s>0$ and $z\in\mathbb R$ put $u_l=z+ls$ and $\Lambda=\sum_{l=0}^nT(u_l)$. Let $c>0$ and $0<T(u_*)<1$. As $n\to\infty$,
\begin{equation}\label{S:crude}
 \sum_{i\ne j}\int_0^\infty\!\!\int_{\mathbb R}|i-j|\,f(u_i)f(u_j)\,e^{-c\Lambda}\,dz\,ds=O(\log n),
\end{equation}
and the same expression with $z$ restricted to $(-\infty,u_*)$ is $O(\log\log n)$. The implied constants depend on $c$, and in the second case also on the law and on $u_*$.
\end{slemma}

\begin{proof}
Let $p=1-e^{-c}$. The function $t\mapsto\log(1-pt)$ is concave on $[0,1]$ and vanishes at $0$. So $1-pt\ge(1-p)^t=e^{-ct}$, and $\prod_{l\ne i,j}(1-pT(u_l))\ge e^{-c\Lambda}$. Consider the sample that is thinned with this $p$. For $i<j$ the map $(z,s)\mapsto(u_i,u_j)$ has the Jacobian $|i-j|$, and $s>0$ says that $u_i<u_j$. So the mean number of positive edges in the thinned sample is
\begin{equation}\label{S:edgeint}
 p^2\sum_{i<j}\int_0^\infty\!\!\int_{\mathbb R}|i-j|f(u_i)f(u_j)\prod_{l\ne i,j}\bigl(1-pT(u_l)\bigr)\,dz\,ds,
\end{equation}
because almost surely no three points are on a line. The left side of~\eqref{S:crude} is therefore at most $2p^{-2}$ times this mean number. With the restriction the same holds for the positive edges with intercept $z<u_*$.

The number of positive edges is at most the number of strict records. Its mean is at most $H_{n+1}$. This proves~\eqref{S:crude}. For the second claim let $a=b=\inf\{u:T(u)\le\frac{(\log n)^2}n\}$. For large $n$ we have $b>u_*$, and $T(b)=\frac{(\log n)^2}n$, since $T$ is continuous. We use Lemma~\ref{S:lem:hullrest}. Its parts (a) and (b) give $O(1)$. In part (c) $\EE B\le2(\log n)^2$, and this gives $O(\log\log n)$. In part (d) $np_0\le n(1-pT(b))^n\le ne^{-p(\log n)^2}\to0$. The other edges with $z<u_*$ are counted by Lemma~\ref{S:lem:hullmain}(a), which gives $O(1)$.
\end{proof}

\subsection*{Proof of Theorem~\ref{S:thm:D}}

Let $\eps_l$ be the sign of $a_l$ and $Y_l=\log|a_l|$. The signs are fair and independent of the $Y_l$. By condition (ii) $f(u)\ge ce^{-\beta u}$ for all large $u$, with some $c>0$. So $Y$ is not bounded above, and Theorem~\ref{S:thm:C} applies to it. Let $n\ge2$ and $P(s)=\sum_{l=0}^n\eps_le^{Y_l-ls}$ for $s>0$. The zeros of $P$ correspond to the roots of $P_n$ in $(0,1)$ by $x=e^{-s}$. Let $Z_n$ be their number. By the symmetries used in the proof of Proposition~\ref{S:prop:KR}, $\EE N_n=4\,\EE Z_n$. The hull almost surely has no horizontal edge, so $\EE L_n=2\,\EE L_n^+$.

\step{Step 1: charging a zero to its largest term} Almost surely at each zero of $P$ exactly one of the terms has the largest absolute value. Indeed two given terms $i$ and $j$ have the same absolute value for at most one $s$. This $s$ depends only on $Y_i$ and $Y_j$, and since $n\ge2$ there is a third coefficient, which has a density. So $P(s)\ne0$ almost surely. Let $j$ be the index of the largest term at a zero $s$, and let $e^z$ be its absolute value. Since $P(s)=0$,
\begin{equation}\label{S:charge}
 |P'(s)|=\Bigl|\sum_l(j-l)\eps_le^{Y_l-ls}\Bigr|\le\sum_{i\ne j}|i-j|\,e^{Y_i-is}.
\end{equation}
Fix an index $i$ and all $\eps_l,Y_l$ with $l\ne i$. On the open set where the sum does not vanish let
\[
 \varphi_i(s)=is+\log\Bigl|\sum_{l\ne i}\eps_le^{Y_l-ls}\Bigr| .
\]
The zeros of $P$ are the solutions of $\varphi_i(s)=Y_i$ at which $\eps_i$ has the sign opposite to that of the sum. At such a point $|\varphi_i'(s)|=|P'(s)|/e^{Y_i-is}$. By Sard's theorem the set of critical values of $\varphi_i$ has measure zero. As $Y_i$ has a density and is independent of $\varphi_i$, all zeros of $P$ are almost surely simple. So~\eqref{S:charge} gives
\begin{equation}\label{S:chargeone}
 1\le\sum_{i\ne j}\frac{|i-j|}{|\varphi_i'(s)|}\qquad\text{at each zero }s,\text{ where }j=j(s).
\end{equation}
For measurable $h\ge0$ the area formula says that
\begin{equation}\label{S:area}
 \int_{\mathbb R}f(y)\sum_{s:\,\varphi_i(s)=y,\ \varphi_i'(s)\ne0}\frac{h(s)}{|\varphi_i'(s)|}\,dy\le\int f(\varphi_i(s))\,h(s)\,ds .
\end{equation}
Fix also $j\ne i$. We take for $h(s)$ the indicator that the $j$-th term is at least as large as all others when $Y_i=\varphi_i(s)$. In the mean over $Y_j$ substitute $Y_j=z+js=u_j$, where $u_l=z+ls$. For $l\ne i,j$ let
\[
 B_l=e^{Y_l-u_l},\qquad R=\eps_j\sum_{l\ne i,j}\eps_lB_l .
\]
The $l$-th term has the absolute value $e^zB_l$. The $i$-th term must have the absolute value $e^z|1+R|$, that is, $\varphi_i(s)=u_i+\log|1+R|$. For each $s$ exactly one of the two values of $\eps_i$ is right, and this gives a factor $\frac12$. So \eqref{S:chargeone} and~\eqref{S:area} yield
\begin{equation}\label{S:Zint}
 \EE Z_n\le\frac12\sum_{i\ne j}\int_0^\infty\!\!\int_{\mathbb R}|i-j|\,f(u_j)\,
 \EE\Bigl[f\bigl(u_i+\log|1+R|\bigr)\one\{|1+R|\le1\}\prod_{l\ne i,j}\one\{B_l\le1\}\Bigr]dz\,ds .
\end{equation}

\step{Step 2: the factor $\frac12$ from the other terms} Let $F_l=1-T(u_l)=\PP(B_l\le1)$ and $J=\{0,\dots,n\}\setminus\{i,j\}$. This set is not empty. We claim that the mean in~\eqref{S:Zint} is at most
\begin{equation}\label{S:half2}
 f(u_i)\Bigl[\frac12\prod_{l\in J}F_l+C_\beta\sum_{l\in J}f(u_l)\prod_{r\in J\setminus\{l\}}F_r\Bigr],
\end{equation}
where $C_\beta$ depends only on $\beta$. Condition (ii) says that $f(u+\log t)\le t^{-\beta}f(u)$ for all $u$ and $0<t\le1$. So the mean is at most $f(u_i)$ times
\[
 \EE\Bigl[|1+R|^{-\beta}\,\one\{-2\le R\le0\}\prod_{l\in J}\one\{B_l\le1\}\Bigr].
\]
Moreover, $B_l$ has on $(0,1]$ the density $\frac1bf(u_l+\log b)\le f(u_l)\,b^{-1-\beta}$.

\emph{The part $-\frac12\le R\le0$.} By convexity $|1+R|^{-\beta}\le1+2|R|\le1+2\sum_lB_l$. Given the $B_l$, the law of $R$ is symmetric, and almost surely it has no atom at $0$. So the term $1$ contributes at most $\frac12\prod F_l$. The term $B_l$ contributes at most $2f(u_l)\int_0^1b^{-\beta}db\,\prod_{r\ne l}F_r$.

\emph{The part $-2\le R<-\frac12$.} Here we use $1\le2|R|\le2\sum_lB_l$. Fix $l$ and all variables except $B_l$. Then $1+R=\gamma\pm B_l$ with some real $\gamma$. By $xy\le\frac12(x^2+y^2)$ the term with $B_l$ contributes at most $2\prod_{r\ne l}F_r$ times
\[
 f(u_l)\int_0^1b^{-\beta}|\gamma\pm b|^{-\beta}\,\one\{|\gamma\pm b|\le1\}\,db
 \le\frac{f(u_l)}2\Bigl(\int_0^1b^{-2\beta}db+\int_{-1}^1|x|^{-2\beta}dx\Bigr)=\frac{3f(u_l)}{2(1-2\beta)} .
\]
Here $\beta<\frac12$ is needed. This proves~\eqref{S:half2}.

\step{Step 3: the main term} The part of~\eqref{S:half2} with the factor $\frac12$ contributes to~\eqref{S:Zint}
\[
 \frac14\sum_{i\ne j}\int_0^\infty\!\!\int_{\mathbb R}|i-j|\,f(u_i)f(u_j)\prod_{l\ne i,j}F_l\,dz\,ds=\frac12\,\EE L_n^+
\]
by~\eqref{S:edgeint} with $p=1$. Each edge occurs twice in the sum over $i\ne j$.

\step{Step 4: the error term} Condition (ii) gives $T(u)=\int_0^\infty f(u+r)\,dr\ge f(u)\int_0^\infty e^{-\beta r}dr=\frac{f(u)}\beta$. So $f\le\beta T\le T$. For real $u_*$ with $0<T(u_*)<1$ let $\eta(u_*)=\sup_{u\ge u_*}\frac{f(u)}{T(u)}$. By condition (i) it tends to $0$ as $u_*\to\infty$. In the products in~\eqref{S:half2} with one factor omitted, three of the indices $0,\dots,n$ are missing. So they are at most $e^{3-\Lambda}$ with $\Lambda=\sum_{l=0}^nT(u_l)$. As $s>0$, we have $u_l\ge z$ for all $l$. So the sum over $l$ in~\eqref{S:half2} is at most
\[
 e^3\eta(u_*)\,\Lambda e^{-\Lambda}\le e^3\eta(u_*)\,e^{-\Lambda/2}\quad\text{for }z\ge u_*,\qquad\text{and at most}\quad e^3e^{-\Lambda/2}\quad\text{for }z<u_* .
\]
By Lemma~\ref{S:lem:crude} with $c=\frac12$ the error term contributes to~\eqref{S:Zint} at most $C'_\beta\,\eta(u_*)\log n+O(\log\log n)$, where $C'_\beta$ does not depend on $u_*$. Let $n\to\infty$ and then $u_*\to\infty$. So the contribution is $o(\log n)$, and
\[
 \EE N_n=4\,\EE Z_n\le2\,\EE L_n^++o(\log n)=\EE L_n+o(\log n).
\]
The last claim of Theorem~\ref{S:thm:D} follows from Theorem~\ref{S:thm:C}.\qed

\step{An example} Let $Y=(E+c)^2$ with $E$ standard exponential and $c\ge2$. For $u>c^2$ we have $T(u)=e^{c-\sqrt u}$ and $f(u)=\frac{e^{c-\sqrt u}}{2\sqrt u}$, and $f=0$ below $c^2$. So $\frac fT=\frac1{2\sqrt u}\to0$, and $-\frac{f'}f=\frac1{2\sqrt u}+\frac1{2u}\le\frac38$. The conditions hold with $\beta=\frac38$.

\subsection*{Few edges give few real roots}

The rest of this section proves Theorem~\ref{S:thm:E}. The following lemma has no probability in it. It says that $P$ has at most two real roots per hull edge if all other points lie far below the lines through the edges.

\begin{slemma}\label{S:lem:gap}
Let $m\ge1$, let $a_0,\dots,a_m$ be real and different from $0$, and $c_l=\log|a_l|$. Let $0=w_0<w_1<\dots<w_\nu=m$ be integers. Suppose that for each pair $(i,j)=(w_{r-1},w_r)$ the line $\lambda$ through $(i,c_i)$ and $(j,c_j)$ satisfies
\begin{equation}\label{S:gap}
 \lambda(l)-c_l\ge8m\qquad\text{for all }l\in\{0,\dots,m\}\setminus\{i,j\}.
\end{equation}
Then $P(x)=\sum_la_lx^l$ has at most $2\nu$ real roots, counted with multiplicity.
\end{slemma}

\begin{proof}
Let $\lambda_r$ be the line that belongs to $(w_{r-1},w_r)$, and let $-y_r$ be its slope. Then $\lambda_r(l)+ly_r$ does not depend on $l$. By~\eqref{S:gap} the numbers $c_l+ly_r$ are equal for $l=w_{r-1}$ and $l=w_r$, and smaller by at least $8m$ for all other $l$. For $r<\nu$ take $l=w_{r+1}$. This gives $c_{w_{r+1}}+w_{r+1}y_r<c_{w_r}+w_ry_r$, which says that $y_r<y_{r+1}$. So $y_1<\dots<y_\nu$. Put $y_0=-\infty$ and $y_{\nu+1}=\infty$. As $a_0\ne0$, every real root is $\pm e^y$ with real $y$.

\emph{No roots away from the $y_r$.} Let $|y-y_r|>2$ for $1\le r\le\nu$. Then there is an $r\in\{0,\dots,\nu\}$ with $y_r+2<y<y_{r+1}-2$. Let $w=w_r$. If $l>w$, then $r<\nu$, and $c_l+ly_{r+1}\le c_w+wy_{r+1}$. So
\[
 c_l+ly\le c_w+wy-(l-w)(y_{r+1}-y)\le c_w+wy-2(l-w).
\]
If $l<w$, then $r\ge1$, and in the same way $c_l+ly\le c_w+wy-2(w-l)$. So all other terms of $P(\pm e^y)$ add up to less than $2\sum_{s\ge1}e^{-2s}=\frac2{e^2-1}<1$ times the absolute value of the term with index $w$. Hence $P(\pm e^y)\ne0$.

\emph{At most one root of each sign near $y_r$.} Let $i=w_{r-1}$, $j=w_r$, $d=j-i$ and $y=y_r+t$ with $|t|\le2$. Fix the sign of $x=\pm e^y$. Divide $P(x)$ by the absolute value of its $i$-th term. The result is
\[
 Q(t)=\sigma+\tau e^{dt}+E(t),\qquad E(t)=\sum_{l\ne i,j}\pm e^{-g_l+(l-i)t},
\]
with $\sigma,\tau\in\{1,-1\}$ and $g_l=\lambda_r(l)-c_l\ge8m$. Since $|l-i|\le m$, we have $|E|\le me^{2m-8m}<1$ and $|E'|\le m^2e^{-6m}$. If $\sigma=\tau$, then $|Q|\ge1-|E|>0$. If $\sigma=-\tau$, then
\[
 \tau Q'(t)\ge d\,e^{-2d}-m^2e^{-6m}\ge me^{-2m}-m^2e^{-6m}>0,
\]
because $se^{-2s}$ decreases for $s\ge\frac12$ and $d\le m$. So $Q$ has at most one zero in $[-2,2]$, and it is simple.

Together there are at most $\nu$ positive and at most $\nu$ negative roots, and all are simple.
\end{proof}

\subsection*{The law}

We recall the law from the proof of Theorem~\ref{thm:S}. Let $e_0=0$ and $e_{k+1}=2(k+1)e_k+1$. For $k\ge0$ let
\begin{equation}\label{S:law}
 q_k=2^{-e_k},\quad n_k=2^{(k+1)e_k},\quad M_k=(n_k+2)^5,\quad h_k=\sum_{i=1}^k(n_i+2)^2e^{M_i}.
\end{equation}
Then $q_{k+1}=\frac1{2n_k^2}$. Let $X$ be uniform on $[-1,1]$. The law is that of $\varphi(X)$, where
\[
 \varphi(x)=\sgn(x)\exp\bigl(h_k-e^{M_k|x|}\bigr)\qquad\text{for }q_{k+1}<|x|\le q_k,\quad k=0,1,2,\dots,
\]
and $\varphi(0)=0$. Let $a_l=\varphi(X_l)$ with $X_0,X_1,\dots$ independent and uniform on $[-1,1]$. We say that the index $l$ is in \emph{block} $k$ if $q_{k+1}<|X_l|\le q_k$. Section~\ref{sec:proof} and Theorem~\ref{thm:upper} show that $\EE N_n/\log n$ tends to $2$ along the degrees $n=n_k$. There block $k$ is well visible, and block $k+1$ is absent with a probability that tends to one. Now we look at larger degrees, at which block $k+1$ is present with only few indices. They lie so high that they alone decide the hull, except for its two ends.

\step{The degrees} Fix $k\ge1$ and let
\[
 m=\Bigl\lceil\frac{4\log n_k}{q_{k+1}}\Bigr\rceil=\bigl\lceil8n_k^2\log n_k\bigr\rceil,\qquad q=q_{k+1},\quad M=M_{k+1},\quad h=h_{k+1},\quad A=(n_{k+1}+2)^2e^M .
\]
So $h=h_k+A$. We have $n_k\ge n_1=4$, hence $m\ge178$. Since $\log n_k\le n_k-1$ and $n_{k+1}=q_{k+1}^{-(k+2)}\ge(2n_k^2)^3$,
\begin{equation}\label{S:msize}
 n_k\le m\le8n_k^3,\qquad n_{k+1}\ge8n_k^6\ge m .
\end{equation}

\step{The good event} Let $G$ be the event that the following three conditions hold.
\begin{enumerate}\setlength\itemsep{1pt}
\item[(G1)] At least one $l\in\{0,\dots,m\}$ satisfies $|X_l|\le q_{k+1}$.
\item[(G2)] No $l\in\{0,\dots,m\}$ satisfies $|X_l|\le q_{k+2}$.
\item[(G3)] Any two of $|X_0|,\dots,|X_m|$ differ by at least $m^{-4}$.
\end{enumerate}
The numbers $|X_l|$ are uniform on $[0,1]$. So (G1) fails with probability $(1-q)^{m+1}\le e^{-qm}\le n_k^{-4}$. By~\eqref{S:msize}, (G2) fails with probability at most $(m+1)q_{k+2}=\frac{m+1}{2n_{k+1}^2}\le\frac m{64n_k^{12}}$. Two given numbers $|X_l|$ differ by less than $m^{-4}$ with probability at most $2m^{-4}$. So (G3) fails with probability at most $m(m+1)m^{-4}\le2m^{-2}$. With~\eqref{S:msize} we get
\begin{equation}\label{S:bad}
 m\,\PP(G^c)\le\frac m{n_k^4}+\frac{m^2}{64n_k^{12}}+\frac2m\le\frac8{n_k}+\frac1{n_k^6}+\frac2{n_k}\le\frac{11}{n_k} .
\end{equation}

\step{The heights on $G$} Let $J$ be the set of all $l\in\{0,\dots,m\}$ with $|X_l|\le q$. On $G$ it is not empty, and all its elements are in block $k+1$. The other indices are in the blocks $0,\dots,k$. Let $c_l=\log|a_l|$. For $l\in J$ write $c_l=h-D_l$. Then
\begin{equation}\label{S:DJ}
 D_l=e^{M|X_l|}\in[1,e^M]\quad(l\in J),\qquad D_l\ge\varrho\,D_i\ \text{ if }D_l>D_i\quad(i,l\in J),\qquad\varrho:=e^{m+2}\ge16m^2 .
\end{equation}
The second claim follows from (G3), because $Mm^{-4}\ge(m+2)^5m^{-4}\ge m+2$ by~\eqref{S:msize}. The last inequality holds since $m\ge178$.

Let $l\notin J$ be in block $i\le k$. Then $c_l\le h_i\le h_k$. If $i\ge1$, then $c_l\ge h_i-e^{M_i}\ge0$, and if $i=0$, then $c_l\ge-e^{M_0}=-e^{243}$. So
\begin{equation}\label{S:lowh}
 -e^{243}\le c_l\le h_k=h-A\qquad(l\notin J).
\end{equation}
Both $e^{243}$ and $h_k$ are at most $e^M$. Indeed $k\le n_k$ gives $h_k\le k(n_k+2)^2e^{M_k}\le(n_k+2)^3e^{M_k}\le e^{2M_k}$, and by~\eqref{S:msize} $M=(n_{k+1}+2)^5\ge(8n_k^6+2)^5\ge2(n_k+2)^5=2M_k\ge2\cdot6^5>243$.

\step{The vertices} On $G$ let $V$ be the set of all $i\in J$ for which $D_i$ is the smallest of the numbers $D_l$ with $l\in J$, $l\ge i$, or the smallest of those with $l\in J$, $l\le i$. Let $t$ be the place of the minimum of $D$ on $J$. The elements of $V$ to the right of $t$ are of the former kind, those to the left are of the latter kind, and $t$ is of both kinds. Further, $V$ contains $\min J$ and $\max J$. Let
\[
 V\cup\{0,m\}=\{w_0<w_1<\dots<w_\nu\}.
\]
Then $w_0=0$, $w_\nu=m$ and $\nu\le|V|+1$. If $0\in J$, then $0=\min J\in V$, and similarly for $m$. So the pairs $(w_{r-1},w_r)$ are the pairs of neighbours in $V$, which we call \emph{inner} pairs, the pair $(0,\min J)$ if $0\notin J$, and the pair $(\max J,m)$ if $m\notin J$.

\begin{slemma}\label{S:lem:gapcheck}
On $G$ all these pairs satisfy~\eqref{S:gap}. Hence $N_m\le2\nu\le2|V|+2$ on $G$.
\end{slemma}

\begin{proof}
The reflection $l\mapsto m-l$ preserves~\eqref{S:DJ}, \eqref{S:lowh} and the definition of $V$. So it suffices to consider inner pairs $(i,j)$ with $t\le i$ and the pair $(0,\min J)$. Let $g_l=\lambda(l)-c_l$.

\emph{Inner pairs with $t\le i<j$.} Here $D_j$ is the minimum of $D$ on $J\cap(i,m]$, and $D_j>D_i$. So $D_j\ge\varrho D_i\ge\varrho$ by~\eqref{S:DJ}. The line is $\lambda(l)=h-D_i-(l-i)y$ with
\[
 y=\frac{D_j-D_i}{j-i},\qquad\Bigl(1-\frac1\varrho\Bigr)\frac{D_j}m\le y\le D_j .
\]
\begin{itemize}\setlength\itemsep{1pt}
\item If $l\in J$, $l>i$, $l\ne j$, then $D_l>D_j$, so $D_l\ge\varrho D_j$ and $g_l=D_l-D_i-(l-i)y\ge(\varrho-1-m)D_j\ge8m$.
\item If $l\in J$, $l<i$, then $g_l=D_l-D_i+(i-l)y\ge y-D_i\ge\bigl(\frac1m-\frac2\varrho\bigr)D_j\ge\frac\varrho m-2\ge16m-2\ge8m$.
\item If $l\notin J$, then $c_l\le h-A\le h-(m+2)^2e^M$ by~\eqref{S:lowh} and~\eqref{S:msize}. Since $D_i$ and $y$ are at most $D_j\le e^M$, we get $g_l\ge(m+2)^2e^M-D_i-my\ge\bigl((m+2)^2-1-m\bigr)e^M\ge8m$.
\end{itemize}

\emph{The pair $(0,j)$ with $j=\min J>0$.} Here $c_j\ge h-e^M$ and $c_0\le h-A$. So the slope $s$ of the line satisfies
\[
 s=\frac{c_j-c_0}j\ge\frac{A-e^M}m\ge\frac{(m+2)^2-1}m\,e^M\ge(m+4)\,e^M .
\]
\begin{itemize}\setlength\itemsep{1pt}
\item If $0<l<j$, then $l\notin J$. By~\eqref{S:lowh}, $g_l=c_0+ls-c_l\ge s-e^{243}-h_k\ge(m+2)e^M\ge8m$.
\item If $l>j$ and $l\in J$, then $g_l=c_j-c_l+(l-j)s\ge-D_j+s\ge(m+3)e^M\ge8m$.
\item If $l>j$ and $l\notin J$, then $c_j\ge h-e^M\ge h-A\ge c_l$, and $g_l\ge s\ge8m$.
\end{itemize}
So~\eqref{S:gap} holds, and Lemma~\ref{S:lem:gap} gives $N_m\le2\nu$.
\end{proof}

\step{Proof of Theorem~\ref{S:thm:E}} On $G$ the numbers $D_l=e^{M|X_l|}$, $l\in J$, are different and in the same order as the $|X_l|$. So $V$ is the set of all $i\in J$ for which $|X_i|$ is the smallest of the $|X_l|$ with $l\in J$, $l\ge i$, or of those with $l\in J$, $l\le i$. We take this as the definition of $V$ everywhere, with $V=\emptyset$ if $J=\emptyset$. Ties have probability $0$. Given $J$, the numbers $|X_l|$, $l\in J$, are iid and uniform on $[0,q]$. The $r$-th element of $J$ from the right is a place of the former kind with probability $\frac1r$, and the $r$-th from the left is a place of the latter kind with probability $\frac1r$. So $\EE(|V|\mid J)\le2H_{|J|}$. Moreover, $\EE|J|=(m+1)q\le4\log n_k+2q\le4\log n_k+1$. Since $a_m\ne0$ almost surely, $N_m\le m$. By Lemma~\ref{S:lem:gapcheck}, \eqref{S:bad} and Jensen's inequality
\begin{align*}
 \EE N_m&\le m\,\PP(G^c)+2\,\EE|V|+2\le\frac{11}{n_k}+4\bigl(1+\log(1+\EE|J|)\bigr)+2\\
 &\le9+4\log(4\log n_k+2).
\end{align*}
Here $m=m_k\ge n_k$, so $\log m_k\ge\log n_k\to\infty$. Hence $\EE N_{m_k}/\log m_k\to0$ as $k\to\infty$.\qed

\section{Evidence for the exact bound}\label{S:sec:evidence}

This section and the next one contain the numbers behind the remarks in Section~\ref{sec:evidence}. The computations in this section are evidence only. No proof uses them. Except where this is said, they were not repeated for this supplement.
\begin{itemize}\setlength\itemsep{2pt}
\item \emph{Kicks.} Averages over all orders and signs were computed for about $400\,000$ sets of magnitudes with $K=8$ kicks, $100\,000$ with $K=9$, $15\,000$ with $K=10$ and $900$ with $K=11$. The sets came from random starts and annealing. The signs of the sums were found in double precision. The bound of Conjecture~\ref{conj:K} was reached but never exceeded. For sets $B$ of eight magnitudes the largest value of $F(B)$ was $1.054$. For $K=10,16,25,40,64$, with $19$ kinds of magnitudes and $200\,000$ samples each, and for $K=1001$ with a few choices, orders and signs were sampled. One apparent violation in an earlier search came from rounding, with magnitudes near $e^{10^{15}}$.
\item \emph{Roots.} Real roots were counted by Sturm chains and averaged over all orders and signs for $140$ sets of magnitudes in degree $7$ and for about $455\,000$ sets in the degrees $4$ to $6$, which are now covered by Theorem~\ref{S:thm:B}(i). The chains were computed in floating point, and again in exact integers where a coefficient was close to $0$. The bound of the Chad conjecture (Conjecture~\ref{conj:R}) was never exceeded. In degrees $2$ to $5$ it was reached, in exact arithmetic.
\item \emph{Degree two.} Put the magnitudes $1,10,11$ in random order with fair signs. Exactly $8$ of the $48$ arrangements give a quadratic without real roots, namely those with $\pm1$ in the middle and equal signs outside. So the value $\frac56$ of Section~\ref{sec:intro} is attained by random orders and signs. This was checked again.
\end{itemize}
A finite search can miss a small set of bad magnitudes, and there is little evidence for large $n$.

\section{What fails}\label{S:sec:fails}

The values in the first two paragraphs are exact. They were computed again with \texttt{check\_numbers.py} and \texttt{insertion\_brute.py}. The magnitudes used are generic in the sense of Section~\ref{S:sec:kicks}.

\step{Term by term} In Proposition~\ref{S:prop:incr} the $k$-th kick adds $\avF_k/(2k)$, and its share of the bound is $\frac1{2k}$. For the six nearly equal magnitudes $10^{10}+16^i$, $0\le i\le5$, we have $F(B)=\frac98$, so the sixth kick exceeds its share. But $F=0$ for all three-element subsets by Lemma~\ref{S:lem:three}. So $\delta_3(B)=1$, and this deficit pays for the excess, as in Section~\ref{S:sec:seven}. The total is $\EE S=\frac{49}{96}$, below the bound $\frac{29}{40}$. For ten nearly equal magnitudes $F(B)=\frac{35}{32}$, by the remark at the end of Section~\ref{S:sec:groups}.

\step{One magnitude at a time} One could hope that adding the smallest or the largest magnitude to a set of $k-1$ magnitudes increases $\EE S$ by at most $\frac1{2k}$. Both fail for $k=4,5,6$. Let $u,x,y,z$ be $3000001$, $6000016$, $8000256$, $11004096$, so their ratios are close to those of $3,6,8,11$. By Lemma~\ref{S:lem:three} $F(\{x,y,z\})=0$, so $\EE S=\frac14$ for these three magnitudes. Adding the smaller magnitude $u$ raises $\EE S$ to $\frac{43}{96}$. Adding the very large magnitude $10^{12}$ instead raises it to $\frac{13}{32}$. The increases are $\frac{19}{96}$ and $\frac5{32}$, and both exceed $\frac18$. The totals stay below the bound $\frac{13}{24}$.

For $k=5$ and $k=6$ the same happens if one or two very large magnitudes are present from the start (\texttt{insertion\_brute.py}).

\step{Multiplicity at zero} For laws with an atom at $0$ the root $0$ must not be counted with multiplicity. For instance, let $n=40$ and let the coefficients be iid with $\PP(a_j=0)=\frac{39}{41}$. Then the mean multiplicity of the root $0$ (with the value $0$ if $P_n\equiv0$) is $\sum_{r=1}^{40}(\frac{39}{41})^r-40(\frac{39}{41})^{41}>11.7$, and $2(H_{41}-1)<6.7$. The next section gives a correct version.

\section{Laws with atoms}\label{S:app:atoms}

Let the law of $(a_0,\dots,a_n)$ be invariant under all permutations of the coordinates and under all changes of sign of single coordinates. This includes iid coefficients with any symmetric law. Let $N_n^*$ count the real roots outside $\{-1,0,1\}$ with multiplicity, plus each of $-1,0,1$ that is a root once. Put $N_n^*=0$ if $P_n\equiv0$.

\begin{slemma}\label{S:lem:atoms}
Let $g_0,\dots,g_n$ be iid with a symmetric law without atoms, independent of $a=(a_0,\dots,a_n)$. For $t>0$ let $a^t=a+tg$, and let $S(a)$ be the number of passages for the kicks $a_0,\dots,a_n$. If $\EE S(a^t)\le c$ for all small $t>0$, then $\EE N_n^*\le4c$ and
\begin{equation}\label{S:atoms}
 \EE\bigl[S(a)\one\{a\ne0\}\bigr]+\tfrac12\PP(P_n(0)=0,\ P_n\not\equiv0)+\tfrac12\PP(P_n(1)=0,\ P_n\not\equiv0)\le c .
\end{equation}
\end{slemma}

\begin{proof}
Write $X_k(a)$ for the position~\eqref{S:pos} at time $k$. Fix $a\ne0$ and $g$ with $g_0\ne0$ and $\sum g_i\ne0$. Since $X_k(a)$ is a linear function of $k$ for $k\ge n$, there is a $k_0\ge n+1$ such that the sign of $X_k(a)$ is the same for all $k\ge k_0$. So all $S(a)$ sign changes occur among the $X_k(a)$ with $k\le k_0$. Not all of these are $0$, because $a\ne0$. For small $t$ the nonzero ones among them keep their sign.
\begin{itemize}\setlength\itemsep{1pt}
\item If $a_0=0$, then $X_1(a^t)=tg_0$ has the sign of $g_0$. This is a fair sign independent of $a$, and it comes before the nonzero $X_k(a)$.
\item If $P_n(1)=0$, then the final velocity of $a^t$ is $t\sum g_i$. So $X_k(a^t)$ has the sign of $\sum g_i$ for all large $k$. This is also a fair sign independent of $a$, and it comes after the $X_k(a)$ with $k\le k_0$.
\end{itemize}
Each of the two signs differs from its neighbour with conditional probability $\frac12$ given $a$, and then there is one more passage. Fatou's lemma for $t\to0$ gives~\eqref{S:atoms}.
As in the proof of Proposition~\ref{S:prop:KR}, for each of the four intervals the expectation of the number of roots in it, multiplied by $\one\{P_n\not\equiv0\}$, is at most $\EE[S(a)\one\{a\ne0\}]$. The points $1$ and $-1$ are roots with equal probability. So
\[
 \EE N_n^*\le4\,\EE\bigl[S(a)\one\{a\ne0\}\bigr]+\PP(P_n(0)=0,\,P_n\not\equiv0)+2\,\PP(P_n(1)=0,\,P_n\not\equiv0)\le4c.\qedhere
\]
\end{proof}

\begin{sproposition}\label{S:prop:atoms}
Let $K=n+1$ and suppose that $\EE S\le c$ for random kicks with any $K$ generic magnitudes. Then $\EE N_n^*\le4c$. In particular the bounds of Theorem~\textup{\ref{S:thm:A}} and of Theorem~\textup{\ref{S:thm:B}(i)} hold for $N_n^*$ and all these laws.
\end{sproposition}

\begin{proof}
Let $g_0,\dots,g_n$ be standard Gaussian. The law of $a^t$ has the same invariance as that of $a$, and its magnitudes are generic almost surely. So $\EE S(a^t)\le c$, and Lemma~\ref{S:lem:atoms} applies.
\end{proof}

\section{One or two negative kicks: the statements}\label{N:sec:statements}

This section and the next nine treat a finer form of Conjecture~\ref{conj:K}, in which the number of negative kicks is fixed. They can be read alone. Outside them only the statements on equality in Section~\ref{L:sec:lev} use them. Their notation is their own. The number of kicks is $M$ (elsewhere $K$ or $n+1$), the number of passages is $N$ (elsewhere $S$), and $S$ is the final velocity. The first kick comes at time $0$.

\step{The model} Let $a_1,\dots,a_M$ be positive numbers, the \emph{magnitudes}. Some of them may be equal. Kick $i$ is $v_i=a_i$ or $v_i=-a_i$, and accordingly it is called positive or negative. A particle rests at the point $0$ of a line. The kicks come one after the other at times $\tau_i$, the first at time $0$, and kick $i$ changes the velocity by $v_i$. After the last kick the particle slides on for ever. Its position at time $t$ is
\[
 x(t)=\sum_i v_i\,(t-\tau_i)^+ ,\qquad y^+=\max(y,0).
\]
A \emph{passage} is a change of side. The number $N$ of passages is the largest $r$ for which there are times $t_0<t_1<\dots<t_r$ with $x(t_{k-1})\,x(t_k)<0$ for $k=1,\dots,r$. So it does not count if the particle touches $0$ or stays there for a while.

The order of the kicks is always uniformly random. Exactly $s$ kicks are negative, and the set of these kicks is uniformly random and independent of the order. The \emph{gaps} are the $M-1$ differences between successive kick times. We say that the kicks come at \emph{unit-spaced times} if all gaps are~$1$, that is, at the times $0,1,\dots,M-1$. We write $H_M=1+\frac12+\dots+\frac1M$.

\begin{stheorem}\label{N:thm:one}
Let $M\ge2$, and let exactly one kick be negative. Let the gaps be positive random numbers, independent of the order and of the choice of the negative kick, and let $(g_1,\dots,g_{M-1})$ and $(g_{M-1},\dots,g_1)$ have the same law. Then
\[
 \EE N\le\frac2M\Bigl(\frac12+\frac13+\dots+\frac1M\Bigr).
\]
\end{stheorem}

This includes unit-spaced times.

\begin{stheorem}\label{N:thm:two}
Let $M\ge3$, let exactly two kicks be negative, and let the times be unit-spaced. Then
\[
 \EE N\le\frac{4(M-2)}{M(M-1)}\Bigl(\frac12+\frac13+\dots+\frac1M\Bigr).
\]
\end{stheorem}

The proof of Theorem~\ref{N:thm:two} is computer-assisted. Section~\ref{S:sec:programs} lists the programs. If all kicks change their signs, $x$ becomes $-x$ and $N$ stays the same. So the two bounds hold as well if exactly $M-1$, respectively $M-2$, kicks are negative.

\begin{conjecture}\label{N:conj:s}
Let $M\ge2$ and $0\le s\le M$, let exactly $s$ kicks be negative, and let the times be unit-spaced. Then
\[
 \EE N\le\frac{2s(M-s)}{M(M-1)}\Bigl(\frac12+\frac13+\dots+\frac1M\Bigr).
\]
\end{conjecture}

Theorems~\ref{N:thm:one} and~\ref{N:thm:two} are the cases $s=1$ and $s=2$. The case $s=0$ is trivial. For $M=6,7$ and $3\le s\le M-3$ the method of Section~\ref{N:sec:base} applies too, but these cases are not proved here. For $M\ge8$ and $3\le s\le M-3$ the conjecture is open. The next three propositions say that the bound cannot be lowered, how the conjecture is related to the Chad conjecture, and that for $s=2$ unit gaps cannot be replaced by more general gaps as in Theorem~\ref{N:thm:one}. They are proved in Section~\ref{N:sec:props}.

\begin{sproposition}\label{N:prop:equal}
Let the times be unit-spaced, let the magnitudes be different, and let each magnitude be larger than $M$ times the sum of all smaller ones. Then there is equality in Conjecture~\ref{N:conj:s} for every $s$. In particular there is equality in Theorems~\ref{N:thm:one} and~\ref{N:thm:two}.
\end{sproposition}

\begin{sproposition}\label{N:prop:average}
If Conjecture~\ref{N:conj:s} holds for some $M$ and all $s$, then for this $M$, unit-spaced times and independent fair signs of the kicks
\begin{equation}\label{N:eq:kick}
 \EE N\le\frac12\Bigl(\frac12+\frac13+\dots+\frac1M\Bigr).
\end{equation}
\end{sproposition}

This is Conjecture~\ref{conj:K} for $M=n+1$ kicks. By Proposition~\ref{prop:KR} it implies the Chad conjecture for the degree $n$. So Conjecture~\ref{N:conj:s} is a refinement of both.

\begin{sproposition}\label{N:prop:gaps}
Let the magnitudes be $115,112,100,99$, let exactly two kicks be negative, and let the gaps be $1,100,100$ in uniformly random order, independent of the kicks. Then $\EE N=\frac{41}{54}$. This is larger than $\frac{13}{18}$, the bound of Theorem~\ref{N:thm:two} for $M=4$.
\end{sproposition}

We found no earlier statement of these results, but we have not searched for them as widely as for the results on real roots.

\section{One negative kick}\label{N:sec:one}

In this section the order and the gaps are arbitrary, kick $i$ is the only negative one, and
\[
 T_i=\sum_j a_j-2a_i
\]
is the final velocity. Let $\mathrm{Neg}_i$ be the event that $x(t)<0$ for some $t$. The \emph{reversed} experiment has the kicks in the opposite order and the gaps in the opposite order.

\begin{slemma}\label{N:lem:one}
\begin{enumerate}
\item[\textup{(i)}] $N=\one[\mathrm{Neg}_i]\,\bigl(\one[\text{kick $i$ is not the first}]+\one[T_i>0]\bigr)$.
\item[\textup{(ii)}] If $\mathrm{Neg}_i$ holds, then $a_i$ is larger than each magnitude that comes before kick $i$.
\item[\textup{(iii)}] If $T_i\ge0$, then $\mathrm{Neg}_i$ cannot hold both for the given and for the reversed experiment.
\end{enumerate}
\end{slemma}

\begin{proof}
Up to time $\tau_i$ all kicks are positive, so $x\ge0$ there, and $x>0$ on $(0,\tau_i]$ if kick $i$ is not the first. After $\tau_i$ the velocity never decreases, so $x$ is convex on $[\tau_i,\infty)$. Hence $\{x<0\}$ is empty or an interval.

(i) If $\mathrm{Neg}_i$ fails, $N=0$. Let it hold. If kick $i$ is not the first, there is a passage from $x>0$ to $x<0$. If it is the first, $x$ is never positive before it is negative. If $T_i>0$, then $x$ is positive at the end, and there is one passage from $x<0$ to $x>0$. If $T_i\le0$, then the velocity is at most $0$ at all times after $\tau_i$, so $x$ stays negative once it is negative. There are no other passages.

(ii) Let $\mathrm{Neg}_i$ hold and let kick $i$ not be the first. Since $x(\tau_i)>0$ and $x$ is convex on $[\tau_i,\infty)$, the velocity just after $\tau_i$ is negative. This velocity is the sum of the magnitudes before kick $i$ minus $a_i$.

(iii) For all real $t$ put
\[
 F(t)=\sum_j v_j(t-\tau_j)^+,\qquad G(t)=\sum_jv_j(\tau_j-t)^+ ,\qquad F(t)-G(t)=\sum_jv_j(t-\tau_j).
\]
Then $F=x$, and $G$ is, after a reflection of time, the path of the reversed experiment. The function $F-G$ is nondecreasing because $\sum_jv_j=T_i\ge0$. Suppose that $F(t)<0$ for some $t$. Then $t>\tau_i$, and $G(t)\ge0$ because only positive kicks come after $\tau_i$. So $(F-G)(\tau_i)\le(F-G)(t)<0$. In the same way $G(t)<0$ for some $t$ implies $t<\tau_i$, $F(t)\ge0$ and $(F-G)(\tau_i)\ge(F-G)(t)>0$. Both cannot happen.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{N:thm:one}]
Let $\EE_i$ and $\PP_i$ refer to the case that kick $i$ is the negative one. We have to show that
\begin{equation}\label{N:eq:sumone}
 \sum_i\EE_iN\le2(H_M-1).
\end{equation}
Kick $i$ is the first with probability $\frac1M$, and then $\mathrm{Neg}_i$ holds. So by Lemma~\ref{N:lem:one}(i)
\begin{equation}\label{N:eq:EiN}
 \EE_iN=(1+\one[T_i>0])\,\PP_i(\mathrm{Neg}_i)-\tfrac1M .
\end{equation}
Number the kicks such that $a_1\ge a_2\ge\dots\ge a_M$. If $\mathrm{Neg}_i$ holds, then by Lemma~\ref{N:lem:one}(ii) kick $i$ comes before the kicks $1,\dots,i-1$. So $\PP_i(\mathrm{Neg}_i)\le\frac1i$. If $T_i\ge0$, then also $\PP_i(\mathrm{Neg}_i)\le\frac12$ by Lemma~\ref{N:lem:one}(iii), since the reversed experiment has the same law.

Suppose first that $T_i>0$ for all $i\ge2$. If $T_1\le0$, then $\EE_1N\le1-\frac1M$ by~\eqref{N:eq:EiN}. If $T_1>0$, then $\EE_1N\le2\cdot\frac12-\frac1M$, which is the same. For $i\ge2$ we have $\EE_iN\le\frac2i-\frac1M$. The sum of these bounds is $2(H_M-1)+1-M\cdot\frac1M=2(H_M-1)$.

Now let $T_i\le0$ for some $i\ge2$. Then $T_1\le0$ too, and the sum of $T_1\le0$ and $T_i\le0$ gives $\sum_ja_j\le a_1+a_i$. So $M=2$. By~\eqref{N:eq:EiN} the left side of~\eqref{N:eq:sumone} is at most $2(1-\frac12)=1=2(H_2-1)$.
\end{proof}

\section{Equality, the mean over \texorpdfstring{$s$}{s}, and other gaps}\label{N:sec:props}

\begin{proof}[Proof of Proposition~\ref{N:prop:equal}]
Let $1\le n\le M$. At time $n$ the first $n$ kicks have come, and $x(n)$ is the sum of these kicks with the weights $n,n-1,\dots,1$. The largest of them has weight at least $1$. All weights are at most $M$, so $x(n)$ has the sign of the largest of the first $n$ kicks and is not $0$. Between successive integer times $x$ is linear. After time $M$ the velocity and the position have the sign of the largest kick. Hence $N$ is the number of sign changes in the sequence $x(1),\dots,x(M)$. Call the $n$-th kick a record if it is larger in magnitude than all kicks before it. Then $N$ is the number of $n\ge2$ for which the $n$-th kick is a record and has not the sign of the previous record. The $n$-th kick is a record with probability $\frac1n$. The signs are independent of the order, and two given kicks have different signs with probability $\frac{2s(M-s)}{M(M-1)}$. So $\EE N=\frac{2s(M-s)}{M(M-1)}\sum_{n=2}^M\frac1n$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{N:prop:average}]
With independent fair signs the number $s$ of negative kicks has the binomial law with parameters $M$ and $\frac12$. Given $s$, the set of the negative kicks is uniform. The mean of $s(M-s)$ is $\frac14M(M-1)$, because $s(M-s)$ is the number of ordered pairs (negative kick, positive kick). So the mean of the factor $\frac{2s(M-s)}{M(M-1)}$ is $\frac12$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{N:prop:gaps}]
There are $24$ orders of the kicks, $6$ choices of the negative kicks and $3$ different orders of the gaps. The program \texttt{check\_examples.py} adds up the number of passages over all cases in integer arithmetic. The bound for $M=4$ is $\frac{8}{12}(\frac12+\frac13+\frac14)=\frac{13}{18}=\frac{39}{54}$.
\end{proof}

\section{Two negative kicks: one kick at a time}\label{N:sec:step}

From here on the times are unit-spaced.

\step{Generic lists} We call a list of magnitudes \emph{generic} if its members are linearly independent over the rational numbers. The lists that are not generic lie in countably many hyperplanes, so the generic lists are dense. For a fixed order and fixed signs $N$ is a lower semicontinuous function of the magnitudes, because $N\ge r$ means that finitely many strict inequalities hold for the positions at suitable times. So $\EE N$, a finite average, is lower semicontinuous too. An upper bound for $\EE N$ that holds for all generic lists therefore holds for all lists. \emph{In the rest of the proof all lists are generic.} Then a linear combination of the magnitudes with rational coefficients is $0$ only if all coefficients are $0$. So there are no ties in the comparisons below.

\step{The last kick} Let $B$ be a generic list of $M\ge1$ magnitudes, and let $f_s(B)$ be the mean of $N$ if exactly $s$ kicks are negative. For $M\ge2$ and $0\le s\le M$ let
\[
 \Delta_s(B)=\frac{2s(M-s)}{M(M-1)}(H_M-1)-f_s(B).
\]
For $M=1$ let $\Delta_s(B)=0$. Always $\Delta_0(B)=\Delta_M(B)=0$, and $\Delta_s(B)=\Delta_{M-s}(B)$. The aim is $\Delta_2(B)\ge0$.

Given the signs, let $S$ be the sum of all kicks. For $i\in B$ let $T_i=S-v_i$. Let $r_j$, $j\in B\setminus i$, be the numbers $1,\dots,M-1$ in uniformly random order, independent of the signs, and let
\[
 X_i=\sum_{j\in B\setminus i}r_jv_j .
\]
We call $r_j$ the \emph{age} of kick $j$. We say that $i$ is \emph{efficient} if $S$ and $T_i$ have opposite signs and $0<X_i/T_i<M$.

\begin{slemma}\label{N:lem:last}
Let $M\ge3$, $1\le s\le M-1$, and let $e_s(B)$ be the sum over $i\in B$ of the probability that $i$ is efficient. Then
\begin{equation}\label{N:eq:rec}
 M\,\Delta_s(B)=\sum_{i\in B}\Bigl(\frac sM\,\Delta_{s-1}(B\setminus i)+\frac{M-s}M\,\Delta_s(B\setminus i)\Bigr)+\frac{2s(M-s)}{M(M-1)}-e_s(B).
\end{equation}
\end{slemma}

\begin{proof}
Let kick $i$ be the last one. It comes at time $M-1$. The position at this time is $X_i$, where $r_j$ is the time since kick $j$. Compare the path with the path without the kick $i$. Both agree up to time $M-1$. After this time they are straight, with the velocities $S$ and $T_i$. So the difference of the two numbers of passages is
\[
 \one[X_iS<0]-\one[X_iT_i<0].
\]
It is $0$ if $S$ and $T_i$ have the same sign. Otherwise it is $\one[Y>0]-\one[Y<0]$ with $Y=X_i/T_i$. If each age $r$ is replaced by $M-r$, then $X_i$ becomes $MT_i-X_i$ and $Y$ becomes $M-Y$. This does not change the law of the ages. So we may replace $\one[Y>0]-\one[Y<0]$ by the mean of its values at $Y$ and at $M-Y$, which is $\one[0<Y<M]$. Hence the mean difference is the probability that $i$ is efficient.

Kick $i$ is the last with probability $\frac1M$, and it is negative with probability $\frac sM$, independently of the order. In this case $s-1$ of the other kicks are negative, and otherwise $s$. Therefore
\[
 M f_s(B)=\sum_i\Bigl(\frac sMf_{s-1}(B\setminus i)+\frac{M-s}Mf_s(B\setminus i)\Bigr)+e_s(B).
\]
Let $q_{M,s}=\frac{2s(M-s)}{M(M-1)}$. Then
\[
 \frac sM\,q_{M-1,s-1}+\frac{M-s}M\,q_{M-1,s}=\frac{2s(M-s)}{M(M-1)(M-2)}\bigl((s-1)+(M-1-s)\bigr)=q_{M,s}.
\]
The sum over $i$ of this identity, multiplied by $H_{M-1}-1$, and $Mq_{M,s}(H_M-1)=Mq_{M,s}(H_{M-1}-1)+q_{M,s}$ give~\eqref{N:eq:rec}.
\end{proof}

\step{The circle} Put the $M$ kicks on the places $1,\dots,M$ of a circle and read the places modulo $M$. Let $v_q$ be the kick at place $q$. We cut the circle at $q$: the kick $v_q$ is the last one, and the kick at place $q+r$ has age $r$ for $1\le r\le M-1$. Let
\[
 T_q=S-v_q,\qquad X_q=\sum_{r=1}^{M-1}r\,v_{q+r},\qquad X_q^*=\sum_{r=1}^{M-1}(M-r)\,v_{q+r}=MT_q-X_q .
\]
The second sum is the first one with reversed ages. We say that \emph{the cut at $q$ is efficient} if $X_q$ and $X^*_q$ both have the sign opposite to that of $S$. The sum of $X_q$ and $X_q^*$ is $MT_q$, so this is the same as to say that the kick at $q$ is efficient in the sense above. We also speak of the cut at a kick, or at its label. On a uniformly random circle the other kicks have uniformly random ages for each cut. So $e_s(B)$ is the mean number of efficient cuts on a uniformly random circle with $s$ negative kicks.

From $X_{q+1}=X_q-(S-v_q)+(M-1)v_q$ we get
\begin{equation}\label{N:eq:circle}
 X_{q+1}=X_q-S+Mv_q=(M-1)S-X_q^* .
\end{equation}

\begin{slemma}\label{N:lem:runs}
Let $S>0$, and let the cut at $q$ be efficient. Then $v_q>S$. If $0\le t\le M-2$ and the kicks at the places $q+1,\dots,q+t$ are positive, then $X_{q+t+1}>0$, and so the cut at $q+t+1$ is not efficient.

If exactly two kicks are negative, there are at most two efficient cuts. If $S>0$, they are at positive kicks. If $S<0$, they are at negative kicks.
\end{slemma}

\begin{proof}
From $X_q<0$ and $X_q^*<0$ we get $T_q<0$, that is $v_q>S$, and $X_{q+1}=(M-1)S-X_q^*>(M-1)S$. If $v_p>0$, then $X_{p+1}>X_p-S$ by~\eqref{N:eq:circle}. So $X_{q+t+1}>(M-1-t)S>0$. For $S<0$ the same argument with all signs changed shows that an efficient cut is at a negative kick. For $S>0$ the efficient cuts are at positive kicks, and between two of them there is a negative kick on each of the two arcs. So two negative kicks allow at most two.
\end{proof}

For labels $i\ne j$ let $\nn{ij}$ be the mean number of efficient cuts on a uniformly random circle if exactly $i$ and $j$ are negative. By Lemma~\ref{N:lem:runs} we have $\nn{ij}\le2$.

\begin{sproposition}\label{N:prop:key}
For every generic list of $M\ge6$ magnitudes
\begin{equation}\label{N:eq:key}
 \sum_{\{i,j\}}\nn{ij}\le2(M-2),
\end{equation}
where the sum is over all pairs of labels.
\end{sproposition}

\begin{sproposition}\label{N:prop:base}
$\Delta_2(B)\ge0$ for every generic list $B$ of $4$ or $5$ magnitudes.
\end{sproposition}

\begin{proof}[Proof of Theorem~\ref{N:thm:two} from Propositions~\ref{N:prop:key} and~\ref{N:prop:base}]
We show $\Delta_2(B)\ge0$ for generic $B$ by induction on $M$. For $M=3$ we have $\Delta_2(B)=\Delta_1(B)\ge0$ by Theorem~\ref{N:thm:one}. For $M=4,5$ use Proposition~\ref{N:prop:base}. Let $M\ge6$. The mean of $\nn{ij}$ over the $\frac12M(M-1)$ pairs is $e_2(B)$. So~\eqref{N:eq:key} says that $e_2(B)\le\frac{4(M-2)}{M(M-1)}$, which is the constant in~\eqref{N:eq:rec} for $s=2$. All $\Delta_1(B\setminus i)$ are nonnegative by Theorem~\ref{N:thm:one} and all $\Delta_2(B\setminus i)$ by induction. So $\Delta_2(B)\ge0$.
\end{proof}

It remains to prove the two propositions. Inequality~\eqref{N:eq:key} is not true for each single circle, only on average. The cases are these.
\begin{center}
\begin{tabular}{lll}
\toprule
number of kicks & magnitudes (notation of Section~\ref{N:sec:pairs}) & proof\\
\midrule
$4$, $5$ & all & computer, Section~\ref{N:sec:base}\\
$6$, $7$ & all & computer, Section~\ref{N:sec:base}\\
$8$ or more & $b>R$ & by hand, Section~\ref{N:sec:big}\\
$8$ to $17$ & $b<R$ & computer, Section~\ref{N:sec:finite}\\
$18$ or more & $b<R$ & by hand, Section~\ref{N:sec:many}\\
\bottomrule
\end{tabular}
\end{center}

\section{Bounds for one pair}\label{N:sec:pairs}

\step{Notation} In Sections~\ref{N:sec:pairs} to~\ref{N:sec:finite} we fix a generic list of $M\ge8$ magnitudes
\[
 a>b>c>d>e>\cdots .
\]
We use the same letter for a kick, its label and its magnitude. Let
\begin{itemize}\setlength\itemsep{0pt}
\item $D$ be the set of the $m=M-2$ labels other than $a,b$, and $W$ the set of the $\nu=M-5\ge3$ labels below $e$,
\item $u=a-b$,\quad $H=\sum_{w\in W}w$,\quad $G=e+H$,\quad $R=\sum_{j\in D}j=c+d+G$.
\end{itemize}
If exactly $i$ and $j$ are negative, we write $S(ij)$ for the sum of all kicks. So
\begin{equation}\label{N:eq:S}
 S(aj)=R-u-2j,\qquad S(bj)=R+u-2j\qquad(j\in D),\qquad S(ab)=R-a-b .
\end{equation}
If $M-1$ labels are given, their \emph{ages} $r_x$ are always the numbers $1,\dots,M-1$ in uniformly random order. For $i\ne j$ let $\hh ij$ be the probability that
\[
 X=\sum_{x\ne i,j}r_xx-r_ii\qquad\text{and}\qquad X^*=\sum_{x\ne i,j}(M-r_x)x-(M-r_i)i
\]
are both positive. Here $j$ has been removed, and $i$ is the only negative kick among the other $M-1$.

\begin{slemma}\label{N:lem:pair}
\begin{enumerate}
\item[\textup{(i)}] If $S(ij)<0$, then $\nn{ij}=\hh ij+\hh ji$.
\item[\textup{(ii)}] If $S(ij)>0$, then $\nn{ij}\le1+\min(\hh ij,\hh ji)$.
\item[\textup{(iii)}] If $S(ij)>0$, then the cut at $x$ can be efficient only if $x\ne i,j$ and $x>S(ij)$. If $\nn{ij}>1$, then at least two of the labels $x\ne i,j$ satisfy $x>S(ij)$.
\end{enumerate}
In particular $\nn{ij}\le1+\hh ij$ and $\nn{ij}\le1+\hh ji$ in all cases.
\end{slemma}

\begin{proof}
(i) By Lemma~\ref{N:lem:runs} only the cuts at $i$ and at $j$ can be efficient. The cut at $j$ is efficient if $X$ and $X^*$ are positive, and this has probability $\hh ij$.

(ii) There are at most two efficient cuts, so $\nn{ij}$ is at most $1$ plus the probability that there are two. Let there be two. They are at positive kicks, and one of them lies on each of the two arcs between $i$ and $j$. Let $q$ be the place of $j$. Going backwards from $q$ to the nearest efficient cut one meets only positive kicks, so $X_q>0$ by Lemma~\ref{N:lem:runs}. Let $q+t$, $t\ge1$, be the place of the next efficient cut after $q$. The kicks between are positive, so by~\eqref{N:eq:circle} we have $0>X_{q+t}\ge X_{q+1}-(t-1)S$. Hence $X_{q+1}<(M-1)S$, and this says $X_q^*>0$. So $X_q$ and $X_q^*$ are both positive, which has probability $\hh ij$. The same holds for the place of $i$.

(iii) The first claim is $v_q>S$ in Lemma~\ref{N:lem:runs}. If $\nn{ij}>1$, two efficient cuts are possible, and they are at different kicks. For the last sentence note that $\hh ji\le1$.
\end{proof}

If $S(ij)<0$, all labels $x\ne i,j$ satisfy $x>S(ij)$. So for every pair
\begin{equation}\label{N:eq:two}
 \nn{ij}>1\quad\Longrightarrow\quad\text{the second largest label $x\ne i,j$ satisfies }x>S(ij).
\end{equation}

\begin{slemma}[Insertion]\label{N:lem:insert}
Let $v_x$ be signed kicks with $K$ labels, and let their ages $r_x$ be $1,\dots,K$ in uniformly random order. Let $i$ be one of the labels, $v_i=-i<0$. Let $\delta>0$ and $\lambda\ge0$. Suppose that $i+v_x\ge\delta$ for all labels $x\ne i$ with at most one exception, and that $i+v_x\ge\delta-\lambda$ and $i+v_x>0$ for the exception. Then for each open interval $I$ of length $\Lambda>0$
\[
 \PP\Bigl(\sum_xr_xv_x\in I\Bigr)\le\frac1K\Bigl\lceil\frac{\Lambda+\lambda}\delta\Bigr\rceil .
\]
\end{slemma}

\begin{proof}
Fix the relative order of the other labels and insert $i$. There are $K$ equally likely ages for $i$. If the age of $i$ goes up by one, $i$ changes places with a label $x$ whose age goes down by one, and the sum falls by $i+v_x>0$. So the ages of $i$ for which the sum lies in $I$ are successive numbers. Let there be $k\ge1$ of them. Between the first and the last the sum falls by at least $(k-1)\delta-\lambda$, and by less than $\Lambda$. So $k-1<(\Lambda+\lambda)/\delta$, and $k$ is at most this number rounded up.
\end{proof}

We use this in two ways. Let first $j$ be removed and $i$ be the only negative kick among the others, as in the definition of $\hh ij$. The sum of the others is $T=S(ij)+j$, and $X^*=MT-X$. So $\hh ij$ is $0$ for $T<0$, and otherwise it is the probability that $X$ lies in $(0,MT)$. If all labels other than $i,j$ are at least $y\ge0$, Lemma~\ref{N:lem:insert} with $\delta=i+y$ and $\lambda=0$ gives
\begin{equation}\label{N:eq:h}
 \hh ij\le\frac1{M-1}\Bigl\lceil\frac{M\,(S(ij)+j)^+}{i+y}\Bigr\rceil .
\end{equation}
Secondly, let $i>j$ be the two negative kicks, let $S(ij)>0$, and consider the cut at $x>S(ij)$. It is efficient if $X_x$ lies in the interval $(M(S(ij)-x),0)$. The only exception in Lemma~\ref{N:lem:insert} is $j$, with $i+v_j=i-j$. So with $\delta=i$ and $\lambda=j$
\begin{equation}\label{N:eq:cut}
 \PP(\text{the cut at $x$ is efficient})\le\frac1{M-1}\Bigl\lceil\frac{M(x-S(ij))+j}{i}\Bigr\rceil .
\end{equation}

\begin{slemma}\label{N:lem:support}
Let $\alpha$ be the number of $j\in D$ with $2j>R-a$ and $\beta$ the number of $j\in D$ with $2j>R-b$. Let $\gamma=1$ if $2(c+d)>R+b$, and $\gamma=0$ otherwise. Let $j\in D$.
\begin{enumerate}
\item[\textup{(i)}] If $\nn{aj}>0$, then $2j>R-a$. If $\nn{bj}>0$, then $2j>R-b$.
\item[\textup{(ii)}] If $i,j\in D$ and $\nn{ij}>0$, then $\{i,j\}=\{c,d\}$ and $\gamma=1$.
\item[\textup{(iii)}] If $\gamma=1$, then $\beta=2$.
\end{enumerate}
So $\nn{ij}>0$ for at most $1+\alpha+\beta+\gamma$ pairs.
\end{slemma}

\begin{proof}
Let $\nn{ij}>0$, and let $z$ be the largest label other than $i,j$. We claim that $i+j$ is larger than the sum of all labels except $i,j,z$. If $S(ij)<0$, this is clear. If $S(ij)>0$, it follows from $z>S(ij)$, which holds by Lemma~\ref{N:lem:pair}(iii).

For the pair $aj$ this says $a+j>R-j$, and for $bj$ it says $b+j>R-j$. This is~(i). For $i,j\in D$ it says $2(i+j)>R+b$, or
\[
 i+j>b+\sum_{x\in D\setminus\{i,j\}}x .
\]
If $i,j$ are not $c,d$, then $c$ or $d$ is one of the $x$. If $c$ is one, then $i+j>b+c$, which is false because $i<b$ and $j<c$. If only $d$ is one, then one of $i,j$ is $c$ and the other is less than $d$, and $i+j>b+d$ is false. This is~(ii).

Let $\gamma=1$, so that $c+d>b+G$. Then $b+c>b+d>c+G$, because $b+d-c-G>b+d-c-(c+d-b)=2(b-c)>0$. Since $R-d=c+G$ and $R-c=d+G<c+G$, this gives $2d>R-b$ and $2c>R-b$. For $j\in D\setminus\{c,d\}$ we have $b+j\le b+G<c+d<R-j$, so $2j<R-b$. This is~(iii).
\end{proof}

\section{Comparing arrangements}\label{N:sec:compare}

Let $z\in\{a,b\}$ and $w\in D$. Give ages to the $M-1$ labels $\{z\}\cup D$ and put
\begin{equation}\label{N:eq:L}
 L_z(w)=\begin{cases}
 2\,\PP\bigl(\sum_{x\in D}r_xx-2r_ww>r_zz\bigr)&\text{if }R-2w<z,\\
 1&\text{if }R-2w>z.\end{cases}
\end{equation}

\begin{slemma}\label{N:lem:L}
Let $\{z,y\}=\{a,b\}$, $j\in D$ and $S(zj)>0$. If $z,j$ are the negative kicks, then the cut at $y$ is efficient with probability $1-L_z(j)$. In particular
\begin{equation}\label{N:eq:low}
 \nn{bj}=1-L_b(j)\qquad\text{for all }j\in D\setminus\{c,d\}.
\end{equation}
\end{slemma}

\begin{proof}
The kicks other than $y$ are $z$ and $D$, and their sum is $T=R-2j-z$. The cut at $y$ is efficient if $X$ and $X^*=MT-X$ are negative, where $X=\sum_{x\in D}r_xx-2r_jj-r_zz$. If $T>0$, this is impossible. If $T<0$, then $X>0$ and $X^*>0$ cannot both hold, and they have the same probability. So the probability that neither holds is $1-2\,\PP(X>0)$.

For $j\in D\setminus\{c,d\}$ we have $j\le e$, and $S(bj)=c+d+u+(e+H-2j)$. For $j=e$ this is $c+(d-e)+u+H>c$. For $j<e$ it is larger than $c$ since $j\le H$. By Lemma~\ref{N:lem:pair}(iii) only the cut at $a$ can be efficient.
\end{proof}

\begin{slemma}\label{N:lem:transfer}
Let $j\in D$. On the left sides below $j$ is removed. On the right sides the ages belong to the labels $\{b\}\cup D$ in~\eqref{N:eq:t1} and~\eqref{N:eq:t2}, and to $\{a\}\cup D$ in~\eqref{N:eq:t3}.
\begin{align}
 \hh aj&\le2\,\PP\Bigl(\textstyle\sum_{x\in D\setminus j}r_xx>r_bb+u\,r_j\Bigr),\label{N:eq:t1}\\
 \hh bj&\le2\,\PP\Bigl(\textstyle\sum_{x\in D\setminus j}r_xx+u\,r_j>r_bb\Bigr),\label{N:eq:t2}\\
 \hh aj&\le2\,\PP\Bigl(\textstyle\sum_{x\in D\setminus j}r_xx>r_aa+\tfrac12u\,r_j\Bigr).\label{N:eq:t3}
\end{align}
\end{slemma}

\begin{proof}
In the definition of $\hh aj$ the labels are $a$, $b$ and $D\setminus j$. The event is not changed if all ages $r$ are replaced by $M-r$. This exchanges $r_a>r_b$ and $r_a<r_b$. So $\hh aj$ is at most twice the probability of $X>0$ and $r_a>r_b$. Write $r_b=\sigma$ and $r_a=\sigma+t$ with $\sigma,t\ge1$, and let $Q=\sum_{x\in D\setminus j}r_xx$. Since $a=b+u$, the event $X>0$ says
\begin{equation}\label{N:eq:t4}
 bt+u(\sigma+t)<Q,\qquad\text{or, what is the same,}\qquad at+u\sigma<Q .
\end{equation}
For $\hh bj$ take $r_a=\sigma$ and $r_b=\sigma+t$ instead. Then $X>0$ says
\begin{equation}\label{N:eq:t5}
 bt<Q+u\sigma .
\end{equation}

We now define new ages for $z$ and $D$, where $z=b$ or $z=a$. The label $z$ gets the age $t$. The label $j$ gets the age $\rho=\sigma$ if $\sigma<t$, and $\rho=\sigma+t$ if $\sigma\ge t$. If $\sigma\ne t$, then some label of $D\setminus j$ had the age $t$. It gets the one of the ages $\sigma$, $\sigma+t$ that is still free. This is $\sigma+t$ for $\sigma<t$ and $\sigma$ for $\sigma>t$, so it is larger than $t$. If $\sigma=t$, the ages $t$ and $2t$ of $a$ and $b$ are now the ages of $z$ and $j$. All other ages stay. So the new ages are again a permutation of $1,\dots,M-1$.

The map is injective: if $\rho<t$, then $\sigma=\rho$, and if $\rho\ge2t$, then $\sigma=\rho-t$. So $t$ and $\rho$ determine $\sigma$, and then the old ages. No label of $D\setminus j$ has got a smaller age, so the new value $Q'$ of the sum over $D\setminus j$ satisfies $Q'\ge Q$. Moreover $\sigma\le\rho\le\sigma+t$ and $\rho\le2\sigma$.

With $z=b$, \eqref{N:eq:t4} gives $Q'>bt+u\rho$, and \eqref{N:eq:t5} gives $Q'+u\rho>bt$. With $z=a$, \eqref{N:eq:t4} gives $Q'>at+\frac12u\rho$. These are the events on the right sides. There are $(M-1)!$ arrangements on both sides.
\end{proof}

\begin{slemma}\label{N:lem:exchange}
Let $j\in D$. If $j<u$, then
\begin{equation}\label{N:eq:small}
 \nn{aj}+\nn{bj}\le2 .
\end{equation}
Let also $w\in D$ and $j>w$. Then
\begin{align}
 j+u>2w&\ \Longrightarrow\ \hh aj\le2L_b(w),\label{N:eq:e1}\\
 j-u>2w&\ \Longrightarrow\ \hh bj\le2L_b(w),\label{N:eq:e2}\\
 u>w&\ \Longrightarrow\ \hh aj\le L_b(w),\label{N:eq:e3}\\
 j>2w&\ \Longrightarrow\ \hh aj\le2L_a(w),\label{N:eq:e4}\\
 u>2w&\ \Longrightarrow\ \hh aj\le L_a(w).\label{N:eq:e5}
\end{align}
\end{slemma}

\begin{proof}
Let $j<u$. Then $S(bj)=(R-j)+(u-j)$ is larger than each label of $D\setminus j$. So only the cut at $a$ can be efficient for the pair $bj$, and $\nn{bj}=1-L_b(j)$ by Lemma~\ref{N:lem:L}. By~\eqref{N:eq:t1} and $u>j$,
\[
 \hh aj\le2\,\PP\bigl(\textstyle\sum_{x\in D\setminus j}r_xx-r_jj>r_bb\bigr).
\]
So $\hh aj\le L_b(j)$ if $R-2j<b$. If $R-2j>b$, then $L_b(j)=1$ and this holds too. With $\nn{aj}\le1+\hh aj$ we get~\eqref{N:eq:small}.

Now let $j>w$. If the value of $L$ on the right side of one of the five claims is given by the second line of~\eqref{N:eq:L}, it is $1$, and the claim is trivial. So we may use the first line. We start with an arrangement in the event of~\eqref{N:eq:t1}, \eqref{N:eq:t2} or~\eqref{N:eq:t3} and change only the ages of $j$ and $w$. We have to reach the event
\[
 \sum_{x\in D\setminus\{j,w\}}r_xx+r_jj-r_ww>r_zz
\]
of~\eqref{N:eq:L}. Let $r_j,r_w$ be the old ages. It is enough to show that the new value of $r_jj-r_ww$ is at least $r_ww-ur_j$ for~\eqref{N:eq:t1}, at least $r_ww+ur_j$ for~\eqref{N:eq:t2}, and at least $r_ww-\frac12ur_j$ for~\eqref{N:eq:t3}.

For~\eqref{N:eq:e1}, \eqref{N:eq:e2} and~\eqref{N:eq:e4} let $k_1<k_2$ be the two numbers $r_j,r_w$. The new age of $j$ is $k_2$, and that of $w$ is $k_1$. At most two old arrangements give the same new one. So $\hh\cdot j\le2\cdot2\cdot\frac12L_z(w)=2L_z(w)$ follows if the inequality holds. In~\eqref{N:eq:e1} we need both
\begin{align*}
 (k_2j-k_1w)-(k_2w-k_1u)&=k_2(j-w)+k_1(u-w)\ge k_1(j+u-2w)>0,\\
 (k_2j-k_1w)-(k_1w-k_2u)&=k_2(j+u)-2k_1w>0 .
\end{align*}
In~\eqref{N:eq:e2} the old value is at most $k_2(w+u)$, and $k_2(j-w-u)-k_1w>k_2w-k_1w>0$. In~\eqref{N:eq:e4} the old value is at most $r_ww\le k_2w$, and $k_2j-k_1w>2k_2w-k_2w$.

For~\eqref{N:eq:e3} and~\eqref{N:eq:e5} we always exchange the ages of $j$ and $w$. This map is one-to-one, so $\hh aj\le L_z(w)$ follows if the inequality holds. The new value is $r_wj-r_jw$. It exceeds $r_ww-ur_j$ by $r_w(j-w)+r_j(u-w)>0$ in~\eqref{N:eq:e3}. It exceeds $r_ww-\frac12ur_j$ by $r_w(j-w)+r_j(\frac12u-w)>0$ in~\eqref{N:eq:e5}.
\end{proof}

\begin{slemma}\label{N:lem:W}
Let $u<c$. Then
\[
 \sum_{j\in W}\nn{aj}\le\nu .
\]
If moreover $R-u-2e>d$, then $\sum_{j\in W\cup\{e\}}\nn{aj}\le\nu+1$.
\end{slemma}

\begin{proof}
Let $V=W$ in the first case and $V=W\cup\{e\}$ in the second. All labels of $V$ are less than $d$. For $j\in V$ we have $S(aj)>d$. For $j=e$ this is the assumption, and for $j\in W$ we have $S(aj)=(c-u)+d+(e-j)+(H-j)>d$. So for the pair $aj$ only the cuts at $b$ and at $c$ can be efficient, by Lemma~\ref{N:lem:pair}(iii). The cut at $b$ is efficient with probability $1-L_a(j)$ by Lemma~\ref{N:lem:L}. We show that for all $j\ne w$ in $V$
\begin{equation}\label{N:eq:pivotc}
 \PP(\text{the cut at $c$ is efficient for the pair }aj)\le L_a(w).
\end{equation}
Then we choose a permutation $\pi$ of $V$ without fixed points and use~\eqref{N:eq:pivotc} with $w=\pi(j)$. The sum of the bounds $1-L_a(j)+L_a(\pi(j))$ over $j\in V$ is the number of elements of $V$.

If $R-2w>a$, then $L_a(w)=1$ and~\eqref{N:eq:pivotc} is trivial. Let $R-2w<a$. Let $D'=D\setminus c$. The labels other than $c$ are $a$, $b$ and $D'$. An efficient cut at $c$ needs $X<0$ and $X^*<0$ for
\[
 X=r_bb-r_aa+Q,\qquad Q=\sum_{x\in D'}r_xx-2r_jj .
\]
As in the proof of Lemma~\ref{N:lem:transfer} its probability is at most twice the probability of $X<0$ and $r_b>r_a$. Let $r_a=\sigma$ and $r_b=\sigma+t$. Then $X<0$ says $bt+Q<u\sigma$.

We define new ages for $\{a\}\cup D$. The label $a$ gets $t$, and $c$ gets $\sigma+t$. The labels of $D'$ get the other ages, in the same relative order as before. The ages not used by $D'$ were $\sigma,\sigma+t$ and are now $t,\sigma+t$. So each age $r_x$, $x\in D'$, changes by at most one. Let $r_x'$ be the new ages and $Q'=\sum_{x\in D'}r'_xx-2r'_ww$. We have $d,j,w\in D'$, and these labels are different, so
\[
 Q+Q'\ge(r_d+r_d')\,d+(r_j'-r_j)\,j+(r_w-r'_w)\,w\ge2d-j-w>0 .
\]
Here the terms of the other labels of $D'$ are positive and have been omitted. Hence, using $u<c$,
\[
 at=bt+ut<u\sigma-Q+ut<u(\sigma+t)+Q'<c(\sigma+t)+Q' .
\]
This is the event of~\eqref{N:eq:L} for $L_a(w)$. The map is injective, because $t$ and $\sigma+t$ are the new ages of $a$ and $c$, and $D'$ keeps its order. This proves~\eqref{N:eq:pivotc}.
\end{proof}

\section{The second largest magnitude exceeds the sum of the smaller ones}\label{N:sec:big}

In this section $b>R$ and $M\ge8$, and we prove~\eqref{N:eq:key} for this case. Since $S(ab)=R-a-b<0$ and $S(ab)+a=R-b<0$, $S(ab)+b<0$, neither the cut at $a$ nor that at $b$ is efficient for the pair $ab$. So $\nn{ab}=0$ by Lemma~\ref{N:lem:runs}. We have $2(c+d)<R+R<R+b$, so $\nn{ij}=0$ for $i,j\in D$ by Lemma~\ref{N:lem:support}. It remains to show
\begin{equation}\label{N:eq:goalbig}
 \sum_{j\in D}\bigl(\nn{aj}+\nn{bj}\bigr)\le2m .
\end{equation}
If $u>c$, this follows from~\eqref{N:eq:small}. \emph{So let $u<c$.}

\step{Excesses} For $j\in\{c,d,e\}$ let $A_j=(\nn{aj}-1)^+$ and $B_j=(\nn{bj}-1)^+$. By Lemma~\ref{N:lem:pair}
\begin{equation}\label{N:eq:exh}
 A_j\le\hh aj,\qquad B_j\le\hh bj .
\end{equation}
By~\eqref{N:eq:S} and~\eqref{N:eq:two}
\begin{equation}\label{N:eq:need}
\begin{array}{lll}
 A_c>0\Rightarrow c+u>G,& A_d>0\Rightarrow d+u>G,& A_e>0\Rightarrow e+u>d+H,\\
 B_c>0\Rightarrow c-u>G,& B_d>0\Rightarrow d-u>G,& B_e=0 .
\end{array}
\end{equation}
For example, $A_c>0$ needs $S(ac)=d+G-c-u<d$, and $A_e>0$ needs $S(ae)=c+d+H-e-u<c$. For $B_e$ use~\eqref{N:eq:low}. If $j<u$, then $\nn{aj}+\nn{bj}\le2$ by~\eqref{N:eq:small}, and we do not need $A_j$ and $B_j$. We call $A_j$ and $B_j$ \emph{charges} if $j>u$.

\step{Losses} By Lemma~\ref{N:lem:W} and~\eqref{N:eq:low} the pairs $aw,bw$ with $w\in W$ satisfy
\begin{equation}\label{N:eq:lossb}
 \sum_{w\in W}\bigl(\nn{aw}+\nn{bw}\bigr)\le2\nu-\sum_{w\in W}L_b(w).
\end{equation}
For $w\in W$ we have $w<e$ and $w<H$, hence
\begin{equation}\label{N:eq:wG}
 2w<G .
\end{equation}
Let $u<d$. Then $S(aw)=c+(d-u)+(G-2w)>c$. So for the pair $aw$ only the cut at $b$ can be efficient, and
\begin{equation}\label{N:eq:lossa}
 \nn{aw}=1-L_a(w),\quad \nn{bw}=1-L_b(w)\qquad(w\in W,\ u<d).
\end{equation}
So~\eqref{N:eq:goalbig} is proved if the sum of all charges is at most the sum of all $L_b(w)$, $w\in W$, and for $u<d$ at most the sum of all $L_a(w)$ and $L_b(w)$. We say that a set of these numbers \emph{pays} a charge if its sum is at least the charge. Different charges must be paid by disjoint sets. We use~\eqref{N:eq:exh} throughout. If~\eqref{N:eq:e1} holds for $j$ and two labels $w,w'$, then $A_j\le L_b(w)+L_b(w')$, and in the same way for~\eqref{N:eq:e2} and~\eqref{N:eq:e4}.

\begin{sproposition}\label{N:prop:nine}
If $M\ge9$ and $b>R$, then~\eqref{N:eq:key} holds.
\end{sproposition}

\begin{proof}
Now $W$ has at least four elements.

\emph{Case 1: $d<u<c$.} The only charges are $A_c$ and $B_c$. If $A_c>0$, then $c+u>G>2w$ for all $w\in W$, and two numbers $L_b(w)$ pay $A_c$ by~\eqref{N:eq:e1}. If $B_c>0$, then $c-u>G>2w$, and two other numbers $L_b(w)$ pay $B_c$ by~\eqref{N:eq:e2}.

\emph{Case 2: $u<d$, and $A_e$ is $0$ or not a charge.} Let $j$ be $c$ or $d$. If $B_j>0$, then $j>j-u>G>2w$ for all $w\in W$. So two numbers $L_b(w)$ pay $B_j$ by~\eqref{N:eq:e2}, and two numbers $L_a(w)$ pay $A_j$ by~\eqref{N:eq:e4}. If $B_j=0$ and $A_j>0$, then $j+u>G>2w$, and two numbers $L_b(w)$ pay $A_j$ by~\eqref{N:eq:e1}. In all we need at most four numbers $L_a(w)$ and four numbers $L_b(w)$.

\emph{Case 3: $u<e$ and $A_e>0$.} By~\eqref{N:eq:need} $u>H+(d-e)$. So $u>H$ and $d-u<e-H<G$, hence $B_d=0$. At most one $w\in W$ satisfies $2w>u$, because the sum of two such labels would be larger than $H$. So for at least three labels $w$ we have $2w<u$. One number $L_a(w)$ for each of them pays $A_c$, $A_d$ and $A_e$ by~\eqref{N:eq:e5}. If $B_c>0$, two numbers $L_b(w)$ pay $B_c$ by~\eqref{N:eq:e2}, since $c-u>G>2w$.
\end{proof}

For $M=8$ the set $W$ has only three elements. We write $W=\{f,g,h\}$ with $f>g>h$. (The label $h$ should not be confused with $\hh ij$.) Then $H=f+g+h$, and
\begin{equation}\label{N:eq:gh}
 2g<H,\qquad 2h<H,\qquad 4h<G .
\end{equation}

\begin{slemma}\label{N:lem:three}
Let $M=8$, $b>R$, $j\in\{c,d\}$ and $j-u>2H$. Then
\[
 2\hh aj\le L_a(f)+L_a(g)+L_a(h),\qquad 2\hh bj\le L_b(f)+L_b(g)+L_b(h).
\]
\end{slemma}

The proof needs a matching of arrangements of four ages. Let $x_1<x_2<x_3<x_4$ be four of the numbers $1,\dots,7$, and let $\mathcal Q$ be the set of their $24$ arrangements $q=(q_0,q_1,q_2,q_3)$. For $p,q\in\mathcal Q$ and $t\in\{1,2,3\}$ let $\epsilon_t=-1$ and $\epsilon_i=1$ for $i\ne t$. We say that $(p,t)$ \emph{serves} $q$ if $p_0\ge q_0$ and
\begin{equation}\label{N:eq:serve}
 \sum_{i=1}^k(2p_0+\epsilon_ip_i-q_i)\ge0\qquad\text{for }k=1,2,3 .
\end{equation}

\begin{slemma}\label{N:lem:match}
One can choose for each $q\in\mathcal Q$ two pairs $(p,t)$ that serve $q$, such that all $48$ pairs are different.
\end{slemma}

\begin{proof}
\emph{The pairs $(q,t)$.} For $p=q$ the $i$-th term of~\eqref{N:eq:serve} is $2q_0$ for $i\ne t$ and $2q_0-2q_t$ for $i=t$. So $(q,t)$ serves $q$ if and only if $q_t\le tq_0$. If $q_t>tq_0$, we call $t$ \emph{bad} for $q$. Let $\xi(q)$ be the number of bad $t$. If $\xi(q)\le1$, we choose for $q$ two pairs $(q,t)$ for which $t$ is not bad. If $\xi(q)\ge2$, we choose all $3-\xi(q)$ such pairs, and $\xi(q)-1$ pairs are missing. If $q_0=x_4$, no $t$ is bad. If $q_0=x_3$, then $t$ is bad only if $q_t=x_4$. So pairs are missing only for $q_0=x_1$ and $q_0=x_2$.

\emph{Free pairs.} If $\xi(p)=0$, one of the three pairs $(p,t)$ is not used. We choose it as follows.

(a) $p_0=x_4$, six arrangements. We keep $(p,2)$ free. Since $2x_4\ge p_i+q_i$, it serves every $q$.

(b) $p_0=x_3$ and $p_1<x_3$, four arrangements. Here $t$ is bad only for $p_2=x_4>2x_3$, because $3x_3\ge9$. This happens only for $x_3=3$, $x_4=7$. So we have four arrangements without a bad $t$, and two if the four numbers are $1,2,3,7$. We keep $(p,3)$ free. It serves each $q$ with $q_0<x_3$: the first sum in~\eqref{N:eq:serve} is $2x_3+p_1-q_1\ge6+1-7$. The second is at least $4x_3+3-x_3-x_4\ge9+3-7$. The third is
\[
 6x_3+(p_1+p_2+p_3)-2p_3-(q_1+q_2+q_3)=5x_3+q_0-2p_3\ge15+1-14 .
\]

(c) If $x_1=1$ and $x_2\ge3$: $p_0=x_2$ and $p_1=1$, two arrangements. Here $t$ is bad only for $p_2=x_4=7$, $x_2=3$. We keep $(p,3)$ free if no $t$ is bad. It serves each $q$ with $q_0=1$: the first sum is $2x_2+1-q_1\ge0$. The second is $4x_2+1+p_2-q_1-q_2\ge4x_2+1-x_4>0$, since $p_2\ge x_3$ and $q_1+q_2\le x_3+x_4$. The third is $6x_2+1+p_2-p_3-(x_2+x_3+x_4)=5x_2+1-2p_3\ge2$, since $p_2+p_3=x_3+x_4$.

(d) If the four numbers are $1,2,5,7$ or $1,2,6,7$: $p_0=x_3$ and $p_1=7$, two arrangements. Here $t=1$ is bad for $p$, so $(p,1)$ is not used so far. It serves each $q$ with $q_0=1$ and $q_1=2$: the first term of~\eqref{N:eq:serve} is $2x_3-7-2>0$, and the others are at least $2x_3+1-7>0$.

\emph{Counting.} Let $\mu_1$ and $\mu_2$ be the numbers of missing pairs for all $q$ with $q_0=x_1$ and with $q_0=x_2$. For $q_0=x_1$ the value $t=1$ is always bad, so the number of missing pairs is the number of bad $t$ among $2,3$. Each of the numbers $x_2,x_3,x_4$ is $q_2$ in two arrangements and $q_3$ in two. So
\[
 \mu_1=2\cdot\#\{i\ge2:x_i>2x_1\}+2\cdot\#\{i\ge2:x_i>3x_1\}.
\]
For $q_0=x_2$ one pair is missing if and only if $x_3$ and $x_4$ both stand at bad places. We distinguish the three places of $x_1$, from the last to the first, and use that $x_3$ and $x_4$ are always bad at the first place:
\[
 \mu_2=\#\{i\ge3:x_i>2x_2\}+\#\{i\ge3:x_i>3x_2\}+\#\{(i,k):\{i,k\}=\{3,4\},\ x_i>2x_2,\ x_k>3x_2\}.
\]
The pairs in (a) and (b) can be used for all $q$ with missing pairs. Their number is $10$, or $8$ for $1,2,3,7$.

If $x_1\ge3$, then $\mu_1\le2$ and $\mu_2=0$. If $x_1=2$ and $x_2\ge4$, then $\mu_1\le6+2$ and $\mu_2=0$. If $x_1=2$ and $x_2=3$, then $\mu_1\le4+2$ and $\mu_2\le1$. If $x_1=1$ and $x_2=2$, the numbers are these.
\begin{center}\small
\begin{tabular}{lccccccc}
\toprule
$x_3,x_4$&$3,4$&$3,5$ or $3,6$&$3,7$&$4,5$ or $4,6$&$4,7$&$5,6$&$5,7$ or $6,7$\\
\midrule
$\mu_1+\mu_2$&$6+0$&$6+1$&$6+2$&$8+1$&$8+2$&$8+2$&$8+4$\\
available&$10$&$10$&$8$&$10$&$10$&$10$&$10+2$\\
\bottomrule
\end{tabular}
\end{center}
In the last column we use the two pairs of (d) for the two $q$ with $q_0=1$, $q_1=2$. For them all three $t$ are bad, so four pairs are missing. If $x_1=1$ and $x_2=3$, then $\mu_1=10$, and $\mu_2$ is $1$ for $x_4=7$ and $0$ otherwise. In (a), (b) and (c) we have $11$ pairs for $x_4=7$ and $12$ otherwise. If $x_1=1$ and $x_2\ge4$, then $\mu_1=12$ and $\mu_2=0$, and we have $12$ pairs. The pairs in (c) are used for $q_0=1$, where at least ten are missing. So in all cases there are enough pairs.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{N:lem:three}]
Here the ages are $1,\dots,7$. Let $z=a$, $u'=0$ for the first claim and $z=b$, $u'=u$ for the second. By~\eqref{N:eq:t3} and~\eqref{N:eq:t2}, $\hh zj\le2\,\PP(\mathcal E)$, where $\mathcal E$ is the event
\[
 r_zz<u' r_j+\sum_{x\in D\setminus j}r_xx .
\]
Since $b>R$, the first line of~\eqref{N:eq:L} applies. Let $\mathcal E_t$ be the event in this line for $w=w_t$, where $w_1=f$, $w_2=g$, $w_3=h$. Fix the ages of the three labels other than $j,f,g,h$. Then four ages $x_1<\dots<x_4$ remain. Let $q=(q_0,q_1,q_2,q_3)$ be the ages of $j,f,g,h$ in an arrangement of $\mathcal E$, and let $(p,t)$ serve $q$. We claim that the arrangement with $p$ in place of $q$ belongs to $\mathcal E_t$. For this we need
\[
 p_0j+\sum_{i=1}^3\epsilon_ip_iw_i\ge u'q_0+\sum_{i=1}^3q_iw_i .
\]
Since $j>2H+u'$ and $p_0\ge q_0$, it is enough that $\sum_{i=1}^3w_i(2p_0+\epsilon_ip_i-q_i)\ge0$. This follows from~\eqref{N:eq:serve} by partial summation, because $w_1>w_2>w_3>0$.

By Lemma~\ref{N:lem:match} we can assign to each arrangement in $\mathcal E$ two arrangements with a mark $t$, all different, so that the arrangement with mark $t$ is in $\mathcal E_t$. So $2\,\PP(\mathcal E)\le\sum_t\PP(\mathcal E_t)$. Hence $2\hh zj\le4\,\PP(\mathcal E)\le\sum_t2\,\PP(\mathcal E_t)=\sum_tL_z(w_t)$.
\end{proof}

\begin{sproposition}\label{N:prop:eight}
If $M=8$ and $b>R$, then~\eqref{N:eq:key} holds.
\end{sproposition}

\begin{proof}
\emph{Case 1: $d<u<c$.} The only charges are $A_c$ and $B_c$. Since $u>d>f$, the number $L_b(f)$ pays $A_c$ by~\eqref{N:eq:e3}. If $B_c>0$, then $c-u>G$, and $L_b(g)$, $L_b(h)$ pay $B_c$ by~\eqref{N:eq:wG} and~\eqref{N:eq:e2}.

\emph{Case 2: $u<e$ and $A_e>0$.} As in Case 3 of the last proof $u>H$ and $B_d=0$. By~\eqref{N:eq:gh} $2g<u$ and $2h<u$. So $L_a(g)$ pays $A_c$ and $L_a(h)$ pays $A_d$ by~\eqref{N:eq:e5}, and $L_b(f)$ pays $A_e$ by~\eqref{N:eq:e3}. If $B_c>0$, then $L_b(g)$, $L_b(h)$ pay $B_c$ by~\eqref{N:eq:e2}.

In the remaining cases $u<d$, and $A_e$ is $0$ or not a charge.

\emph{Case 3: $d-u<G$.} Then $B_d=0$. If $B_c>0$, then $c>c-u>G$, so $L_b(f)$, $L_b(g)$ pay $B_c$ by~\eqref{N:eq:e2} and $L_a(f)$, $L_a(g)$ pay $A_c$ by~\eqref{N:eq:e4}. If $B_c=0$ and $A_c>0$, then $c+u>G$, and $L_b(f)$, $L_b(g)$ pay $A_c$ by~\eqref{N:eq:e1}. In both cases $L_a(h)$ and $L_b(h)$ are left for $A_d$. If $A_d>0$, then $d+u>G$, and with $u<d$ we get $d>\frac12G>2h$. So $A_d\le2L_a(h)$ by~\eqref{N:eq:e4} and $A_d\le2L_b(h)$ by~\eqref{N:eq:e1}. Hence $L_a(h)+L_b(h)\ge A_d$.

\emph{Case 4: $d-u>G$.} Then $S(ae)=c+(d-u)+G-2e>c+2G-2e>c$. So for the pair $ae$ only the cut at $b$ can be efficient, and $\nn{ae}=1-L_a(e)$ by Lemma~\ref{N:lem:L}. Also $\nn{be}=1-L_b(e)$ by~\eqref{N:eq:low}. So $L_a(e)$ and $L_b(e)$ can be used for payments too, and $e$ has no charge. Both $c$ and $d$ are larger than $G+u$.

If $c-u>2e$, then $L_b(e)$, $L_b(f)$ pay $B_c$ by~\eqref{N:eq:e2}, $L_a(e)$, $L_a(f)$ pay $A_c$ by~\eqref{N:eq:e4}, and in the same way $L_b(g)$, $L_b(h)$ pay $B_d$ and $L_a(g)$, $L_a(h)$ pay $A_d$, because $d-u>G>2g$.

If $c-u<2e$, then $G<d-u<c-u<2e$, so $H<e$ and $G>2H$. Then $c-u$ and $d-u$ are larger than $2H$. By Lemma~\ref{N:lem:three} $A_c+A_d\le\sum_{w\in W}L_a(w)$ and $B_c+B_d\le\sum_{w\in W}L_b(w)$.
\end{proof}

\section{At least 18 kicks}\label{N:sec:many}

\begin{slemma}\label{N:lem:bside}
Let $M\ge8$ and $R>b$.
\begin{enumerate}
\item[\textup{(i)}] The sum over $j\in D$ of the probability that the cut at $a$ is efficient for the pair $bj$ is at most $3+\frac2{M-1}$.
\item[\textup{(ii)}] $\sum_{j\in D}\nn{bj}+\nn{cd}\le6+\frac2{M-1}$.
\item[\textup{(iii)}] If $u>c$, then $\sum_{j\in D}\nn{bj}+\nn{cd}\le3+\frac2{M-1}$.
\end{enumerate}
\end{slemma}

\begin{proof}
Let $\eta=R-b>0$, and let $\beta,\gamma$ be as in Lemma~\ref{N:lem:support}. Only the $\beta$ labels $j\in D$ with $2j>\eta$ contribute to the sums over $bj$.

(i) For $\beta\le2$ this is clear. Let $\beta\ge3$. The cut at $a$ can be efficient only if $S(bj)>0$. We have $a-S(bj)=2j-\eta$. By~\eqref{N:eq:cut}, with $b$ in place of $i$, the probability is less than
\[
 \frac1{M-1}\Bigl(1+\frac{M(2j-\eta)+j}b\Bigr).
\]
The sum of the $\beta$ labels is at most $R=b+\eta$, and the sum of the numbers $2j-\eta$ is at most $2(b+\eta)-\beta\eta=2b-(\beta-2)\eta$. So the sum of the probabilities is at most
\[
 \frac1{M-1}\Bigl(\beta+2M+1+\frac\eta b\bigl(1-M(\beta-2)\bigr)\Bigr)\le\frac{\beta+2M+1}{M-1}\le\frac{3M-1}{M-1}=3+\frac2{M-1},
\]
because $\beta\le M-2$.

(ii) If $\beta\le2$, then at most $\beta+\gamma\le3$ of the pairs contribute, and each contributes at most $2$. Let $\beta\ge3$. Then $\gamma=0$ and $\nn{cd}=0$ by Lemma~\ref{N:lem:support}. For $j\in D\setminus\{c,d\}$ only the cut at $a$ can be efficient for $bj$, by~\eqref{N:eq:low} and its proof. For $j=d$ we have $S(bd)=u+(c-d)+G>x$ for all $x\in D\setminus\{c,d\}$, so only the cuts at $a$ and $c$ can be efficient. For $j=c$ there are at most two efficient cuts. So the cuts other than that at $a$ contribute at most $1+2$, and~(ii) follows from~(i).

(iii) For $j\in D$ we have $S(bj)=(R-j)+(u-j)>R-j$. So only the cut at $a$ can be efficient for $bj$. If $\gamma=0$, then $\nn{cd}=0$ and~(iii) follows from~(i). Let $\gamma=1$. Then $\beta=2$, and the pairs $bj$ contribute at most $2$. We have $a>b+c>c+d$. So $S(cd)>0$, and if a positive kick other than $a$ is removed, the sum stays positive. Hence only the cut at $a$ can be efficient for $cd$, and $\nn{cd}\le1$.
\end{proof}

\begin{sproposition}\label{N:prop:eighteen}
If $M\ge18$ and $b<R$, then~\eqref{N:eq:key} holds.
\end{sproposition}

\begin{proof}
We have $m\ge16$.

\emph{Case 1: $R>a+b$ and $\beta=0$.} Then $\gamma=0$ by Lemma~\ref{N:lem:support}(iii). If $\alpha<m$, at most $1+\alpha\le m$ pairs contribute, and each contributes at most $2$. Let $\alpha=m$. Let $y<z$ be the two smallest labels of $D$. Then $2y>R-a$. By~\eqref{N:eq:two}, $\nn{aj}>1$ is possible only if $S(aj)<c$, that is
\begin{equation}\label{N:eq:Aj}
 R-u<c+2j .
\end{equation}
If~\eqref{N:eq:Aj} fails for two labels $j\in D$, the sum in~\eqref{N:eq:key} is at most $2(m+1)-2=2m$. Otherwise~\eqref{N:eq:Aj} holds for $j=z$. Let $j\in D$ and $j\ge z$. Then $S(aj)+j=R-u-j\le R-u-z<c+z$. From $\beta=0$ we get $2c\le R-b<R-c$, so $c<\frac R3$. The $m-2$ labels of $D\setminus\{c,y\}$ are at least $z$, so $z<\frac{R-c}{m-2}$. Hence
\[
 c+z<\frac{(m-3)c+R}{m-2}<\frac{mR}{3(m-2)} .
\]
Moreover $a+y>R-y\ge\frac{m-1}mR$. So
\[
 \frac{(S(aj)+j)^+}{a+y}<\frac{m^2}{3(m-1)(m-2)}\le\frac{256}{630}<\frac12 ,
\]
since $\frac{m^2}{(m-1)(m-2)}$ decreases in $m$. All labels other than $a$ and $j$ are at least $y$. So by~\eqref{N:eq:h}
\[
 \hh aj\le\frac1{m+1}\Bigl\lceil\frac{m+2}2\Bigr\rceil\le\frac{m+3}{2(m+1)}\le\frac{19}{34}<\frac23 .
\]
So $\nn{aj}\le\frac53$ for the $m-1$ labels $j\ge z$. The sum in~\eqref{N:eq:key} is at most $2(m+1)-\frac{m-1}3<2m$.

\emph{Case 2: $R>a+b$ and $\beta\ge1$.} Then $2c>R-b$, so $R<b+2c<3b$ and $a<R-b<2b$. We add up the $\beta$ inequalities $2j>R-b$ and, for the other $\alpha-\beta$ labels counted by $\alpha$, the inequalities $2j>R-a$. The sum of all these labels is at most $R$. So
\[
 (\alpha-2)R<\alpha a-\beta(a-b) .
\]
Let $\alpha\ge2$. Then $(\alpha-2)(a+b)<\alpha a-\beta(a-b)$, which is the same as
\[
 \alpha<4+(2-\beta)\Bigl(\frac ab-1\Bigr),\qquad\text{where }0<\frac ab-1<1 .
\]
If $\beta=1$, then $\alpha\le4$ and $\gamma=0$. If $\beta=2$, then $\alpha\le3$. If $\beta\ge3$, then $\alpha\le3$, so $\beta=3$ and $\gamma=0$. In all cases $1+\alpha+\beta+\gamma\le7$, also for $\alpha=1$. So at most $7$ pairs contribute, and the sum is at most $14<2m$.

\emph{Case 3: $b<R<a+b$ and $u<c$.} By Lemma~\ref{N:lem:W} the pairs $aj$, $j\in D$, contribute at most $\nu+6=m+3$. The pairs $bj$ and $cd$ contribute at most $6+\frac2{M-1}$ by Lemma~\ref{N:lem:bside}, and $ab$ at most $2$. The other pairs do not contribute. The sum is $m+11+\frac2{M-1}<2m$.

\emph{Case 4: $b<R<a+b$ and $u>c$.} By Lemma~\ref{N:lem:bside} the pairs $bj$ and $cd$ contribute at most $3+\frac2{M-1}$. Let $J$ be the set of $j\in D$ with $\nn{aj}>1$. For $j\in J$ inequality~\eqref{N:eq:Aj} holds, that is $S(aj)+j=R-u-j<c+j$. By~\eqref{N:eq:h} with $y=0$
\[
 \nn{aj}\le1+\hh aj\le1+\frac1{M-1}\Bigl(1+\frac{M(c+j)}a\Bigr)\qquad(j\in J).
\]
So
\[
 \sum_{j\in D}\nn{aj}\le m+\frac1{M-1}\Bigl(m+\frac{M(mc+R)}a\Bigr).
\]
For the pair $ab$ we have $S(ab)+b=R-a$, and~\eqref{N:eq:h} gives
\[
 \nn{ab}\le1+\hh ab\le1+\frac1{M-1}\Bigl(1+\frac{M(R-a)^+}a\Bigr).
\]
From $R<a+b$ we get $R+(R-a)^+\le a+2b$. From $u>c$ we get $b<a-c$ and, since $b>c$, $c<\frac a2$. Hence
\[
 mc+R+(R-a)^+\le mc+a+2(a-c)=3a+(m-2)c<\frac{(m+4)a}2 .
\]
So the sum in~\eqref{N:eq:key} is at most
\[
 m+4+\frac1{M-1}\Bigl(m+3+\frac{M(m+4)}2\Bigr).
\]
With $m=M-2$, the inequality that this is at most $2m$ becomes
\[
 (M-6)(M-1)\ge M+1+\frac{M(M+2)}2,\qquad\text{or}\qquad M^2-18M+10\ge0 .
\]
This holds for $M\ge18$.
\end{proof}

\section{\texorpdfstring{$8$ to $17$ kicks and $b<R$}{8 to 17 kicks and b < R}}\label{N:sec:finite}

Let $8\le M\le17$ and $b<R$, and let $\ell=M-1$. We bound $\ell\,\nn{ij}$ for all pairs by numbers that depend only on the six quantities
\begin{equation}\label{N:eq:six}
 \frac H\nu,\ e,\ d,\ c,\ b,\ u,\qquad 0<\frac H\nu<e<d<c<b,\quad u>0 ,
\end{equation}
and then two programs check that the sum $\Phi$ of these bounds is at most $2m\ell$. Recall that $\nu=M-5$, $a=b+u$, $G=e+H$ and $R=c+d+G$.

\step{Notation} For $Y>0$ and an integer $K\ge0$ let
\[
 \cl XYK=\min\bigl(K,\max(0,\lceil X/Y\rceil)\bigr),\qquad \kappa(T,x)=\cl{MT}x\ell .
\]
By~\eqref{N:eq:h} with $y=0$ we have $\ell\,\hh ij\le\kappa(S(ij)+j,\,i)$. For positive $x,S,i,j$ let
\[
 \theta(x,S;i,j)=\cl{M(x-S)+j}i\ell\ \text{ if }x>S,\qquad\theta(x,S;i,j)=0\ \text{ if }x\le S .
\]
This is nondecreasing in $x$. By~\eqref{N:eq:cut} it is, for $i>j$ and $S=S(ij)>0$, an upper bound for $\ell$ times the probability that the cut at $x$ is efficient for the pair $ij$.

\step{The bounds}
\begin{enumerate}
\item[(B1)] $\ell\,\nn{ab}\le E_{ab}$, where
\[
 E_{ab}=\begin{cases}
 \kappa(R-b,b)+\kappa(R-a,a)&\text{if }R<a+b,\\
 \ell+\min\bigl(\kappa(R-b,b),\kappa(R-a,a)\bigr)&\text{if }a+b<R<a+b+c,\\
 0&\text{if }R>a+b+c.\end{cases}
\]
\item[(B2)] $\ell\,\nn{cd}\le E_{cd}=\kappa(R-a-2G,\,a-e)+\kappa(R-b-2G,\,b-e)$.
\item[(B3)] Let $\{i,y\}=\{a,b\}$, $j\in\{c,d,e\}$ and $S=S(ij)$. Let $c'>d'$ be the two labels of $\{c,d,e\}\setminus j$. Let
\[
 Q_{ij}=\theta(c',S;i,j)+\theta(d',S;i,j)+\nu\min\bigl(\theta(e,S;i,j),\theta(H,S;i,j)\bigr),
\]
but let $Q_{be}=0$, and replace $Q_{bd}$ by $\min(\ell,Q_{bd})$. Then $\ell\,\nn{ij}\le E_{ij}$, where
\[
 E_{ij}=\begin{cases}
 \kappa(S+j,i)+\kappa(S+i,j)&\text{if }S<0,\\
 \min\bigl(\ell+\kappa(S+j,i),\ \theta(y,S;i,j)+Q_{ij}\bigr)&\text{if }0<S<y,\\
 0&\text{if }S>y.\end{cases}
\]
\item[(B4)] Let $\{i,y\}=\{a,b\}$, and let $S(iw)>0$ for all $w\in W$. Let $U_i$ be the maximum of $0$ and of the numbers
\[
 \min\Bigl(q\ell,\ q-1+\min_{Y\in\{H,\,qe\}}\cl{Mq(i-R)+(2M+1)Y}i{q\ell}\Bigr)
\]
for those $q\in\{1,\dots,\nu\}$ with $q(R-i)<2H$ and $R-i<2e$. Then $U_i$ is an upper bound for $\ell$ times the sum over $w\in W$ of the probability that the cut at $y$ is efficient for the pair $iw$. In particular $\ell\sum_{w\in W}\nn{bw}\le U_b$.
\item[(B5)] Let $u<c$. Let $V_1=\min(\nu\ell,U_a)$ if $R-u>c+2\min(e,H)$, and $V_1=\nu\ell$ otherwise. Then
\[
 \ell\sum_{j\in W\cup\{e\}}\nn{aj}\le E_W=\begin{cases}
 \min\bigl(V_1+E_{ae},\,(\nu+1)\ell\bigr)&\text{if }R-u-2e>d,\\
 V_1+E_{ae}&\text{otherwise.}\end{cases}
\]
\item[(B6)] Let $u>c$. If $R-u>c+2\min(e,H)$, let $V_2=\min(\nu\ell,U_a)$. Otherwise let $V_2=\nu\ell+P$. Here $P=0$ if $R<u$ or if there is no $q\in\{1,\dots,\nu\}$ with $q(R-u-c)<2H$ and $R-u-c<2e$. If there is such a $q$ and $R>u$, let $q$ be the largest one and
\[
 P=\min\Bigl(q\ell,\ q-1+\cl{Mq(R-u)}a{q\ell},\ q-1+\cl{Mq(R-u+c)}{2a}{q\ell}\Bigr).
\]
For each $t\in\{e,H\}$ with $S_t=R-u-2t>0$ let
\[
 V^{(t)}=U_a+\nu\bigl(\theta(c,S_t;a,t)+\theta(d,S_t;a,t)+(\nu+1)\,\theta(e,S_t;a,t)\bigr).
\]
Then $\ell\sum_{j\in W\cup\{e\}}\nn{aj}\le E_W$, where $E_W$ is $E_{ae}$ plus the minimum of $V_2$ and these $V^{(t)}$.
\item[(B7)] $\ell\bigl(\sum_{j\in D}\nn{bj}+\nn{cd}\bigr)\le E_b$, where $E_b=\min\bigl(E_{bc}+E_{bd}+E_{be}+U_b+E_{cd},\ \omega\ell+2\bigr)$ with $\omega=6$ for $u<c$ and $\omega=3$ for $u>c$.
\end{enumerate}
Let $\Phi=E_{ab}+E_{ac}+E_{ad}+E_W+E_b$. If $u>c$, let $\Phi$ be the minimum of this number and of $2m\ell+E_{ab}+E_{cd}$.

\begin{slemma}\label{N:lem:Phi}
For each generic list with $M\ge8$ and $b<R$ the bounds \textup{(B1)} to \textup{(B7)} hold, and $\ell\sum_{\{i,j\}}\nn{ij}\le\Phi$.
\end{slemma}

\begin{proof}
(B1) We have $S(ab)=R-a-b$. The bounds for $S(ab)<0$ and $0<S(ab)<c$ are Lemma~\ref{N:lem:pair}(i),(ii) with $S(ab)+a=R-b$ and $S(ab)+b=R-a$. If $S(ab)>c$, no cut is efficient by Lemma~\ref{N:lem:pair}(iii).

(B2) $S(cd)=a+b+G-c-d>G$. So only the cuts at $a$ and $b$ can be efficient. Consider the cut at $b$. The other kicks are $a$, $-c$, $-d$ and the labels $e$ and $W$, and their sum is $T=a+G-c-d=a+2G-R$. The cut is efficient if $T<0$ and $X\in(MT,0)$. If the age of $a$ goes up by one, $X$ goes up by at least $a-e$. So by Lemma~\ref{N:lem:insert}, applied to the kicks with opposite signs and to $i=a$, $\delta=a-e$, $\lambda=0$, the probability is at most $\frac1\ell\kappa(R-a-2G,a-e)$. The cut at $a$ is treated in the same way.

(B3) For $S<0$ this is Lemma~\ref{N:lem:pair}(i). Let $S>0$. The largest positive kick is $y$, so no cut is efficient for $S>y$. Let $S<y$. The first number in the minimum comes from Lemma~\ref{N:lem:pair}(ii). For the second one we add up the bounds $\theta(x,S;i,j)$ for the cuts at all positive kicks $x$. These are $y$, $c'$, $d'$ and the labels $w\in W$. Each $w$ is less than $e$ and less than $H$. For the pair $be$ only the cut at $a$ can be efficient by the proof of~\eqref{N:eq:low}, and for $bd$ only those at $a$ and $c$ by the proof of Lemma~\ref{N:lem:bside}(ii).

(B4) We have $y-S(iw)=i-R+2w$. Let $q$ be the number of $w\in W$ for which this is positive, and let $\Omega$ be their sum. Let $q\ge1$. By~\eqref{N:eq:cut} the number in question is at most the sum over these $w$ of
\[
 \min\Bigl(\ell,\Bigl\lceil\frac{M(i-R+2w)+w}i\Bigr\rceil\Bigr).
\]
A sum of $q$ numbers $\lceil t_k\rceil$ is less than $\sum t_k+q$, so it is at most $q-1+\lceil\sum t_k\rceil$. Hence we have the bound
\[
 \min\Bigl(q\ell,\ q-1+\Bigl\lceil\frac{Mq(i-R)+(2M+1)\Omega}i\Bigr\rceil\Bigr).
\]
Now $\Omega\le H$ and $\Omega<qe$. So we may replace $\Omega$ by $Y=H$ or $Y=qe$. Also $0<q(i-R)+2\Omega$ is at most $q(i-R)+2Y$ for both, so $q$ is one of the numbers over which the maximum is taken. For $i=b$ all $S(bw)$ are positive, and only the cut at $a$ can be efficient, by the proof of~\eqref{N:eq:low}.

(B5) The bound $\nu\ell$ and the bound $(\nu+1)\ell$ are Lemma~\ref{N:lem:W}. Let $R-u>c+2\min(e,H)$. Then $S(aw)=R-u-2w>c$ for all $w\in W$. So only the cut at $b$ can be efficient, and~(B4) gives the bound $U_a$.

(B6) For $R-u>c+2\min(e,H)$ the bound $U_a$ holds as before. In this case $S(aw)>c$ implies $\nn{aw}\le1$, which gives $\nu\ell$. In the other case we use $\ell\,\nn{aw}\le\ell+\ell(\nn{aw}-1)^+$. Let $\nn{aw}>1$ for exactly $q$ labels $w\in W$, and let $q\ge1$. By~\eqref{N:eq:two} these labels satisfy $2w>R-u-c$. The sum of these inequalities gives $q(R-u-c)<2H$, and $w<e$ gives $R-u-c<2e$. For each such $w$ we have
\[
 0<\ell(\nn{aw}-1)\le\ell\,\hh aw\le\kappa(S(aw)+w,a)=\cl{M(R-u-w)}a\ell .
\]
So $R-u-w>0$, and in particular $R>u$. Both $R-u$ and $\frac12(R-u+c)$ are larger than $R-u-w$. With the inequality for sums of rounded numbers used above, the sum of the $q$ excesses is at most the expression for $P$. This expression does not decrease if $q$ increases, so we may take the largest $q$ allowed. This proves the bound $V_2$.

Let $S_t>0$. Then $S(aw)=R-u-2w>S_t>0$ for all $w\in W$, since $w<t$. The cuts at $b$ contribute at most $U_a$ in total by~(B4). For each $w$ the other positive kicks are $c$, $d$, $e$ and $W\setminus w$. By~\eqref{N:eq:cut} the cut at $x$ contributes at most $\cl{M(x-S(aw))+w}a\ell$ if $x>S(aw)$, and nothing otherwise. This is at most $\theta(x,S_t;a,t)$. Apart from $c$ and $d$ these are $\nu$ labels, and they are at most $e$. In $V^{(t)}$ there is one more term than necessary.

(B7) This is Lemma~\ref{N:lem:bside}(ii),(iii) together with (B2), (B3) and (B4).

By Lemma~\ref{N:lem:support} the pairs in $D$ other than $cd$ do not contribute. So the sum of the bounds is a bound for $\ell\sum\nn{ij}$. If $u>c$, then $\sum_{j\in D}(\nn{aj}+\nn{bj})\le2m$ by~\eqref{N:eq:small}, which gives the last bound.
\end{proof}

\begin{sproposition}[computer]\label{N:prop:finite}
Let $8\le M\le17$. For all points~\eqref{N:eq:six} whose coordinates are linearly independent over the rational numbers and which satisfy $b<R$ we have $\Phi\le2m\ell$. Hence~\eqref{N:eq:key} holds for $8\le M\le17$ and $b<R$.
\end{sproposition}

The second sentence follows from the first and Lemma~\ref{N:lem:Phi}, since the six coordinates of a generic list are linearly independent over the rational numbers. The first sentence is checked by each of two programs, \texttt{two\_reduced.cpp} and \texttt{simplicial\_prove.cpp}. They were written by two different AI systems and use different subdivisions. We describe the method, which is also used in the next section.

\step{The method of cells} All conditions in the definition of $\Phi$ are signs of linear forms with integer coefficients in the six coordinates, and all values are obtained from numbers $\cl XYK$ with such forms $X,Y$. A \emph{cell} is a closed convex cone with interior points, given by integer vectors on its extreme rays. All computations are in exact integers.

A form that is nonnegative on all rays of a cell, and not identically $0$, is positive in the interior. So the program knows the sign of a form in the interior, or the form has both signs on the rays. In the second case the sign is undecided, and the program takes the larger of the bounds for the possible signs. The denominators $Y$ that occur are $a,2a,b,c,d,e,a-e,b-e$. They are nonnegative on all rays. The program bounds $\cl XYK$ in the interior by the largest value on the rays. Here a ray with $X\le0$ has the value $0$, and a ray with $X>0=Y$ has the value $K$. This is correct: if the largest value is $k<K$, then $X\le kY$ on all rays, hence in the whole cell. In this way the program gets an upper bound for $\Phi$ in the interior of the cell. If it is at most $2m\ell$, or if $R\le b$ on all rays, the cell is closed. Otherwise the program cuts the cell into two by a hyperplane $F=0$, where $F$ is a form with integer coefficients and with both signs on the rays. If there is a cell that it can neither close nor cut, the program stops with an error. If all cells are closed, the claim is proved: a point with linearly independent coordinates lies on none of the cutting hyperplanes, so it lies in the interior of a closed cell.

The first program starts with the cone~\eqref{N:eq:six}. A cell can have many rays. If a cell is cut, the new rays are the intersections of the hyperplane with the two-dimensional faces of the cell. Two rays span such a face if and only if no third ray satisfies all the constraints that are equalities on both. The program keeps the list of these constraints for each ray. For $M=8,\dots,17$ it needs $1513,777,375,217,131,93,55,51,29,21$ cells, including those that are cut, together $3262$.

The second program uses the differences of successive coordinates in~\eqref{N:eq:six} and $u$ as coordinates. Then the cone becomes the set of vectors with nonnegative entries. Each of its cells has exactly six rays. If a form is positive on one ray and negative on another, the ray in the plane of these two on which the form is $0$ replaces one or the other, and this gives the two parts. It closes the ten cases with $16\,542$ cells, not counting those that are cut.

\section{Two negative kicks: up to seven kicks}\label{N:sec:base}

\begin{sproposition}[computer]\label{N:prop:seven}
\begin{enumerate}
\item[\textup{(i)}] Proposition~\ref{N:prop:base} is true: $\Delta_2(B)\ge0$ for generic lists $B$ of $4$ or $5$ magnitudes.
\item[\textup{(ii)}] \eqref{N:eq:key} holds for $M=6$ and $M=7$.
\end{enumerate}
\end{sproposition}

Both parts are proved with the method of cells. The coordinates are now the magnitudes $a_1<a_2<\dots<a_M$ themselves, and the first cell is the cone $0\le a_1\le\dots\le a_M$. We say what is counted.

\step{The count} Let $1\le s\le M-1$. Consider the triples that consist of a set of $s$ negative kicks, a label $i$ and an unordered pair $\{r,M-r\}$ of reversed arrangements of the ages $1,\dots,M-1$ for the other labels. Let $\chi$ be the sign of $v_i$. The kick $i$ is efficient if and only if
\begin{equation}\label{N:eq:sigma}
 \chi S>0,\qquad\chi X_i<0,\qquad\chi(MT_i-X_i)<0 .
\end{equation}
Indeed, if $i$ is efficient, $v_i=S-T_i$ has the sign of $S$. Condition~\eqref{N:eq:sigma} is the same for both arrangements in a pair. Let $A_s(B)$ be the number of triples with~\eqref{N:eq:sigma}. There are $\frac12(M-1)!$ pairs of arrangements, so
\begin{equation}\label{N:eq:count}
 e_s(B)=\frac{2A_s(B)}{\binom Ms(M-1)!},\qquad \sum_{\{i,j\}}\nn{ij}=\frac{2A_2(B)}{(M-1)!} .
\end{equation}

In a cell the program finds an upper bound for $A_s(B)$. It omits a triple if one of the forms $\chi S$, $-\chi X_i$, $-\chi(MT_i-X_i)$ cannot be positive in the interior of the cell, and it also uses that~\eqref{N:eq:sigma} implies $\chi T_i<0$. The remaining triples are grouped by the sign vector $\chi v$. For two opposite sign vectors only one of the sums $\chi S$ can be positive. So the program takes the larger one of the two numbers of triples, and adds these numbers over all pairs of opposite sign vectors.

\step{Part (ii)} By~\eqref{N:eq:count} the claim is $A_2(B)\le(M-2)(M-1)!$. The program \texttt{graded\_cones.cpp} proves this with $15\,263$ cells for $M=6$ and with $121\,819$ cells for $M=7$. A second program, \texttt{two\_simplex.cpp}, proves it too. It was written later by another AI system from the text of this supplement alone. Its cells are simplicial cones, as in Section~\ref{S:sec:seven}, and it needs $12\,277$ and $152\,637$ cells.

\step{Part (i)} For $M=4$ and $M=5$ inequality~\eqref{N:eq:key} is not used. We use the recursion~\eqref{N:eq:rec} down to three kicks. Let
\[
 Z_s(B)=\frac{M!}2\binom Ms \Delta_s(B).
\]
Multiplication of~\eqref{N:eq:rec} by $\frac12(M-1)!\binom Ms$ gives
\begin{equation}\label{N:eq:Z}
 Z_s(B)=(M-1)!\binom{M-2}{s-1}-A_s(B)+\sum_{i\in B}\bigl(Z_{s-1}(B\setminus i)+Z_s(B\setminus i)\bigr).
\end{equation}
Always $Z_s=Z_{M-s}$ and $Z_0=Z_M=0$. For two kicks $\Delta_1=0$, since the path has a passage if and only if the smaller kick comes first, and this has probability $\frac12$. For three kicks $x<y<z$ we claim
\begin{equation}\label{N:eq:three}
 Z_1=Z_2=\one[2x>y]+\one[2x>z] .
\end{equation}
By~\eqref{N:eq:Z} this says that $A_1=2-\one[2x>y]-\one[2x>z]$. Let $p$ be the label of the cut and let $k_1<k_2$ be the other two. There is one pair of arrangements. If the negative kick is $p$, then $S$ must be negative and $X_p,MT_p-X_p>0$ holds. This is one triple if $z>x+y$, for $p=z$. If the negative kick is not $p$, then~\eqref{N:eq:sigma} says that $T_p<0$, $p>-T_p$ and that both $X_p$ and $3T_p-X_p$ are negative. So the negative kick is $k_2$, $p>k_2-k_1$, and $2k_1-k_2<0$. For $p=z$ this is $y>2x$. For $p=y$ it is $z<x+y$ and $z>2x$. For $p=x$ it would be $x>z-y$ and $z>2y$, which is impossible for $x<y$. So $A_1=1+\one[y>2x]$ if $z>x+y$, and then $z>2x$. And $A_1=\one[y>2x]+\one[z>2x]$ if $z<x+y$. This proves~\eqref{N:eq:three}.

The program \texttt{grade\_joint.cpp} takes the list $B$ of $M=4$ or $5$ kicks, $s=2$, and all its sublists of at least three kicks with all $s$ that occur in~\eqref{N:eq:Z}, up to $Z_s=Z_{M-s}$. In a cell it computes lower bounds for all these $Z_s$, from the small sublists to the large ones. For three kicks it uses~\eqref{N:eq:three} and counts only the inequalities that hold in the whole cell. For the others it uses~\eqref{N:eq:Z} and the upper bound for $A_s$. A negative lower bound for a proper sublist is replaced by $0$. This is allowed: $Z_1\ge0$ by Theorem~\ref{N:thm:one}, and for $M=5$ also $Z_2\ge0$ for sublists of four kicks by the run for $M=4$. The cell is closed if the lower bound for $Z_2(B)$ is nonnegative. The program closes all cells, with $31$ cells for $M=4$ and $307$ for $M=5$.\qed

\medskip
Propositions~\ref{N:prop:nine}, \ref{N:prop:eight}, \ref{N:prop:eighteen}, \ref{N:prop:finite} and~\ref{N:prop:seven}(ii) contain Proposition~\ref{N:prop:key}, since $b\ne R$ for generic lists. With Proposition~\ref{N:prop:seven}(i) this completes the proof of Theorem~\ref{N:thm:two}.

\section{Two inequalities that imply the conjecture}\label{L:sec:lev}

This section reduces Conjecture~\ref{conj:K} in two ways to a single inequality. The first one is about paths that end in a special way, the second one about the time after the first of the two largest kicks. We hope that they are easier to attack. As before there are $M\ge1$ kicks of given magnitudes at the times $0,1,\dots,M-1$ in uniformly random order, now with independent fair signs, and $N$ is the number of passages. In the first part of this section a list of magnitudes is called generic if no nonempty subset of them has a signed sum equal to $0$. Let $V_k$ be the velocity after the first $k$ kicks, and
\[
 u_k=\binom{2k}k4^{-k},\qquad \sum_{k\ge0}u_kx^k=(1-x)^{-1/2},\qquad \sum_{k=0}^mu_ku_{m-k}=1 .
\]
Consider the last stretch $l,l+1,\dots,M$ on which all $V_k$ have the same sign. Let $T$ be the index $k$ in this stretch for which $|V_k|$ is smallest. For generic lists $T$ is unique, since $V_i\ne V_k$ for $i\ne k$. In words, after the $T$-th kick the velocity keeps its direction and always stays larger in size than it was then.

\pagebreak[3]
\begin{slemma}\label{L:lem:T}
Let the list be generic.
\begin{enumerate}
\item[\textup{(i)}] For $m\ge0$ kicks, all partial sums $V_1,\dots,V_m$ are positive with probability $u_m$.
\item[\textup{(ii)}] $N$ does not change if the kicks after the $T$-th one are omitted.
\item[\textup{(iii)}] For $1\le j\le M$ let $B$ be a uniformly random sublist of $j$ magnitudes, and let $\EE_B$ refer to the kicks of $B$ alone. Then
\[
 \EE\bigl[N\one[T=j]\bigr]=u_{M-j}\,\EE\,\EE_B\bigl[N\one[T=j]\bigr].
\]
\item[\textup{(iv)}] $\PP(T=M)=u_{M-1}$.
\end{enumerate}
\end{slemma}

\begin{proof}
(i) This is due to Sparre Andersen in greater generality, see~\cite{Spitzer}. Here is a direct proof by induction on $m$. The case $m=0$ is trivial. The minimum of $0=V_0,V_1,\dots,V_m$ is attained at exactly one index $k$. Given the set of the first $k$ kicks, this event says two things. All partial sums of the later kicks are positive, and all partial sums of the first $k$ kicks, taken backwards from the $k$-th one, are negative. These are independent. For $0<k<m$ their probabilities are $u_{m-k}$ and, by symmetry, $u_k$. For $k=0$ and $k=m$ the probability is that in the claim, say $q$. So $2q+\sum_{0<k<m}u_ku_{m-k}=1$, and $q=u_m$.

(ii) Up to the $T$-th kick the two paths agree. After it all velocities have the sign of $V_T$, with or without the later kicks. So each of the two paths then moves strictly monotonically to infinity on the side of $V_T$. If the puck is on the other side when the $T$-th kick comes, each path crosses $0$ exactly once more. Otherwise both paths are strictly on the side of $V_T$ at all later times. So the two paths have the same sequence of signs away from $0$, and the same $N$.

(iii) We have $T=j$ if and only if the same holds for the first $j$ kicks alone and all partial sums of the later kicks have the sign of $V_j$. The first $j$ kicks are a random sublist $B$ in random order with fair signs. Given these, the second condition has probability $u_{M-j}$, by~(i) and because the signs are fair. Now use~(ii).

(iv) The proof of~(iii) also gives $\PP(T=j)=u_{M-j}\,\EE\,\PP_B(T=j)$. By induction $\PP_B(T=j)=u_{j-1}$ for $j<M$. So $\PP(T=M)=1-\sum_{j=1}^{M-1}u_{M-j}u_{j-1}=u_{M-1}$.
\end{proof}

\begin{conjecture}\label{L:conj:lev}
For every generic list of $M\ge2$ magnitudes
\[
 \EE[N\mid T=M]\le\lambda_M,\qquad \lambda_M=\Bigl(1-\frac1{2M}\Bigr)\Bigl(1+\frac13+\dots+\frac1{2M-1}\Bigr)-\frac12 .
\]
\end{conjecture}

\begin{sproposition}\label{L:prop:lev}
If the inequality of Conjecture~\ref{L:conj:lev} holds for all sublists of two or more magnitudes of a generic list of $M$ magnitudes, including the list itself, then $\EE N\le\frac12(H_M-1)$ for this list. So Conjecture~\ref{L:conj:lev} implies Conjecture~\ref{conj:K} and the Chad conjecture. There is equality in Conjecture~\ref{L:conj:lev} if the magnitudes are different and each is larger than $M$ times the sum of all smaller ones.
\end{sproposition}

\begin{proof}
Lemma~\ref{L:lem:T}(iii) and~(iv) give
\begin{equation}\label{L:sum}
 \EE N=\sum_{j=1}^Mu_{M-j}u_{j-1}\,\EE\,\EE_B[N\mid T=j].
\end{equation}
For $j=1$ the inner mean is $0=\lambda_1$. We claim that
\begin{equation}\label{L:value}
 \sum_{j=1}^Mu_{M-j}u_{j-1}\lambda_j=\tfrac12(H_M-1).
\end{equation}
Then the first claim follows, since all coefficients in~\eqref{L:sum} are positive. Let $O_j=1+\frac13+\dots+\frac1{2j-1}$. Since $u_j=(1-\frac1{2j})u_{j-1}$, we have $u_{j-1}\lambda_j=u_jO_j-\frac12u_{j-1}$. The coefficient of $x^j$ in $(1-x)^{-a}$ is $a(a+1)\cdots(a+j-1)/j!$. Its derivative at $a=\frac12$ is $2u_jO_j$. Hence
\[
 \sum_{j\ge1}u_jO_jx^j=\tfrac12(1-x)^{-1/2}\log\frac1{1-x} .
\]
So the left side of~\eqref{L:value} is the coefficient of $x^M$ in $\frac12(1-x)^{-1}\log\frac1{1-x}$, which is $\frac12H_M$, minus $\frac12\sum_{j=1}^Mu_{M-j}u_{j-1}=\frac12$. This proves~\eqref{L:value}.

The bound of Conjecture~\ref{conj:K} extends from generic to all magnitudes, as explained in Section~\ref{S:sec:kicks}, and implies the Chad conjecture by Proposition~\ref{prop:KR}. If the magnitudes are different and each is larger than $M$ times the sum of all smaller ones, the list is generic, and the same holds for all sublists. For every sublist $B$ of $j\ge2$ magnitudes, Proposition~\ref{N:prop:equal} and the calculation in the proof of Proposition~\ref{N:prop:average} (the mean over the number of negative kicks) give $\EE_BN=\frac12(H_j-1)$. For $j=1$ both sides are $0$. By induction on $M$, \eqref{L:sum} and~\eqref{L:value} give $\EE[N\mid T=M]=\lambda_M$.
\end{proof}

Conjecture~\ref{L:conj:lev} is stronger than Conjecture~\ref{conj:K} and also open. Exact computations with about $34$ million lists of four to eight magnitudes, chosen by random starts and by climbing towards large values, found no violation. For all lists that have been counterexamples to other attempts the inequality is strict with room to spare. The event $T=M$ has the same probability for every generic list, which is what makes the reduction work. These computations are not part of the ancillary files.

\step{A second inequality of this kind} Let $M\ge2$. In this part we call a list of $M$ magnitudes $a_i$ generic if $\sum c_ia_i\ne0$ for all integers $c_i$ with $|c_i|\le M$ that are not all $0$. This is the definition of Section~\ref{S:sec:kicks}. Let $J$ be the number of kicks that come before the first of the two largest ones. Let $x_k$ be the position of the puck at time $k$. For $1\le k\le M$ this is one unit of time after the $k$-th kick. Let $S$ be the final velocity, and let $R$ be the number of sign changes in the sequence $x_J,x_{J+1},\dots,x_M,S$, after zeros are deleted. For generic lists only $x_0$ is $0$. So $R$ counts the passages from the arrival of the first of the two largest kicks on.

\begin{conjecture}\label{L:conj:tps}
For every generic list of $M\ge2$ magnitudes $\EE R\le\frac34-\frac1M$.
\end{conjecture}

\begin{sproposition}\label{L:prop:tps}
If the inequality of Conjecture~\ref{L:conj:tps} holds for all generic lists of eight or more magnitudes, then Conjecture~\ref{conj:K} and the Chad conjecture hold. There is equality in Conjecture~\ref{L:conj:tps} if the magnitudes are different and each is larger than $M$ times the sum of all smaller ones.
\end{sproposition}

\begin{proof}
Let $c_0=0$ and $c_j=\frac12(H_j-1)$ for $j\ge1$. We show $\EE N\le c_M$ for generic lists of $M\ge1$ magnitudes by induction on $M$. For $M=1$ both sides are $0$, and for $2\le M\le7$ this is proved in Section~\ref{S:sec:seven}. Let $M\ge8$. Since $x_J\ne0$ if $J\ge1$, we have $N=N'+R$, where $N'$ is the number of sign changes in $x_1,\dots,x_J$. For $J\le1$ we have $N'=0$. Given $J=j\ge2$, the first $j$ kicks are a random sublist of the other $M-2$ magnitudes in random order with fair signs, and sublists of generic lists are generic. Until time $j$ the puck moves as if only these kicks came. So $N'$ is at most the number of passages for these kicks alone. Hence $\EE[N'\mid J=j]\le c_j$ for all $j$ by the induction hypothesis, and
\begin{equation}\label{L:split}
 \EE N\le\sum_{j=0}^{M-2}\PP(J=j)\,c_j+\EE R .
\end{equation}
To find the sum, count the records, that is, the kicks that are larger in size than all kicks before them. The $k$-th kick is a record with probability $\frac1k$. So there are $H_M-1=2c_M$ records on average after the first kick. Given $J=j$, there are $2c_j$ of them on average among the first $j$ kicks. The first of the two largest kicks is always a record, and it is not the first kick with probability $\PP(J\ge1)=1-\frac2M$. The second one is a record with probability $\frac12$. No other kick after the first of the two is a record. Hence $2c_M=2\sum_j\PP(J=j)c_j+1-\frac2M+\frac12$, that is,
\begin{equation}\label{L:records}
 \sum_{j=0}^{M-2}\PP(J=j)\,c_j=c_M-\Bigl(\frac34-\frac1M\Bigr).
\end{equation}
With $\EE R\le\frac34-\frac1M$ we get $\EE N\le c_M$. As before, the bound extends to all lists, and Proposition~\ref{prop:KR} gives the Chad conjecture.

Now let the magnitudes be different and each larger than $M$ times the sum of all smaller ones. Then $x_k$ for $k\ge1$ and $S$ have the sign of the last record, as in the proof of Proposition~\ref{N:prop:equal}. So $R$ counts the records from time $J$ on whose sign differs from that of the record before. The first of the two largest kicks contributes $\frac12\PP(J\ge1)$ and the second one $\frac12\cdot\frac12$. The sum is $\frac34-\frac1M$.
\end{proof}

Conjecture~\ref{L:conj:tps} is open too. In exact computations with several hundred lists of at most seven magnitudes, among them those that refute other attempts, the inequality was never violated.

\section{The constant 27}\label{C:sec:c27}

Theorem~\ref{thm:upper} has the constant $27$, while Theorem~\ref{S:thm:A} has $30$. The proof of the smaller constant was found by Claude in the course of the formalisation, and it exists only as a Lean proof. \emph{This section describes that proof. It is not a proof itself.} The proof consists of the file \texttt{Shepp/Ceiling/Sharp27.lean} of the repository named in Section~\ref{sec:status} and the files it uses. The names there are \texttt{meanPass\_le\_27} and \texttt{expectedZeros\_le\_harmonic\_add\_27}.

\step{The statement} Lean proves that random kicks with any $K\ge1$ generic magnitudes have on average at most $\frac12(H_K-1)+\frac{27}4$ passages. With Proposition~\ref{S:prop:KR} this gives $\EE N_n\le2(H_{n+1}-1)+27$.

\step{The sum} The frame is that of Section~\ref{S:sec:concl}. The increments $F(B)$ for integer times are compared with $1$ or with the increments $\Fc(B)$ for uniform times, and passages after time~$1$ occur on average at most $\frac14$ times. In this way
\[
 2\,\EE S\le H_K-1+2\cdot\tfrac14+12.95 ,
\]
and twice the right side is less than $2(H_K-1)+27$. The number $12.95$ is the sum of the following bounds, with $k=m+1$ magnitudes in $B$.
\begin{itemize}\setlength\itemsep{1pt}
\item For $k\le6$ nothing is lost. The exact bound for up to six kicks has been proved in Lean before.
\item For $7\le k\le64$ the sum of the bounds for $\frac1k(F(B)-1)$ is at most $4.98$. Here $F(B)$ is at most $w_k=\EE|\eps_1+\dots+\eps_k|$, and also at most $u+\beta w_k$ if $u\ge0$, $0<\beta\le1$, $\beta^3k\ge1.54^2$ and $u^2\ge1.54^2+(1+\frac1{k-1})(1-\beta)^2$.
\item For $64\le m<2^{40}$ the sum of the bounds for $\frac1k(F(B)-\Fc(B))$ is at most $7.89$. This range is divided into $125$ intervals. (The table in Lean has $131$ rows, and the last six are empty.) In each of them Lean uses one bound if the largest magnitude is at least $r$ and another one if it is smaller, where $\sum_{i\in B}a_i^2=1$ and $r$ depends on the interval. The bounds follow from inequalities between rational numbers. They are checked by the kernel of Lean.
\item For $m\ge2^{40}$ the difference $F(B)-\Fc(B)$ is at most $4m^{-2/9}$, and these terms contribute at most $0.08$.
\end{itemize}

\step{What is different} If there is a large magnitude, the proof is that of Lemma~\ref{S:lem:big} with better constants. For instance, the interval grows only by the range of the partial sums and not by twice their largest absolute value. If all magnitudes are small, the method is again to swap two neighbours, but the main step is not the same. Let $x_1,\dots,x_m$ be a list with sum $0$ and square sum $1$ in random order, all $|x_j|\le A$, and let $Y$ be its sum with the weights of the integer model. The conditional variance of $Y$ under a swap, suitably normalised, has the form
\[
 Q=1+q+\nu .
\]
Here $q$ is a linear function of the squares $x_j^2$, and $\nu$ comes from the products of neighbours. Both have mean~$0$, and $\EE q^2\le\frac15A^2$, $\EE\nu^2\le\frac5{4m}$. In Section~\ref{S:sec:comp} the term $q$ is estimated by an exponential inequality, which costs an error of the order $A\sqrt{\log m}$. For $m<799$, that is, in the first $27$ of the $125$ intervals, Lean bounds the second moment of $Q-1$, like the supplement. From $m=799$ on it applies the exchangeable pair to $g(Y)\psi$ instead of $g(Y)$, with the weight
\[
 \psi=1-q+2q^2,\qquad(1+q)\psi=1+q^2(1+2q)\ge1\quad\text{if }q\ge-\tfrac12 .
\]
So $q$ disappears from the main term. The weight brings in the mean of $|Y|q$. It is bounded with Stein's equation for the function $|y|$ and the normal law with variance $\frac13$. The losses are then only of the order $A^2+A/\sqrt m$, together with the probability of the event $q<-\frac12$, which is at most $e^{-2/(9A^2)}$. The deficit $\delta(B)$ of Section~\ref{S:sec:small} and Ball's theorem are not used. The latter is replaced by the bound $0.77$ for the density of $\sum a_iU'_i$, if $\sum a_i^2=1$, which Lean proves by a direct Fourier estimate.

\section{Programs}\label{S:sec:programs}

All programs were written by AI systems, and no human has checked them. Each of them runs in at most about two minutes. The Python programs are ancillary files of this document (folder \texttt{anc}). The programs in C and C++ are contained in the ancillary file \texttt{c\_programs.py}, which writes them to disk and compares their SHA-256 sums. The Lean repository named in Section~\ref{sec:status} does not contain these programs. The long numbers are the SHA-256 sums of the files. 

\step{Numbers in the comments} In the comments of the programs, Section~3, Lemma~9.5 or formula~(3.13) of the supplement means Section~S3, Lemma~S9.5 or formula~(S3.13).

The programs for two negative kicks were written before the present text. In their comments and output the letters $k,m,M,N$ stand for $M,m,\ell,\nu$ in Section~\ref{N:sec:finite}.

\step{Which program is needed for what} The programs used in proofs are needed for the following statements. The other theorems need no program.
\begin{itemize}\setlength\itemsep{0pt}
\item \texttt{constant30.py}: Theorem~\ref{S:thm:A}.
\item \texttt{seven\_kicks\_cert.cpp}: Theorem~\ref{S:thm:B}(i) for $n\ge3$.
\item \texttt{signs\_table.py}: Theorem~\ref{S:thm:B}(iii). It needs no other program.
\item \texttt{random\_times\_cert.cpp} and \texttt{random\_times\_constants.py}: Theorem~\ref{S:thm:X}.
\item \texttt{grade\_joint.cpp}, \texttt{graded\_cones.cpp} (both include \texttt{grade\_batch.hpp}, whose content is only used with an option that we do not set) and \texttt{two\_reduced.cpp}: Theorem~\ref{N:thm:two}. Proposition~\ref{N:prop:gaps}, an example, is computed by \texttt{check\_examples.py}.
\item \texttt{group\_table.c} and \texttt{group\_bounds.py}: only Section~\ref{S:sec:groups}, that is, Proposition~\ref{S:prop:groups} and what follows from it, namely Proposition~\ref{S:prop:grouproots}, the bound with $\frac5{12}$ in Proposition~\ref{S:prop:groupcor}(a), and Proposition~\ref{S:prop:groupcor}(b) and~(c). Part~4 of \texttt{group\_bounds.py} belongs to the first proof of Theorem~\ref{S:thm:B}(iii) and is no longer used.
\end{itemize}

\begin{center}\small
\begin{tabular}{@{}ll@{}}
\toprule
\multicolumn{2}{@{}l}{\emph{Used in proofs}}\\[2pt]
\texttt{seven\_kicks\_cert.cpp} & Proposition~\ref{S:prop:cert}, four to seven kicks\\[-1pt]\multicolumn{2}{@{}l@{}}{\scriptsize\texttt{faeb90ad8185078ec54c1a03de33c1b3b43be08907d0e1308175551644fd84ae}}\\[3pt]
\texttt{random\_times\_cert.cpp} & the two tables of Section~\ref{S:sec:exponents}\\[-1pt]\multicolumn{2}{@{}l@{}}{\scriptsize\texttt{4884412679552f3ae199984a435711dd20fc37f5622c6e85a7adcdae4f8bdff0}}\\[3pt]
\texttt{random\_times\_constants.py} & the comparisons marked with a dagger in Section~\ref{S:sec:exponents}\\[-1pt]\multicolumn{2}{@{}l@{}}{\scriptsize\texttt{be042d0485d8f9e13b6b9ca20f65d8fd14e99bf656fa9ee70eb36a115fdcce75}}\\[3pt]
\texttt{constant30.py} & the constants of Sections~\ref{S:sec:small} to~\ref{S:sec:concl}\\[-1pt]\multicolumn{2}{@{}l@{}}{\scriptsize\texttt{ce0d5eac57cf6562ee2bc478d0cca9644f81b6862e2f7c1930d6702e7dc46e61}}\\[3pt]
\texttt{signs\_table.py} & the table and the comparisons in Section~\ref{S:sec:signs}, $K\le200$\\[-1pt]\multicolumn{2}{@{}l@{}}{\scriptsize\texttt{5358a006acc80bb9622e01094f1b306a3e6b13ea4f223f5d40d9e0c55cc6ec97}}\\[3pt]
\texttt{group\_table.c} & Lemma~\ref{S:lem:table}, $m<160$\\[-1pt]\multicolumn{2}{@{}l@{}}{\scriptsize\texttt{65b4bc19f7246713a3252c24740ea8889a4d035fe507095fab128cadf6c95d02}}\\[3pt]
\texttt{group\_bounds.py} & the other finite evaluations of Section~\ref{S:sec:groups}\\[-1pt]\multicolumn{2}{@{}l@{}}{\scriptsize\texttt{4aa61d14c1765f225cfdb17bbaadb129893223ab38f005f40e33a37e782e0dbe}}\\[3pt]
\texttt{grade\_joint.cpp} & Proposition~\ref{N:prop:seven}(i), four and five kicks\\[-1pt]\multicolumn{2}{@{}l@{}}{\scriptsize\texttt{0f0f88cf58cb92b7d5756eac099ed0ae366c9805bcc06b7e13b0b09ca533c66f}}\\[3pt]
\texttt{graded\_cones.cpp} & Proposition~\ref{N:prop:seven}(ii), six and seven kicks\\[-1pt]\multicolumn{2}{@{}l@{}}{\scriptsize\texttt{93fe07b65803bb99c8fa4a09fb90859b529529e58d8015990476d392c4f805ad}}\\[3pt]
\texttt{grade\_batch.hpp} & included by the previous two\\[-1pt]\multicolumn{2}{@{}l@{}}{\scriptsize\texttt{22db5619efa96c5b3d383b871f7243d35466443c5c5b39ff2864b6f9ecb578e0}}\\[3pt]
\texttt{two\_reduced.cpp} & Proposition~\ref{N:prop:finite}, $8$ to $17$ kicks\\[-1pt]\multicolumn{2}{@{}l@{}}{\scriptsize\texttt{6ca2c95d058291846c9838a57e0d19737dd442aa84c8ae70e9d152dd3b6e7db4}}\\[3pt]
\bottomrule
\end{tabular}

\medskip
\begin{tabular}{@{}ll@{}}
\toprule
\multicolumn{2}{@{}l}{\emph{Second programs and tests}}\\[2pt]
\texttt{simplicial\_prove.cpp} & Proposition~\ref{N:prop:finite} with another subdivision\\[-1pt]\multicolumn{2}{@{}l@{}}{\scriptsize\texttt{6cafc9b9caf515906d12d768c0d7fb7f176656ea028e4b0c1fd22aa7c9ea31e5}}\\[3pt]
\texttt{sec49\_bounds.hpp} & the function $\Phi$ for the previous program\\[-1pt]\multicolumn{2}{@{}l@{}}{\scriptsize\texttt{a36c77213dc9856f027e7bcfc32557822406c398ff92f475a1fc9aa104a0ca35}}\\[3pt]
\texttt{two\_simplex.cpp} & Proposition~\ref{N:prop:seven}(ii) with simplicial cones\\[-1pt]\multicolumn{2}{@{}l@{}}{\scriptsize\texttt{b905e5f0ea29e7bdec7d7f04b5600c87578f2eed2a0bc918613bb13587474756}}\\[3pt]
\texttt{bb.cpp} & Theorem~\ref{N:thm:two} for $M\le6$ without Section~\ref{N:sec:step}\\[-1pt]\multicolumn{2}{@{}l@{}}{\scriptsize\texttt{9465d6359546db39341635183d0d005c7f8a6aa5cf6ebc3297693786734b71d7}}\\[3pt]
\texttt{hand8.py} & each step in the proof of Lemma~\ref{N:lem:match}\\[-1pt]\multicolumn{2}{@{}l@{}}{\scriptsize\texttt{7de4ae670e83ca67417d4a89b473b32bd31ca92e9ccc120830569f471b778bb3}}\\[3pt]
\texttt{four\_slots.py} & Lemma~\ref{N:lem:match} by a search for a matching\\[-1pt]\multicolumn{2}{@{}l@{}}{\scriptsize\texttt{9139377e46910d51a8872518ea5775d49a478a61638b51e1f74215a34774c3b3}}\\[3pt]
\texttt{check\_examples.py} & Proposition~\ref{N:prop:gaps}, tests of Section~\ref{N:sec:step}\\[-1pt]\multicolumn{2}{@{}l@{}}{\scriptsize\texttt{02d88a5bad2bb0e8b80f7297bbd153caea93127eae9878be53e7c742ad814ac5}}\\[3pt]
\texttt{cones.cpp} & a second program for six and seven kicks\\[-1pt]\multicolumn{2}{@{}l@{}}{\scriptsize\texttt{2593452959cf2090b842df82c03e2301382ab0c3c5081593e4b78e813b2278ee}}\\[3pt]
\texttt{check\_supplement.py} & identities of Sections~\ref{S:sec:kicks} and~\ref{S:sec:comp}\\[-1pt]\multicolumn{2}{@{}l@{}}{\scriptsize\texttt{7934a4ae6b679c341c8459dfa9f8c56cd5ecde3678548e03522a9a210d464852}}\\[3pt]
\texttt{check\_numbers.py} & examples and numbers in the text\\[-1pt]\multicolumn{2}{@{}l@{}}{\scriptsize\texttt{fb4836a5212ca53946656cf83a1716bf69cc02b42058c41e572aa9f8f8e0b18d}}\\[3pt]
\texttt{insertion\_brute.py} & the examples of Section~\ref{S:sec:fails}\\[-1pt]\multicolumn{2}{@{}l@{}}{\scriptsize\texttt{58499e2ec70fb7a1fc4f9a70c65e63214d4c5b716319a0fec381d386f45db098}}\\[3pt]
\bottomrule
\end{tabular}
\end{center}

\step{Commands} The C++ programs need a C++17 compiler, and the programs for kicks and \texttt{group\_table.c} also need $128$-bit integers. The Python programs need only the standard library and are started without arguments.
{\small
\begin{verbatim}
for k in 4 5 6 7; do c++ -std=c++17 -O2 -DK=$k seven_kicks_cert.cpp -o c$k; done
./c4 0 1; ./c5 0 1; ./c6 1 2; ./c7 4 5
for k in 6 7; do c++ -std=c++17 -O2 -DK=$k cones.cpp -o d$k; done
./d6 1 2; ./d7 4 5
c++ -std=c++17 -O2 -ffp-contract=off random_times_cert.cpp -o rt; ./rt
cc -O3 group_table.c -lm -o gt; ./gt
python3 constant30.py
python3 random_times_constants.py
python3 signs_table.py
python3 group_bounds.py
c="c++ -std=c++17 -O2 -ftrapv -UNDEBUG"
for k in 4 5; do $c -DK=$k grade_joint.cpp -o j$k; ./j$k 2; done
for k in 6 7; do $c -DK=$k graded_cones.cpp -o g$k; ./g$k 2 0 1; done
$c two_reduced.cpp -o tr; for k in $(seq 8 17); do ./tr $k; done
$c simplicial_prove.cpp -o sp; ./sp
for k in 6 7; do c++ -std=c++17 -O3 -DM=$k two_simplex.cpp -o s$k; ./s$k; done
$c bb.cpp -o bb; ./bb 4 2 0 1 60; ./bb 5 2 0 1 60
for p in $(seq 0 39); do ./bb 6 2 $p 40 60; done
python3 hand8.py; python3 four_slots.py; python3 check_examples.py
\end{verbatim}
}
The runs of \texttt{seven\_kicks\_cert.cpp} end with \texttt{PROVED}, \texttt{random\_times\_cert.cpp} ends with \texttt{PASS}, and \texttt{signs\_table.py} and \texttt{group\_bounds.py} end with \texttt{all checks passed}. The option \texttt{-ftrapv} stops the programs for two negative kicks if a signed integer overflows, and \texttt{-UNDEBUG} keeps their assertions active. The first three of them end with \texttt{PASS}, the fourth reports \texttt{status=CLOSED} for each number of kicks, \texttt{two\_simplex.cpp} ends with \texttt{PASS}, and \texttt{bb.cpp} ends with \texttt{ALL <= target}. The option \texttt{-ffast-math} must not be used.

\end{document}